\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[nomath]{lmodern}

\usepackage{needspace}
\usepackage{array}
\usepackage{xurl}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,longtable}
\usepackage[margin=28mm,headheight=14pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{153D54}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Abelian logarithms, division orbits and a p-adic Schanuel problem},pdfauthor={Sihan Chen}}
\allowdisplaybreaks[2]
\hypersetup{bookmarksdepth=2}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\et}{\text{\'{e}t}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\G}{\mathbb{G}}

\DeclareMathOperator{\Lie}{Lie}

\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\aug}{aug}

\newcommand{\AbQ}{\mathbb Q}
\newcommand{\AbZ}{\mathbb Z}
\newcommand{\AbC}{\mathbb C}
\newcommand{\AbA}{\mathbb A}

\newcommand{\AbG}{\mathbb G}
\newcommand{\AbP}{\mathbb P}
\newcommand{\AbD}{\mathcal D}
\newcommand{\AbLie}{\operatorname{Lie}}
\newcommand{\Abtr}{\operatorname{trdeg}}
\newcommand{\AbEnd}{\operatorname{End}}
\newcommand{\AbSym}{\operatorname{Sym}}
\newcommand{\AbGal}{\operatorname{Gal}}

\newcommand{\Abaug}{\operatorname{aug}}
\newcommand{\AbdR}{\mathrm{dR}}

\newcommand{\Abwt}{\mathcal W}
\newcommand{\AbTay}{\mathcal T}
\newcommand{\AbO}{\mathcal O}

\newcommand{\cmp}{\mathsf{M}}
\newcommand{\num}{\mathsf{N}}
\newcommand{\alg}{\mathsf{A}}
\newcommand{\shp}{\mathsf{S}}
\newcommand{\emailaddr}{\href{mailto:3565586261@qq.com}{\texttt{3565586261@qq.com}}}
\newcommand{\exttag}[1]{\par\smallskip\noindent{\color{ink}\bfseries #1}\enspace\ignorespaces}

\title{\bfseries Abelian logarithms, division orbits\\and a \(p\)-adic Schanuel problem}
\author{Sihan Chen}
\date{28 December 2026 \enspace\textperiodcentered\enspace Research draft}
\begin{document}
\maketitle
\begin{abstract}
We consider a point on the universal vector extension of
an abelian variety of dimension \(g\) over the algebraic
numbers. Suppose its projection generates a dense cyclic
subgroup. We give an argument for the lower bound \(2g\)
on the transcendence degree of the point and its numerical
\(p\)-adic logarithm, using specified comparison and
approximation results from the OpenAI preprints. A quotient
formula for differential rank reduces the problem to points
over finite extensions of \(\Q_p\). The main comparison
step constructs joint measurements of path systems with
both endpoints moving. It uses the same arithmetic
representatives for the ordinary and auxiliary equations
at each receiving place. We separate the division-orbit
calculation for toric extensions from the transcendence
bound. For algebraic points we use a theorem of He and
Jian to describe the inverse image of a logarithmic span
by a quotient and a finite-rank subgroup. On generating
curves this gives a finiteness criterion uniform in the
prime and embedding.
\end{abstract}

\medskip
\noindent\begin{minipage}{\linewidth}
\small
Time constraints prevented a comprehensive check for overlap
with the literature. Readers who notice substantial overlap
between this paper and any published work are invited to
contact the author at \emailaddr.
\end{minipage}

\section{Introduction}\label{intro}

An algebraic point and an arbitrary \(p\)-adic point pose different
questions. For an algebraic point the issue is which polynomial
relations its logarithm satisfies. For an arbitrary point one must
also count the freedom in the point itself. In a descent argument
this distinction arises as soon as a point is known only to lie
over a local field. A finite extension of \(\Q_p\) contains elements
transcendental over \(\Q\).

\subsection{Statement and status}
Fix a prime \(p\) and an embedding of the algebraic numbers in
\(\AbC_p\). Write \(A^\natural\) for the universal vector extension
of an abelian variety \(A/\overline{\AbQ}\), with convention
\[
 0\longrightarrow H^1(A,\AbO_A)^\vee\longrightarrow A^\natural
       \longrightarrow A\longrightarrow 0,
 \qquad
 \AbLie A^\natural=H_1^{\AbdR}(A).
\]
We write \(L_A=\AbLie A^\natural\).
The numerical logarithm on \(A^\natural(\AbC_p)\) is the unique
extension by division of the analytic group logarithm at zero.
In fact each point of \(A(\AbC_p)\) is congruent modulo any small
open subgroup to a point over a finite extension of \(\AbQ_p\),
by smooth local approximation. A multiple of that point, hence
of the original point, belongs to the open subgroup by compactness
over the finite extension. For \(A^\natural\) first apply this to
the image of a small open subgroup in \(A\), lift inside the
subgroup, and take a further power of \(p\) on the vector kernel.

\exttag{Notation and external inputs.}
We use \(\alg\) for the assertion of
He and Jian \cite[Theorem~1.2]{HJ} that the ordinary logarithm of a
dense cyclic \emph{algebraic} point is generic in \(\Lie A\).
We write \(\num\) for the following assertion for every such \(A\)
and every dense cyclic \(P\in A(\C_p)\), with no algebraicity
condition on \(P\),
\[
       \Abtr_{\overline{\Q}}\overline{\Q}(P,\log_A P)\ge\dim A.
\]
It implies \(\alg\). We use \(\cmp\) for the joint
measurement property in Definition~\ref{def:comparison}.
Theorem~\ref{thm:m-real} derives it for the abelian systems
from the specified preprint results and the arithmetic data
of Sections~3 and 10. That proof uses neither \(\alg\) nor
\(\num\).

We use the comparison and approximation results of OpenAI
\cite{AbAT,AbAC,AbMP,AbOZ,AbPS} as external inputs where
specified. The statements below that depend on them are
implications from the cited results in the indicated versions.
We do not independently verify those inputs.

\exttag{A case without a comparison assumption.}
Let \(K_p\) denote the algebraic closure of \(\Q_p\) inside
\(\C_p\). For a positive-dimensional \(A\) suppose that no
positive-dimensional abelian quotient sends \(P\) to a point
defined over \(K_p\). Proposition~\ref{prop:minrank} and
Corollary~\ref{cor:local} give full differential rank and
\[
 \Abtr_{K_p} K_p(R,\log_{A^\natural}R)\ge 2g+1 .
\]
In particular this applies on a simple variety whenever
\(P\notin A(K_p)\). The reduction is in the spirit of the
torus rank formula in \cite[Theorem~2.3]{AbPS}. We also
derive the minimum from Ax's formal intersection theorem
\cite[Theorem~1F]{AxF}. The rank reduction alone leaves the numerical test
on dense points over finite extensions of \(\Q_p\),
including those transcendental over \(\Q\). Sections~3--12
treat that case under the preprint inputs. See Corollary~\ref{cor:equi} for the quantifiers.

\begin{theorem}[Abelian logarithms under the cited preprint inputs]\label{ab:thm}
Assume the external results used in Theorem~\ref{thm:m-real}
and the approximation input of \cite[Proposition~6.1]{AbPS}.
Suppose that \(P\in A(\AbC_p)\) generates a Zariski dense cyclic
subgroup. For any \(R\in A^\natural(\AbC_p)\) above \(P\), put
\(Z=\log_{A^\natural}R\). If \(g=\dim A\), then
\[
 \Abtr_{\overline{\AbQ}}\overline{\AbQ}(R,Z)\ge 2g.
\]
More precisely, the \(2g\) entries of
\[
    R^*\omega-dZ\ \in\
    L_A\otimes\Omega^1_{\AbC_p/\overline{\AbQ}}
\]
are linearly independent over \(\AbC_p\).
Here \(\omega\) is the invariant \(L_A\)-valued differential of the
identity on \(A^\natural\), and \(d\) is the absolute field differential
over \(\overline{\AbQ}\).
\end{theorem}

The notation \(\overline{\AbQ}(R,Z)\) uses any affine chart defined
over the algebraic numbers. For an algebraic local section
\(\sigma\) of the vector torsor at \(P\), write
\(R=\sigma(P)+u\). Both terms of the discrepancy then acquire the
same \(du\). It is enough to treat \((P,\log_{A^\natural}\sigma(P))\).
For such a point the differential assertion implies the claimed
inequality by separability. It implies the inequality for arbitrary
\(R\) as well, since \(u\) is defined over
\(\overline{\AbQ}(R)\).

\begin{corollary}[Ordinary logarithms and algebraic points]\label{ab:ordinary}
Under the hypotheses of Theorem~\ref{ab:thm},
for \(P\) as above,
\[
 \Abtr_{\overline{\AbQ}}
       \overline{\AbQ}(P,\log_A P)\ge g.
\]
If \(P\) and one lift \(R\) are algebraic, the \(2g\) coordinates
of \(\log_{A^\natural}R\) are algebraically independent.
For an arbitrary tuple of algebraic points take the product of the
varieties and let \(H\) be the identity component of the cyclic
closure of the tuple. The transcendence degrees for first-kind
and simultaneous first- and second-kind logarithms are respectively
\(\dim H\) and \(2\dim H\). Their algebraic loci are the corresponding
Lie space and an algebraic affine translate of \(L_H\).
\end{corollary}

\begin{proof}
Project the differential onto \(\AbLie A\), or use an algebraic section
and omit the remaining \(g\) coordinates. To treat the tuple, multiply
it into \(H\) and choose an algebraic lift in \(H^\natural\).
The inclusion on universal extensions is injective on Lie algebras,
by complete reducibility up to isogeny. In the ambient vector extension
the difference of the two lifts is an algebraic vector.
\end{proof}

\exttag{What is already in the literature.}
For algebraic \(P\), the ordinary and universal-extension assertions
are \cite[Theorems~1.2 and~1.3]{HJ}. Even the absolute differential
assertion for an arbitrary lift of this \(P\) is immediate from
their Theorem~1.3. Choose an algebraic lift \(R_0\). Its discrepancy
is \(-d\log R_0\) in the sense of field differentials of the numerical
coordinates. Algebraic independence gives independence of these
differentials in characteristic zero. Translating by a vector cancels
from both terms. This does not prove algebraic independence of the
logarithm of an arbitrary lift by itself. The change in its vector
coordinates need not be algebraic.

The complex split problem and the Albanese reduction are treated by
Goel \cite[Theorem~1.1, Lemmas~2.3 and~3.2]{AbGoel}. His theorem
includes the complex period frame. For a relative differential
rank theorem over complex period fields and the treatment
of shared logarithms see Long and Le Blanc
\cite[Theorem~1.1, \S3 and Lemma~5.1]{LL}.
The toric numerical argument, approximation by
algebraic points, guard construction and comparison apparatus come
from OpenAI \cite{AbPS}. The use of two comparisons, translates and
successive intervals of digits for scalar special values has a direct
precedent in Davidson \cite[\S4 and \S\S9--19]{Dav}. For abelian
division grids at algebraic points see Fan and Wan \cite{AbFW} and
He and Jian \cite{HJ}. The present moving-curve construction also
shares the operator and approximation strategy of the author's
public mixed Tate preprint \cite[\S\S9--18]{ChenMT}.
All definitions and additional hypotheses needed here are given
below. Neither that transfer theorem nor any unpublished companion
manuscript is used as an input.

The assertions from \cite{HJ} are preprint results
with their own dependencies. Their \S1.1 and \S\S5--6 use the
connected Mumford--Tate assertion \cite[Theorem~1.1]{OMT} and
OpenAI's obstruction for equality tensors, in the precise form
of \cite[Theorem~6.2]{HJ}. Their references [Ope26c,d] specify
the \href{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2}{revision \texttt{25d68c071b48}}.
We do not infer the abelian logarithm theorem from the
Mumford--Tate equality alone.
\subsection{Reading guide and dependencies}

\begin{center}
\small
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}p{.18\linewidth}p{.75\linewidth}@{}}
\toprule
Sections & What is established and what is assumed\\
\midrule
2--6 & Quotient rank formula, descent to local fields, moving Kummer estimate and
finite tests on path spaces. The approximating varieties use
\cite[Proposition~6.1]{AbPS}.\\
7--12 & Systems and size inequalities. Section~11 proves
the joint measurement property from the cited inputs. Section~12
compares the two growth rates.\\
13--15, 17 & Split, relative and nonsplit variants. The
additional geometric and arithmetic data are specified in
each case. The relative arguments retain the short-path
condition \(\shp\). The division count in \S15 is separate.\\
16 & Heights follow from the algebraic-point case of the nonsplit
statement. The distinction between a full matrix and its restriction
is essential.\\
18--20 & The exact algebraic locus uses only \(\alg\) among the
new logarithm inputs. Finite-rank Mordell--Lang gives finiteness.
Uniform exhaustion uses \(\num\). Global descent and sections have
their own stated inputs.\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
One may start with Theorem~\ref{th:loc} and Theorem~\ref{ab:finite}
for the applications. For the proposed numerical inequality the
key numerical feature is a saving of one power of the jet order
in \eqref{ab:jetbound}. If \(H\) has dimension \(h\), the Kummer
construction supplies \(\binom{d+2h}{2h}\) directions. Section~12
compares these two growth rates. The role of \(\cmp\) is to put
the readings for all directions on a common system of coordinates
with the required inequalities. A separate realization for each
test does not do this.

\paragraph{What to check first in the comparison.}
Here \(k\) is an approximation scale, \(R_0\) a jet order and
\(d\) a bound on word length in the target. First hold \(R_0,d\)
fixed and let \(k\) tend to infinity. The differential equations
in Sections~6--8 make a single coefficient \(c_0\) observable
in many word directions. On the common chart the equations
can be read at both places with equal sizes. On the arc only a
one-sided comparison is available. To get a lower bound for
the image of \(c_0\), one must bound the kernel on the correct
side. This is why \eqref{ab:kernelbound} precedes the subtraction
of lengths. Then \eqref{ab:sum} uses the same ambient image for
the different directions. Theorem~\ref{thm:m-real} gives
the simultaneous realization needed for these steps.
For each choice of \(R_0,d\) we first obtain inequalities
after the limits of Section~11. Only then do we compare
these inequalities as \(R_0\) grows with \(d\) a function
of \(R_0\).

\medskip
\begingroup
\small
\setlength{\parskip}{0pt}
\makeatletter
\let\unspacedsection\l@section
\def\l@section#1#2{\begingroup\def\addvspace##1{\vskip .52em}\unspacedsection{#1}{#2}\endgroup}
\makeatother
\tableofcontents
\endgroup
\clearpage
\section{The differential reduction}

\subsection{Closed forms and an isolated zero}

The differential method goes back to Ax \cite{Ax}. Compare
Kirby \cite[Proposition~3.7 and Theorem~3.8]{Kir} for
semi-abelian exponential differential equations and Jaoui and
Kirby \cite[Lemma~2.11 and Proposition~2.13]{JK} for exponential
forms. The argument below uses the algebraic differentials of
individual numerical values. It does not use a continuous
derivation that differentiates the numerical logarithm.

We record the following version of the constant-relations argument
for closed forms. It is the compact Albanese argument in the
terminology of \cite{AbGoel}. Compare also the minimal-relation and uniform-contact arguments in \cite[\S4]{AbPS}. It applies also after extension of
the algebraically closed ground field.

\begin{lemma}\label{ab:alb}
Let \(k\) be algebraically closed of characteristic zero,
\(F/k\) finitely generated, \(Q\in A(F)\) and
\(S\in A^\natural(F)\) above \(Q\). Let \(D\) be the
abelian subvariety generated by differences of points of the
\(k\)-locus of \(Q\). If a row \(c\in L_A^\vee(k)\) satisfies
\[
       S^*(c\omega)=df\quad\text{in }\Omega^1_{F/k},
       \qquad f\in F ,
\]
then \(c\) vanishes on \(L_D\).
\end{lemma}
\begin{proof}
Invariant forms on \(A^\natural\) identify with
\(H^1_{\AbdR}(A)\). For clarity, the vector torsor induces an
isomorphism on de Rham cohomology by affine homotopy invariance
and Zariski descent. An invariant form with zero cohomology class
has a global algebraic primitive by the low-degree exact sequence
of the de Rham complex. After subtracting its value at zero the
primitive is a homomorphism to \(\AbG_a\), hence zero by the
universal property of the extension. Dimension \(2g\) now gives
the identification, which is functorial.

Take a smooth projective model \(Y\) with a morphism to \(A\)
induced by \(Q\), resolving the graph if necessary. On an open
part where \(S\) and \(f\) are regular the pullback class vanishes.
Restriction on \(H^1_{\AbdR}(Y)\) to such an open is injective,
by localization after resolving the boundary, or by comparison
and the surjectivity on first homology. The map \(Y\to A\) is,
up to translation, the composite through
\(\operatorname{Alb}(Y)\twoheadrightarrow D\).
Consequently the pullback on \(H^1_{\AbdR}(D)\) is injective.
This proves the assertion. The argument by comparison may be
made after descending the finite diagram to a subfield embeddable
in \(\AbC\).
\end{proof}

For the conditional proof, suppose the differential assertion
fails and choose such a point
with \(g\) minimal. Translate the lift by a vector to use an
algebraic local section, and multiply the point if convenient.
Multiplication by a nonzero integer multiplies the discrepancy by
the same integer, also when the section is subsequently changed.
Set
\[
 X=(P,Z),\qquad
 W=\operatorname{loc}_{\overline{\AbQ}} X,\qquad
 \Omega=\sigma^*\omega-dZ .
\]
The point is generic on \(W\). The tangent image
\(A_X=\Omega(T_XW)\subset L_A\otimes\AbC_p\) contains no \(L_D\)
for \(D\subset A\) a nonzero abelian subvariety. Indeed projection
to \(A/D\) projects the discrepancy and would lower its rank by
\(2\dim D\), leaving a dependence in smaller dimension. The image
point still generates densely. If the projected lift is replaced
by a section downstairs, the extra vector is subtracted in both
places and the differential is unchanged.

Here is the rank calculation in the quotient. Set \(r=\dim A_X\).
If \(L_D\subset A_X\), the image downstairs has dimension
\(r-2\dim D<2\dim(A/D)\), since the kernel on Lie spaces is exactly
\(L_D\) by complete reducibility up to isogeny. The case \(D=A\)
is already excluded by \(r<2g\). The differential of the projected
pair can be computed in the original field. The natural map on
differentials into an extension after scalar extension is injective
in characteristic zero, as one sees by extending a transcendence basis.
This concerns absolute field differentials. Continuity of derivations
in the \(p\)-adic topology is neither assumed nor used.

\begin{lemma}\label{ab:simple}
The dimension of \(W\) equals the rank \(r<2g\) of \(\Omega\).
The point \(X\) is defined over a finite extension of \(\AbQ_p\).
\end{lemma}
\begin{proof}
Work in \(M=\overline{\AbQ}(X)\). The rank is unchanged in
\(\Omega^1_{M/\overline{\AbQ}}\), by separability.
Express the dependent rows in a maximal independent set.
Since the rows are closed, taking exterior differentials shows
that every differential of a coefficient is in the span of the
independent rows. Explicitly, if
\(\alpha=\sum c_i\alpha_i\), then \(0=\sum dc_i\wedge\alpha_i\).
To extract the coefficients one completes the independent rows to a
basis and reads the coefficients on the mixed wedges with the
added basis vectors. Enlarge the base by all these coefficients
and take its algebraic closure, working in a compositum. Over
this new base all the relation rows give exact forms on the
section. Lemma~\ref{ab:alb} shows that their common kernel contains
\(L_D\) for the abelian variety generated by differences of the
new locus of \(P\). Abelian subvarieties do not increase after
algebraically closed base extension, by rigidity of homomorphisms
and Poincar\'e reducibility. Thus \(D=0\) by minimality.
It follows that \(P\) is algebraic over the coefficient field.
Back over \(\overline{\AbQ}\), all differentials of \(P\), and then
all differentials of \(Z\), lie in the span of the chosen rows.
This proves the dimension assertion.

We may assume \(P\) lies in a small analytic neighborhood of zero
and that \(\sigma\) is regular there with \(\sigma(0)=0\).
The analytic equations
\(\log_{A^\natural}\sigma(P)-Z=0\) have differential \(\Omega\)
along \(W\). Choose \(r\) of them and complementary algebraic
equations smooth at \(X\), with invertible joint Jacobian.
The local series have coefficients in a finite extension of
\(\AbQ_p\) in algebraic local coordinates. The simple-zero
argument of \cite[Lemma~2.4]{AbPS} applies, by approximating the
zero over finite extensions and using Newton iteration there.
More explicitly, choose a closed ball of convergence about a nearby
algebraic local coordinate tuple with the zero in its interior.
On a smaller ball the inverse Jacobian is bounded by some \(C\),
and the quadratic Taylor remainders are bounded by \(D\|h\|^2\)
for a uniform \(D\). Approximate the zero by a tuple in
\(K_p\) there. Its initial Newton step can be made
smaller than the radius and than \(1/(2CD)\).
Subsequent steps are bounded by \(CD\) times the square of the
previous bound. They stay in the finite extension generated by the
coefficients and that one tuple. Completeness and local uniqueness
give the original zero. For rank zero the locus is a point and
the assertion is immediate.
\end{proof}

\subsection{An exact rank formula over local and global constants}

For this subsection drop the minimality and density assumptions.
Let \(k\) be an algebraically closed field with
\(\overline{\Q}\subseteq k\subseteq K_p\). Write
\(\rho_k(A,P)\) for the rank over \(\C_p\) of the discrepancy
with differentials relative to \(k\). For every abelian
subvariety \(D\subseteq A\), write \(B=A/D,\ P_B=\pi P\) and
\[
 t_k(B,P_B)=\Abtr_k k(P_B,\log_{B^\natural}\sigma_B(P_B)).
\]
Choose an algebraic section on a neighborhood of \(P_B\) over
\(\overline{\Q}\). Its replacement adds a vector rational in
\(P_B\), so the field does not change. The two quantities are
zero for \(B=0\).

\begin{proposition}[Quotient rank formula]\label{prop:minrank}
Without any arithmetic comparison hypothesis,
\begin{equation}\label{eq:minrank}
 \rho_k(A,P)=\min_{D\subseteq A}
            \big\{2\dim D+t_k(A/D,\pi P)\big\}.
\end{equation}
There is a largest minimizing \(D\) under inclusion, and for
this \(D\) one has \(\pi P\in(A/D)(K_p)\).
\end{proposition}

\begin{proof}
This is the quotient version of the minimum argument in
\cite[Theorem~2.3, Lemma~2.4 and Proposition~4.1]{AbPS}.
Use the section convention on \(A\). Let \(U\subseteq L_A\otimes
\C_p\) be the image obtained by pairing the vector of discrepancies
with the dual of \(\Omega^1_{\C_p/k}\). It has dimension
\(\rho_k(A,P)\). Its projection to \(L_B\otimes\C_p\) is the
corresponding image for \(B\). Indeed the projected lift and
the chosen section differ by a vector whose differential cancels.
The kernel of \(L_A\to L_B\) is \(L_D\) by the isogeny splitting.
Thus
\[
 \rho_k(A,P)=\dim(U\cap L_{D,\C_p})+\rho_k(B,P_B)
             \le 2\dim D+t_k(B,P_B).
\]
The inequality uses the dimension of the differentials of
the field defining \(t_k\).

Take the largest \(D_0\) with \(L_{D_0,\C_p}\subseteq U\).
A sum of two eligible subvarieties is eligible, by functoriality
and complete reducibility. A finite sum of maximal dimension
therefore suffices. All abelian subvarieties involved descend
to \(\overline{\Q}\) by rigidity. On \(B_0=A/D_0\) the projected
image contains no \(L_{E,\C_p}\) for a nonzero abelian subvariety
\(E\). Its inverse image would otherwise contain the Lie space
of the universal extension of \(\pi^{-1}E\), contradicting maximality.

If \(B_0\ne0\), this exclusion is the only use of minimality
in Lemma~\ref{ab:simple}. More explicitly, work over \(k\) in
the field generated by \(P_{B_0}\) and its section logarithm.
Over the algebraic closure of the field of the relation
coefficients, Lemma~\ref{ab:alb} puts the Lie space of the
subvariety generated by differences of the new point locus
inside the projected image. The exclusion makes that locus
a point. The mixed-wedge calculation in Lemma~\ref{ab:simple}
then gives \(t_k(B_0,P_{B_0})=\rho_k(B_0,P_{B_0})\).
The same isolated-zero argument places \(P_{B_0}\) in
\(B_0(K_p)\), since the finitely many coefficients of its locus
lie in a finite extension of \(\Q_p\). For this step one may
first multiply into a logarithm chart. This preserves \(t_k\)
because multiplication is finite and the change in the section
logarithm, apart from multiplication, is rational in the point.
It also preserves membership in \(K_p\). The zero quotient
satisfies both conclusions trivially.

We have equality for \(D_0\). Equality for any other \(D\)
forces \(L_{D,\C_p}\subseteq U\) in the first display of the
proof. Such a \(D\) is contained in \(D_0\).
\end{proof}

\paragraph{How much follows from Ax.}
For clarity, the minimum identity itself can also be deduced
from Ax's formal intersection theorem. Thus its use here should
not be read as a new functional transcendence theorem. We give
the argument, which provides an independent check on the direction
of the inequality in \eqref{eq:minrank}. Related minimum formulas
in the multiplicative setting include \cite[Theorem~1.3]{Ki2}
and \cite[Theorem~2.3]{AbPS}, with different choices of constants
and of the space over which the minimum is taken.

Embed the section locus in \(A^\natural\times L_A\), where \(L_A\)
is an additive group. Write \(t=t_k(A,P)\), \(\rho=\rho_k(A,P)\).
The horizontal germ on this locus at the given point is the
fibre of \((R',Z')\mapsto\log R'-Z'\). It is smooth of
dimension \(t-\rho\). Indeed the differential is algebraic of
rank \(\rho\) at the generic point, hence on an open neighborhood.
Use \(\rho\) components as part of a system of formal coordinates.
In characteristic zero the other components are constant along
the corresponding formal fibres.

Translate the point to the identity. This germ \(\mathcal K\)
lies in the formal graph \(\mathcal H\) of the group logarithm.
Let \(V\) be its Zariski closure over \(\C_p\) in the product,
and \(E\) the abelian subvariety generated by its projection
to \(A\). By \cite[Theorem~1F]{AxF}, in the formulation
\cite[Theorem~1.2]{Kow}, a formal subgroup contains both
\(\mathcal H\) and \(\widehat V\) and has dimension at most
\(\dim V+2g-(t-\rho)\). In formal logarithm coordinates this
subgroup is linear. Its image modulo \(\mathcal H\) contains
\(L_E\). In fact any row killing the image gives an invariant
form \(c(\omega-dZ')\) vanishing on \(\widehat V\), hence on
\(V\) by faithful flatness of completion applied to the finite
module of differentials. Lemma~\ref{ab:alb} over \(\C_p\)
then gives \(c|_{L_E}=0\). This proves
\(\dim V\ge 2\dim E+t-\rho\).

On undoing translation, the section pair for \(A/E\) is constant
along this germ. Its point is constant by the definition of \(E\),
and after subtracting the vertical difference of the two lifts
the projected logarithm is constant as well. The same rational
equalities hold on the closure. The induced map of algebraic
loci is dominant, with generic fibre dimension
\(t-t_k(A/E,\pi P)\). The point downstairs is generic over
\(k\), since the projection and the section change are defined
there. Hence
\(\dim V\le t-t_k(A/E,\pi P)\). Together these two bounds give
\(\rho\ge 2\dim E+t_k(A/E,\pi P)\), as required.
This argument concerns the formal germ. The descent of an
isolated zero to a finite local field is a separate analytic step.

\begin{corollary}[Separating the locally algebraic quotient]\label{cor:local}
Let \(D_{\rm loc}\) be generated by differences of the
\(K_p\)-locus of \(P\). Set \(d=\dim D_{\rm loc}\),
\(B=A/D_{\rm loc}\). Then
\begin{align*}
 \rho_{K_p}(A,P)&=2d,\\
 \rho_{\overline{\Q}}(A,P)&=2d+\rho_{\overline{\Q}}(B,P_B).
\end{align*}
If \(d>0\), then for every lift \(R\)
\[
 \Abtr_{K_p} K_p(R,\log_{A^\natural}R)\ge 2d+1,\qquad
 \Abtr_{K_p} K_p(P,\log_A P)\ge d+1 .
\]
\end{corollary}

\begin{proof}
The irreducible locus has a \(K_p\)-point and projects to a
point of \(B(K_p)\). Every quotient on which \(P\) becomes
\(K_p\)-rational kills \(D_{\rm loc}\). The section logarithm
of \(P_B\) lies in \(K_p\), since the logarithm at a point
over a finite extension is computed there by division. In
\eqref{eq:minrank} for \(k=K_p\), \(D_{\rm loc}\) therefore
gives \(2d\), and the largest minimizer contains \(D_{\rm loc}\).
This proves the first equality. For \(k=\overline{\Q}\) the
largest minimizer again contains \(D_{\rm loc}\). Thus the
kernel of projection on the image \(U\) for this \(k\) is all
of \(L_{D_{\rm loc},\C_p}\). This proves the second equality.

If \(d>0\), equality \(t_{K_p}(A,P)=2d\) would make the
zero on the \(K_p\)-locus simple, by the invertible-minor
argument of Lemma~\ref{ab:simple}. This would put \(P\) in
\(A(K_p)\), a contradiction. Passing from a section to an
arbitrary lift only enlarges the generated field. To pass to
the ordinary logarithm, the projection of the section logarithm
in \(L_B\) lies in \(K_p(P)\), by comparison with the section
at \(P_B\). Given the ordinary logarithm, the remaining
freedom is in the kernel of \(L_{D_{\rm loc}}\to\Lie D_{\rm loc}\),
of dimension \(d\). This gives the last bound.
\end{proof}

\Needspace{14\baselineskip}
\begin{corollary}[Reduction to finite local fields]\label{cor:equi}
Fix \(p\). The following two statements, each quantified over
all abelian varieties over \(\overline{\Q}\), are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Every dense cyclic point in \(A(\C_p)\) has absolute
discrepancy rank \(2\dim A\).
\item For every finite extension \(L/\Q_p\) in \(\C_p\) and
every dense cyclic point \(P\in A(L)\) with \(A\) defined
over \(L\), one has \(t_{\overline{\Q}}(A,P)\ge 2\dim A\).
\end{enumerate}
\end{corollary}
\begin{proof}
Rank bounds transcendence degree from below. Conversely, in
\eqref{eq:minrank} the largest minimizer has locally algebraic
quotient point, still dense cyclic. Enlarge its local field to
include the coefficients of the quotient and a section. Apply
(ii) there. The corresponding term in the minimum is at least
\(2\dim A\).
\end{proof}

In particular if \(P_B\) in Corollary~\ref{cor:local} is
algebraic over \(\Q\) and generates densely, then
\cite[Theorem~1.3]{HJ} on \(B\) gives full absolute rank on
\(A\). If \(B=0\), no result on algebraic logarithms is needed.
The strict improvement by one in that case concerns a base
field containing the local constants. It cannot settle (ii),
where this base field would already contain all the values.

\subsection{Contact for the remaining minimal case}

Return to the minimal counterexample over \(\overline{\Q}\)
of Lemma~\ref{ab:simple}. All subsequent calculations through
Section~12 address this case.
\begin{lemma}\label{ab:contact}
For \(b\) in a dense open part of \(W\) containing \(X\), the formal map
\[
 \Phi_b=\log_{A^\natural}(\sigma(P)-\sigma(P(b)))-(Z-Z(b))
\]
embeds the smooth germ into \(L_A\).
There is a constant \(C\), uniform in \(b\), with the following
property. If \(U_0\subset L_A\) has dimension \(u\ge1\) and
\(\Omega_b(\xi)\in U_0\) for some tangent vector
\(\xi\) with \(dP(\xi)\ne0\), then the quotient of the jet ring
of order \(\le m\) of \(W\) by the pullback of the ideal of \(U_0\)
has dimension at most \(C(m+1)^{u-1}\).
This bound also holds for \(U_0=L_A\) without the tangent condition.
\end{lemma}

\begin{proof}
The immersion follows from Lemma~\ref{ab:simple}. Use the same
nonzero minor throughout, so its image is given by formal graphs
with algebraic Taylor coefficients on an open set.
We exclude at \(X\) a line \(s\beta\) in the image whose lift
\(X(s)\) moves \(P\) to first order. In
\(K=\AbC_p(s,X(s))\subset\AbC_p((s))\), put
\(\theta=\Omega(X(s))-\beta\,ds\).
All its rows are closed and vanish on the derivation
\(d/ds:K\to\AbC_p((s))\). Write each dependent row in an
independent sublist. Differentiating exteriorly and contracting
with this derivation shows that every coefficient has derivative
zero. Indeed if
\(\theta_j=\sum a_i\theta_i\) in a basis of rows, contraction of
\(\sum da_i\wedge\theta_i=0\) gives
\(\sum (d a_i/ds)\theta_i=0\) after extension to the Laurent field.
Independence persists after extension of scalars. Thus the
coefficients belong to \(\AbC_p\). For a constant relation the
term in \(ds\) is exact, so Lemma~\ref{ab:alb} supplies a common
positive-dimensional \(D\) whose \(L_D\) is killed by all the
relations. Positivity follows from the motion of \(P\).
For any algebraic local normal row \(\lambda\) to \(\Omega\),
\[
    \lambda(X(s))\theta+\lambda(X(s))\beta\,ds=0 .
\]
Contraction gives \(\lambda(X(s))\beta=0\), and hence
\(\lambda(X(s))\theta=0\). Setting \(s=0\) after evaluating
on \(L_D\) gives \(L_D\subset A_X\), a contradiction.

On the tangent bundle of the chosen open the coefficients obtained
by substituting \(s\Omega_b(\xi)\) in the graph equations are
regular. Noetherianity gives a finite list detecting whether all
vanish. The locus where they all vanish with \(dP(\xi)\ne0\)
projects to a constructible set missing the generic point. Shrink
away from its closure. Some equation on each specified \(U_0\)
therefore has initial order \(1\le e\le e_0\), uniformly.
Counting multiples of its initial form in \(u\) variables bounds
the quotient by
\(\binom{m+u}{u}-\binom{m-e+u}{u}\), the second term taken as
zero for \(m<e\). For the full space use \(r<2g\).
\end{proof}

\section{Fixed curves and the algebraic approximations}

We first put all moving geometric data over \(\AbQ\).
Choose a number field \(K_0\) defining \(A\) and set
\(B=\operatorname{Res}_{K_0/\AbQ}A\), of dimension \(b_0\).
Use the embedding \(A\hookrightarrow B_{\overline{\AbQ}}\)
as one factor with the other entries zero. We keep the symbols
\(P,Z\) for their images. In particular the cyclic closure in \(B\)
is \(A\), and all numerical targets have their original dimension.
The comparison will use the larger fixed path system of \(B\).

\subsection{Curves, maps and charts}

Choose \(b_0\) smooth geometrically connected projective curves
\(C_i\subset B\) over \(\AbQ\) through zero, with tangent lines
forming a basis of \(\AbLie B\). Use smooth complete intersections
of sufficiently ample hypersurfaces through zero with independent
first jets, by Bertini and connectedness. Weak Lefschetz gives
injectivity on \(H^1\) from \(B\) for each curve separately. In
dimension one use \(B\) itself. Addition
\(\tau:\prod_i C_i\to B\) is \'etale at the origin.

On each \(C_i\) take a finite morphism \(T_i:C_i\to\AbP^1\)
over \(\AbQ\), with value zero at the origin and \'etale over
the whole fiber of zero. A general pencil of sufficiently high
degree with the prescribed zero has this property. Denote the
selected inverse germ by \(b_i(T_i)\), and the selected origin by
\(a_i\). Choose a regular section of \(B^\natural\to B\) on an
affine open containing all the finite sets above zero, with value
zero at the origin. It exists since a vector torsor on an affine
scheme is trivial. Write \(\sigma_i\) for the restrictions to the
curves and
\[
       \sigma_C(c_1,\ldots,c_{b_0})=\sum_i\sigma_i(c_i).
\]
This is a lift of \(\tau\) on an open of the product.

Scale the \(T_i\) over \(\AbQ\) so that each closed unit
\(p\)-adic disk and a slightly larger one are split for the entire
finite map and avoid the images of the exceptional points of the
sections. This is possible by the inverse function theorem at
the finite fibers. The invariant forms of \(B^\natural\) in a
rational basis pull back via \(\sigma_i b_i\) to algebraic power
series times \(dT_i\), with rational coefficients. We may arrange
integral coefficients after a further fixed scaling and a fixed
basis change. At \(p\) use the radius margin, and elsewhere use
Eisenstein's theorem on the denominators of algebraic power series,
using the substitution \(T_i=bT_i'\) in the series, with
\(b\) an integer prime to \(p\), then renaming \(T_i'\)
as \(T_i\).
All later finite coordinates may be chosen affine near the
distinguished origins.

For each \(i\) take an affine open \(Y_i\subset C_i\) where the
forms are regular. Remove also the points over infinity and at
least three more geometric points away from the split disks. Two
of these, denoted by \(r_i,s_i\), must be in different unramified
fibers, with only one puncture in each of those two fibers, even
after taking Galois orbits. Here is a way to arrange this over
\(\AbQ\). Take a primitive rational function \(f\) for
\(\AbQ(C_i)/\AbQ(T_i)\) regular above the split disk, reducing the
disk first if necessary. Choose a rational value of \(f\) of
\(p\)-adic norm larger than its bound there. Avoid the finitely
many bad fibers of the birational map \((T_i,f)\), the prescribed
deleted fibers and the ramified fibers. Over each value of \(T_i\)
at most one point has that \(f\)-value. Repeat with disjoint
fibers. The third puncture ensures independence of the two small
loops in \(H_1(Y_i)\). Let \(S_i\subset\AbA^1\) avoid every branch
value and every image of a deleted point. Over \(S_i\) use the
finite \'etale family of all preimages. Paths will always be taken
on \(Y_i\), including the other points above the two special
puncture values.

\subsection{Lifting the numerical point}

Over the finite local field of Lemma~\ref{ab:simple}, enlarged
by fixed algebraic constants, choose the polynomial \(g_0\)
and generator \(\theta\) in \cite[Lemma~11.1]{AbPS}. Its constant
term is a signed power of \(p\), it is monic integral, irreducible
over \(\AbQ_p\) and a power of the coordinate modulo \(p\).
Make a fixed further multiplication on \(P\) so it belongs to
the image under \(\tau\) of the selected split charts and
\[
       T_i^*=T_i(c_i^*)\in\theta\AbZ_p[\theta],
       \qquad \sum_i c_i^*=P .
\]
We also place \(P\) in a torsion-free logarithm neighborhood small
enough for the fixed integral basis of \(\AbEnd B\) and the finite
charts used below. This does not enlarge the local field. All
discrepancy and contact statements are unchanged after pulling
back along the local inverse of the multiplication and changing
the section, since the discrepancy is multiplied by a nonzero
integer. Equivalently apply Lemmas~\ref{ab:simple} and
\ref{ab:contact} again to the resulting point, before choosing
the approximation exponents.

Use the data
\[
       x=(c_1^*,\ldots,c_{b_0}^*,P,L^*),\qquad
       L^*=\log_{B^\natural}\sigma_C(c_1^*,\ldots,c_{b_0}^*).
\]
Embed in affine coordinates including the \(T_i\) and local
coordinates of \(P\). The algebraic variety on which we
approximate is obtained by pulling \(W\) back by \(\tau\) and
replacing \(Z\) by
\[
 L=Z+\sigma_C(c)-\sigma(P).
\]
The last difference is in the vector kernel, identified with
its Lie algebra. These are algebraic operations, and on this
variety \(\sigma_C^*\omega_B-dL\) is the original discrepancy.
We may use an affine closure and then restrict to the smooth
chart containing \(x\). If \(P\) is algebraic restrict to its
specified constant value. In that case append a free coordinate
having at \(x\) any transcendental value in \(\AbQ_p\). This
coordinate will not occur in the discrepancy or the moment.
The numerical value of \(L\) is over a finite local field, by
the section formula and Lemma~\ref{ab:simple}.

Apply \cite[Proposition~6.1]{AbPS}. For nonalgebraic \(P\)
designate a transcendental coordinate of \(P\) first. Otherwise
designate the appended coordinate. We obtain a smooth geometrically
integral sheet variety \(\mathcal S\) finite \'etale over a principal
open of affine space with coordinates \(A_0\) drawn from the tuple,
over a field \(E_0\) of subpower degree. We use \emph{subpower}
for bounds \(k^{o(1)}\) on the retained sequence. The scale change
in \cite[\S6.4]{AbPS} gives exponents \(\alpha<1\), \(\delta>0\)
and sampling factors \(0<\rho\le1\). For candidates \(b\) used
at the selected embeddings we have
\begin{equation}\label{ab:height}
     1+\mathrm{ht}(b)+\log k\le \rho k^\alpha,\qquad
     \|b-x\|_p\le \exp(-k^{1+\delta}).
\end{equation}
There is a distinguished analytic sheet over the specified
polydisk in the coordinates \(A_0\), with the proximity assertion
of that proposition on the entire sheet. We use in particular
its part (ii) for polynomials of subpower degree and logarithmic
height over a common field of subpower degree. Enlarge \(E_0\)
by fixed fields as needed. Strict exponent margins allow any fixed
affine rescalings made later, by slightly relaxing the exponents
now.

The equations used on the wires can be taken to be the fixed
number of integer polynomials
\begin{equation}\label{ab:sheet}
            F_j(A_0,X_j)=0
\end{equation}
of part (i), one for each other coordinate. Take an irreducible
factor vanishing on \(\mathcal S\). The degree and logarithmic
height are still subpower, by polynomial factor bounds in fixed
dimension. The derivative with respect to \(X_j\) is generically
nonzero by separability. Avoid all its zeros when choosing the
candidate, as permitted by part (iii). Thus these equations give
the exact smooth germ of the image sheet at every conjugate of
the candidate, by the implicit function theorem. In particular
the sheet ideal in jets needs only the multiples of
\eqref{ab:sheet} by monomials of bounded degree. We do not need
global defining equations of the varying abelian subvariety
introduced next.

\section{Uniform control of the abelian translations}

The fixed-point background is Kummer theory for abelian varieties
\cite{Ri,BeK,Tr,Per}. The question here is quantitative. The variety
\(B\) and auxiliary prime are fixed, whereas the constant field,
the map to \(B\), its connected cyclic closure and its lattice can
all vary. A finite index for each individual map would not suffice.
The estimate below keeps track separately of the index of the
linear image and the saturation of the point module.

Let \(F=E_0(\mathcal S)\), \(Q=\tau(c)\in B(F)\), and \(H\)
the connected component of the closure of \(\AbZ Q\). Thus
\(H\subset A\subset B\). All geometric endomorphisms of \(B\)
are defined over a fixed number field \(E_{\rm f}\) contained in
\(E_0\). This field defines every abelian subvariety of \(B\)
by reducibility up to isogeny. Write \(R_B=\AbEnd B\).
The degree of the graph in the chosen affine coordinates is
subpower by B\'ezout applied to \eqref{ab:sheet}. In computations
with heights we can replace \(\mathcal S\) by this graph on its
smooth open image, of function field contained in \(F\). For
precision, we take the graph model itself as the cover after
normalization over the original principal open. Its coordinates
are regular and integral over that open after the localization
in part (i). This intermediate cover is finite \'etale, being
an intermediate extension of a finite \'etale cover of a normal
base. The distinguished sheet and the small-value assertion
descend to it. Thus \(F\) can and will denote the function field
of the graph. The point selection of part (iii) is applicable
to any further geometrically integral finite \'etale cover of an
open base.

\begin{lemma}\label{ab:lattice}
The lattice
\(\mathcal T=\{f\in R_B:fQ\text{ is torsion}\}\) has an integral
basis of subpower size in a fixed basis of \(R_B\). The image
\(\Gamma=R_B Q\) in \(B(F)/\mathrm{tors}\) has subpower index in
its saturation. Moreover \(Q\in H(F)\), and the integral homology
lattice of \(H\) is a primitive sublattice of that of \(B\)
admitting a basis extendible to an integral basis of subpower size.
\end{lemma}

\begin{proof}
Fix a symmetric very ample line bundle on \(B\).
On the torsion-free quotient take the sum of two nonnegative
quadratic heights. Set the first height to zero for a
zero-dimensional model. In positive dimension use a smooth projective
resolution of the graph model and intersect the pullback of the
line bundle with \(\dim\mathcal S-1\) hyperplanes pulled back
from the graph. Rational maps to \(B\) extend on a smooth model.
This height is quadratic by the theorem of the cube, and a
nonconstant map has height at least one. Indeed a general
hyperplane section on \(B\) pulls back to a nonzero divisor
meeting the open where the resolution is an isomorphism.
For \(Q\) the upper bound is subpower by the degree of the graph,
since the coordinates of \(Q\) are included. The same holds for
the images of \(Q\) by a fixed basis of \(R_B\).

Choose on the smooth cover a specialization of subpower
degree and height by taking a small integer grid in the
principal open and using \cite[(6.1)]{AbPS}. To avoid additional
exceptional equations of subpower degree one may exclude their
norms, still of subpower degree by elimination in fixed dimension.
Alternatively take the specialization on the smooth original
finite \'etale cover and pull every map back to it.
For the second height use the N\'eron--Tate height at this
specialization. It is subpower on the generators in question.
A nonzero class of vanishing geometric height comes from a
nontorsion constant. The polynomial lower bound of Masser
\cite[pp.~154--155]{AbMasser} gives squared norm at least \(k^{-o(1)}\).
Here the field of constants of \(F\) is \(E_0\) by geometric
integrality. Hence the degree in the lower height estimate for
a constant is bounded by \([E_0:\Q]\), even if a point has been
obtained by division in \(B(F)\). The resolution and specialization
can be fixed before varying a map. Every rational map from the
smooth projective resolution to an abelian variety extends and
the resolution can be chosen unchanged on the smooth open.
Thus all distinct points in the saturation have mutual distance
at least \(k^{-o(1)}\).

In the rational span of \(\Gamma\) the real extension of this
quadratic form is positive definite. Otherwise a maximal
independent set would generate a subgroup in a lower-dimensional
Euclidean space with positive separation and too large a rank.
The packing bound gives covolume at least \(k^{-o(1)}\) for
the saturation in this fixed rank. A maximal independent subset
of the given generators has covolume at most \(k^{o(1)}\) by
Hadamard. This proves the index bound. The same volume comparison
and Cramer's rule bound numerators and denominators of the
coordinates of the remaining generators by \(k^{o(1)}\).
Integer elimination in fixed dimension gives the claimed relation
basis. Here and below the elementary lattice assertion follows
by bounding minors, taking Hermite bases of the resulting
sublattices and completing primitive sublattices by the extended
Euclidean algorithm in bounded dimension.

The common identity component of the kernels of \(\mathcal T\)
is \(H\), by Poincar\'e reducibility. On the distinguished sheet
each \(fQ\), \(f\in\mathcal T\), is a torsion constant. All
integral combinations of the fixed endomorphisms take the chosen
small \(p\)-adic neighborhood to a torsion-free neighborhood.
This follows by first doing so for each generator and taking a
common open subgroup. Thus every such constant is zero. The
logarithm of \(Q\) on the sheet lies in \(\AbLie H\), and \(Q\)
lies in \(H\) itself there. To see uniformity in \(H\), restrict
the power series for \(\exp_B\) to \(\AbLie H\). The formal
identities for algebraic equations of \(H\) imply their analytic
identities on the entire fixed small convergence ball of \(B\),
by using a common affine chart at zero. The analytic sheet is
Zariski dense, giving \(Q\in H(F)\). Finally the common kernel on
integral first homology is precisely \(H_1(H,\AbZ)\), since the
subtorus lattice is primitive. Apply integer elimination once more.
\end{proof}

Fix the auxiliary prime \(\ell=2\) for \(p\ne2\), and \(\ell=5\)
for \(p=2\). Let \(T=T_\ell B\), \(T_H=T_\ell H\) and
\(V_\ell=T\otimes\AbQ_\ell\). Choose compatible division points of
\(Q\) in \(H\). The image of the Kummer map over
\(F(B[\ell^\infty])\) is denoted by \(U_\ell\subset T_H\).

\begin{proposition}\label{ab:kummer}
There are integers \(s_k=o(\log k)\) with
\[
                 \ell^{s_k}T_H\subset U_\ell\subset T_H .
\]
\end{proposition}

\begin{proof}
Put \(D=\AbEnd_{R_B\otimes\AbQ_\ell}V_\ell\) and
\(G=\AbGal(E_{\rm f}(B[\ell^\infty])/E_{\rm f})\).
The linear image \(G'\) over \(F\) has index at most
\(e=[E_0:E_{\rm f}]\) in \(G\), by regularity.
By Faltings's semisimplicity and endomorphism theorems
\cite{AbFaltings} over a fixed finite extension, and the double
centralizer theorem, \(D\) is spanned by finitely many fixed
\(g_i\in G\) congruent to \(1\bmod\ell^2\). Indeed we can work
over the field of the \(\ell^2\)-torsion. For
\(t=\lceil\log_\ell e\rceil\) one has
\(g_i^{\ell^t}\in G'\), by intersecting \(G'\) with the procyclic
pro-\(\ell\) group generated by \(g_i\).
Write \(Y_i=(g_i^{\ell^t}-1)/\ell^{t+2}\), an integral matrix.
The coefficients of \(Y_i^j\) in
\((1+\ell^{t+2}Y_i)^{\ell^{-t}}\) have valuations at least
\(2j-v_\ell(j!)\). This convergent expansion equals \(g_i\)
by the logarithm on \(1+\ell^2\AbEnd(T)\).
By Cayley--Hamilton the integral span of the first
\(2b_0\) powers of \(Y_i\) is closed and contains \(g_i\).
It follows that
\[
    \ell^a (D\cap\AbEnd T)\subset \AbZ_\ell[G'],
          \qquad  a=O(1+\log e)=o(\log k).
\]
For instance a factor \(\ell^{(2b_0-1)(t+2)}\) suffices for
each \(g_i\), with a fixed further factor for the span.

Let \(\varphi\in T^\vee\) restrict to a primitive row on \(T_H\)
and suppose \(\varphi(U_\ell)\subset\ell^m\AbZ_\ell\).
Choose \(v\in T_H\) with \(\varphi(v)=1\). For the semisimple
algebra \(D\) choose a symmetric separability tensor
\(\sum_i a_i\otimes b_i\), with
\(\sum_i a_i b_i=\sum_i b_i a_i=1\) and
\(\sum_i d a_i\otimes b_i=\sum_i a_i\otimes b_i d\) for \(d\in D\).
It exists by matrix units after a splitting field and descent
of linear equations. Then
\[
    f=\sum_i a_i(v\otimes\varphi)b_i\in
             \AbEnd_D V_\ell=R_B\otimes\AbQ_\ell .
\]
The space \(V_\ell(H)\) is a \(D\)-submodule, by a rational
projector onto \(H\). Cyclic invariance of trace gives
\(\operatorname{Tr}_{V_\ell(H)}f=1\).
The Kummer image is \(G'\)-stable. Clearing fixed denominators
of the \(a_i,b_i\) and of the integral endomorphism lattice, we
obtain \(f'=\ell^{c_0}f\in R_B\otimes\AbZ_\ell\) for fixed
\(c_0\), with
\[
             f'(U_\ell)\subset\ell^{m-a}T .
\]
The element \(f'Q\) of \(\Gamma\otimes\AbZ_\ell\) cannot be
divisible there by \(\ell^{c_0+1}\), for the following reason.
If \(f'Q=\ell^{c_0+1}hQ\) there with \(h\in R_B\otimes\Z_\ell\),
then \(f'-\ell^{c_0+1}h\in\mathcal T\otimes\Z_\ell\) by flatness.
It kills \(T_H\). Since \(f'\) preserves \(V_\ell(H)\), so does
\(h\). Primitivity gives
\(h(T_H)\subset T\cap V_\ell(H)=T_H\).
Its trace on this submodule is integral. But the trace identity
would give \(\ell^{c_0}=\ell^{c_0+1}\Tr(h|T_H)\), an impossibility.
By Lemma~\ref{ab:lattice} its divisibility in the saturation
is at most \(c_0+o(\log k)\).

For \(m>a\), take the Kummer class of \(f'Q\) modulo
\(\ell^{m-a}\), interpreting \(f'\) by integral representatives
at that level. It is zero on the kernel of the linear action and
hence inflated from \(G'\). Bogomolov's homothety theorem
\cite{AbBog} supplies a fixed scalar \(\lambda\) of infinite
order in \(G\) congruent to \(1\bmod\ell^2\). Its
\(\ell^t\)-th power belongs to \(G'\). For a cocycle \(c\) on \(G'\) and the
central scalar \(z=\lambda^{\ell^t}\), evaluating at \(z\gamma\)
and \(\gamma z\) gives
\[
             (z-1)c(\gamma)=(\gamma-1)c(z).
\]
This is the degree-one argument of Sah's lemma. The right
side is a coboundary. Thus \(z-1\) annihilates the class and
\(v_\ell(z-1)=v_\ell(\lambda-1)+t\) by our congruence,
including at \(\ell=2\). The Kummer injection implies
\[
 m-a\le O(1+t)+c_0+o(\log k).
\]
Indeed the divisibility of a representative after multiplication
by that scalar passes to the torsion-free quotient, and any
division there is in the saturation. This proves \(m=o(\log k)\)
uniformly over primitive rows. More precisely, if
\(I=[\Gamma^{\rm sat}:\Gamma]\), the greatest possible such
\(m\) is bounded by
\[
 (2b_0-1)(t+2)+t+v_\ell(I)+O_{B,E_{\rm f},\ell}(1).
\]
The terms respectively pay for the group algebra, the central
homothety and division in the saturation. This bound is also
valid when \(m\le a\) by increasing the fixed constant.
The elementary divisor theorem
now gives the assertion, including full rank.
\end{proof}

\subsection{The effective number of variables on the sheet}

On \(\mathcal S\) one has for every \(f\in\mathcal T\)
\begin{equation}\label{ab:fidentity}
      df^\natural(L)= f^\natural(\sigma_C(c)).
\end{equation}
Here \(df^\natural\) is the Lie algebra action, and the right side
is in the vector kernel since \(fQ=0\).
It suffices to check this on the basis of Lemma~\ref{ab:lattice}.
At the center of the distinguished sheet the left side differs
from \(df^\natural\log_{B^\natural}\sigma_C(c)\) by at most
\(\exp(-K^{1-o(1)})\) in the original approximation scale \(K\)
of \cite[Proposition~6.1]{AbPS}. This follows by local analyticity,
the proximity to \(x\), and uniform boundedness of the action of
integral linear combinations of the fixed endomorphisms in
\(p\)-adic norm. The logarithm of the right side is that vector
itself. Thus the polynomial test in part (ii) of that proposition
proves the identity, as we now justify.

For the use of doubling on moving sheets compare Goel
\cite[Theorem~1.1 and \S4]{GoTrans}. His transfer puts a complex
period germ in an algebraic subgroup. It does not supply the
joint arithmetic readings at \(p\) required in \S\ref{sec:measure}.
Here the expressions on both sides, in fixed affine charts, have
subpower degree and logarithmic coefficient height after clearing
denominators. Use the fixed basis maps on \(B^\natural\), addition
and doubling in charts about the identity. On the small sheet all
these operations are defined in the chosen charts, after the
fixed preliminary multiplication and shrinking at zero, since a
common small open subgroup contains all intermediate sums. There
are \(O(1+\log(1+\|f\|))\) stages of bounded-degree substitution
using binary expansions. Degree and logarithmic height grow by
at most a fixed factor plus a fixed constant at each stage, by
homogenizing with a common denominator. The resulting estimates
are subpower. The linear identification of the vector kernel
uses fixed rational functions regular near zero. Multiplying by
the denominators costs at most \(\exp(k^{o(1)})\) in the
small-value test. All coefficients are in a fixed number field.
Thus \cite[Proposition~6.1(ii)]{AbPS} indeed applies.
The identities required on the entire sheet are identities of
rational maps, for which nonvanishing at the distinguished center
suffices when clearing denominators.

The common kernel of the Lie maps \(df^\natural\) is \(L_H\),
again by a projector in the isogeny category. At a complex
candidate \(b\) choose a path in \(H\) from zero to \(Q(b)\)
as reference in the path torsor of \(B\). Lift its homotopy
class to \(B^\natural\) ending at \(\sigma_C(c(b))\). The lift
is unique as a homotopy class since the vector fibers are
contractible. Write \(\mathscr L\) for the associated local
complex primitive of \(\omega_B\), with that branch. By
\eqref{ab:fidentity},
\[
         \mathscr L(\sigma_C(c))-L\in L_H
\]
in the formal germ of the sheet. Indeed the projected path under
\(f\) has constant base and hence the induced logarithm on the
vector kernel has no period. Its variation after centering at
\(b\) equals the pullback of \(\Phi_b\) from the original locus,
with the corresponding conjugate and base point understood.

Write \(h=\dim H\). For nonalgebraic \(P\) the first independent
coordinate of the sheet moves \(P\). Its tangent lies in the
hypotheses of Lemma~\ref{ab:contact}, so \(h\ge1\).
The open in that lemma contains the numerical point, and
proximity puts all chosen candidates in it, with the assertion
transported to the conjugate charts. When \(P\) is algebraic,
\(H=A\) and \(h=g\). Thus, uniformly, the span of the jets
of order \(\le m\) of all polynomials in
\(\mathscr L(\sigma_C(c))-L\) on the sheet has dimension at most
\begin{equation}\label{ab:jetbound}
                        C(m+1)^{2h-1}.
\end{equation}
For the algebraic case use \(r<2g\) and the fact that the
additional free coordinate is absent from these functions.
The assertion concerns a pullback of a quotient of the jet
ring, and does not require the sheet itself to have dimension
at most \(2h-1\).

\section{Paths and the two filtrations}

Fix \(1\le d<R_0\). The integer \(R_0\) counts active jet levels.
The integers \(d,R_0\) are chosen only after the height and
precision exponents. We use \(D\) for a larger auxiliary path
length to be fixed below. For endpoints \(z,b\in Y_i\) write
\[
 E_i(z,b)=\AbQ[\mathrm{Paths}_{Y_i}(z,b)]/I^{D+1}
\]
for the linearized homotopy torsor with its augmentation
filtration. The associated graded for the length \(j\) is
\(H_1(Y_i)^{\otimes j}\), since the fundamental group of an
affine curve is free. Denote the tensor product over the \(b_0\)
curves by \(E\). Each decreasing filtration by the minimum
length in a specified tensor factor will be called a length
filtration. These differ from the weight filtration \(\Abwt\)
of the mixed Hodge structure. Set \(D_{\rm tot}=b_0D\).

We use the Hain--Zucker theorem on the two-endpoint variation
\cite{HZ}, in the formulation of \cite[Theorems~10.6 and 10.9]{AbHain}, dualized and truncated.
It supplies admissibility, including at coincident endpoints,
and the mixed Hodge morphisms for concatenation. To specify
the algebraic coordinates, choose regular differentials on
\(Y_i\) representing a basis of \(H^1_{\AbdR}(Y_i)\) whose first
\(2b_0\) members are the pullbacks of the chosen invariant
forms on \(B^\natural\). Weak Lefschetz and the argument of
Lemma~\ref{ab:alb} permit this choice. The word connection is
the free truncated connection for these forms. Its horizontal
transport has the iterated integrals as coefficients, acting
on the left at the terminal and on the right at the initial
endpoint. This gives an algebraic word basis over \(\AbQ\)
which need not split the Hodge filtration.

Here are details concerning the rationality of the Hodge
filtration in that basis. For distinct algebraic endpoints
use Beilinson's construction as in
\cite[\S3, Propositions~3.4 and 3.10]{DG} and its path-pair
calculation on a punctured line in \cite[Proposition~3.2]{AbOZ}.
For the integral comparison see \cite[Theorem~1.1]{Lo}.
Here we work with the compactification
\(C_i^j\) and its normal-crossing complement. Intersections of
the endpoint and diagonal faces still correspond to cutting a
chain of equalities. The normal-crossing assertion here
concerns the complement of the affine product on each face
\emph{separately}. The union of the diagonals with the boundary
need not have normal crossings. For example, two puncture divisors
and the diagonal can pass through one point of a surface.
Use the alternating resolution by the endpoint and diagonal faces
on the open product. Its stalk on a nonempty set of incident
faces is the augmented simplex complex. Each nonempty intersection
is a smaller product of \(Y_i\)'s compactified separately, with
coordinate boundary. Face maps are projections into repeated
coordinates or insertion of a fixed endpoint, so the logarithmic
complexes pull back. This gives the relative filtered complex
without a normal-crossing claim about the union. Normalized K\"unneth terms for an affine
curve have only \(H^1\) in each nondegenerate factor. The bar
comparison, its signs and filtration argument apply unchanged.
The regular differential representatives give the normalized
de Rham classes of the words, since wedge products of forms
vanish on a curve. Thus at these points the filtration is
defined over the endpoint field and respects conjugation.
On the full algebraic endpoint space the filtered extension
is algebraic by admissibility, canonical extension and GAGA.
The comparison with the word connection is algebraic by full
faithfulness for regular singular connections. For this last
use of regularity one can also filter the word connection by
length, as extensions of regular singular connections are
regular singular. The equality of the two filtrations after
each field automorphism follows on a Zariski dense set of
algebraic endpoint pairs. It follows everywhere and gives
descent to \(\AbQ\).

\subsection{Hidden letters}

At a fixed rational origin the loop algebra has a word basis
simultaneously adapted to \(\Abwt\) and \(F\), the decreasing
Hodge filtration. Lift a bifiltered basis of \(I/I^2\) to \(I\).
Simultaneous strictness for this epimorphism follows from the
functorial splitting of mixed Hodge structures over \(\AbC\).
In de Rham coordinates the lifting equations are linear over
\(\AbQ\), so rational lifts exist. Multiplication gives a
bifiltered word basis by the length quotients. The first homology
letters have weights \(-1,-2\) and Hodge indices \(0,-1\).
Call those of index zero hidden and those of index \(-1\)
visible. For a tensor word let \(j\) be its total length,
\(\kappa\) its hidden count and \(\rho=j-\kappa\) its visible
count. Its Hodge index is \(-\rho\).
We can and do take the two independent puncture loops in first
homology among the visible letters after extending scalars for
the monodromy argument.

On the affine curve take an algebraic section \(t_b\in F^0
E_i(a_i,b)\) of augmentation one, normalized to one at \(a_i\).
Strictness and affineness give a section, and its value at the
origin can be normalized by multiplication. In the coordinates
\(x\mapsto t_b x t_z^{-1}\) both filtrations are as above.
An augmentation-one element is invertible in the torsor sense
by nilpotence. For \(a\in\AbZ\) let \(K^a\) be the span of
tensor words with at least \(a\) hidden letters. Set \(K^a=E\)
for \(a\le0\). This is a two-sided ideal in the based algebra
and is horizontal in the path spaces, because changes between
flat markings act by left and right multiplication. An
augmentation-zero hidden lift has only hidden terms in any
other such basis. No \(K^a\) condition will be imposed on an
arithmetic register.

Let \(V\) be the linearized path torsor on \(B\) from zero to
the sum of the selected endpoints, truncated at \(d\). Its
graded space is the symmetric algebra through degree \(d\) of
\(H_1(B)\). In invariant integral coordinates the chain of
a path acts by multiplication by its truncated symmetric
exponential. At a common center let
\[
   U=V_H\subset V,\qquad q=\dim U=\binom{d+2h}{2h},
\]
where \(V_H\) consists of paths in \(H\). This is a sub-mixed
Hodge structure. Use the saturated integral group-ring
lattices. The maps on associated gradeds are the symmetric
algebra maps in the chosen homology bases. We use the same
hidden filtration on \(V\) defined by the letters in \(F^0H_1(B)\).

There is a flat epimorphism \(\pi\) from the selected tensor of
paths to \(V\), obtained by prepending the initial short segments
from \(a_i\), then applying the curve maps and addition. For
initial endpoints \(a_i\) it is an epimorphism of mixed Hodge
structures by the first-homology surjection followed by the
symmetric length quotients. It is strict for the weight and
Hodge filtrations at those endpoints. With the added initial
paths it remains strict for weights, since translations induce
the identity on graded pieces. Also
\begin{equation}\label{ab:Ksurj}
                         \pi K^a=K_V^a .
\end{equation}
At the based loop algebra this follows by strictness on first
homology and induction on length. A hidden lift maps into
\(F^0\) with augmentation zero. Multiplication by arbitrary
paths preserves the hidden filtration in both directions,
proving the assertion for the changed endpoints.
In particular \(K_V^a=0\) for \(a>d\).

\subsection{Finite direct images and the two bases}

For \(s_i,e_i\in S_i\) take the full local system
\[
 \mathbb E_{s,e}=
     \bigotimes_i\bigoplus_{\substack{T_i(z_i)=s_i\\T_i(b_i)=e_i}}
                                  E_i(z_i,b_i).
\]
It has independent initial and terminal geometric actions.
On the terminal side the action is a permutation of the sheets
followed by left multiplication, and on the initial side it is
a permutation followed by right multiplication. These two
actions commute. All preparation and geometric gates act on
this full direct image.
In the final Betti restrictions on the vector unknowns we set
all components outside the selected initial and terminal sheets
equal to zero in flat markings. These are restrictions imposed
after transport. The increase in the rank of the full system
does not increase the number of variables of the target \(V\).

The independent germ variables are denoted by
\(Y=(e,X,t,v)\). The initial parameters are all \(v\) on
the selected branches from \(a_i\), and the terminal parameters
are the independent \(e_i\), with their values equal to the
\(T_i\) of the candidate at the common center. The de Rham
domain for testing operators uses the selected initial sheets
and \emph{all} terminal sheets, giving
\[
 \mathscr D_y=\bigotimes_i
         \bigoplus_{T_i(b)=e_i} E_i(b_i(v),b)_{\AbdR}.
\]
In a terminal finite algebra over \(\AbQ[e_i,1/P_i(e_i)]\)
choose a module basis containing \(1\), possible by the trace
splitting over this principal ideal domain. Use this basis
times either the word-connection basis or the Hodge adapted
words. The letter \(e_i\) here denotes a coordinate and \(b_i(v)\)
the selected inverse near zero.

Move the two endpoints in each curve by
\[
      (v,e_i)\longmapsto(v+\beta_{ji}v,\ e_i+\gamma_{ji}v)
\]
for a list of integer pairs indexed by \(j\), including the
zero displacement. Write \(\Theta_j\) for the transport on
\(\mathscr D\) to the displaced points in de Rham coordinates
and \(\mathcal H_j\) for the displaced and pulled back Hodge
flag on the selected output in flat markings. The pullback
includes the movement of the endpoints. The entries of
\(\Theta_j^{\pm1}\), with Hodge and word bases at either end,
have \(v\)-expansions in \(\AbQ(e)[[v]]\). Indeed the pushed
connection in the finite algebra basis has rational function
coefficients, and the selected initial motion starts on a
rational ordinary branch. This use of every terminal sheet is
necessary to get rational functions. It does not require a
single nonrational inverse branch to be coded as a scalar germ.

\section{A finite scalar test}

Set \(M=R_0+2D_{\rm tot}+2\). Fix
\(1\le a\le R_0+D_{\rm tot}+1\), \(m=R_0-a\) and
\(0\le l<R_0\).
The following assertion is an operator statement on fibers,
before any length comparison.

\begin{lemma}\label{ab:scalar}
For \(D\) sufficiently large in terms of \(R_0,d\), one finite
list of integer displacements has both properties below at the
common and arc centers used in this proof.
\begin{enumerate}
\item For \(0\le c\le D_{\rm tot}+1\),
\[
             \bigcap_j\mathcal H_j^{-D_{\rm tot}+c}=K^c.
\]
\item Let \(C:\mathscr D_y\to E_{\rm sel}/K^a\) preserve each
length filtration, have image in \(K^{l-m}/K^a\), and satisfy
\[
       C(\Theta_j^{-1} F^i)\subset
         (\mathcal H_j^{i-m+l}+K^a)/K^a
                 \quad\text{for all }i,j
\]
in a common reference frame. Through total length \(d\)
it is a scalar multiple of the selected terminal projection
modulo \(K^a\). If \(l>m\) the scalar is zero. For \(l\le m\)
any scalar is possible. The full dimensions of the linear
solution spaces and of the kernels of passage to these scalars
agree at both centers.
\end{enumerate}
In a quotient, \(K^u/K^a\) denotes the image of \(K^u\).
\end{lemma}

\begin{proof}
First allow every sufficiently small independent displacement
of the \(2b_0\) endpoints. Conditions that a flat vector lies
in a moving step and that a map has a bounded loss between
moving steps are holomorphic. Thus they extend on the universal
cover, and the spaces for the complete tests are conjugate
at all base points connected on the selected sheets.
The selected lifted endpoints are connected on the product of
the punctured curves. The other terminal sheets are simply
carried along by their permutations. Length and \(K\) are
horizontal throughout.

Restrict the endpoint loops to those fixing all sheets.
They still span first homology rationally in the selected
factor, since any loop on the curve can be perturbed off the
additional deleted fibers and some positive power of its
projection fixes all sheets. The linear span of the monodromy
operators in that factor contains multiplication by the entire
truncated loop algebra, by induction on length. For the first
assertion a word with \(c\) hidden letters cannot acquire more
than \(D_{\rm tot}-c\) visible letters by multiplication.
Conversely multiply a nonzero component of prescribed multidegree
by visible words in each factor to reach top multidegree.
Keep the component of fixed multidegree
\(\mathbf j\), and multiply by a fixed pure visible word of length
\(D-j_i\) in each factor \(i\). A component larger in any factor
is truncated. Any surviving component of different multidegree
is below the top in some factor. Distinct words of multidegree
\(\mathbf j\) remain distinct at the top and the visible suffix
leaves their hidden counts unchanged.
This detects every component with fewer than \(c\) hidden letters.
It proves the first assertion for the complete family.

For the second assertion write \(C=\sum_\delta C_\delta\) by
multidegree increase, with \(\delta_i\ge0\).
In one factor take an element of the terminal or initial
monodromy Lie algebra for the joint action on domain and range,
of first length \(L'\ge L_0=R_0+2\). For the action on each
sheet we mean that all lower lengths vanish. Zariski closure
is permissible because the step conditions at a returned point
are algebraic in the acting matrices. Equivalently one takes
integer powers of each unipotent loop matrix and differentiates
in their algebraic one-parameter subgroups. For a word of total
length \(j_0\), contained in \(F^{-j_0}\), the derivative of
the conjugated operator has zero components in output length
\(j_0+L'+|\delta|\) modulo \(K^a\). Indeed any such nonzero
component in the quotient has visible count at least
\[
       j_0+L'+|\delta|-a+1>j_0+m-l,
\]
contrary to the required loss. We will use this to commute
\(C_\delta\) with leading left and right multiplication after
lower increases have been treated.

The two special puncture loops in a factor give terminal
monodromies trivial on every other terminal sheet of that
factor. Conjugate a small loop by a path to the specified
puncture. Its other lifts are loops about ordinary points
and are trivial on \(Y_i\). The leading letters \(X_1,X_2\)
are independent visible letters. Iterated brackets give two
elements with leading words \(X_1^{L_0-1}X_2\) and \(X_1^{L_0}X_2\)
for a lexicographic order with \(X_1>X_2\).
One may bracket either with arbitrary individual letters by
using linear combinations of loop logarithms. The support
on the selected terminal sheet is preserved. For the initial
loops one obtains the same leading Lie words on the right
using the first-homology surjection. All claims here are about
leading homogeneous terms, so a letter lift need not itself
be primitive.

For clarity about truncation put \(B_d=d\),
\(B_{u-1}=B_u+L_0+1+d\), and take
\(D>B_0+L_0+1+d\). Induct on \(u=|\delta|\) from zero to \(d\),
showing that the remainder vanishes on inputs of total length
at most \(B_u\). At increase zero subtract the scalar selected
projection as soon as it is identified. For the above derivative
in multidegree \({\bf j}+L'{\bf e}_i+\delta\), higher terms
of the monodromy involve strictly smaller increases. We only
use identities with \(j_0+L'\le B_u+L_0+1\). The inputs for
those smaller increases have total length at most
\(B_u+L_0+1+d\le B_{u-1}\). They have already been disposed
of. This gives the stated leading commutations.

For an unselected input choose a factor where the terminal
sheet differs from the selected one and a leading left
multiplier supported on the selected sheet of that factor. The
multiplier annihilates that input while acting injectively
on allowed output lengths modulo \(K^a\). Injectivity follows
by separating the hidden counts and using the free algebra.
Thus the remainder is zero there. On the selected input the
leading commutations show that \(C_\delta(1)\) commutes with
the two displayed Lie words in every factor. Their common
centralizer in a free algebra consists of constants. Indeed a
leading monomial of positive degree would have to commute with
both leading words, which are not powers of one word. We are
below the truncation bound, and separation by hidden count
justifies the same test in the quotient. In a tensor product
apply it coefficientwise in each factor.
Thus the term is zero for \(u>0\). At increase zero it is
a scalar, which must vanish for \(l>m\) by the image condition.
For \(l\le m\) the corresponding full selected projection
satisfies the tests, because the domain and output move
together, so its subtraction is allowed.

To pass from the unit to a word \(w\), induct on its total
length. For either leading Lie word \(Z_0\) in any factor one has
\[
              [Z_0,C_\delta(w)]=C_\delta([Z_0,w]).
\]
Expand the bracket by the Leibniz rule and move each new Lie
bracket to the left of the preceding letters. Each further
commutator is again an admissible leading Lie element or zero.
A typical term after the move has the form \(Z'w'\), with
\(Z'\) a bracket of length \(L'+j\), and \(w'\) shorter by
\(j\ge1\). Its total incoming length plus the bracket length is
still \(|w|+L'\). Thus the same bound, even for a longer bracket,
is within the induction range. The available commutations
reduce every term to the value on a shorter word. The right
side vanishes. The same centralizer argument proves vanishing
on \(w\). This finishes the induction.

For a finite list, take enough displaced tests to attain the
complete ranks. Fix terminal centers first, and let \(v\) vary
near zero. At nonzero \(v\) every small displacement is obtained
by varying the multipliers \(\beta_{ji},\gamma_{ji}\) over
\(\AbC\). The \(v\)-coefficients of the finite minors are
polynomials in these multipliers. At the terminal origins and
at a complex embedding of the field generated by the numerical
terminal centers one can choose nonzero coefficients for all
required ranks. These coefficients are algebraic functions of
the terminal sheet coordinates over \(\AbQ\), using the
word and Hodge bases above. Take the union of the lists and
choose integer multipliers avoiding the zeros of the finite
product. At the numerical \(p\)-adic point the chosen coefficients
remain nonzero, hence also at sufficiently close candidates
and all their conjugates. The coefficient bounds near the
two centers, given below, ensure that the rank is attained
at the nonzero \(v\) used in the comparisons. Rank cannot exceed
the complete rank. This proves all assertions.
\end{proof}

\section{Rows and the retained coordinate}

\label{sec:measure}

The argument from here to Section~12 has two distinct parts.
The identities on complex flag steps are ordinary linear algebra.
To convert these identities into inequalities for sizes at
a finite place we need a joint arithmetic realization.
Definition~\ref{def:comparison} lists the properties used
in the calculations that follow. The proof of those properties
in Theorem~\ref{thm:m-real} is independent of the size
inequalities in Sections~8--10.

\subsection{Objects, readings and specialization}

We recall the conventions of \cite[\S\S7--9]{AbPS}.
A wire here is a sequence of finite abelian \(\ell\)-groups of
bounded generator rank with order at most \(k^{O(1)}\).
Use a common limiting ultrafilter as \(k\) grows. The normalized
order is \(\mathcal L(C)=\lim_k\log\#C/\log k\).
A digit interval of width \(b\) on a lattice is a copy of that
lattice modulo \(\ell^b\). A complex coordinate has two real
copies. The dual group consists of labels. An object is a capped
state on the labels in the sense of \cite[Proposition~7.5]{AbPS},
with temperatures normalized to the interval \([0,1]\).

Here are the linear operations we use. On dual labels a wire map
gives a shear. It is an arrow if that shear fixes the product of
the two states. Inclusion on one wire uses the identity map.
For \(S\subset C\), let \(r_S(t)\) be the cold-based reference ray
on the quotient labels \(S^\vee\) at speed \(\sqrt{\mathcal L(S)}\),
keeping the other labels at baseline. The size of the restriction
of \(X\) to \(S\) is the reading
\[
 |X|_S=\lim_{t\to\infty}
       \frac{t^2\mathcal L(S)-d(X,r_S(t))^2}{2t},
 \qquad |X|=|X|_C .
\]
The limit on wires precedes the ray limit. For a map \(P\),
the size of the projected image is \(|X|-|X|_{\ker P}\).
For nested subgroups the size of the intervening quotient is the
difference of the readings. Sizes add on products, detect proper
inclusion and are bounded by normalized orders. These are the
restriction, image and grading rules of
\cite[Proposition~7.5 and Lemma~7.6]{AbPS}.

A scalar column on an input \(I\), modulo a fixed output object
\(O\), is a joint object projecting onto \(I\) with vertical
kernel \(O\). Its rank is the size of its output image less
\(|O|\). The size of the solution with output zero is \(|I|\)
less this rank. Independent columns use separate inputs. On one
input agreement means rank zero for the difference, as in
\cite[Lemma~7.7]{AbPS}. For instance, if the image of a pair
already has the rank of its first projection, its vertical
kernel modulo outputs has size zero. This assertion concerns
one joint image, and does not identify two unrelated graphs.

\paragraph{Three flags on a sufficiently large band.}
Let \(m_j\) be the marker exponents of the wires,
\(h(F)=\sum_i i\dim\gr_F^i\), and let \(J\) be the normalized
right endpoint in units \(\log\ell/\log k\).
Use the scales \(a_{\rm sc}<s_{\rm sc}\) of Section~11.
For the three flags \(F_1,F_2,F_3\) in the order of
\cite[Proposition~9.1]{AbPS}, the size formula is
\begin{equation}\label{size:flags}
 2\sum_j(J-m_j)+
 2\{\eta h(F_1)+(\eta_a-\eta)h(F_2)+(1-\eta_a)h(F_3)\}.
\end{equation}
We take \(0<\eta_*\le\eta=\eta_s\le\eta_a\le1\) with
\(\eta_*\) independent of the later ranks and jet orders.
The first flag is active and the last two are called dormant at
scale \(s_{\rm sc}\). For a rational subspace of subpower height
the formula on induced flags bounds the size of the restriction
from below. Equality uses separate simultaneous frames for each
flag and the subspace. In moving coordinates the frame and
inverse bounds, in order, are
\(\exp(O(k^{s_{\rm sc}})),\exp(O(k^{a_{\rm sc}})),k^{o(1)}\).
Allowed perturbations of ambient step projections, before restriction,
are respectively \(\exp(-Ck),\exp(-c k^{s_{\rm sc}})\)
and \(\exp(-c k^{a_{\rm sc}})\), with \(C\) sufficiently large
and \(c>0\) fixed. Changing a tiny entry after taking a kernel
can change its dimension.

\begin{definition}[Joint measurement for a specified family]\label{def:comparison}
Write \(\cmp(\mathcal D)\) for the following requirement on a family
\(\mathcal D\) of the finite systems specified below. For each fixed
set of orders and test lists and the approximating sequence of
Section~3, one can pass to a subsequence with common states at
infinity and receivers at \(p\), as follows.
\begin{enumerate}[label=\textup{M\arabic*.},leftmargin=*]
\item The products, shifted copies and arithmetic markings in
Sections~7--10 have simultaneous representatives in the normalized
comparison of \cite[\S\S7--9]{AbPS}. Their geometric inputs are
the indicated three-flag objects with \eqref{size:flags}. Every
occurrence of a shared input or output has the same representative
after the prescribed identification. The complex common centre
is a single conjugate of one candidate. All the requests in
Section~10 use that candidate and the indicated translated sheets.
\item On these products the two full anchor rays, self-shears,
arrow shears, joint lower and upper controls and specified subgroup
readings meet \cite[Proposition~7.8]{AbPS}. Distances for common
readings agree. On the arc they can only decrease at a receiver.
Include the subgroups specifying the equations with all witnesses,
the projections' kernels used in common comparisons, the interval
readings of Section~10 and the scalar column tests of Section~8.
The two charts at a receiver identify the unguarded systems and
their reading partitions. This requirement includes the full
marking controls after selection.
\item The scalar extensions, ordinary inputs and guard of
\cite[\S\S9.3, 10.4 and 12.4]{AbPS} are prepared with the
common output and the independent jets specified in Sections~7--8.
The tensor products with paths are prepared as ambient objects
before imposing zero outputs. The same prescriptions allow the
corrections in Section~11 before restriction, with the input
and output coordinate identifications unchanged.
\end{enumerate}
Use the abelian family for Theorem~\ref{ab:thm}.
An enlarged family uses its own finite list of shifts,
readings and auxiliary representations in this definition.
\end{definition}

The property concerns specified distances on ambient
systems. It does not stipulate the size of a projected solution.
In particular M2 only gives a lower bound for an arc restriction.
An image arises by subtracting a kernel, so this lower bound by
itself would be insufficient. Section~8 bounds that kernel.
Section~11 proves M1--M3 together. The toric realization
theorem \cite[Theorem~5.1]{AbPS} supplies the model for
the argument. The mixed path preparations and their joint
movements require the additional work there.

The following rows and their operator interpretation adapt
the construction on the punctured line in
\cite[\S\S12.1--12.3]{ChenMT}. The additional separation
here is between the visible count and the true weight of a
word on a curve of positive genus.

\subsection{Vector rows}

Each vector unknown uses the full Betti input above and is
restricted to the selected sheets. For a list of unknowns
\(z_\lambda\), scalar germs \(f_\lambda\), displacement \(j\)
and offset \(0\le i_0<M\), tensor the ordinary scalar extension
of order \(M-i_0\) with the displaced path system. Set the
outputs to zero and impose the input diagonals in the flat
coordinates. The scalar indices of input and polynomial output
of degree \(s_0\) are \(M\) and \(i_0+s_0\). On a tensor word
of visible count \(\rho\) the respective indices are reduced
by \(\rho\). Use the markers
\[
 m_{\rm in}+w/2,\qquad 200(i_0+s_0)+w/2,
 \qquad m_{\rm in}=200M+E_+ ,
\]
where \(w\) is the true weight and \(E_+\) will be sufficiently
large. In active step \(a\le R_0+D_{\rm tot}+1\) all input
components are present since \(a+D_{\rm tot}\le M\).
We use the scalar calculation of \cite[Lemma~9.3]{AbPS}
on the tensor product at the centre. In a basis splitting the
path flag there, the summand of index \(-\rho\) is tested at
the scalar index \(a+\rho\). The input there is present and
\(a+\rho\le M\). The output polynomial must vanish below order
\(a+\rho-i_0\), at most the available order \(M-i_0\).
The basis splitting is taken at this one point, before testing scalar
jets. It is not differentiated. Reassembling the summands gives
\begin{equation}\label{ab:contactrow}
       \sum_\lambda (\partial^\gamma f_\lambda)(y) z_\lambda
                 \in\mathcal H_j^{a-i_0-|\gamma|}
              \qquad\text{for all multi-indices }\gamma .
\end{equation}
In components it requires vanishing in orders strictly below
\(a-i_0+\rho\). Nonpositive orders impose nothing. The
derivatives include the dependence on \(v\) and on all the
independent germ variables. They leave the output basis at
the chosen center fixed. A common nonzero analytic unit in the
row changes these jets by an invertible triangular map. Thus
ordinary and logarithmic coordinates give the same condition
at the chosen centers.

Write
\[
 \AbTay_{<R_0,u} f(Y)
   =\sum_{|\alpha|<R_0}
       \frac{\partial^\alpha f(u)}{\alpha!}(Y-u)^\alpha .
\]
Use a separate family of unknowns for each member \(e_\lambda\)
of a set of lifts of a basis of \(V\) in the word-connection
basis. We take words using the first invariant letters, with
finite-algebra coefficient \(1\) on each terminal fiber. There
is one empty lift, and all others have positive length. We
reserve \(e_i\) for endpoint parameters when no lift is intended.
The following description suppresses the family index.

\begin{enumerate}[label=\textup{(\arabic*)}]
\item In the word-connection basis \(u_j\) of \(\mathscr D\),
use \(z_{Y^\alpha u_j}\) for \(|\alpha|<R_0\) and restrict
the output to length at least that of \(u_j\) in every factor.
Add \(z_{Y^\beta u_j}\), \(|\beta|=R_0\), without those
length restrictions.
\item For each displacement \(i\) and Hodge basis member
\(f_j\) on the displaced domain, put
\(a_{ij}(Y)=\Theta_i(Y)^{-1} f_j\), in the word-connection
basis. Use an additional \(z_{Y^\alpha a_{ij}}\) for
\(|\alpha|<R_0\), giving distinct names to the different
unknowns even when the germs coincide.
\item Give every variable the row with scalar germ \(1\)
and offset \(R_0+D_{\rm tot}\) for every displacement.
Lemma~\ref{ab:scalar} makes this the cap \(z\in K^{-m}\),
where \(m=R_0-a\). At \(a=R_0+D_{\rm tot}+1\) all the
variables vanish, hence also above by nesting.
\item For every extra variable \(z_f\) in (1) or (2) use
the reverse row
\[
 z_f-\sum_{|\alpha|<R_0,\,j}
   [Y^\alpha u_j]\AbTay_{<R_0,u}f(Y)\ z_{Y^\alpha u_j}
\]
at offset \(D_{\rm tot}\) for all displacements. Its derivative
of order \(\gamma\) with respect to \(u\) at \(y\) belongs to
\(K^{a-|\gamma|}\) by Lemma~\ref{ab:scalar}.
\item At displacement \(i\) use the centered row
\[
      \sum_{\beta\le\alpha}
       [Y^\beta](Y-u)^\alpha\, z_{Y^\beta a_{ij}}
\]
with offset \(R_0+\rho(f_j)-|\alpha|\). This lies between
\(1\) and \(M-1\). The derivatives are already accounted for
by smaller \(\alpha\), so at step \(a\) the value at \(u=y\)
must belong to
\(\mathcal H_i^{-\rho(f_j)+|\alpha|-m}\).
\end{enumerate}

\begin{lemma}\label{ab:operator}
At each positive active step through \(R_0+D_{\rm tot}\),
modulo \(K^a\) the vector equations describe the differential
operators on de Rham sections
\[
       \Phi_E(y)\AbD(f)
            =\sum_{|\alpha|<R_0}
                 C_\alpha(\nabla^\alpha f)(y)
                   \pmod {K^a}
\]
where \(\Phi_E\) is the Betti-to-de Rham comparison on the
selected output. For \(C_\alpha\) the conditions are exactly
those of Lemma~\ref{ab:scalar} with \(l=|\alpha|\).
The dimensions of the extra freedoms in lifting the quotient
systems are identical at the two centers.
\end{lemma}

\begin{proof}
Define the operator on vector polynomials of degree below
\(R_0\) by (1). In a component of hidden count \(\kappa<a\)
the cap first requires vanishing if \(\kappa<-m\).
Otherwise the reverse rows require the ordinary Taylor conditions
through order \(a-\kappa-1\). For a degree-\(R_0\) monomial
the Taylor polynomial is \(Y^\beta-(Y-u)^\beta\).
Its positive derivatives in \(u\) force vanishing on all
centered monomials of degrees \(>m+\kappa\) and \(<R_0\).
When \(a-\kappa=1\) there are none. The same vanishing kills
the positive derivatives of the Taylor remainders for every
extra section. The value of every extra variable in that
component is then determined by the operator. Thus the ordinary
coefficient of order \(l\) has image in \(K^{l-m}\) modulo
\(K^a\) and preserves each length filtration.
Replacing ordinary derivatives by covariant ones is triangular
by order with identity diagonal. The correction operators in
the domain preserve the length filtrations, and \(K^{l-m}\)
decreases with increasing \(l\), so the same conditions result.

On \((Y-y)^\alpha a_{ij}\) the derivatives of smaller order
vanish. Starting with the largest order, the centered rows
therefore impose the stated loss on each coefficient separately.
For sufficiency the displaced domain filtration satisfies
Griffiths transversality for the reference connection. Indeed
the transport is a flat isomorphism with the pullback connection
in the independent coordinates. The derivatives beyond the
first \(|\alpha|\) cost at most one Hodge step each. This
verifies every centered row for any one allowed high coefficient
and allows subtraction while descending in order.

Finally the lifts of the lower degree variables in (1) have
independent increments \(K^a\) intersected with the prescribed
length bounds. Those of degree \(R_0\) have increments \(K^a\).
Use the centered basis for (2), an invertible triangular change.
The quotient value has a lift in its prescribed displaced step,
and such a lift satisfies the cap since \(K^a\subset K^{-m}\).
The free increments are the intersections of that step with
\(K^a\). Their dimensions are constant since \(K^a\) is horizontal
and its dimensions in the undisplaced Hodge steps are given by
word counts. The reverse conditions do not couple these increments.
This proves the assertion.
\end{proof}

\subsection{The numerical rows}

Use a single retained coordinate
\[
       c_0=\sum_\lambda \pi_B z_{\lambda,e_\lambda}\in V ,
       \qquad
       w_{\lambda,\alpha}
          =\Abaug z_{\lambda,Y^\alpha e_{\varnothing}}
                  \quad (|\alpha|<R_0),
\]
where \(\pi_B\) is the map in flat Betti coordinates. Keep
separate ordinary scalar domains for all the \(w\)'s and
identify them by these augmentation equations, on the common input wires. The empty lift has all terminal
coefficients equal to one. In particular
\(\Abaug c_0=w_{\varnothing,0}\) since the other lifts have
positive length and the length restrictions were imposed.

By Lemmas~\ref{ab:scalar} and \ref{ab:operator} there are
arbitrary distributions \(P_\lambda\) of order at most
\(m=R_0-a\) at the center, zero for \(m<0\), such that
\begin{equation}\label{ab:moment}
 w_{\lambda,\alpha}=P_\lambda(Y^\alpha),
 \qquad c_0=\sum_\lambda P_\lambda(Q_\lambda(Y))
                                      \pmod {K_V^a},
 \qquad Q_\lambda=\Phi_V(e)^{-1}\pi_Y e_\lambda .
\end{equation}
Here \(\pi_Y\) first selects the designated terminal summand
and then applies the flat projection, in de Rham coordinates,
and \(\Phi_V\) is the target comparison. These equations follow
from horizontality after projecting through total length \(d\).
The scalar coefficients are independently arbitrary because
the selected projection itself passes the tests.
By \eqref{ab:Ksurj} all corrections in \(K_V^a\) are possible
through the empty variable of the empty family, with the \(w\)'s
unchanged. The dimension of the kernel of all \(P_\lambda\)
together with \(c_0=0\) is consequently the same at both centers.

Write \(B_v\) for the matrix with columns \(\pi_Y e_\lambda\).
In the invariant integral coordinates these are the fixed
symmetric words multiplied by the exponential of the initial
short segments. Thus \(B_v\) and its inverse have rational
power series in \(v\) alone and are unipotent triangular in a
compatible ordering. We used the invariant differential
representatives in the word connection for precisely this
property. The Hodge basis need not give this rationality.

Let \(J_0>2M+2R_0\) be fixed. For each curve, expand the
\(B^\natural\)-valued logarithmic integral from the point of
coordinate \(T_i\) in \(X\) to the point of coordinate \(e_i\)
on the same local branch. Use its Taylor polynomial through
degree \(J_0\) in \(e_i-T_i\), denoted by \(D_i(e_i,X)\).
The vector coefficients are rational functions of the
coordinates in \(X\), regular at the chosen points after
shrinking the charts. Indeed the map \(T_i\) is \'etale there,
so the coefficients are obtained by differentiating regular
algebraic differentials. Choose any such rational representatives
in the ambient variables. Define
\[
  b(Y)=\exp_{\le d}\biggl(L+\sum_i D_i(e_i,X)\biggr),
       \qquad (p_\lambda(Y))_\lambda=B_v^{-1}b(Y),
\]
where the exponential is in the symmetric algebra. In these
formulas \(b(Y)\) is a vector, distinguished from a candidate
point \(b\) by its argument. Its empty coordinate and that of
\(B_v^{-1}b(Y)\) are one. In the jet ring of order at most
\(R_0\) on the sheet with the independent variables \(e,t,v\),
\begin{equation}\label{ab:cancel}
       \Phi_V(e)^{-1} b(Y)=
             \Phi_V(T)^{-1}\exp_{\le d}(L).
\end{equation}
In fact the true transport and the prescribed transport differ
by terms in the ideals \((e_i-T_i)^{J_0+1}\).
This cancels the auxiliary endpoints as independent variables.
In a flat target frame based on the reference path in \(H\)
the right side is the symmetric exponential of
\(L-\mathscr L(\sigma_C(c))\) in a fixed period basis.
Hence it lies in \(U\) and its coefficients satisfy
\eqref{ab:jetbound}. At the center in particular
\begin{equation}\label{ab:targetdr}
        \Phi_V U=\exp_{\le d}(L(b))\,\AbSym^{\le d} L_H .
\end{equation}
The right side is an algebraic description, even when the
reference path used in \(\mathscr L\) has transcendental periods.

The remaining ordinary scalar rows have offset zero and order
\(M\). For each family and \(|\alpha|<R_0\) use the germs
\begin{align}
 w_{\lambda,\alpha}
  -\sum_{|\delta'|<R_0}
      [Y^{\delta'}]\AbTay_{<R_0,u}(Y^\alpha p_\lambda(Y))
                        w_{\varnothing,\delta'} &=0,
       \label{ab:pformula}\\
 \sum_{|\delta'|<R_0}
      [Y^{\delta'}]\AbTay_{<R_0,u}(Y^\alpha F_j(X))
                        w_{\varnothing,\delta'} &=0
             \quad\text{for all }j .\label{ab:fformula}
\end{align}
Use a fresh output for each equation. Clear fixed denominators
of a row by a unit at both centers. At positive active steps
through \(R_0\) the equations are exactly
\begin{equation}\label{ab:distributions}
             P_\lambda=p_\lambda\Lambda,\qquad
             \Lambda=P_\varnothing,\qquad
             \Lambda(I_{\mathcal S})=0 ,
\end{equation}
where \(\Lambda\) is a distribution on the full independent
variables and \((p\Lambda)(f)=\Lambda(pf)\). In fact the
value of the Taylor polynomial tested by \(\Lambda\) is the
value on the original germ. Its derivatives of positive order
\(<a\) are killed by \(\Lambda\), since the remaining centered
order is at least \(R_0-a+1\). The monomial multiples of the
\(F_j\) generate the ideal of the sheet in the jet ring.
At higher positive steps all \(w\)'s vanish, while at nonpositive
steps these rows impose no conditions. In particular the common
restriction \(c_0\in U\) can be imposed at all active steps.
For \(a>d\) it follows automatically from
\eqref{ab:moment}--\eqref{ab:cancel} whenever the scalar rows
hold. At \(a\le d\) use \eqref{ab:Ksurj} to correct the lift.

\section{An auxiliary graph and a kernel estimate}

\subsection{The arc}

It is important to distinguish the genuine endpoint variables
from their copies in the equations of the sheet. Use
\cite[(11.2) and the proof of Lemma~11.1]{AbPS} to prescribe
integer bounded-digit series \(e_i(T)\) with zero constant
term and \(e_i(\theta)=T_i^*\). Only their values are needed.
For all the other affine coordinates replace \(X_j\) by
\(1+p^c(X_j-X_j^0)\), with \(X^0\) the chosen rational origin
of the ambient coordinates. Choose \(c\) large enough, depending
on \(J_0\), that integral bounded-digit series \(X_j(T)\)
with constant term one have the prescribed constant jets through
order \(J_0\) at \(\theta\). In fact in
\(\AbZ_p[T]/g_0^{J_0+1}\) the image in the local jet algebra
is a full lattice and \(T\) is invertible in the rational
algebra. Subtracting the constant term, multiplying by a
sufficient power of \(p\) and dividing by \(T\) puts the desired
vector in that lattice. Repeated division with digits modulo
\(T\) gives the required series. This fixed affine change was
made after the height exponents and preserves
\eqref{ab:height} with the reserved slack. Clear denominators
in the equations \eqref{ab:sheet} after it.
We write \(X(T)\) also for the chart obtained by undoing the
change when substituting into a fixed rational function.
In all wire polynomials of unbounded degree use only the
normalized integral variables.

Substitute \(T=t^{b_1}\) in every arc series, with \(b_1\)
sufficiently large for the denominator bounds below. Choose
\(t_*^{b_1}=\theta\) and \(G(t)=g_0(t^{b_1})\).
All roots lie in the open unit disk and the prescribed
interpolation holds at all of them by local conjugation.
Put
\[
 \gamma(t,v)=(e(t),X(t),t,v),\quad
 b_*(t)=\exp_{\le d}\left(
     \sum_i\int_{0}^{e_i(t)}(\sigma_i b_i)^*\omega_B
                          \right).
\]
Each integral is the regular primitive at zero.
At the \(p\)-adic points over the roots of \(G\) the integral
is the numerical group logarithm. Indeed the \(p\)-adic
charts can be taken inside small exponential neighborhoods for
the selected sections. At the complex origin these same series
represent the local path from the coincident endpoints. At
every root of \(G\), \(b_*\) and \(b\circ\gamma\) agree through
order \(J_0\). This follows from the flat jets of \(X(t)\)
and Taylor transport in \(e_i-T_i\), even though \(e_i(t)\)
is not required to have a flat jet.

Take a fixed polynomial \(P_0(X)\) clearing the denominators
in \(b\), nonzero at the numerical point and the chosen
origin. Extend rational functions in ambient coordinates
using only denominators nonvanishing at these points. For the
integral Taylor coefficients this can be done on the common
affine \'etale chart, or by using one affine open around both
points. Set
\[
 \begin{split}
 B(Y)&=P_0(X)b(Y),\\
 B'(Y)&=B(Y)+P_0(X(t))b_*(t)-B(\gamma(t,v)),\\
 b'(Y)&=B'(Y)/P_0(X),\qquad
     p'(Y)=B_v^{-1}b'(Y),\\
 F'_j(Y)&=F_j(X)-F_j(X(t)).
 \end{split}
\]
The empty coordinates of \(b'\) and \(p'\) remain one.
Use the same row denominators in the ordinary and primed
forms of \eqref{ab:pformula}--\eqref{ab:fformula}, high enough
to clear them after the specified derivatives. On the arc,
\[
 \Phi_V(e(t))^{-1}b'(\gamma(t,v))=\mathbf 1_{\rm arc},
 \qquad F'_j(\gamma(t,v))=0 ,
\]
where \(\mathbf 1_{\rm arc}\) is the constant flat path class.
For the second equation the unprimed correction \(F_j(X(t))\)
may have a nonzero value at \(t_*\). We will use the finite
division estimates of \cite[Proposition~11.3]{AbPS}, never
evaluate a quotient there.

\subsection{Guarded rows}

Use the ordinary scalar domain \(D_w\) at index \(M\), the
guard \(U_g\) and the shared output of
\cite[Lemma~12.4 and Proposition~12.5]{AbPS}. The guard is
the input obtained by matching the constant and clock monomials
as in that lemma. Its separate unit comparison uses no varying
endpoint. The construction with an auxiliary two-variable
system parallels \cite[\S13]{ChenMT}.
Write \([f]\) and \(\langle f\rangle\) for ordinary and guarded
columns, with all components of a vector germ on a single
input. We recall the precise uses of scalar exactness. Put
\(\eta=\eta_s\) in \cite[Proposition~9.1]{AbPS}.
The ranks of the ordinary and guarded unit columns both equal
\(2\eta M\), the latter by the separate common unit comparison.
A joint list with independent inputs in the arc calculation
has rank bounded above by \(2\eta\) times the sum, for
\(1\le a\le M\), of the dimensions of the spans of its jets
of order \(<a\). This is the jet calculation in
\cite[Proposition~12.5]{AbPS} applied under M3.
The variables here include the ramp itself. After the unit
normalization, a jet of a germ depending on \(v\) is taken
in that variable as well. At \(v\ne0\) the matrix between
\(\partial_v^j\) and \((v\partial_v)^j\) is triangular with
diagonal \(v^j\). Its inverse has norm at most
\(\exp(O(Mk^{s_{\rm sc}}))\) for fixed \(M\), admissible
in the active frame. This step cannot discard the ramp derivatives.
The ordinary unit and every list of ordinary monomials needed
below have equality by the same calculation as in
\cite[Lemma~12.2]{AbPS}. For the complete monomial lists this
requires only translation to the centre and inversion of the
log coordinates on truncated jets. The former uses bounded-degree
polynomials and the latter has the preceding active bound. The
powers \(G^M P\) have zero common jets through order \(M-1\)
since \(G(t_*)=0\).
For each input match
\[
                 [1]w=\langle1\rangle w'.
\]
Paired with all ordinary germs \(f\) on that input,
\([1,f]\) and \(\langle1,f\rangle\) have the same image,
since their joint upper bound is already attained by each
first projection. On unit matches the remaining components
therefore agree modulo the output object.

For each component of the row corrections \(f'-f\), form the
complex germ \(q_f=(f'-f)/G(t)^M\) at the arc origin.
Use all ordinary pairs
\[
             [P,G(t)^M P]\qquad (P=Y^\alpha,\ |\alpha|<M).
\]
The first entries span the full jet spaces in the independent
variables \(e,X,t,v\), and the second entries have rank zero
at the common point. On the arc the pairs, including the new
pair \(\langle q_f,G^M q_f\rangle\), lie in the graph of
multiplication by \(G^M\) on the same jet spaces. The
prescribed jets ignore the auxiliary clock and digit variables.
Thus the enlarged list has the same rank and its second
projection has rank zero. The common guard subtraction rule
gives \(\langle f'\rangle=\langle f\rangle\). These arguments
are the paired-image arguments of \cite[\S13]{ChenMT}
with all independent germ variables included. In particular a
solution with matched guards and the primed scalar rows projects
to an unguarded solution at the receiver. We need only this
inclusion after adding further equations.

\subsection{A second family of witnesses}

We need a bound for the \emph{projected} solution on the arc.
Subtracting an unverified kernel could lose the entire gain.
Introduce the following ordinary scalar system \(A_{\rm jet}\)
in two variables \(s=(t,v)\). Use unknowns \(\mu_\delta\)
for \(|\delta|\le R_0\) in the same domains as the \(w\)'s.
Give each the cap of offset \(R_0\) with scalar germ one.
For \(|\beta|=R_0\) give it the reverse row of offset zero
\[
  \mu_\beta-\sum_{|\delta|<R_0}
       [s^\delta]\AbTay_{<R_0,s_0}(s^\beta)\mu_\delta .
\]
At \(1\le a\le R_0\) this is exactly a distribution \(\mu\)
of order \(m=R_0-a\) on \(s\), with \(\mu_\delta=\mu(s^\delta)\),
by the reverse-row computation. It vanishes at higher active
steps. Nonpositive active steps are free, as are the dormant
steps through \(M\). Denote by \(A_{\rm jet}^0\) the literal
restriction \(\mu_0=0\). Both sizes are common measurements,
with ordinary scalar rows independent of the candidate.

Let \(Z^{\rm base}\) be the vector system including the ordinary
scalar domains and augmentation equalities, with
\(c_0=0\) and separate equations \([1]w_{\lambda,\alpha}=0\).
Omit \eqref{ab:pformula} and \eqref{ab:fformula}.
It has an exact common size. At each positive active step it
forces \(P_\lambda=0\) for all \(\lambda\) and retains precisely
the vector witnesses with \(c_0=0\) described after
\eqref{ab:moment}.

In the enlarged arc system \(Z^+\) take the vector system,
replace \eqref{ab:pformula}--\eqref{ab:fformula} by their primed
guarded versions with unit matches on all \(w\), and include
\(A_{\rm jet}\). Impose the literal restrictions
\[
             c_0\in\AbQ\mathbf 1_{\rm arc},
             \qquad \mu_0=\Abaug c_0 .
\]
For each \(\mu_\delta\), \(|\delta|<R_0\), include another unit
match with a guard \(\mu'_\delta\). Add the rows
\begin{equation}\label{ab:auxrow}
 [1]w_{\lambda,\alpha}
   =\sum_{|\delta|<R_0}
       \langle g_{\lambda,\alpha,\delta}\rangle \mu'_\delta,\qquad
 g_{\lambda,\alpha,\delta}(s_0)
       =[s^\delta]\AbTay_{<R_0,s_0}
                 \left(\gamma(s)^\alpha p'_\lambda(\gamma(s))\right).
\end{equation}
These need only be coded on the arc. On the graph,
\(p'\circ\gamma=B_v^{-1}b_*\), so no reciprocal of the
arbitrary series \(P_0(X(t))\) is needed.

At a positive active step through \(R_0\), choose any \(\mu\)
and prescribe
\[
                   P_\lambda(f)=\mu((f p'_\lambda)\circ\gamma).
\]
These distributions of order at most \(m\) satisfy all the
primed scalar rows. They give
\(c_0=\mu(1)\mathbf 1_{\rm arc}\) modulo \(K_V^a\).
Use \eqref{ab:Ksurj} to obtain the exact equality. The correction
does not change any \(w\). Equation \eqref{ab:auxrow} follows from
the same Taylor remainder identity as
\eqref{ab:distributions}. The scale change between guarded and
ordinary effects in the active jets is common to all components
by \cite[(12.7)]{AbPS} and is fixed by the unit matches.
All the positive-step vector witnesses of \(Z^{\rm base}\)
can be added. For \(a>R_0\) retain the vector witnesses alone.

Let \(N_g\) be the total number of added guard coordinates.
Writing \(|\cdot|\) for length, we claim at each receiver that
\begin{equation}\label{ab:kernelbound}
 |Z^+|_{c_0=0}\ \le\
 |A_{\rm jet}^0|+|Z^{\rm base}|+
                      N_g(|U_g|-2\eta M).
\end{equation}
Here the left side denotes the length of the restriction.
Indeed its \(\mu\)-projection lies in \(A_{\rm jet}^0\).
In the kernel of this projection all \(\mu'\)'s belong to the
guarded unit kernel. On a single guard the joint vector
\(\langle1,g\rangle\) for all its \(g\)-components has rank
at most \(2\eta M\) by the arc bound, and the first coordinate
attains that rank. Thus those \(g\)-effects vanish on the
unit kernel modulo the output object. Equation~\eqref{ab:auxrow}
forces all \([1]w\) to vanish there. The \(z,w\)-projection
now lies in \(Z^{\rm base}\). In its remaining kernel every
guard lies in the corresponding unit kernel. All other inputs
are forced copies, with actual zero outputs. Applying
\cite[Lemmas~7.6--7.7]{AbPS} to these successive projections
gives \eqref{ab:kernelbound}.

\section{Two length bounds}

Let \(K_c\) be the image on \(c_0\) of the original ordinary
solution with \(c_0\in U\) in the common calculation.
Let \(K_i\) denote this image at a receiver. Write \(\ell_i\)
for the transported constant-path line of that receiver,
which lies in \(U\) as verified below. Write \(J\) for the
right band endpoint. We claim
\begin{align}
 |K_c|&\le 2q(J-m_{\rm in}+d)
        +2\eta\bigl(dq+C_1R_0^{2h}\bigr)
        +2(1-\eta)Mq ,\label{ab:upper}\\
 |K_i|_{\ell_i}&\ge 2(J-m_{\rm in})+2\eta R_0
                      +2(1-\eta)(M-d).\label{ab:lower}
\end{align}
The symbols in \eqref{ab:lower} denote restriction to the line.
Take a subsequence of constant \(h\) if necessary.
The constant \(C_1\) depends only on the contact bound and
the original variety, not on \(d,R_0\).

For \eqref{ab:upper} subtract a lower estimate for the true
zero-coordinate kernel from the exact common size of the
ordinary solution restricted to \(U\). This is permitted by
the common and one-sided flag comparisons
of Theorem~\ref{thm:m-real} and \eqref{size:flags}. The marker contribution of the difference
is at most \(2q(J-m_{\rm in}+d)\), since the empty vector
variable reaches \(V\) strictly for weights and the target
indices of the markers are in \([m_{\rm in}-d,m_{\rm in}]\).
At nonpositive active steps the first family of vector variables
is unrestricted beyond its length requirements. The centered
extra variables have the same freedoms for either restriction.
Consequently the gain equals the dimension gain, and the
codimension terms in the sum of indices cancel. At positive
active steps \(1\le a\le d\) bound the gain by \(q\).
At \(d<a\le R_0\) use \eqref{ab:jetbound} and
\eqref{ab:cancel} to bound the gain by \(C(m+1)^{2h-1}\).
It is zero above \(R_0\). Dormant positive steps have gain
at most \(q\) each through \(M\). The nonpositive dormant
steps again have gain equal to the total dimension gain.
Summing over both conjugate orientations gives \eqref{ab:upper}.

For \eqref{ab:lower} take the lower bound on the full enlarged
arc solution and subtract \eqref{ab:kernelbound}. The resulting
image lies in \(K_i|_{\ell_i}\), by the guarded inclusion and
the relative marking calculation below. Each added guard
contributes precisely the amount \(|U_g|-2\eta M\) accounted
for in \eqref{ab:kernelbound}. Its unit match fixes it at
positive active levels through \(M\), and it is free at
nonpositive levels and keeps its original dormant indices.
The marker gain after subtracting the base and \(A_{\rm jet}^0\)
is one coordinate of marker \(m_{\rm in}\), since the line has
augmentation one and its augmentation is identified with
\(\mu_0\). At nonpositive active levels there is one dimension
of gain, the graph of this identification, so the codimension
differences vanish. Positive active steps through \(R_0\)
gain at least one by arbitrary variation of \(\mu(1)\) in
\eqref{ab:auxrow}. All the other witnesses needed for the two
subtracted systems were verified above.

For both dormant factors remove the small displacements, return
each initial point to \(a_i\), and use the actual, possibly
moving, terminal points. At each step the empty variable maps
onto exactly the corresponding Hodge step of \(V\) by strictness.
Thus the unguarded zero-coordinate steps have identical
dimensions in both calculations, including at the last \(d\)
levels. For steps through \(M-d\) the entire target is reached,
hence we can vary the line and set \(\mu_0\) to its augmentation.
Through \(M\) the remaining gains are nonnegative by setting
\(c_0=\mu_0=0\). Nonpositive steps again have vanishing
codimension differences. This proves \eqref{ab:lower}.
It is essential here that the loss on each line is only \(d\)
levels, with no multiplier \(\dim V\).

\section{Kummer markings and the comparison of digit intervals}

Set \(m_\ell=\lfloor\epsilon\log_\ell k\rfloor\) and
\(N=\ell^{m_\ell}\), where \(\epsilon>0\) is small in terms of
the height exponent and the fixed ranks. Over \(\mathcal S\)
take the torsor consisting of a basis of \(H[N]\) and a solution
of \([N]r=Q\) in \(H\). It is a right torsor under
\((\AbZ/N)^{2h}\rtimes\operatorname{GL}_{2h}(\AbZ/N)\).
One may include a basis of \(B[N]\) extending that of \(H[N]\),
with the corresponding parabolic linear group.
Use a connected component over \(E_0\), and denote its sheets
over the distinguished analytic sheet by \(\mathscr S\), including
all embeddings over the specified embedding of \(E_0\).
The degree is \(\le k^{C_2\epsilon+o(1)}\). These sheets split
over the polydisk. In fact a distinguished root is
\[
                    r_{\rm sm}=\exp_B(N^{-1}\log_B Q),
\]
lying in \(H\) by the small-ball argument of
Lemma~\ref{ab:lattice}. All other roots differ by constant
torsion points. In a marked basis \(j\) write
\(r=r_{\rm sm}+j c(S)\). The vector \(c(S)\in(\AbZ/N)^{2h}\)
is constant on each sheet.

By Proposition~\ref{ab:kummer} the right translations
\[
            c(S)\longmapsto c(S)+\ell^{s_k}\alpha ,
             \quad \alpha\in\AbZ_{\ge0}^{2h},\quad|\alpha|\le d
\]
permute the sheets of this component. To check this for an
arbitrary component, identify a geometric generic fiber with
the marking group. The left arithmetic image contains the
translation subgroup \(\ell^{s_k}(\AbZ/N)^{2h}\). This subgroup
is invariant under every linear conjugation in the marking group,
so right translation preserves each orbit of the left action.
This is the non-scalar analogue of \cite[Lemma~6.4]{AbPS}.

There is one arithmetic marking for the candidate and for all
the prescribed embeddings. Choose it extending the marked root
and basis, to the higher levels needed by the wires. In a path
torsor on an abelian variety the \(\ell\)-adic first homology
description of a path starting at zero is the compatible sequence
of its lifts to the multiplication covers. These covers are
cofinal for the pro-\(\ell\) fundamental group, by comparison
with the topological lattice. The marked root determines the
path class modulo \(N T_H\). On the selected local analytic
charts the path used on the arc sends the empty vector to
the compatible system of the small roots. Addition of the
individual small paths has this property since all the
\(\ell\)-power divisions preserve the common small disk.
Thus the transported line lies in \(U\).
In the marked basis its generator in the group-ring truncation
is the class of the displacement \(-c(S)\). If the inverse
convention on paths is used, all signs change together.
A change of the torsion basis cancels by expressing the
displacement in that basis, exactly as for the generator in
\cite[\S6.6]{AbPS}. The scalar Tate twist on the wire can only
multiply the generator by a unit.

For completeness, any basis of the finite torsion marking lifts
to a basis of \(T_H\), and any compatible choice of roots gives
an integral marking of the path lattice. Using \(X_i=\gamma_i-1\)
for basis loops, the class with coordinate vector \(a\in T_H\)
has coefficients
\[
                   \prod_i\binom{a_i}{\beta_i},
                   \qquad |\beta|\le d .
\]
The first \(m_\ell\) digits of \(a\) determine these coefficients
to at least \(m_\ell-c_d\) digits, where \(c_d\) is fixed by
the factorial denominators. The \(q\) columns indexed by the
preceding translations have a determinant with
\(\ell\)-adic valuation \(o(\log k)\).
Indeed translation by the initial vector is an integral
unipotent basis change. In the basis of multi-binomial
polynomials dilation by \(\ell^{s_k}\) has diagonal entries
\(\ell^{s_k|\beta|}\). Evaluation on \(\alpha\) with
\(|\alpha|\le d\) is unitriangular in increasing degree.
This proves the determinant assertion for any lifts of the
specified digits. At infinity one common invertible change
of basis takes the marking on the target to the reference path
in \(H\). The subspace \(U\) and its zero restriction are
unchanged.

Apply \cite[Proposition~6.1(iii), \S6.7 and Proposition~6.5]{AbPS}
to the chosen component over its relative constant field.
Here are the field and sheet counts in this application of
their sampling proof. Write \(z=\deg(\mathcal S/U_0)\), where
\(U_0\) is the independent-coordinate open. Let \(E'\) be the
relative constant field of the chosen connected marking component
over \(E_0\) and \(c=[E':E_0]\).
Over the algebraic closure the \(c\) components are conjugate,
each of some degree \(t_0\) over the geometrically integral
\(\mathcal S\). The degree over \(U_0\) of one such component
is \(e'=zt_0\), so \(ce'\le k^{C_2\epsilon+o(1)}\), increasing
\(C_2\) if necessary. For each embedding of \(E'\) fixing the
chosen copy of \(E_0\), precisely \(t_0\) marking sheets lie
over the distinguished analytic section. They all split there
by the small-root construction. This is the entire sampling set
\(\mathscr S\), of cardinality \(ct_0\). We make no splitting
assumption on other branches of \(\mathcal S\).

Choose a uniform starting sheet in \(\mathscr S\) and request
its translate for each \(\alpha\). Each marginal is uniform.
In particular the requested embedding of \(E'\) is uniform over
\(E_0\). Condition on that embedding. The lower bound on the
mass of each requested sheet is
\(p_0=c_0\rho/e'\), with the base degree \(z\) still in the
denominator. Iteratively adjoin all data of earlier candidates
before choosing the next one by \cite[Proposition~6.1(iii)]{AbPS}.
For a fixed sheet, let \(A_i\) be the event that conjugation
sends candidate \(i\) there, \(\mathcal F_i\) the information
through that candidate, and \(p_i\) the conditional probability
given \(\mathcal F_{i-1}\). We have \(p_i\ge p_0\).
The sampling density for candidate \(i\) under this conditioning
is \({\bf1}_{A_i}/p_i\). Hence the density relative to unconditioned
Haar measure is bounded by \([E':\Q]/p_0\).

For \(N_0\) successive choices, the centered densities
\({\bf1}_{A_i}/p_i-1\) are orthogonal martingale differences
with second moments at most \(1/p_0\). Their average has
\(L^1\)-norm at most \((N_0p_0)^{-1/2}\). Choosing \(N_0\)
large and averaging over the sheets leaves the law conditioned
only on \(E_0\), up to this arbitrarily small error.
Thus the losses for a candidate-dependent test and a common
test independent of both candidate and request are respectively
\[
       D_1=k^{C_2\epsilon+o(1)}/\rho,\qquad
       D_2=[E_0:\Q]=k^{o(1)} .
\]
Only marginal bounds are used. The joint requests need not be
independent.

Cut the digit band into intervals of length at most
\(m_\ell-c_d\), taking full lengths except possibly at the end.
The number of intervals is bounded. Following the interval method of \cite{AbPS,Dav}, let \(C_j=\ell^j C\) on the two copies of
the target band of \(U\). For an interval \([j,j')\) read the
ordinary solution with all witnesses, first with \(c_0\in C_{j'}\)
and then with
\(c_0\in(\ell_i\cap C_j)+C_{j'}\).
The difference of sizes, second minus first, is the size of
the restriction of its interval image to the indicated line.
Both readings use only the known digits. In fact a vector
of augmentation one generates a primitive line. Multiplying it
by \(\ell^j\) and reducing modulo \(C_{j'}\) requires only its
first \(j'-j\) digits, regardless of \(j\). Use the same generator
on the two real copies. A determinant of valuation \(v_0\)
gives a kernel of size at most \(\ell^{v_0}\) on one interval
on one copy by Smith normal form, including intervals of width
smaller than \(v_0\). The interval image of
the full line restriction at receiver \(i\) injects into this
restricted interval image, by grading the inclusion. The
latter size agrees with the one on the common product.
Add the \(q\) restricted interval images there. The row rule
makes this addition an arrow, and its kernel has order at most
\(\ell^{o(\log k)}\) by the determinant bound on both copies.
It therefore has zero normalized length. Summing and telescoping
gives
\begin{equation}\label{ab:sum}
                    \sum_{i=1}^q |K_i|_{\ell_i}\le |K_c| .
\end{equation}
This argument uses the common size comparison for the short
restrictions of the solution with witnesses. It does not use
an exact flag computation on the individual digit subgroups.

\subsection{Using a minor in a larger space}\label{sec:project}

We record a variant to be used in Sections~14, 15 and 17.
It also avoids imposing \(U\) in the abelian case if desired.
Keep the full common moment image \(K_c^{\rm full}\).
Suppose \(q'\) primitive lines in its ambient common lattice of
rank \(N'\) have a \(q'\)-row minor of valuation \(o(\log k)\).
Assume that the full common solution size is computed exactly,
the actual kernel for the projected calculation admits a lower
estimate by induced flags, and the ordinary short readings in
the full lattice are shared. For a projection \(P_*\) onto rows
of such a minor, one has
\begin{equation}\label{eq:minor}
 \sum_{i=1}^{q'} |K_i|_{\ell_i}\le |(P_*)_!K_c^{\rm full}|.
\end{equation}
Here \((P_*)_!\) denotes the image of an object. The projection
is chosen at infinity, after transferring the interval readings.

To prove this, grade the map from the full image to its projection
between each pair \(C_{j'},C_j\), since \(P_*\) sends both
filtration terms into the corresponding terms in the target.
Compose the transferred inclusions with this arrow and add.
The determinant bound in the preceding argument applies to the
resulting square matrix. The number of intervals is bounded,
so the total normalized loss vanishes. This gives
\eqref{eq:minor} by telescoping. One may pass to a subsequence
fixing the row indices. If the original minor was obtained after
an integral change of coordinates over \(\Z_\ell\), the ideal of
maximal minors is unchanged by Cauchy--Binet applied in both
directions. Some coordinate minor in the original basis thus
has the same valuation bound.

For the upper estimate, subtract the induced-flag lower bound
for \(P_*c_0=0\) from the exact size of the full system.
The coordinate projection is defined by zeros and ones. It needs
no arithmetic preparation at a receiver. If the moment target
has markers in \([m_{\rm in}-D',m_{\rm in}]\), the quotient
of the input by this kernel has \(q'\) markers in that interval,
by strictness of the empty coordinate on weights. At nonpositive
steps the gain is at most the total dimension gain, so the
subtracted codimension contributions can only lower the bound.
Positive-step ranks are bounded by \(q'\) and by the rank of the
full moment map. In particular a bound \(C(m+1)^{u-1}\)
after step \(D'\) gives the upper bound of \eqref{ab:upper}
with \(q',D',u\) in place of \(q,d,2h\). The lower bound
on each line uses the unprojected system, with the last \(D'\)
dormant steps allowed for. The same proof works for a tensor
of two moment targets with \(D'\) the sum of their costs.

\section{Joint comparison for moving paths}\label{sec:real}

We establish the properties in Definition~\ref{def:comparison}
for the indicated systems. The scalar construction and the
comparison at the receiving places follow \cite[\S\S7--12]{AbPS}.
We adapt the organization of the proof on the punctured
line in \cite[\S\S15--18]{ChenMT}, in particular its
Lemmas~16.1, 18.1 and 18.2 and the selection in its
Theorem~18.3. Here the contribution of weight \(-1\)
from the first homology of the compact curve gives a
drop by half a marker in the path connection. We must handle
this drop on the full finite direct image and keep the two
endpoint actions compatible with the scalar extension.
The argument is given below without assuming the mixed
Tate comparison theorem.

\paragraph{Guide to the proof.}
The following results can be checked in this order.
\begin{enumerate}[leftmargin=*,label=\textup{(\roman*)}]
\item Lemmas~\ref{lem:m-end} and~\ref{lem:m-source}
identify the fixed lattices, including extension data.
Proposition~\ref{prop:m-seed} gives prescribed arithmetic
expressions approximating these inputs.
\item Lemmas~\ref{lem:m-motion} and~\ref{lem:m-tensor}
transport whole products, with separate estimates for
geometry and arithmetic. The intervening frame calculations
explain why the endpoint gates can use a common marking.
\item Lemma~\ref{lem:m-control} verifies the tests that
can depend on the full markings. Theorem~\ref{thm:m-real}
makes one selection and proves M1--M3. Its last three
steps isolate output kernels, the guard and the order
of the corrections.
\end{enumerate}

\paragraph{Two kinds of simultaneity.}
OpenAI \cite[Theorem~1.3]{Sim} supplies one law at each prime
for all integral placed tensors and scales. In its notation one
has \(P_\lambda(T)\le H(T)\) on the support and
\[
 \sum_p\mathbf E[H(T)-P_\lambda(T)]\le\lambda h_\infty(T).
\]
This allows a family of specified tensors to be tested on the same
sample. It presupposes that the tensors have been supplied. Here
one also needs to construct the arithmetic operators for the moving
path data, with the stated bounds for their simultaneous geometric
readings. The law alone gives no such construction.

\subsection{Scales}

Use \(0<a_-=a_+/2<a_+<\min(1-\alpha,\delta)/100\) with
\(a_-\le a_{\rm sc}\le a_+\) and
\(1-3a_+\le s_{\rm sc}\le1-2a_+\).
Here \(a_{\rm sc},s_{\rm sc}\) denote the exponents called
\(a,s\) in \cite{AbPS}, distinct from our active step \(a\).
The flag assignment gives
\(\eta\ge\eta_*(1-a_+)>0\) independently of the ranks and
indices. Fix \(\epsilon\) in the marking construction sufficiently
small that the constant times \(\epsilon\) in every occurrence
of \(D_1\) is less than \(a_+\), after all ranks and lists
are fixed. For the two complex growth rates use
\[
  R_*=k\sqrt{\log k},\qquad
  \lambda=(n_*B_{\rm cl})^{-1/2},\qquad
  \lambda_p=k^{a_{\rm sc}}\lambda .
\]
Here \(n_*\) and \(B_{\rm cl}\) are the replica and cloud
indices. Put \(S_v=k^{s_{\rm sc}}\), \(S_t=c_* k^{a_{\rm sc}}\)
for \(0<c_*<-\log|t_*|_p\). The guard depth is
\(k^{a_{\rm sc}} H_k\), where \(H_k\) is subpower and dominates
\([E_0:\AbQ](1+\log k)^C\) for the fixed logarithmic exponents
that occur. The private cusps, initial deep ramp and errors
have depths sufficiently large fixed multiples of \(k\).
Use all shared specializations in \cite[(8.1)--(8.5)]{AbPS}
at the prescribed matched radii. On the arc specialize \(t\)
to \(t_*\) at \(p\). At the finite comparison use the same
root choices and the same endpoint errors on every shared
occurrence.

\subsection{Coding the germs}

For the ordinary vector rows the connection on a terminal
direct image in a finite algebra basis has entries in
\(\AbQ[e_i,1/P_i(e_i)]\). The initial motion has algebraic
coefficients on the ordinary inverse branch at zero. At Taylor
order \(j\) in \(v\), the shifts, the changes of basis and
the inverses of the transports have denominators dividing a
fixed product \(P(e)^{C(j+1)}\) times an integer of logarithm
\(O((j+1)\log(j+2))\). Numerator degrees are \(O(j+1)\), with
the same logarithmic height bound. One uses the recurrence for
the derivatives of horizontal sections by differentiating a
fixed rational connection and dividing by \(j!\). Fixed-order
derivatives required by our rows preserve these bounds.
Taylor coefficients of the initial inverse branches satisfy
the stronger algebraic power series bounds. These calculations
take place in the same rational finite-algebra basis on both
charts. No terminal inverse branch occurs as a separate scalar
wire.

Truncate the \(v\) expansions at \(K_0=\lceil k^{4a_+}\rceil\).
The error, also after each of our fixed differentiations, is
\(\exp(-K_0 k^{s_{\rm sc}}/2)\) for large \(k\). At the common
point the possible loss per Taylor order is \(\exp(o(k^{s_{\rm sc}}))\)
by the height estimates below, and on the arc the endpoint
origins are ordinary. Clear the common rational denominators
of these vector rows after truncation by multiplying each entire row by a common power of \(P(e)\) and the integer denominator. The required multiplier has logarithmic
coefficient size \(O(K_0\log(2K_0))\) and degree \(O(K_0)\).
To stay within the monomial restrictions an additional detail
about this clearing operation is given below.

For the numerical rows the only denominators in the \(v\)
coefficients apart from fixed rational constants belong to
initial path integrals and their polynomial inverses. They have
the preceding factorial bounds. Fixed powers of \(P_0(X)\)
clear the remaining rational functions, separately on each
whole row. This clearing is independent of \(K_0\).
All ordinary and primed germs are differentiated only a fixed
number of times. On the arc the correction terms involving
\(b_*\) have a fixed-power least-common-multiple bound. Indeed each of the first integrals of
the algebraic series through degree \(j\) has denominator
dividing \({\rm lcm}(1,\ldots,j)\) up to a fixed factor,
and substitution of the bounded integral digits preserves
this divisibility. A product through degree \(d\) and each
fixed derivative costs a fixed power. Before the substitution
\(T=t^{b_1}\) a new prime denominator \(q'\) cannot first occur
before degree \(q'\) in \(T\), apart from the fixed shifts for
derivatives. After substitution this first degree is at least
\(b_1 q'-O(1)\). More explicitly, write all arc derivatives as derivatives
in \(t\) after substitution. If at most \(C_0\) derivatives are
taken, an index \(j\) then uses no integral coefficient from
degree greater than \(\lfloor(j+C_0)/b_1\rfloor\) in \(T\).
An earlier \(T\)-derivative of fixed order can alternatively
be balanced by multiplying the whole row by that power of \(T\),
a unit at the two nonzero measurement centers. Thus it suffices
to take \(b_1\ge b_{\min}+C_0+1\). The fixed powers in the
denominator bound, hence \(b_{\min}\) in
\cite[Proposition~11.8]{AbPS}, can be taken before choosing
\(b_1\).

In \eqref{ab:sheet} we use the integer polynomial obtained
by clearing the fixed affine substitutions before evaluation.
A substitution of degree one with fixed rational coefficients
in a degree-\(D'\) polynomial requires only \(O(D'+1)\)
additional logarithmic height for clearing. We choose the
primitive integral representative. Thus the terms \(F_j(X(t))\) have no new prime denominators, even
though the degrees of \(F_j\) vary, since their arguments
are independent integral series. They have logarithmic
coefficient bounds \(k^{o(1)}+O(j)\) in degree \(j\) by
Cauchy's estimate on a fixed small disk. At \(p\), after any
of the required derivatives, the low Taylor jets of these
terms at the roots of \(G\) are zero up to an error of norm
\(\exp(-k^{1+\delta'})\) for some \(\delta'>0\). Indeed
\(X(t)\) is flat there through order \(J_0\), and \(F_j\)
vanishes at the nearby algebraic candidate. The inequality
uses the maximum norm on integral coordinates and holds
uniformly for integral polynomials. On division by \(G^M\),
the polynomial remainder of degree below \(M\deg G\) has
coefficients of that same bound up to a fixed factor by
Hermite interpolation over the local splitting field.
Expanding the reciprocal at zero costs at most a fixed constant
per degree in the logarithmic bound at \(p\). Hence through
degree \(Ck\) for every fixed \(C\) the finite coefficients
satisfy the integral bound of
\cite[Proposition~11.3]{AbPS}. For the \(b_*\) corrections
there is exact vanishing to the required order. Division at
\(p\) preserves the logarithmic denominator bound, by division
from the high degrees at each interior root. For one such root
\(\tau\), if \(A(\tau)=0\), the coefficient of degree \(j\) in
\(A(T)/(T-\tau)\) is
\(\sum_{n\ge j+1}A_n\tau^{n-1-j}\). A bound \(C(n+1)^D\)
on the local norms is carried to \(C'(j+1)^D\), because the
supremum of \((r+2)^D|\tau|_p^r\) is finite.
Iterate for the fixed number of roots and multiplicities. At primes other than \(p\) the reciprocal
of \(G^M\) is integral. Terms in \(q_f\) are finite sums of
products of these series with ordinary coordinate monomials
and initial-path coefficients. Thus the same assertions apply
after the fixed derivatives and common clearing of denominators.
We have used only the coefficients at the arc origin of
\(q_f\), so there is no assumption of analyticity of that
quotient at \(t_*\).

We give the bounds for the single-gate coding because the
cleared vector rows allow larger endpoint exponents than
\cite[(10.4)]{AbPS}. Use the clock expansion of
\cite[\S11.5]{AbPS} with a fixed log degree \(Q_{\rm cl}\)
and the digit lemma \cite[Lemma~11.5]{AbPS}. Its common integer multiplier has
logarithm
\[
       O(K_0\log(2K_0)+k^{a_-/4}+\log k)+k^{o(1)}
                        =o(k^{5a_+}).
\]
The subpower term includes the logarithmic heights of the
integer sheet equations. The fixed lattice multipliers are
absorbed in this common choice. Truncate the free \(t\)
coefficients through degree \(k\) for coding and the analytic
substitutions through degree \(k^2\) for the physical endpoints.
The estimates of \cite[Corollaries~11.4 and 11.9]{AbPS} apply
by the coefficient bounds just established. If necessary,
before the clock step multiply through by a common power
\(p^{O(1+\log k)}\) to make every relevant coefficient through
degree \(k+O(1)\) integral at \(p\). This does not change the
bounds at other finite primes and costs \(O(1+\log k)\) in log
height. Factors from the initial endpoint expansions can be
cleared separately before the clock step, uniformly through
order \(K_0\).
Put \(u=v\) for the final ramp and \(B_{\rm dig}\) for the
digit base variable. After the integer coding a polylogarithm
argument has the form
\[
      u^l B_{\rm dig}^{r} X^\mu(1+e)^{\mu'}t^j \xi^\nu
\]
in normalized coordinates with \(l\ge1,\ j\ge0\), and
\[
 \begin{split}
   |\mu|+|\mu'|+|\nu|&\ll l k^{4a_++o(1)},\\
   |r|&\ll l k^{6a_+}+j k^{a_-/2},\\
   j&\ll l k^{4a_++o(1)}\qquad\text{in common expressions}.
 \end{split}
\]
Indeed a coefficient with exponent \(l_0\ge0\) in the original
ramp has new ramp exponent \(i(l_0+1)\), where
\(1\le i\le K_0\) is the multiplier in the digit lemma.
Every other original exponent is multiplied by \(i\). The
cleared vector expressions have degree \(O(K_0)\) in the
endpoint variables, and logarithmic coefficient heights
\(O(K_0\log(2K_0))\). The digit-base exponent for an arc
coefficient of free degree \(j_0\) is bounded by a fixed
multiple of
\(i(K_0\log(2K_0)+k^{a_-/4}+k^{o(1)}+j_0 k^{a_-/3})\).
These estimates give the displayed bounds. All occurrence
counts, exponents and final integer coefficients are bounded
by fixed powers of \(k\). The numbers of independent coordinates,
inputs and output components are fixed. The occurrences on
a given input form a single gate.

In the proof of \cite[Lemma~10.3]{AbPS}, the modification of
the exponent bound replaces the height contribution in (10.5)
by
\[
    H(u)+H(u_0)\ll (1+\mathrm{ht}(b)) k^{4a_++o(1)}
                         +k^{6a_+}+O(\log k),
\]
where \(H\) denotes the weighted sum of coefficient slopes.
The same replacement in the offsets multiplying the mode
count is allowed. At an archimedean arc substitution powers
of the series units cost \(O(l k^{4a_++o(1)})\) in log norm,
charged to the ramp degree. The estimate (10.6) still holds because the
additional cost is absorbed by \(k^{6a_+}\).
At finite places the fractional binomial estimate uses only
the \(\ell\)-power denominator of the exponent. The conditioning
bound for Common 1 is at most
\[
             k^{\alpha-1+10a_++C_2\epsilon+o(1)}=o(1)
\]
using \eqref{ab:height} and \(a_{\rm sc}-s_{\rm sc}\le4a_+-1\).
The second common comparison uses only the fixed unit and
the separate guard, with loss \(D_2\) absorbed by \(H_k\).
Use the original mode count of \cite[(9.13)]{AbPS} on
these scalar gates. At the selected archimedean embeddings
absolute log moduli of the finitely many nonzero algebraic
coordinates may be bounded by \(k^{\alpha+10a_++o(1)}\)
by heights and Markov's inequality. Thus multiplication by
\(k^{4a_++o(1)}\) still gives \(o(k^{s_{\rm sc}})\).
All polylogarithm arguments have modulus at most
\(\exp(-l k^{s_{\rm sc}}/2)\) for large \(k\), using the
positive \(t\)-degree to absorb the second digit-base term on
the arc. With the deep starting ramp the same estimate uses
its deep depth. The remaining terms after the digit
cancellation have total degree larger than \(K_0\) in the
initial argument. The geometric tail including fixed logarithmic
derivatives is \(O(\exp(-K_0 k^{s_{\rm sc}}/3))\).
Because \(4a_++s_{\rm sc}>1\) this and the truncation estimates
allow the correction of the ambient lifts before taking
restrictions by \cite[Lemma~12.1 and Proposition~12.5]{AbPS}.
The common scalar multiplier and common ramp unit are removed
in each jet ring before any componentwise tests.

Use the log-polynomial translations, shears and the projection
to the output kernel for ordinary and guarded scalar columns
as in \cite[Proposition~10.4 and \S12.4]{AbPS}. For use with the ramp itself,
the triangular jet conversion is explained in Section~8.
The preparation for the enlarged list is justified in
Lemma~\ref{lem:m-tensor} and Theorem~\ref{thm:m-real}.
The output-only polynomial transports
preserve the indicated smaller system after adjoining unused
variables. The paired unit test on the guard uses the unit
code chosen independently of the candidate or sheet, and
the order of the polylogarithm for a log monomial of degree
\(j\) there is \(M+Q_{\rm cl}-j\). Its \(j\) normalized
logarithms give the same total normalizing exponent
\(M+Q_{\rm cl}\). In a path-valued row the scalar extension
is tensored with the identity of the full path module. The
path endpoints are fixed at their final values while the
scalar gate is performed. The identification \(u=v\) is made
on the resulting functions. Each scalar marker drop is still
\(200\), with the extra \(E_+\) for input-to-output entries.
Choose \(E_+\) after the fixed polynomial bounds of the coding.
The energy estimate for this tensor motion is included
in Lemma~\ref{lem:m-motion}, following
\cite[Lemma~9.5 and Proposition~9.6]{AbPS}.
No exactness of a vector column at the receiver is asserted.

\subsection{Arithmetic realization of the initial path lattices}
\label{sec:m-source}

The source points for all motions are fixed, ordinary and
pairwise distinct on each path. Choose two different rational
parameters in each \(S_i\) outside the specified \(p\)-adic
disks. Split their preimages and the puncture sets over a
fixed number field. Take the direct sums and tensor products
of \S5 at those parameters. We explain the compatibility
required by \cite[\S8.1]{AbMP} in some detail. Identifying
the pure length grades alone would leave the extension
classes undetermined.

\begin{lemma}[Two endpoints, including the diagonal]\label{lem:m-end}
For any one of the smooth affine curves \(Y\) just used, the
length-\(D\) path lattices have the following comparison.
At distinct endpoints \(a,b\) their duals have the relative
presentation of \S5. Its arithmetic action at each level
\(\ell^\nu\), in the integral comparison, is the action on
the truncated linearized path torsor. The comparison
intertwines the two endpoint motions and includes the constant
path on the diagonal. It is compatible with direct sums over
the sheets, tensor products and the length and augmentation maps.
\end{lemma}

\begin{proof}
Use the face construction of
\cite[\S\S3.4, 3.8--3.12]{DG},
\cite[Theorem~1.1 and the closing discussion]{Lo} and
\cite[Proposition~3.2]{AbOZ}. We give the relative argument
to track the arithmetic action. Over \(S=Y^2\) use the projection
\(p_S:S\times Y^D\to S\). Number the adjacent equalities
in \(a,x_1,\ldots,x_D,b\) by \(0,\ldots,D\).
Let \(i_B\) impose those in \(B\). With coefficients
\(\Lambda=\Z/\ell^\nu\), take the alternating restrictions
in the complex
\[
  C^q=\bigoplus_{|B|=q}i_{B,*}\Lambda\quad(0\le q\le D),
                   \qquad \mathcal L=R^D p_{S,*} C^\bullet .
\]
Omit the term for the full intersection even over \(a=b\).
Each intersection retained is a product \(S\times Y^{D-q}\).
Base change for these terms follows by compactifying the
individual curve, using the complement sequence for the finite
boundary and taking products. It follows for the finite complex.
Off the diagonal this computes the indicated relative group
by the exact augmented simplex resolution on each stalk.

Here are details with integral coefficients on the complex
side and with \(\Lambda\) on either side. On the page of
vertical cohomology sum over the copies with \(s=D-q\)
free variables, then normalize by the degeneracies that
forget a variable. To see this reduction, put
\(L=\{0,\ldots,D\}\setminus B\) and, after shift by \(D\),
change the sign of a summand by
\((-1)^{\sum_{b'\in B} b'+\binom q2}\).
Deletion in position \(i\) of \(L\), starting at zero,
then has sign \((-1)^{s+i}\).
Filter by normalized degree. In degree \(h\) the degeneracy
copies are indexed by increasing (in the weak sense) surjections
from \(L\) to \(\{0,\ldots,h\}\). A deletion losing a value is
zero in this quotient. Set aside the subcomplex where \(D\)
is the only label given value \(h\). In the quotient by it,
append \(D\) with value \(h\) when absent, and take zero
otherwise. Deleting the appended label gives the identity
and all other terms cancel. The remaining subcomplex reduces
by removing \(D\) to the calculation for \(D-1,h-1\), down
to the singleton for \(h=0\). This is the normalization homotopy
of \cite[Proposition~3.2]{AbOZ}. No division occurs.
By K\"unneth and affineness, the normalized contribution is
\(H^1(Y)^{\otimes h}\) in total degree \(D\) only. Consequently
\(\mathcal L\) is locally constant and free, with those grades,
and commutes with reduction. Indeed extensions of locally free
local systems here are again locally free and locally constant,
as one sees by lifting a finite basis locally.

At \((a,a)\) evaluating at the constant configuration gives the
map to the same complex for a point, with top cohomology
\(\Lambda\). Denote its dual vector by \(e_a\). The omitted
intersection is essential for this vector. In Betti coordinates
one can represent the class of a path by its ordered simplices
on the faces, with orientations given by the face differential.
Their boundaries are insertion of an endpoint and repetition
of a coordinate. In a family of paths the prisms over an
interval have these same side faces with opposite boundary
signs, so they identify the two end cycles by transport.
In particular transporting \(e_a\) in the terminal variable
along \(\gamma\) gives that path class.

For an integral check take free generating loops at \(a\).
The augmentation ideal raises dual length because geometric
monodromy on each grade is trivial. Thus \(\gamma\mapsto
T_\gamma e_a\) factors linearly through the truncated group
ring. On a length-\(h\) grade, take regular complex forms
period-dual to the loops. Their external product on the one
remaining \(h\)-face restricts to zero on its smaller faces,
by constancy of an endpoint or the wedge of two forms on a
curve. Its pairing with the simplex is the corresponding
iterated integral. In evaluating a product of \(h\) loop
differences, cut the ordered simplex at the junctions.
Terms missing any segment cancel between the two choices
for that difference. Each segment must therefore take one
form. This gives the identity matrix up to signs and word
order on the integral grades. The complex forms only compute
this matrix on cohomology. The original filtered integral map
is consequently an isomorphism, also after reduction and
transport to a different endpoint.

For rational endpoints over the chosen field the point
construction fixes \(e_a\) arithmetically, and functoriality
of the fundamental groupoid gives
\[
                 \sigma(T_\gamma e_a)=T_{\sigma\gamma} e_a .
\]
Modulo \(\ell^\nu\) the group of units congruent to one in
the truncated augmentation algebra is a finite \(\ell\)-group.
Comparison and density of topological paths thus give the
indicated arithmetic action on every level, since these
vectors span. Transport in the initial coordinate is inverse
precomposition by the prism calculation. The same argument
after splitting the source points gives the permutation and
transport rule on a finite direct image. For the Hodge and
de Rham identifications use the normalized filtered face
calculation of \S5. The maps there preserve both filtrations,
with the same column shift before taking the weight
d\'ecalage. Products and the stated maps commute with these
identifications.
\end{proof}

\paragraph{Suspension and duality.}
Return to the two \emph{distinct} fixed endpoints.
The all-face intersection is empty, so every nonempty
intersection involves only proper subsets of the
adjacent equalities. The diagonal entered the transport
argument above, where we omitted the all-face term.
We do not assert normal crossings for a fiber with
coincident endpoints.

We detail the one geometric change to
\cite[Lemma~3.3]{AbOZ}. In the suspension of the boundary
divisors \(D_j\) of the path pair on an affine product \(Y^D\)
the diagonals can fail to be principal. Take \(u_j\) in a
trivial line and \(v_j\) in \(\AbO(D_j)\) and impose
\[
                    u_jv_j=s_{D_j},
\]
with \(s_{D_j}\) its defining section. This is affine over an
affine base and smooth by the same chain-of-equalities
normal-crossing test. On the open \(u_j\ne0\) for all \(j\)
one gets the product with a torus. The retractions setting
\((u_j,v_j)=(1,s_{D_j})\) are globally defined and commute.
Over an intersection in the boundary one can contract the
vanishing pair to zero and then move \(u_j\) to one, so the
product of the complementary projectors kills the cohomology
of that boundary. For the relative direct images the contraction
of the vanishing triples
\((u_j,v_j,s_{D_j})\mapsto(a u_j,a v_j,a^2s_{D_j})\)
is local in the base, where each line is trivial. This is the
local calculation of \cite[Lemma~3.3]{AbOZ}. Thus the same
projected absolute cohomology, with torus twists, supplies
the path-pair presentation in the three realizations.

For a dual use
\(C^\vee=\bigwedge^{n-1}C\otimes(\det C)^\vee\) in rank \(n\).
After splitting the finite puncture sets, the determinant
of \(H_1(Y_i)\) is Tate by the compact curve polarization
and the puncture exact sequence. The same is true of path
determinants by the length quotients. The alternating projector
is taken rationally. Every subquotient lattice is saturated.
Bounded differences of integral models are handled on a band
enlarged by fixed digits on either side before grading back.

For use below, if \(r=D+1\) and \(e_j\) are the commuting
retractions, the summand is
\[
   \prod_j(1-e_j^*) H^{D+r}(Z)
       \simeq H^D(Y^D,\bigcup_jD_j)(-r).
\]
Indeed on the open where the \(u_j\) are units the same
contraction at a vanishing triple just keeps \(u_j\)
fixed and scales the base parameter. Thus the two relative
direct images have zero stalk cohomology there over the
boundary and agree over the complement. Restriction compares
them. In the product with the torus the projector keeps exactly
the term with \(H^1\) from every torus factor. These comparisons
are the maps of pairs, retractions and external products of
\cite[Lemma~3.3]{AbOZ}. One can check the relative isomorphism
in Betti cohomology and transfer it by comparison, so no
topological contraction is used as an arithmetic morphism.

\begin{lemma}[Source of the fixed preparations]\label{lem:m-source}
At either auxiliary prime the fixed path systems, their indicated
duals, twists and tensor products are subquotients of limiting
polarized blocks as required for the constant-base construction
of \cite[\S\S9--11]{AbMP}. The chains are arithmetic on saturated
lattices and inertia acts trivially on the indicated quotients.
\end{lemma}

\begin{proof}
We spell out the change of coefficients. The arithmetic
realization in \cite[Proposition~8.2]{AbMP} is stated at two.
We use its geometric construction for both primes. Its
Lemma~8.1 applies to the presentations just obtained. In the
reduction to smooth affine sources in a common degree,
external products, pullbacks, maps of pairs and the
localization sequence commute with comparison. For the
change of prime use smooth proper base change on the smooth
compactifications and their boundary strata, then localization
and purity, and take the shifted cone for a pair. This gives
the same comparison of maps with \(\Z/\ell^\nu\) coefficients.
The torsion term \(H^{j+1}[\ell^\nu]\) in degree \(j\) has
transition multiplication by \(\ell\), hence zero inverse
limit for these finitely generated groups. After taking
the limit, passage to the free lattice gives the indicated
completion. The rational tensor operations can be made at
this stage.

For clarity consider the projective pencil in the proof of
that proposition. Use its even central member and smooth
fibers, and the integral lattice obtained by intersecting
the vanishing part with the free middle cohomology. The
ambient part comes by restriction and its complement by
the polarization. The smooth auxiliary section has the
given algebraic cycle. Clearing fixed denominators makes
its class integral, and its reductions give the required
arithmetic vector. The pairing gives the covector. Spanning
by their translates in each direction is the Betti assertion
of the construction. It persists under conjugation by
comparison at \(\ell\), since the topological group has dense
image in the geometric profinite group and a linear span in
a finite dimensional \(\Q_\ell\)-space is closed.

Here is the specialization step on the whole direct image.
At each finite level take \(w=z^{e_\nu}\) killing the finite
inertia image, with \(e_\nu\mid e_{\nu+1}\). With \(j\) the
punctured inclusion after this pullback, the map
\(\mathcal F\to j_*j^*\mathcal F\) for the middle direct
image gives the map on the central stalk. Proper base change
identifies the source with central cohomology. The target is
the extended smooth system there, with a fixed tangential
choice of compatible roots. In Betti coordinates this is the
nearby restriction on the same sector. Compatibility with
further power pullbacks gives the inverse-limit comparison.
The image is fixed by inertia. Invert \(\ell\) before taking
the minus part, represented by \((v,-v)\) on the two affine
copies of the central member, and projecting away the ambient
part. The Betti injection and its limiting Hodge compatibility
in \cite[\S8.1]{AbMP} now give the same injection in the
arithmetic realization. This argument requires no involution
of a nearby smooth member. It extends the change of level in
\cite[Appendix~A.4]{AbPS} from the Legendre example to the
present subquotients.

For tensor factors use the changes of coordinate fixing the
cusp and auxiliary section in \cite[\S8.1]{AbMP}, separating
all other punctures. Loops about those other punctures
generate the monodromy of each factor independently, since
the common cusp loop is the inverse of their product on that
factor. This supplies the spanning vectors on the tensor
block itself. Take inverse images along the subquotient
chains and saturate in the integral lattices. An inertia
change preserves the whole chain and is trivial on the
desired quotient. The same holds for the exponential of
the monodromy logarithm in the limiting flag calculation.
For a fixed rational isomorphism clear a fixed denominator.
Smith form bounds kernel and cokernel on the bands by
constant orders. To compare objects, push forward through
this map \(f\), using the quotient by \((f,1)\) on the
product with a cold copy of the target. The flag arrow
gives inclusion in the target object and the rational
indices give equality of lengths, the bounded losses being
zero in normalized units. This procedure uses no inverse of
\(f\) on a finite level.
\end{proof}

Choose a fixed field \(K_{\rm f}\) containing the geometric
sources, cycles, marked sections and \(\sqrt{-1}\).
Enlarge the fixed fields in \S3 accordingly. At infinity
require just the given embedding of \(K_{\rm f}\) on these
data. In the packet notation of \cite[\S10.1]{AbMP} the
mass is \(1/[K_{\rm f}:\Q]\). Give the family a dummy
parameter with constant disk. Its center has bounded height,
so one may use any \(7/10<\beta<1\) and
\(0<\alpha'<2\beta-1\) there, independently of the
approximation exponent in \S3. There is no varying-disk
interpolation cost. At a source of index \(i\), the
arithmetic action on the twisted path lattice is
\(\chi^{-i}\rho_E\). On the labels of each real copy it is
\(\chi^i(\rho_E^{-1})^{\mathsf t}\).

\paragraph{An additive shift for odd weights.}
Weights of odd degree give half-integral natural markers.
Use the additive digit shift
\[
           d_k(w/2)=-w\lfloor(\log_\ell k)/2\rfloor
\]
for every integer \(w\), including twice the integer scalar
markers. This differs from the real logarithmic shift by
\(O(1)\) on the fixed finite range. The ordinary weight rule in
\cite[\S5.2]{AbMP} uses precisely \(k^{-w/2}\).
The three-flag statement \cite[Proposition~9.1]{AbPS} is worded
for integral markers. To extend the flag calculation, perform
the active and dormant projections before the diagonal shift,
as in its proof. They are independent of the weights.
On changing back, an entry from marker \(m\) to \(m'\le m\)
has size multiplied by \(O(k^{m'-m})\), hence still has
subpower growth if it originally did. A subpower change of
basis adapted to the integral weights \(2m\) and to a rational
subspace has the same property, as does its inverse. On labels
the step moves by \(-d_k(m)\) digits, since the action is
contragredient. The right endpoint of the \emph{preimage}
band therefore changes by \(d_k(m)\log\ell/\log k=-m+o(1)\).
Thus the moving-frame bounds, normalized marker term and
the two conjugate copies in \eqref{size:flags} are unchanged.
For a twisted path block of natural marker \(i+w/2\)
and target marker \(m+w/2\) shift every label by
\(d_k(i)-d_k(m)\) digits, with \(m=200i\) on a polynomial
output and \(m=200M+E_+\) on the input of index \(M\).
This uniform shift commutes with the full, possibly
nonsplit, arithmetic action.
Start high enough for all source bands and all these shifts,
then descend to one physical modulus on every set of wires
joined by a translation or shear. One must shift a whole
twisted path block at once. Independent changes of individual
weight grades could change the action on an extension.

\subsection{A prescribed expression for each fixed input}
\label{sec:m-seed}

We use the constant-disk argument of \cite[\S11.7]{AbMP}.
Compare \cite[Lemma~16.1]{ChenMT} for mixed Tate paths.
We give the details needed to apply
\cite[Proposition~8.6]{AbPS} to our mixed inputs. The distinction between a
point given by a flag and an arithmetic expression approximating
that point matters here.

\begin{proposition}[Simultaneous source preparations]\label{prop:m-seed}
For a fixed finite list and each positive accuracy, one can
prescribe expressions made from templates, private gates,
permutations, products and geodesic interpolation for the
recentered fixed inputs. The prescriptions may include known
ancillary templates. Their geometric targets can be taken
once each in any enlarged finite diagram of the kind in
\cite[\S H4c]{AbAC} containing the tests below. For sufficiently
slowly decreasing dyadic mode amplitudes and all sufficiently
large dyadic replica numbers at fixed \(k\), the root mean
square errors in the cloud limit over the private angles are
at most the chosen accuracy plus \(o_k(1)\). The continuity
holds also along converging sequences of private angles.
The gates and inverses have Common~1 coefficient cost
\(O((1+\log k)/k)\) after the cloud limit. This assertion
concerns construction and comparison at infinity. It requires
no realization at a receiving place.
\end{proposition}

\begin{proof}
We give the details that let us use \cite[Lemma~11.1]{AbMP}
with Lemma~\ref{lem:m-source}, including the radix change
for mixed systems. The constant Tate case is
\cite[Proposition~9.2]{AbPS}.

\paragraph{The vertex approached by the residue calculation.}
Fix the geometric grid and an admissible thermal functional.
At \(w_{\rm c}=\exp(2\pi\sqrt{-1}\,z)\), with
\(|w_{\rm c}|=\exp(-C k)\), work first in one bounded sector.
The geometric argument of \cite[Theorem~5.4 and \S9.3]{AbMP}
replaces the smooth flag by \(\exp(zN)F_{\lim}\), to error
\(\exp(-Ck)\) times a fixed power of \(k\). Here \(N\) is the
monodromy logarithm. Take \(C\) sufficiently large after fixing
the bands. In moving coordinates \(N^j\) gains \(k^{-j}\)
because it lowers weight at least \(2j\). The exponential
and its inverse are bounded there. Apply it to the simultaneous
splitting of the limiting mixed Hodge structure and the two
subspaces in the chain. Both subspaces are preserved and the
induced action on the quotient is trivial. This gives the
residue frames and the same quotient flag at each angle.
For a further determination use the integral inertia
permutation, preserving the chain and inducing the identity
on the quotient.

Use \cite[Proposition~10.4]{AbMP} at a fixed accuracy for the
subgroup, quotient, lattice map and band operations of
Lemma~\ref{lem:m-source}. Each matching of a nonsplit group
with a product uses cyclic coordinates and the least
nonnegative lifts of the digits. The difference between
subtraction before and after this identification has at most
one borrow for each cyclic factor. If the number of factors
is \(b\), either statistic determines the other up to
\(2^b\) choices. The entropy cost is at most \(b\log 2\),
also at five, giving \(O(1/\sqrt{\log k})\) in signal
distance on a fixed interval. The separation at finite time
and change of law in \cite[Lemmas~10.2--10.3]{AbMP}
therefore give the same finite construction. The subgroup
and quotient steps use saturated lattices and the annihilator
of \(\ell^j\) on a band of width \(\nu\) is
\(\ell^{\nu-j}\) times the band for \(0\le j\le\nu\).
The interpolation fractions and temperature bounds are
fixed at this accuracy. Use the prescribed arithmetic section throughout.
After a marking change its transported cyclic generators
and lifts give the section used for the change of law.
Only two comparisons here need the borrow estimate:
the quotient reading and the separated product of
\cite[proof of Proposition~10.4]{AbMP}. For both, the
original law and this one product law have the required
caps. At the separated product the lower cap of the
translated quotient reaches the upper cap of the kernel.
Changing to any other geometric section there translates
the kernel by a function of the quotient, an exact
control as in \cite[Lemma~10.2]{AbMP}. We use no entropy
bound for an arbitrary change of section on the
unseparated input.

\paragraph{The two anchor distances.}
For the raw polarized blocks use the proof of
\cite[Proposition~H.10]{AbAC}. It uses both directions
of a shear. The vector writes an external Hodge coordinate
into the block and the covector writes back in the reverse
direction. At the auxiliary section these are Hodge arrows
with the external \(W_{00}\) line. On a smooth compact patch
carry them along finitely many generating paths and back.
The resulting integral matrices for the off-diagonal blocks
are square and nonsingular over \(\Q\). Only the vector
direction will need an arithmetic section for the private
gate. We verify the two tangent estimates directly to avoid
any divisibility issue in changing the alphabet.

In either direction put \(h=v_\ell(\det A)\) for the
respective matrix \(A\) acting on labels. Write
\(x,y\in(\Z/\ell^\nu)^b\) for independent uniform main
and external labels, and \(\nu=m_-+m_+\) for the lower and
upper digit counts. Denote a digit interval by
\([i,j)y\), and the upper reading by \(U(y)=[m_-,\nu)y\).
For the cold baseline compare \(U(y)\) and \(U(y+Ax)\).
Given \(y\), the latter label before reading is uniform
on a coset of a group containing all multiples of
\(\ell^h\), by the adjugate identity. The digits starting at
\(\max(m_-,h)\) are uniform and independent of the original
reading. Use \(-A\) for the reverse assertion.
For the hot baseline compare \((x,U(y))\) with
\((x',U(y))\), where \(x'=x+Ay\). Write \(B=\operatorname{adj} A\),
\(\det A=\ell^h u_1\), \(t_1=\min(m_-,(\nu-h)_+)\).
Then
\[
        Bx'=Bx+\ell^h u_1y .
\]
Conditionally on the first reading the digits
\([h,h+t_1)Bx'\) are uniform. Indeed they equal
\(\lfloor Bx/\ell^h\rfloor+u_1 y\bmod\ell^{t_1}\)
coordinatewise, and the low \(t_1\) digits of \(y\)
are still free. The reverse reading works with the opposite
sign. Empty intervals give the constant statistic.
These shortenings lose at most \(h\) digits per coordinate
from the required contributions.

Write \(A_1,A_2\) for either pair of reading points at
equal fractions from the origin, \(C_1,C_2\) for the shortened
readings. Each \(C_i\) is a function of \(A_i\)'s label
and independent of the other reading. Using the product
metric for independent readings and subtraction of squared
lengths for nested readings as in \cite[\S H3b]{AbAC} gives
\[
 d(C_1,C_2)^2
 =\tfrac12\sum_{i=1}^2
      \big(d(A_i,C_{3-i})^2-d(A_i,C_i)^2\big)
 \le d(A_1,A_2)d(C_1,C_2).
\]
The last inequality is the CAT(0) four-point inequality.
All alphabets here are powers of the same prime, so the
independent reading coordinates can be completed by
bijections on the equal fibers. Divide by the fraction
and take tangent distances. The two squared lower bounds
at full amplitude are twice \(b m_\pm\log\ell/\log k\)
up to \(o(1)\) in the units of \cite[\S H3]{AbAC}.
On the two signed sectors the squared distances average.
This proves the ideal estimates for both calibrations.

The compact-patch transport and square argument of
\cite[\S H4, Proposition~H.10]{AbAC} now give the two
lower bounds for squared distances to cold and hot.
Their sum is the length of the entire band, so each attains
its length upper bound. For the passage to the cusp use
the same proposition's scalar harmonic comparison. By
\cite[Theorem~G.12 and Lemma~H.9]{AbAC} the hole energy is
\(o(k\log k)\) in raw units. The squared difference of the
scalar anchor distances is at most \(O(k)\) times this
energy by Cauchy--Schwarz on the logarithmic annuli and the
fixed-patch trace estimate. It is \(o(R_*^2)\). Thus after
the common recentering we have the profile required in
\cite[\S11.5]{AbMP}. In particular for the step reading \(E\)
on the external wires, with the main wires and modes at
the origin \(o\), put \(a_0=d(o,E)\). If \(P\) is the true
main point times that reading, then
\(d(P,E)^2=a_0^2+o(1)\). Indeed write \(J_c\) for
the recentering translation, \(T_c\) for the old width
and \(L_\pm=b m_\pm\log\ell/\log k\) in the units of
\cite[\S11.5]{AbMP}. Adding \(2J_c T_c L_+
+J_c^2(L_-+L_+)\) to the squared distance \(T_c^2 L_+\)
from old cold gives
\(J_c^2 L_-+(J_c+T_c)^2 L_+\), the squared length of
the two-temperature reading. The errors vanish at fixed
\(J_c,T_c\).

\paragraph{Loop formula and the coefficient bound.}
Take the spanning paths and return paths of
\cite[\S11.1]{AbMP}, subdivided using fixed intermediate
points in \(\Q(\sqrt{-1})\). Include these points and
the algebraic data of the auxiliary sections in the
fixed field at infinity. For a fixed small positive
value \(c\) of the cusp variable, choose the steps short
enough for the disks in the short-step estimate there.
Keep adjacent vertices separated also near the sampling
circle, inserting fixed detours if needed. On a step
\(x\to y\), put \(z'=(z-x)/(y-x)\) in the affine coordinate.
We use precisely the two operators of
\cite[(11.1)--(11.2)]{AbMP}. For the rectangular
frame \(F,F'\) of that construction,
\(FF'=1\) by the diagonal idempotent on pairs of deck
translates. This identity uses the group order only as
a coefficient. Write \([\,]_{a,D}\) for Taylor truncation
about \(a\) through degrees below \(D\), as a polynomial
in \(z'\). With \(D_c\) modes and the fixed sufficiently
large integer \(C_1\) there, the step on a polynomial \(V\)
is
\[
             \big[\,[F[F'V]_{0,D_c}]_{1,C_1D_c}\,\big]_{0,D_c}.
\]
This explains why the coefficient of the principal part
at the first point really is \(V\). Insert the arithmetic
shears at the auxiliary sections. If \(A_+,A_-\) are the
two circuits with opposite prescriptions, take
\[
 U=
 \begin{pmatrix}1&A_+\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\-A_-&1\end{pmatrix}
 \begin{pmatrix}1&A_+\\0&1\end{pmatrix}
 \begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
It has determinant one and gives the ideal shear and its
inverse on the two sectors in the ideal case. In particular
the approximation needs no inverse of a truncated circuit.
The sector and replica doublings and the private mode count
remain binary at \(p=2\), as in \cite[Appendix~A.4]{AbPS}.

Intermediate changes of marking have the form
\(C_{i+1}T_i C_i^{-1}\) on a step and \(C_i S_i C_i^{-1}\)
at an auxiliary section. This follows for the step from
equivariance, since the marking changes are locally constant
in the flat Taylor charts, and for the section from the
arithmetic vector of Lemma~\ref{lem:m-source}. The right
frame factors cancel within a step. Only the starting
conjugation survives on the loop, acting on the main wires.
The external step alone has those wires at the origin.
Conjugating the coefficients gives another rectangular
frame with the same identities. At fixed \(k\) the constants
in the short-step errors \(C_k\exp(-c_1D_c)\), \(c_1>0\),
may be maximized over those finitely many conjugates.
The inner limit is taken before varying \(k\). To see
that the decay exponent can be fixed, in the normalized
disk of radius four about \(1\) bound the polynomial
\([F'V]_{0,D_c}\) for \(\|V\|\le1\) by \(C_k\exp(C_2D_c)\)
using the radius margin at zero. Use the same type of
bound for its product with \(F\). On radius two the
Taylor remainder at \(1\) gains \(2^{-C_1D_c}\).
Restriction to the first \(D_c\) coefficients at \(0\)
costs at most another fixed exponential. This gives the
claim with \(C_1\) chosen once, as in
\cite[Lemma~H.8]{AbAC}.

The holomorphic growth hypothesis in the annulus
comparison below also holds. Off zero the normalized
coefficients for a step use \((y-x)^j\) times
ordinary Taylor coefficients. Thus an intermediate
coincidence of vertices does not introduce a pole.
Choose the outer radius \(c'>c\) below the other
punctures and continue the moving lift on the root
cover. The meromorphic frame has pole orders bounded
at fixed \(k\). On disks of radius a small fixed
multiple of \(|w_{\rm c}|\), Cauchy's inequality
bounds its log coefficient norms at order \(j\) by
\((O(j)+O_k(1))(1+\log|w_{\rm c}|^{-1})\).
Translations from \(1\) back to \(0\) cost \(O(D_c)\).
Hence throughout the punctured disk
\[
 \log^+\|U^{\pm1}\|\le
          (O(D_c)+O_k(1))(1+\log|w_{\rm c}|^{-1}).
\]
The constant on \(D_c\) is independent of \(k\).
This supplies the outer-circle estimate after applying
\(\lambda/R_*\) and taking the cloud limit.

For completeness, the slope calculation of
\cite[Proposition~11.2]{AbMP} starts with the fixed
level-\(\ell\) chart. The kernel from level \(\ell^\nu\)
to that chart on a rank \(b\) lattice has order at most
\(\ell^{b^2(\nu-1)}\). The prescribed inertia model extends
up the tower by \cite[Lemma~H.13]{AbAC} at two and
\cite[Lemma~A.1]{AbPS} at five. On passing through a central
cyclic kernel, the torsor of equivariant lifts splits near zero
and extends across it by this splitting. The unit-root
calculation in \S\ref{sec:m-finite} below then loses at most
the factor \(|\ell|_v^2\) in radius. Only the fixed initial
chart exponent multiplies the accumulated loss on descent.
It is \(O(1+\log k)\) in weighted log sum and individually
over \(p\). For a final mesh denominator \(e\) we have
\(\log e=O(1+\log k)\). For \(q\in e^{-1}\Z\) the divided
derivative coefficient \(\binom qj\) is integral away from
\(e\). At a finite place dividing \(e\) its positive log norm
is at most \(2j\log |e|_v^{-1}\), by the factorial bound.
At infinity use the usual Taylor bound on a smaller disk,
or \(|\binom qj|\le 2^{O(1+|q|+j)}\).

Each factor of the displayed step uses \(O(D_c)\) orders.
A mode coefficient is formed from a bounded number of
frame coefficients and polynomial translations, with a
polynomial number of summands in \(D_c\). Extra poles at
the fixed level have bounded order at fixed \(k\).
Thus the Puiseux pole order is \(O(D_c)+O_k(1)\).
The slopes have the preceding logarithmic bound, and the
weighted intercept is
\(C_k+O(D_c(1+\log k)+\log(2D_c))\). The same bound holds
over \(p\) and for the inverse by the signed product.
In a representation on many copies, a deck sum
\(\sum_g f_g\Pi_g\) uses \(\sum_g f_g\Pi_g^{\otimes n_*B_{\rm cl}}\).
Its norm costs the sum of absolute coefficients at infinity
and the maximum at finite places. This is essential to the
independence of \(C_k\) from the two inner indices.

Write \(r_*=\log k\). The private mode space is at
the origin. Its dimension remains dyadic also at
\(\ell=5\) by the final paragraph of
\cite[Appendix~A]{AbPS}. The dimension has no role
in the addition law for the labels. With the scaling
of \cite[\S16.1]{ChenMT} take a dyadic \(D_c\) with
\[
       \theta\sqrt{r_*}\le\lambda D_c<2\theta\sqrt{r_*},
                     \qquad 0<\theta\le1 .
\]
Then \(\lambda m_{\rm c} Ck=O(R_*)\) after the inner
limit, where \(m_{\rm c}\) is the pole bound. The weighted
cost in \cite[(8.3)]{AbPS} is \(O((1+r_*)/k)\). Multiplication
by \(D_1k^{a_{\rm sc}}\) still gives \(o(1)\), since
\(\rho^{-1}\le k^\alpha\) and the extra exponent from the
marking is less than \(a_+\). The individual bounds over
\(p\) also give \cite[(8.4)]{AbPS}.

\paragraph{One realization for all net points.}
Let \(\epsilon_k\downarrow0\) majorize twice the largest
degree-normalized raw hole energy divided by \(k r_*\)
for the fixed raw blocks. The existence of this bound follows
from \cite[Theorem~G.12, Lemma~H.9]{AbAC} as in
\cite[Lemma~11.4]{AbMP}. In fact the area is bounded, the
hyperbolic speed is bounded by \(\exp(O(k))\), and the
separations on the sampling circles are at least
\(\exp(-O(k))\). One can use holes of radius
\(\exp(-C_h k)\) for a sufficiently large \(C_h\).
The bound is uniform in the angles, since any sequence of
angles still satisfies the same geometric hypotheses. Let
\(\theta\to0\) with \(\epsilon_k/\theta\to0\).

Apply \cite[Lemma~11.3]{AbMP} to a common root cover
at fixed \(k,\theta\). Its continuity estimate uses the
common range of the positive Taylor coefficients of the
steps. The proof applies to these rectangular frames and
their finite products, for both radices. In more detail, differentiate
\((z')^{-D_c}F[F'V]_{0,D_c}\) at fixed normalized coordinate
\(z'\). All positive parameter derivatives have zero principal
part at zero on every lift. A derivative at a moving puncture
with coordinate \(u^e=z'-z'_0\) increases the pole order by
at most \(e\). Consequently the derivatives through order
\(m\), with order zero excluded, lie in one meromorphic
function space of dimension \(O_k(1+m)\) tensored with the
register before modes. Reading jets at \(1\) and translating
back is a single linear map on that space. Truncating at
\(m=\lfloor\gamma D_c\rfloor\) gives rank fraction
\(O_k(\gamma)+o(1)\) for the whole increment through that
order. The scaled log norm of the remaining terms at relative
distance \(q_0<1/2\) is at most
\(\lambda D_c(C_k+\gamma\log q_0)+o(1)\).
First choose \(\gamma\), then \(q_0\), and telescope the
bounded product. The clipping and small-rank estimate in
the same lemma applies, since all the other factors are
bounded-temperature templates or origins with bounded
log dimension divided by \(n_*B_{\rm cl}\) at fixed \(k\). Use a finite angle net giving error at most
\(1/k\) in the arithmetic expressions and in
\(d_*^2=d(E,UE)^2\) after the cloud limit, uniformly in the
replica level. The continuity assertion for a convergent
sequence of phases through the cloud limit is the other
conclusion of that lemma.

At every net point include the original block values, both
anchor tests, all boundary lifts for the two circuits,
and the finite residue constructions with their distances
to the named targets. Include the finite tail and cap tests
of \cite[\S\S11.4--11.6]{AbMP}. In the present constant
disk one uses the same target at every net point,
and no clipping of an interpolated disk is needed
\cite[last paragraph of \S11.7]{AbMP}. Further finite tests
may be added before applying \cite[\S H4c]{AbAC}. Take
energy errors at most \(\epsilon_k k r_*/2\) in raw units
after division by cover degree and distance errors at most
\(1/k\) in signal units, decreasing both if necessary.
For \emph{every} sufficiently high dyadic level, form the displayed
circuit at that very level. The two error terms of the
calibration in \cite[Lemma~11.4]{AbMP}, in signal units,
are \(O(\epsilon_k/\theta+\theta)\). Indeed the energy term
is divided by \(\lambda D_c R_*\), while the change of modes
costs \(O(k\lambda D_c/R_*)\). The ideal auxiliary shear
preserves the product at that vertex by the Hodge arrow
there. The hypotheses of the calibration are thus met for
\(o,P\) in the enlarged realization.

\paragraph{From first moments to one arithmetic point.}
We detail the last use of \cite[\S11.6]{AbMP}. Its
calibration gives small first absolute moments for the
movements of \(o,P\). To obtain the side length
\(d(P,UE)^2=a_0^2+o(1)\) one compares differences of squared
distances to \(UE\) and \(o\). At bounded thresholds the
first moments suffice. On the tail the volume increment
\(F\) of \cite[\S8.1]{AbPS} satisfies, for \(0<\delta_0<1/2\),
\[
 F_{P,UE}(t)-F_{P,o}(t)\le
 F_{P,o}((1-\delta_0)t)-F_{P,o}(t)+F_{o,UE}(\delta_0 t).
\]
The integral of the difference on the right is \(O(\delta_0)\)
by the bounded squared distance to \(o\). With \(\delta_0\)
fixed, the last term has small tail integral by the norm
control at the origin and the template tails. Interchange
the comparison points and repeat in both orders, as in
the cited square argument, also with \(UP\) in place of
\(P\). For \(o,Uo\) the norm estimates give uniform
quadratic tails, so \(d(o,Uo)=o(1)\) and
\(d(o,UE)=a_0+o(1)\). Since \(d(UP,UE)=d(P,E)\)
and \(d(UP,o)=d(P,o)+o(1)\), this gives the side estimate
without inferring quadratic convergence of an arbitrary
first-moment error. The four-point inequality now gives
\(d_*^2\le2a_0^2+o(1)\).

This upper bound on the arithmetic diagonal passes from
the net to the entire circle by continuity. For the reverse
bound use the annulus with inner radius
\(\exp(-Ck)\) and outer radius a small fixed \(c'>c\).
The probability of exit on the inner circle from \(c\) is
\[
             h_0=\frac{\log(c'/c)}{Ck+\log c'}\asymp k^{-1}.
\]
At \(c\) the short-step exponential accuracy gives the ideal
action in the tangent cone. The original external reading
has two temperatures after recentering. Discarding its
lowest \(h\) digits in both copies leaves independent
readings, by the same coset argument above. The tangent
distance is at least \(\sqrt2 a_0-O(r_*^{-1/2})\).
The annulus estimate of \cite[Lemma~H.14]{AbAC} as applied
in \cite[\S11.6]{AbMP} compares the readings at fraction
\(h_0\). The inner root mean square is multiplied by \(h_0\)
and the outer error is \(O(\theta/k)\). Dividing through
gives a lower bound \(\sqrt2 a_0-o(1)-O(\theta)\) for the
conditional inner root mean square of \(d_*\).
For the passage through the cloud limit, first use
a finite threshold mesh. The continuity along every
converging phase sequence implies uniform convergence
along the ultrafilter at those thresholds, by compactness
of the phase cover at fixed \(k\). Otherwise a sequence
of witnesses would contradict that continuity at its
limit. The Lipschitz bound in the threshold and the
quadratic tails for the two readings and their images
allow removal of the mesh and cutoff in this order.
The conditional exit law dominates a fixed multiple of
uniform measure by Harnack's inequality on the fixed
subannulus. The value of \(d_*\) is independent of
the inertia determination since the main system in \(E\)
is at the origin. Together with the upper bound this gives
\[
                   \int |2a_0^2-d_*^2|\,d\mu=o_k(1)
\]
for uniform angles, also on a common covering circle.
Replacing the angles by their nearest net points adds at
most \(1/k\) to this bound.

Use \(E(Z)\) with the two reading temperatures multiplied
by \(Z\ge2\). For \(t_0=1/Z\) set \(X=[UE,E(Z)]_{t_0}\),
the point a fraction \(t_0\) along the geodesic. Applying
squared-distance convexity once to \(X\) and once to
\(E=[o,E(Z)]_{t_0}\) gives
\[
      d(P,X)^2\le t_0^2a_0^2+
                   (1-t_0)(2a_0^2-d_*^2)+o(1).
\]
Here we used \(d(P,E(Z))^2=d(P,E)^2+(Z-1)^2a_0^2\).
The root mean square error is at most \(a_0/Z+o(1)\).
First prescribe the residue accuracy and a recentering
interval. Then fix \(Z\) using the uniform template bounds
on that interval. Use the same template and origins as
padding on the other branches of an interpolation. By
convexity, product isometry and the \(L^2\) triangle
inequality the errors add over the finitely many leaves
in an expression. No sum over net points occurs. All
expressions for the same input use the same prescriptions
and auxiliary slots. The finite number of tests may
change the geometric level threshold but leaves the
arithmetic instructions unchanged. This proves the
proposition.
\end{proof}

\subsection{Geometry of a one-endpoint gate}

Compare the energy and mode estimates for a punctured
line in \cite[\S\S16.2--16.3]{ChenMT}. Here the part
of the connection lowering weight by one has no residue.
We use absolute coordinates for the Taylor modes so that
the parameter zero can be an ordinary endpoint.

Use the fixed ordinary point \(a_i\) on the curve
as reference throughout. On its compactification choose
a smooth \(F^0\) section of augmentation one, holomorphic
in the canonical extension near each puncture. Indeed the
augmentation is a morphism of admissible variations and is
strict onto the constant quotient in the limiting mixed
Hodge structure. Local such sections can be patched by a
smooth partition of unity. Multiplication by the section, or
by its inverse for a moving initial point, gives the adapted
frame \(g\) in flat coordinates. In this frame \(g^{-1}dg\)
is multiplication by \(t_z^{-1}\nabla t_z\), or the
corresponding right multiplication with the opposite sign.
In this argument the inverse of an augmentation-one
element is a finite geometric series after identifying
the torsor by any path. To see that the inverse respects
\(F^0\), multiplication by the original element gives a
filtered isomorphism on the underlying vector spaces and
an isomorphism on each length grade. Its inverse is then
filtered by induction on length. The multiplier in the
connection has augmentation zero, so strictly decreases
the true weight. Its \((1,0)\) part belongs to \(F^{-1}\)
by transversality and its \((0,1)\) part to \(F^0\).
In a bifiltered word basis this means that the first
part has at most one visible letter per word and the
second has none. Left or right multiplication therefore
preserves the index or lowers it by one. A drop can
occur only in type \((1,0)\). A holomorphic choice of the section is needed only
in the puncture charts. Multiplication extends to the canonical
extensions by functoriality for unipotent local monodromy.
The residues lower weight by at least two, because the first
homology of a small loop has weight \(-2\) and all terms in
\(I^2\) have weight at most \(-2\).

In moving coordinates with dilation \(D_{\rm sc}\) for the
markers, the smooth coefficients have size \(O(k^{-1/2})\)
and the logarithmic pole coefficients size \(O(k^{-1})\).
Near a puncture write \(d_z=-\log|z|\) and multiply a column
of weight \(w\) by \(f^w\), where
\[
                 f=(1+(d_z-c k)_+/k)^{-1}.
\]
A drop in weight acquires a positive power of \(f\).
We may smooth the corner with the same estimates. We have
\[
     \int |d\log f|^2=O(k^{-1}),\qquad
     \int f^2|dz/z|^2=O(k).
\]
Here the log integral is taken on a fixed coordinate
disk. With \(u=-\log|z|\), the contribution before
\(ck\) is \(O(k)\) and the remaining integral is bounded
by a constant times
\(\int_0^\infty(1+x/k)^{-2}\,dx=k\). The derivative
bound uses \(\int_0^\infty(k+x)^{-2}\,dx=k^{-1}\).
The smooth terms also contribute \(O(k^{-1})\) to
the energy. Use the normalized lower-row representatives
\(W_{j,-N_0}\) of \cite[proof of Lemma~9.5]{AbPS},
with \(N_0\) large enough for the lower recursion over
all the translated index ranges. On each summand place
one node per basis element in the scaled adapted frame. The same-index terms use the dilation and self-shear
estimate of \cite[\S G2]{AbAC}. For the adjacent downward term
use the \(X\)-density estimate of \cite[Lemma~9.5]{AbPS},
which is pointwise in the coefficient of a \((1,0)\) form.
Pure dilation terms are diagonal. Every other entry
uses a pair of distinct columns, with the remaining
columns constant for its infinitesimal estimate.
The sum of their squared bounds suffices up to a fixed
rank factor by the triangle inequality for the energy
seminorm. Apply the higher comparator to this field
and its complex conjugate, which have the same integral
monodromy. Pass to the band by canonical restriction.
These two operations cost at most the sum of the two
energies by \cite[Theorem~E.15]{AbAC}. At an endpoint
the two orientations give the single-flag assignment
by \cite[\S9.2c]{AbMP} and \cite[Proposition~9.1]{AbPS}.

For uniformity when the opposite endpoint is itself a varying
candidate, use a single fixed reference \(a_i\) throughout
and \(t_b x t_z^{-1}\) for the two ends. Then the initial and
terminal coefficients are respectively right and left products
independent of the other endpoint. The same construction works
on the tensor product with the other factors kept fixed.
In the full finite direct image one adds the energy over the
sheets. A finite branch value introduces no additional pole.
This follows by using the parameter \(u\) over \(u^e\), conformal invariance of
two-dimensional Dirichlet energy, and the sheet permutation.
At a deleted branch value the direct-image field has bounded
local hyperbolic speed for each fixed \(k\). For a puncture
this uses the decay of \(f\) against the log pole. For an
unpunctured ramification point it follows from differentiation
in \(u\). One may therefore truncate the cusps on the
finite-monodromy cover by \cite[Theorem~E.15]{AbAC}.

Outside sets of archimedean probability tending to zero, the
absolute logarithms of the distances of the candidate endpoints
to a fixed finite exceptional set, and their positive log
moduli, are \(O(k^{\alpha+10a_++o(1)})=o(k^{s_{\rm sc}})\).
Choose the fixed starting parameters of the gates different
from all numerical endpoints, which is possible already by
avoiding the \(p\)-adic disks. Include them in that finite
set. Use paths of bounded angular winding near each singularity.
The rank filtration of the residues gives powers of the log
distance of degree at most half the decrease in weight in
each entry of the nilpotent exponential. Thus the scaled
adapted frames and inverses are uniformly bounded at the gate
endpoints. On disks of radius \(\exp(-C_3 k)\) about each
endpoint the derivative losses of order
\(\exp(o(k^{s_{\rm sc}}))\) from the distances are harmless.
Flattening to constant values on the holes costs exponentially
small energy. On the arc the limiting terminal and initial
origins are ordinary. The depth multiplier \(f\) is one at
all these endpoints for large \(k\).

The energy is \(O(k^{-1})\) in the \(D^2\) units of
\cite[\S D2]{AbAC}, hence \(O(1/(k\log k))\) in squared
signal units and \(J_{\rm raw}=O(k)\) in raw units. In these
endpoint gates choose the number of Taylor modes \(D_*\),
an \(\ell\)-power, with \(\lambda D_*\asymp1\).
For a finite-cover frame \(F\) as below, match the Taylor
jets \(U_x P\) and \(U_y P\) of \(FP\) of order \(<D_*\)
at the two gate endpoints, for vector polynomials \(P\) of
degree \(<D_*\). Use the absolute Taylor coordinates
\(z-x,z-y\), so that zero is an allowed endpoint. The translation
coefficients are \(\binom ji(y-x)^{j-i}\). In the proof of
\cite[Proposition~9.6]{AbPS} use the principal part of
\((z-x)^{-D_*}F(z)P(z)\) at \(x\). With \(P=U_x^{-1}V\) and disk coordinate
\((z-x)/\rho_x\), the negative coefficients in order
\(j-D_*\) are \(\rho_x^{j-D_*}V_j\), for
\(0\le j<D_*\). Equivariance gives the data on all
lifts. As \(P/(z-x)^{D_*}\) vanishes at infinity,
the remaining poles are bounded by the divisor of the
frame at this fixed level, away from both slightly
enlarged holes. Read \(D_*\) regular coefficients at \(y\)
and undo the division. The mode changes on the holes,
polynomial translation and multiplication by
\((z-x)^{\pm D_*}\) at \(y\) cost
\(O(kD_*)+O_k(1)+O(\log(2D_*))\) in log norm. This follows
from the distance bounds and the bound
\(2^{2D_*}\) for the requisite binomial and negative
binomial coefficients. Multiplication by the two germs
of \(F\) and \(F^{-1}\) in unit disk coordinates costs
only \(O_k(1)+O(\log(2D_*))\) by Cauchy's estimate on
larger disks. The scaled log norm condition thus holds
for the divided map as well as the final one. At fixed \(k,n_*\) the mode lengths for
\cite[Theorem~C.29]{AbAC} are bounded above and away from zero
through the inner limit, since
\(B_{\rm cl}^{-1/2}D_*=\sqrt{n_*}\lambda D_*\).
The normalized two leak contributions of
\cite[(9.16)]{AbPS} therefore satisfy
\[
        \frac{J_{\rm raw}}{\lambda D_* R_*}
           +\frac{\lambda kD_*}{R_*}
               =O((\log k)^{-1/2}).
\]
For the normalization, let \(f_0\) include every passive
dimension except the modes, \(\lambda_0=B_{\rm cl}^{-1/2}\)
and \(\mathcal L\) be the total leak of the principal-part
operation. The bound of \cite[Theorem~C.29]{AbAC} on the
actual tuple is
\(\lambda_0\mathcal L/f_0\le n_* J_{\rm raw}/(2\pi)\)
in the cloud limit. Thus
\[
  \frac{\mathcal L}{f_0D_*\sqrt{n_*}}=
  \frac{\lambda_0\mathcal L/f_0}{n_*\lambda D_*}
           \le\frac{J_{\rm raw}}{2\pi\lambda D_*}.
\]
This is the normalization of \cite[(9.16)]{AbPS}.
Use the reversed motion for the opposite increment. An
identical spectator can be inserted by the identity in
each operation. This does not require independence of parts
of the endpoint state.

\subsection{Calibration on a whole product}\label{sec:m-cal}

\begin{lemma}\label{lem:m-motion}
The one-coordinate gates just described, and the scalar
gates on their full path targets, admit simultaneous
geometric transport in signal distance to any prescribed
accuracy up to \(o_k(1)\). The target includes the origin
on each new mode register. The same assertion holds for the
baseline and the output readings of the extension gate.
All geometric tests needed for this bound can be imposed
before choosing the replica level.
\end{lemma}
\begin{proof}
For an edge with connected marking cover of group \(\Gamma\)
and original boundary states \(x,y\), include the test
\[
   |\Gamma|^{-1}J\left((\Pi_g^{-1}x)_{g\in\Gamma},
                         (\Pi_g^{-1}y)_{g\in\Gamma}\right)
\]
at the two actual holes, with all lifts. Include one such
test for each edge. In particular perform both tests even
when two endpoint actions commute. Accuracy \(k^{-20}\)
in squared signal units suffices, and at fixed \(k\)
we can decrease it. The choice is made on the original
geometric field. The error incurred on substituting an
arithmetic expression for \(x\) will be estimated by a
distance after applying the gate.

\paragraph{Scalar edges with the endpoints held fixed.}
In one vector row let \(g_E\) be the already transported
path frame, \(g_s\) the scalar frame. Over the scalar
motion \(g_E\) is constant. With the product of the
two dilations one has
\[
 (D_s\otimes D_E)^{-1}(g_s\otimes g_E)^{-1}
 d(g_s\otimes g_E)(D_s\otimes D_E)
  = (D_s^{-1}g_s^{-1}dg_sD_s)\otimes 1 .
\]
The two orientations use the same normalized grid, with
the scalar index translated by the path index in each
summand. Hence the adjacent holomorphic estimate and the
same-index estimate apply a fixed number of times. All
puncture cutoffs for this motion act on the scalar factor.
For instance, if \(k^q\) bounds the number of punctures
and total coefficient size of the logarithmic residues
before the input shift, the contribution in
\cite[Lemma~9.5]{AbPS} with the enlarged monomials is
bounded up to a fixed factor by
\[
       k^{-50}
        + k^{-400-2E_++2q}(1+k^3+k^{q+50}).
\]
The first term includes the cutoff gradient for the
input, taking the second cutoff scale \(k^{q+50}\).
For the second term the uncut range costs \(O(k^3)\),
and the squared pole after the cutoff integrates over
log depth at cost \(O(k^{q+50})\). Choose \(E_+\) after
\(q\), for example larger than \(2q+1\) and increased
for the endpoint norm estimates. The earlier polynomial
bounds are independent of that marker. The doubled endpoint
holes of radius \(\exp(-k^4)\) are free of punctures by the
small monomial bounds above. Flattening as in the cited
lemma costs \(o(k^{-20})\) in squared signal units.
Use an \(\ell\)-power mode count with
\(\lambda D_*\asymp R_*k^{-9}\). This gives
\(O(k^{-11}+k^{-5})\) for the sum of the two normalized
costs. For an ordinary logarithmic translation with endpoints
too close together, factor geometrically through a separated
point of modulus one. With the same lift, frame and modes
there the two Taylor matrices cancel. This auxiliary point
never occurs in the arithmetic formula.

\paragraph{Quadratic tails.}
The energy bounds so far control first moments. We apply
the second half of the proof of
\cite[Proposition~9.6]{AbPS}. To specify the necessary
extra tests let \(c,c'\) be the lower and upper anchors
of the recentering interval and use
\[
 I_h(x,y)=\int_h^\infty(F_{xy}+F_{yx})(t)\,dt,\qquad
                         4I_0(x,y)=d(x,y)^2 .
\]
For either endpoint \(x\) take \(v=x\otimes c^{\otimes b}\).
For each \(i\) let \(v_i\) interchange \(x\) with the
\(i\)-th anchor by \((z,w)\mapsto(-w,z)\).
Prescribe both cap shears and the distance from the
successive geodesic average of these \(b\) points to
\(c^{\otimes(b+1)}\). The latter is \(d(x,c)/\sqrt b\)
by the product rule. These are finite tests at fixed \(b\).

The signed interchange uses three shears. One direction
is a cap test at \(c\), the other becomes a cap test on
changing to \(c'\) and back. The only links of appreciable
size thus compare two anchor templates after cancelling
an identical factor. They have uniformly small quadratic
tails by \cite[Lemma~H.3]{AbAC}. For \(s\) links one has
\[
    I_h(v_0,v_s)\le s\sum_{j=1}^s
                         I_{h/s}(v_{j-1},v_j).
\]
The number of links for one swap is independent of \(b\).
Convexity in the second endpoint gives the tail estimate
also to the average. The remaining squared distance to
the all-anchor product is \(O(1/b)\) plus the realization
error. Cancelling the common anchors yields the estimate
for \(x,c\), and likewise for \(y,c\).

For the actual gate \(T\), use the three links from \(Tx\)
via \(Tc,c\) to \(y\). The middle link has the template
bound of \cite[Lemma~H.3]{AbAC} by the two operator norm
estimates and removal of the scalar determinant mean,
with the mode at the origin. The other links are the ones
just bounded. Thus we can first fix \(b\), then \(h\) large
enough for any tail tolerance. Up to \(h\) the integral
is bounded by \(h\) times the sum of the two increments
at zero, which tends to zero by the leak calculation.
This proves the assertion on the full register, including
the mode. Every further gate is extended by the identity
on earlier modes.

Finally the output-only reading uses a common baseline on
the unused labels and a hotter template on the restriction
of labels to the output lattice. Extension monodromy is
triangular on wires with invariant output lattice. On labels
it permutes the parts and acts within each fiber by a
conditional permutation. This fixes the template by
\cite[\S B6]{AbAC}. The constant field of this template
therefore has zero boundary energy. Its tails follow
directly from the template bound. The full baseline is
invariant as well. This proves the assertion for the
readings used below.
\end{proof}

\subsection{Finite frames and their radii}\label{sec:m-finite}

For one motion let \(\Gamma_\nu\) be the geometric frame group
at level \(\ell^\nu\). There is a quotient of bounded order from
the permutation of the sheets, with kernel an \(\ell\)-group
of order \(\ell^{O(\nu)}\). Indeed on the kernel the action
on each length grade is the identity. Take a connected component
of the frame torsor. The group-algebra construction of
\cite[\S H4a]{AbAC} applies on
\(S_i\). After extending the coefficient field each simple
block is a vector bundle over the localization of a polynomial
ring in one variable, hence free. This gives an invertible
regular matrix and inverse with
\[
                    F(jg)=\Pi_g^{-1}F(j),
\]
where \(\Pi\) acts on labels by the contragredient permutation.
Indeed the comparison on vectors is right-multiplied by \(g\)
under \(j\mapsto jg\), so the adapted frame is left-multiplied
by its inverse. The group-algebra norm bound is the sum of
absolute coefficients at infinity and the maximum at finite
places, independent of the representation multiplicity.

Here is a useful precision about freeness in this argument.
Over a splitting field \(K\), the equivariant functions
\(f(jg)=g^{-1}f(j)\) with values in \(K[\Gamma_\nu]\)
form a right group-algebra bundle on the base. It is locally
the right regular module in the \'etale topology, by evaluation
at a lift. For a factor \({\rm Mat}_r(K)\), multiplication
on the right by a minimal diagonal idempotent gives a vector
bundle of rank \(r\). Trivialize this bundle and recover the
whole factor by the matrix units. Taking the value of this
module isomorphism on \(1\) gives an equivariant unit in the
group algebra at each lift, with regular inverse. Apply the
label representation only now. Replication means applying
the representation of the diagonal action on the larger label
set to this same unit.

In particular the change \(T_{xy}=U_yU_x^{-1}\) on the modes
has every block in the represented algebra. In absolute
coordinates \(U_x\) is translation from polynomials to
Taylor coefficients followed by lower triangular multiplication
by \(J_x^{<D_*}F\). Its inverse uses truncated multiplication
by the germ of \(F^{-1}\) first. Computing an inverse by a
determinant in the growing representation would lose the
multiplicity bound and could also repeat the fixed cost of
the frame once per Taylor order.
For arithmetic estimates first split the fixed permutation
cover. On the \(p\)-adic disk this was already done for all
sheets. Elsewhere its ordinary Taylor radii at a center \(x\)
cost \(O(1+\mathrm{ht}(x))\) in the weighted sum of log slopes.
For example take a finite affine \'etale presentation, clear
a fixed discriminant on the base, and apply the simple-root
Taylor expansion on disks with radii bounded below by fixed
powers of the inverse local denominators, the discriminant
modulus truncated at one and \(\max(1,|x|)^{-1}\). At almost
all places these powers have no constant loss. The sum of
their log losses is bounded by the elementary height formula.
A primitive presentation may require removing a few extraneous
values. One can use finitely many presentations covering the original
base and one valid at the numerical center. Equivalently split
on the fixed Galois closure of the original finite cover.

\paragraph{A radius calculation at an ordinary centre.}
We give the two-radix argument since the literal statement
of \cite[Lemma~A.1]{AbPS} concerns a punctured disk at level five.
Over a complete algebraically closed nonarchimedean field
of characteristic zero and residue characteristic
\(r>0\), let a finite \'etale torsor on
\(|T|<R\) have group of order \(\ell^n\) and a chosen lift
of zero. It splits compatibly with that lift on
\[
                   |T|<R\,|\ell|^{2n}.
\]
Induct through a central subgroup of order \(\ell\).
A section of the quotient torsor leaves a cyclic torsor on the
smaller disk. On each strictly interior closed disk the eigenspace
of a primitive character is free of rank one over the Tate algebra
by Weierstrass division \cite[\S2.2, Corollary~10]{Bosch}. A generator has
\(\ell\)-th power a unit, and after a scalar change this is
\(1+u(T)\), with \(u(0)=0\) and \(\|u\|<1\).
For \(r\ne\ell\), the binomial coefficients of the exponent
\(1/\ell\) are integral. At \(r=\ell\) their \(\ell\)-valuations
are \(-j-v_\ell(j!)\ge-2j\) in degree \(j\).
Shrinking the radius by \(|\ell|^2\) gives
\(\|u\|<|\ell|^2\), enough also for \(\ell=2\).
Choose the root with its value fixed at zero. The sections
agree on nested disks by uniqueness with that value. Exhaustion
and induction prove the claim. In our application there are
\(O(1+\log k)\) steps. The sum of the extra log losses with
local weights is \(O(1+\log k)\), and is zero at \(p\).

After splitting these covers the regular frames and inverses
are analytic on the resulting disks. Their algebraic equations,
or the nonarchimedean root bound, give a summable offset
depending on \(k\) at the chosen centers. The offset does not
depend on multiplicity or mode count. In particular at \(p\)
one can use the entire open arc disk and the open error disks,
as all terminal preimages split and the remaining covering
group is an \(\ell\)-group with \(\ell\ne p\).

At an ordinary center the \(i\)-th divided derivative costs
at most \(i\) additional powers of the inverse radius. This
is seen by differentiating the full power series before
forming the truncated multiplication matrix. Its inverse
is obtained from the inverse frame. Absolute-coordinate
translation only uses nonnegative powers of \(y-x\), so
its two directions have the same bound. Thus there are no
Laurent poles in the endpoint or error variables. For common
centers the summed slopes are \(O(1+\mathrm{ht}(b)+\log k)\),
and the sum of offsets for a bounded product of these matrices
is
\[
       C_k+O(D_*(1+\mathrm{ht}(b)+\log k))+O(\log(2D_*)).
\]
The coefficient bound for the frame occurs only once per
factor, never once per mode. On the arc the endpoint inputs
are the integral series \(e_i(t)\) truncated at \(k^2\), plus
the independent errors. Substitution into the common expansion
at zero uses the usual coefficient slopes of the series, with
a fixed archimedean increase by Cauchy's estimate. Here and in
the estimate of offsets one can replace \(\mathrm{ht}(b)\)
by zero. The actual error at \(p\) makes each endpoint exactly
that of the candidate, by \eqref{ab:height} and the
\(k^2\)-order truncation. Its depth exceeds every required
fixed multiple of \(k^{1-a_{\rm sc}}\). The \(t\)-slope
at \(p\) is zero.

With \(\lambda D_*\asymp1\) the common normalized error in
\cite[(8.3)]{AbPS} after the inner limit is bounded by
\[
    O\!\left((1+\mathrm{ht}(b)+\log k)
                    (R_*^{-1}+k^{-s_{\rm sc}})\right).
\]
Multiplying by \(D_1 k^{a_{\rm sc}}\) still gives \(o(1)\)
by \eqref{ab:height}. The arc terms are
\(O((1+\log k)(R_*^{-1}+k^{-s_{\rm sc}}+k^{-a_{\rm sc}}))\),
with the required separate \(p\)-adic bounds by the radius
calculation. At good places sum each series and its inverse
on the matched radii, using the maximum at finite places and
the geometric series on fixed meshes at infinity. The
probability that a common local slope exceeds half the
matched depth tends to zero by the same weighted estimates
and the conditioning bound. The resulting two operator-norm
bounds give the normalized log determinant bound
\cite[(8.5)]{AbPS}.

\subsection{A scalar motion over a path lattice}\label{sec:m-scalar}

\begin{lemma}\label{lem:m-tensor}
For the enlarged list in the coding above, use one modulus
\(N=\ell^\nu\) large enough for the bands and one marking
of all roots through this level, with \(\log N=O(\log k)\).
The arithmetic gates and their inverses have the required
equivariance and the bounds of
\cite[Proposition~8.2]{AbPS} for the three comparisons.
For the arc the estimates at the specified place hold after
the error substitutions, including zero errors.
\end{lemma}
\begin{proof}
For a scalar polynomial block of offset \(i_0\) use copies
\(L(-q)\) of the full path lattice, \(q=i_0+j\) on log degree
\(j\). Here the common integral Tate change in degree \(q\)
is \(\chi^{-q}\). First take all scalar translations and
input-to-output additions of \cite[\S9.3]{AbPS} tensored
with \(1_L\) in the underlying lattice. Then take their
contragredient permutations on the labels of this lattice.
There is no tensor product formula for a label permutation
on an arbitrarily chosen factorization of the register.

For example, if \(A\) is a change of path marking, the two
changes on vectors and labels are
\[
   {\cal A}=\bigoplus_q\chi^{-q}A,\qquad
   {\cal A}^{-\mathsf t}=\bigoplus_q\chi^q A^{-\mathsf t}.
\]
On vectors, for a monomial with exponent row \(a_m\),
the integral polynomial identities of \cite[\S9.3]{AbPS}
become, with the tensor symbols suppressed,
\[
 T_dG_{m,b}T_d^{-1}=G_{m,b+a_m d},\quad
 {\cal A}G_{m,b}{\cal A}^{-1}=G_{m,\chi b}^{\,\chi},\quad
 {\cal A}T_d{\cal A}^{-1}=T_{\chi d}.
\]
Indeed the same \(A\) occurs on both ends of every addition,
and the common shift by \(i_0\) cancels. These identities hold
also on labels. Each \(G_{m,b}\) and each \(T_d\)
has order dividing \(N\) on these bands, using the integral
polynomial lattices in the cited construction. No assertion
on the exponent of the group they generate is needed.

For a permutation \(P\) write \(z^{[P]}\) for the sum of
\(z^{i/N}\) times the respective eigenspace projectors
for \(\zeta_N^i\), \(0\le i<N\). In a translation use
\(z^{[T]}\). In the extension use
\[
 F(u)=\left(\prod_m\prod_{b\bmod N}
      (1-\zeta_N^{-b}m^{1/N})^{[G_{m,b}]}\right)u^{[T]},
\]
where \(T\) translates the moving coordinate. The binomial
branches start at \(m^{1/N}=0\). The preceding identities
give precisely the reindexing in \cite[Lemma~10.1]{AbPS}.
More explicitly, in the scalar factor put
\(C_x=S_\chi^{-1}T_{v_x}\), with root changes \(v_x\) and
common stationary part \(d\), in the old-to-new convention
of \cite[(9.10), (10.2)]{AbPS}. Distinguish
the change of basis vectors from that of the coordinates
of a fixed vector. The new Tate generator in degree \(q\)
is \(\chi^{-q}\) times the old generator. At unchanged
coordinate roots the coordinates of a fixed vector
therefore acquire \(\chi^q\), so the factor in \(C_x\)
is \(S_\chi^{-1}\). In comparing an embedded marking
\(\zeta^\chi\) back to the reference \(\zeta\) it is
\(S_\chi\). This gives the same degree-\(M\) unit on
all ordinary inputs in each direction. The change of
the frame is left multiplication
by \(C_x\) and right multiplication by \(T_{-d}S_\chi\).
A simultaneous old-to-new change of the path coordinates
adds the same path permutation on the left and its inverse
on the right, since this action commutes with every scalar
generator and hence with all the spectral projectors. All
these multipliers are constant on the marked germs. The
right multiplier cancels in \(U_yU_x^{-1}\). If a vertex
requires a different stationary marking, insert its
permutation there. With one marking at each vertex the
two internal changes are then inverses even on the full
Taylor registers.

\paragraph{Slopes for both signs.}
The commuting additions belong to the additive group of
matrices from the whole input lattice to the output lattice
modulo \(N\). A character on the subgroup extends to this
additive group since \(\Q/\Z\) is divisible. Its exponents
are therefore in \(N^{-1}\Z/\Z\). The entries of the additions
as functions of \(b\) are integral polynomials of bounded
degree, say at most \(d_0\), also after tensoring. Thus
the cyclic difference of order \(d_0+1\) of any lift of
the exponents is integral. For the coefficient of degree
\(h\) in \(m^{1/N}\) the valuation loss above a rational
prime \(q'\) is bounded by
\((5d_0+2)v_{q'}(N)h/N\), by \cite[Lemma~10.2]{AbPS}.
This applies to the product over all \(b\), in either
direction. The character projectors cost only a fixed-\(k\)
offset since they are averages of permutations of a group
of bounded order at fixed \(k\). At infinity use the circle
of radius \(\exp(-1/N)\) in \(m^{1/N}\), and its Cauchy
bound with slope \(1/N\).

A term of this degree uses \(lh/N\) of the ramp. This
explains the division by \(l\) in charging algebraic
heights and powers of units in the coding estimates.
After clearing poles, a coefficient of a product uses
the sum of the degrees. At a finite place the common
local slope thus suffices for the entire product.
At infinity shrink the radii once by a fixed factor
and sum the resulting geometric series. With fractional
mesh \(1/e\) the resulting log offset per variable and
factor is at most \(-\log(1-\exp(-1/e))\), allowed at
fixed \(k\). The mesh and number of frame factors before
taking Taylor matrices are independent of the cloud size.
This gives the following version of
\cite[(10.6)]{AbPS} for the arc
\[
 \begin{split}
 H(u)+H(u_0)&\ll k^{6a_+}+(1+\log k)^C,\\
 H(t)&\ll k^{a_-/2}+(1+\log k)^C,\qquad
 H(g)+\sum H({\rm error})\ll (1+\log k)^C .
 \end{split}
\]
The part with exponent \(j k^{a_-/2}\) for the digit base
has been charged to \(t\). At the distinguished place the
series units are integral with constant term one and
\(\ell\ne p\). The digit base is a unit. In particular
the \(t\)-slope there is zero.

\paragraph{Taylor offsets and a repeated variable.}
Using relative coordinates as in \cite[Lemma~10.3]{AbPS}
for these scalar motions, a divided derivative of order
\(i\) on a power of denominator \(N\) has extra finite
cost \(O(i\log N)\) in the weighted sum, by the binomial
formula. At infinity apply Cauchy's estimate in the
relative variable with fixed radius. Translation of
polynomial coordinates in either direction costs Laurent
powers of order \(O(D_*)\) in the endpoint coordinates.
Compute \(F\) first, then take its Taylor operator, once
per edge. In particular \(D_*\) does not multiply a
separate change of polynomial basis for each monomial.
For clarity, the estimates just obtained and those for
the path edges give the following bounds. In the last
column we omit an additive \(C_k+O(\log(2D_*))\) from
the weighted offsets before dividing by \(D_*\).
\[
\begin{array}{lccc}
\toprule
 \text{edge}&\lambda D_*&\text{pole orders at most}
                    &\text{offset per mode, up to constants}\\
\midrule
 \text{ordinary path}&\asymp1&0&1+\mathrm{ht}(b)+\log k\\
 \text{scalar}&\asymp R_* k^{-9}&O(D_*)+O_k(1)
       &1+\log N+\sum_z H(z)\\
\bottomrule
\end{array}
\]
In the ordinary arc bound omit \(\mathrm{ht}(b)\).
No error coordinate has a pole. The fixed offset disappears
after multiplication by \(\lambda/R_*\) and passage to the
cloud limit at fixed \(k,n_*\). For the scalar modes the
factor on the remaining offset is \(O(k^{-9})\), and the
corresponding pole costs are \(O(k^{-8})\) at matched
depths, \(O(k^{a_{\rm sc}-9})\) for \(t_*\) at the receiver.
In particular these costs satisfy the pole condition in
\cite[(8.3)]{AbPS}. The common slope calculation in the
coding above already includes \(D_1 k^{a_{\rm sc}}\) in
the final error bound. In Common~2 only the candidate-free
calculations are used and the guard costs at most
\(O(D_2(1+\log k)^C/H_k)\) after conditioning.

The scalar motion is formed with the path value fixed.
Its mode register is new. Identifying \(u=v\) in an entry
of the resulting product adds the two cleared degrees and
their pole bounds, so the preceding product estimate
applies unchanged. This operation identifies the value
of the variable and its root, not the two mode registers.
The normalized determinant estimate follows in both
directions as for the ordinary frames above. These are
the coefficient and determinant assertions needed for
the row comparison.
\end{proof}

\subsection{Simultaneous frames}

We describe which exact computations require inverse estimates.
They are the common system with \(c_0\in U\), the common
\(Z^{\rm base}\), the ordinary systems \(A_{\rm jet}\) and
\(A_{\rm jet}^0\), and the stated scalar ranks. A lower bound
suffices for the actual common \(c_0=0\) kernel with the
numerical equations. No inverse estimate for the rank in
\eqref{ab:jetbound} is required. The enlarged arc calculation
also uses only the lower comparison.

\paragraph{Which inverses are needed.}
For clarity let \(S\) be the subspace defined by the wire
equations and restrictions in one such calculation, after
putting the indicated outputs equal to zero. Write
\(S=\ker A\) in the remaining variables. The retained
\(c_0\) is a linear function, with no additional free wire.
If \(C_b\) is the map from the remaining variables to the
step-\(b\) quotient of the ambient flag, the condition
in \cite[\S12.2]{AbPS} is a bounded right inverse on
the image of \(C_b|_S\). For \(y\) in that image solve
\[
 \begin{pmatrix} A\\ C_b\end{pmatrix}x
             =\begin{pmatrix}0\\ y\end{pmatrix}
\]
on a full-rank minor. Invertible row operations on \(A\)
need no norm bound. Operations on \(C_b\) and conversion
from the solution coordinates back to the source do need
one. The simultaneous bases can also be constructed by
successively extending bases of images and subtracting
their expansions from the remaining columns, using the
same minor bounds in the fixed dimensions.

Here is the quotient calculation giving the matrices.
Let \(b_*=R_0+D_{\rm tot}+1\). In the centered polynomial
basis, on a path component of index \(-\rho\), the shadow
of the lift in a row of offset \(i_0\), up to sign, is
\[
 j_{b+\rho-i_0}\left((2\pi i)^{-(M-i_0)} A_k u\, W_{\rm row}
                        \sum_\lambda f_\lambda z_{\lambda,\rho}\right).
\]
Here \(A_k\) denotes the common nonzero integer multiplier,
\(W_{\rm row}\) is the common clearing unit of this vector
row, and \(j_n\) takes total orders \(<n\), giving zero for
\(n\le0\). Use the untruncated germs after correcting the
ambient lift. In particular the desired lift still includes
the unit. Its power of \(P(e)\) has exponent \(O(K_0)\).
The fixed-order jets of this power and of its reciprocal cost
at most
\(\exp(O(K_0(k^{\alpha+10a_++o(1)}+\log(2K_0))))\)
at the common centers and \(\exp(O(K_0\log(2K_0)))\)
near the ordinary arc origins. Both are \(\exp(o(k^{s_{\rm sc}}))\).
For the scalar numerical columns the fixed clearing factors
have already been included in the germs in both charts. They
are never divided out of just one column at a receiver. This formula uses the corrected ambient lifts
described below. For \(b\le b_*\) it accounts for every
constraint of the vector step since \(b+\rho\le M\).
Divide by the entire jet of the unit, in each truncated
ring. For \(u=v\), logarithmic derivatives up to any fixed
order \(h\) are triangular in ordinary derivatives with
diagonal \(1,v,\ldots,v^h\). Both the unit changes and
these coordinate changes have norms and inverse norms
at most \(\exp(O(k^{s_{\rm sc}}))\). Use the algebraic
path Hodge basis at this value of the coordinates, so no
derivative hits the basis. This gives \eqref{ab:contactrow}.
On a nonpositive step the reverse rows give no tests even
for \(\rho=D_{\rm tot}\). The centered rows may still
constrain extra variables and are retained.

At \(b_*\), the cap of offset \(R_0+D_{\rm tot}\) on
each vector already requires membership in
\(\mathcal H_i^1=0\). Thus the map to this quotient
is injective there. Higher steps use projection to this
one. For an ordinary scalar domain the cap of offset
\(R_0\) gives the same conclusion at \(R_0+1\), and a
free scalar can always be read above its input step.
This reduces the inverse estimates to a fixed finite list.
Use \(\Phi_E\) on the vector variables and \(\Phi_V\) on
the retained coordinate. In these coordinates all common
restrictions used for exact computations are algebraic at
\(v=0\) with convergent \(v\)-expansions. For the \(U\)
restriction use \eqref{ab:targetdr}. The equations for \(L_H\)
are the Lie actions of the basis in Lemma~\ref{ab:lattice}.
The raw length restrictions are algebraic, and the augmentation,
initial prepending and selected projection have their described
word-connection matrices. For all the needed common active
linear systems, each minor has \(v\)-coefficients in a fixed
finitely generated localization with the centers and the finite
list of parameters as variables. These include the finitely
many derivatives of the \(F_j\) to bounded order at the candidate,
the entries of the Lie actions and the center's affine lift
coordinates. The growing degrees of the \(F_j\) do not introduce
a growing number of parameters, since the germ tests have
fixed orders. Use the exact active lifts before clearing row
units. To include the moving Hodge steps, use the algebraic
adapted frames and the displacement transport, without
introducing numerical period entries.

The ideal generated by the coefficients of a given minor is
generated by a finite initial segment, by Noetherianity. Hence
the first nonzero coefficient of every nonzero specialized
minor has uniformly bounded index. Its logarithmic height
is at most \(k^{\alpha+o(1)}\) by \eqref{ab:height} and the
subpower bounds. This applies also to the denominators of
the finitely many algebraic coordinate charts. At a retained
archimedean embedding their absolute log moduli are at most
\(k^{\alpha+10a_++o(1)}\). The radii and coefficient moduli
of the analytic displacement series cost
\(\exp(O((j+1)k^{\alpha+10a_++o(1)}))\) at order \(j\),
by the fixed regular differential systems and distances from
their exceptional sets. Thus at \(|v|=\exp(-k^{s_{\rm sc}})\)
the leading term dominates, and selected inverses cost at
most \(\exp(O(k^{s_{\rm sc}}))\). This verifies in particular
the common-center rank assertion of Lemma~\ref{ab:scalar}.
At the arc the same finite minors chosen at the origins
have convergent series in \(t,v\). Use the first nonidentically
zero \(v\)-coefficient after substitution. Its vanishing order
in \(t\) is finite, and \(s_{\rm sc}>a_{\rm sc}\) gives the
same domination. All basis changes between word and smooth
canonical frames have the required active bounds, using
regular singularity and the distance estimates. Above the
last cap a restriction that already has injective quotient
map remains so by projection to this step.
Gaussian elimination in the fixed matrix sizes, or the
simultaneous-frame criterion of \cite[\S12.2]{AbPS}, now
gives adapted bases within the active bound.

For the dormant factors, the scalar extensions and the endpoint
displacements can be omitted. The latter change the projections
onto the moving steps by
\(\exp(-k^{s_{\rm sc}}+o(k^{s_{\rm sc}}))\), since
the inverse distances at the moving centers contribute only
\(\exp(o(k^{s_{\rm sc}}))\), and the initial endpoints are
ordinary. Return the starting segments to \(a_i\).
The kernel and image calculations now use actual Hodge
epimorphisms and length subobjects. To see the uniform
simultaneous bound, first use the smooth augmentation-one
sections of the single-endpoint calculation. The based map
to the symmetric path algebra is then fixed up to translation
by a Hodge-index-zero augmentation-one element. Its coefficients
and inverse are bounded in scaled coordinates. Equivalently
one can split its strict epimorphism at the based algebra and
transport by the \(t_b\)'s. On the target take invariant
holomorphic integration coordinates for the ordinary quotient
by \(F^0H_1(B)\). In these coordinates the moving \(F^0\)
torsor is a translate by the first-kind integral, and the
whole flag is obtained by multiplication from the fixed
symmetric filtration. This follows from strictness and the
fact that a change by an augmentation-one element in the
symmetric hidden letters preserves the filtration.
The representative path in \(H\) can be chosen with first-kind
integral of norm \(k^{o(1)}\) using a fundamental parallelepiped
for the lattice of Lemma~\ref{ab:lattice}. Relative to this
representative the translation can be taken in \(L_H\), by
choosing a lift of the first-kind coordinate in \(L_H\) with
the Hodge metric. It preserves \(U\). On true weight grades
\(H_1(H)\) is a pure Hodge substructure with an orthogonal
Hodge splitting for the fixed polarization on \(B\).
This gives uniformly adapted orthonormal complex bases on
these grades. Their symmetric powers have bounded distortion
in fixed degree. Changes of integral homology basis have
subpower norms in both directions by
Lemma~\ref{ab:lattice}. The change from the paths induced by
bounded-winding paths on the curves to the representative in
\(H\) has subpower homology coordinates because integration of
holomorphic forms on the compact curves stays bounded in the
chosen sectors and the difference is a period of \(B\).
The smooth canonical frames at the possibly moving punctures
were estimated above in scaled coordinates. These constructions
give the \(k^{o(1)}\) frame bound also for the last dormant
factor. Common diagonals, the length restrictions and
augmentation equalities can be split with the same bases.
For the retained moment first split using the unrestricted
empty variable, subtract the images of the other allowed
variables through this splitting, and then impose \(U\)
or zero on the resulting target block. This operation has
bounded distortion up to the displayed subpower factors
because the unsplit maps respect both filtrations.
The two scalar-only auxiliary systems need only the ordinary
monomial changes of basis in the two variables. This verifies
the simultaneous-frame and perturbation conditions of
\cite[Proposition~9.1]{AbPS} for the stated exact computations.

\paragraph{Finite equations and saturated lattices.}
The readings in a comparison use the actual finite subgroups.
To justify the use of rational restrictions at infinity,
let \(D_k\) be a matrix of integral equations in geometric
markings for one of the non-interval restrictions, after
clearing any denominators. Put \(N=\ell^\nu\). Then
\[
 S_1=\mathrm{red}_N\ker_{\Z}D_k
      \ \subset\ S_2=\ker(D_k\bmod N),\qquad
 \log_\ell\#(S_2/S_1)=
          \sum_{d_j\ne0}\min(\nu,v_\ell(d_j)),
\]
where the \(d_j\) are its Smith factors. The right side
is \(o(\log k)\). Indeed the lengths, augmentations,
diagonals and output conditions have fixed integral data.
Use the same short initial segments and a finite choice of
connecting paths to bounded-winding sectors. The difference
from the chosen path in \(H\) on projecting to \(B\) has
subpower homology coordinates, as just checked. Its
fixed-degree group-algebra entries are binomial polynomials
in these coordinates. The equations for \(U\) use coordinate
projection in the completed lattice basis of
Lemma~\ref{ab:lattice}. Thus the matrix entries are
\(k^{o(1)}\) in bounded sizes, and any nonzero maximal
rank minor bounds the product of the nonzero Smith factors.
The zero matrix gives equality of the two kernels.

For both real copies the log index is at most twice this
bound. The graded contribution of the difference is bounded
by the full upper anchor on that quotient and hence vanishes
after normalization, by \cite[\S7]{AbPS}. The same argument
handles bounded denominators by the corresponding finite
lattice arrows. No Smith estimate of this kind is being
made for interval subgroups, and no small archimedean
height is required of the later arithmetic change of
label marking.
\subsection{Compatibility of markings and measurements}

We describe the conjugation for a variable ordinary endpoint,
to specify how the arithmetic changes enter the Kummer
calculation. A source marking has constant abstract domain
\(W_\nu\). Under an embedding over the fixed ground field
write \(\sigma j_o=j_o S\) at the fixed source. At a moving
point \(x\) use a reference marking on the conjugate fiber
and write \(\sigma j_x=j_{\sigma x}S_x\). The two determinations
are related by \(S_xS^{-1}\) in the reference geometric deck
group. Indeed the conjugate frame component is the reference
component translated by \(S\), as follows by comparing their
fibers at the fixed source. The matrix
\[
           \widetilde F(j)=\Pi_S F^\sigma(jS)\Pi_S^{-1}
\]
on the reference component has value
\(\Pi_{S_x}F^\sigma(\sigma j_x)\Pi_S^{-1}\)
at the target marking. As the extra factors are constant on
ordinary charts, the conjugation formula holds in every
Taylor order, with the right factor canceling between the
Taylor matrices. The frame remains a group-algebra frame,
with the same fixed-\(k\) norm requirements. The terminal and
initial geometric actions commute, so the combined target
change is
\[
                 (S_{\rm term}S^{-1})(S_{\rm init}S^{-1})S .
\]
This is the argument of \cite[\S17.1]{ChenMT} on full direct
images. Tensor factors from different curves commute as well.

There is an operator check in passing from a rectangle of
paths to a product of Taylor operators. Write
\(d_b=S_bS^{-1}, d_v=S_vS^{-1}\) for the two geometric
changes from the original source. The conjugated initial
edge has every Taylor block in the algebra of
\(S^{-1}\Gamma_v S\) and uses separate modes. It therefore
commutes with \(\Pi_{S^{-1}S_b}\), including through its
inverse frame. Thus on the whole register
\[
 \begin{split}
 &(\Pi_{S_v}\mathcal T_v^\sigma\Pi_S^{-1})
  (\Pi_{S_b}\mathcal T_b^\sigma\Pi_S^{-1})\\
 &\hspace{10mm}=\Pi_{d_b d_v S}
                  \mathcal T_v^\sigma\mathcal T_b^\sigma\Pi_S^{-1}.
 \end{split}
\]
Commutation of the two monodromy actions alone would not
justify moving a permutation through a general matrix.
The calculation uses the group-algebra choice. The
transport estimate for the second gate still uses the
field with the first endpoint already in place.

At the chosen \(p\)-adic embedding first embed the algebraic
data. Continue the lift \(j_0\) at the origin and compare it
to the lift \(j_b\) at the candidate. In these embedded
coordinates their ratio is the constant
\(g=j_b^{-1}\tau_p(j_0)\), with \(\tau_p\) continuation
in the split disk. Indeed the two lifts then differ by
right multiplication by \(g\) on the entire common
neighborhood, by uniqueness. Hence the arc determination
of the frame is \(\Pi_g^{-1}\) times the common one,
in every Taylor order. The source determination is
identical. Apply this argument on the rectangle of both
endpoints, after substituting the actual errors. Continuing
along either pair of edges gives the same lift. In
particular this comparison never commutes an arbitrary
field embedding with summation of an infinite series.
The scalar factor has the same property by
Lemma~\ref{lem:m-tensor}. Use one root for each shared
coordinate, with binomial determination at one for
the series units. The interior changes cancel and
the scalar input has the common Tate change of degree
\(M\), including on \(w\).
The reference initial branch and all its small shifts are
ordinary at zero. At a candidate the terminal branch is
specified by its coordinates on \(\mathcal S\), with the
other branches present on the full register. At a requested
\(p\)-adic embedding it is the branch from \(a_i\), by
proximity and splitting. Every further displacement of a
selected branch is given by continuation from the identity.
The small paths for the shifted copies thus agree at the
meeting point. At \(p\) the arc endpoints with their errors
and the ordinary candidate endpoints agree exactly. The same
is true of the unguarded scalar preparations and their roots,
using the units based at one. The repeated diagonals,
length restrictions and augmentations are therefore compatible
in these markings. In the projection on \(V\) the initial
small segments cancel against the change of the initial
marking, leaving exactly the local multiplication-cover
description used for \eqref{ab:sum}. The selected-summand
conditions are respected between the conjugate selected
sheets. This does not require that the whole geometric
monodromy fix a terminal sheet. At infinity the same argument
preserves the common \(U\), since \(H\) is defined over the
fixed field and the reference path lies in \(H\). On the
arc the local empty line is the one from the ordinary
coincident endpoints.

More explicitly, with the common Tate factor suppressed,
the marking changes on the path and abelian coordinates
satisfy
\[
 M_V\pi_{B,{\rm ar}}=\pi_{B,{\rm geom}}M_E,\qquad
                      \aug M_E=\aug .
\]
For a subgroup \(D\) the restricted values of a label
\(\lambda'\) on \(D\) and of \(\lambda'M_E^{-1}\)
on \(M_E D\) determine each other. Both real copies use
this same identification. The multiplication-cover
calculation of Section~10 and the binomial precision loss
therefore apply before taking limits. The common subgroup
for an interval is determined by the requested digits.
No choice of higher digits enters this reading. Full
markings will only permute the control groups below.
\subsection{Controls chosen after the arithmetic sample}

Prescribe the full products, witnesses, restrictions and
ordinary short-interval readings in Common 1, with all
candidate-dependent gates and their inverses. Use Common 2
for the unit guard and the independent auxiliary calculations
only, without imposing any of the varying endpoint data
there. The entire arc prescription is fixed before the
choice of a candidate or requested sheet, except for the
deep errors at \(p\). In particular the \(F_j\) depend on
the initial sheet variety, fixed before this sampling.
All diagrams for these products use finitely many operations
at each fixed accuracy, with bounded ambient wire ranks as
\(k\) varies.
The branch data of a request determine short readings.
A full-level control can depend on the remaining embedding.
An assertion about the marginal law of a random index does not
bound the failure probability for an adaptively chosen index.
For example let \(U\) be uniform on a finite group \(G\), and
declare precisely \(h=U\) bad. Every deterministic index has
failure probability \(1/\#G\), but the choice \(h=U\) always
fails. Here we can use the following counting argument, as in
\cite[\S18.2]{ChenMT}.

\begin{lemma}[Uniform control from fixed tests]\label{lem:controls}
Let a finite group \(G\) act isometrically, and let \(x\) and
a subset of successful tests depend on a common sample.
Suppose each fixed \(h\in G\) has probability at most \(b\)
of failure. On success suppose \(d(x,hx)\le\epsilon\)
for that same \(x\). Outside a set of probability at most \(4b\),
\(\sup_{g\in G}d(x,gx)\le2\epsilon\).
\end{lemma}
\begin{proof}
The expected fraction of failures is at most \(b\), so with
the indicated exception the good set \(S\) has size
greater than \(3\#G/4\). For every \(g\), the sets \(S\)
and \(Sg^{-1}\) meet. Choose \(h\) in the intersection.
Then both \(h,hg\) are good, and
\(d(x,gx)=d(hx,hgx)\le d(x,hx)+d(x,hgx)\).
The choice of \(g\) is unrestricted.
\end{proof}

We verify the uniformity needed to apply this argument.
The control argument and the geometric list follow
\cite[Lemmas~18.1--18.2]{ChenMT}. We give the details here,
including the larger cap groups and the markers in this
problem.

\begin{lemma}[Simultaneous controlled tests]\label{lem:m-control}
Use prescribed arithmetic operands as in
\cite[\S8.4]{AbPS} with the source and motion formulas
above. At a fixed geometric accuracy the same arithmetic
selection as in \cite[Proposition~8.5]{AbPS} can be made
with the following extra conditions. For each product and
control type there is a set of more than three quarters
of the controls on which \emph{all} retained row tests
succeed, in both directions of each increment. The
auxiliary factors, private phases and the uncontrolled
operand are common to those tests. If the products
approximate the recentered products to arbitrarily small
error as in \cite[Proposition~8.6]{AbPS}, then the cap
conclusion holds for arbitrary prescribed controls on
the resulting receivers, including those selected after
full marking changes.
\end{lemma}
\begin{proof}
For a single joint old label in \(X\) and a new cold
label in \(Y\) use
\[
         G_k=\prod_{x\in X}\mathfrak S(Y),\qquad
                  (x,y)\longmapsto (x,h_x(y)).
\]
Use all translations of an old coordinate by functions
of the new hot label for the upper test. The functions
form a group by pointwise addition. Repeat the operation
entrywise on the \(n_*B_{\rm cl}\) copies. In particular
\(G_k\) is independent of these two inner indices.
Permuting the old labels permutes the lower fibers,
and changing an old group marking linearly conjugates
the upper translations to translations. Tests of lower
controls by translations alone would be insufficient here.

All partners are kept, including any prescribed finite
number of fresh copies and anchors. At a fixed step of
the countable closure in \cite[Proposition~7.5]{AbPS},
anchor sizes may be \(\ell^j\) with varying \(j\), but
\(j\le j_*=O(\log k)\) by the original ranks and the
fixed number of preceding operations. Pad with an
independent anchor of order \(\ell^{j_*-j}\) at the
same temperature. A controller may ignore such padding,
and a controlled permutation can fix it. The extra
factor cancels by product isometry. This padding uses
only anchor label sets. It does not replace group
markings on the original state by arbitrary bijections.
Upper controls on products can be tested componentwise.
Thus the initial comparisons in that proposition need
only the specified original products and the padded
anchors, at each fixed finite stage.

\paragraph{A fixed group element.}
Fix all arithmetic tolerances for the moment. Use the
ordinary-wire presentation, padding, clipping and finite
interpolation of \cite[\S8.4]{AbPS}. The relevant
uniform bounds are as follows. The log dimensions are
\(O(n_*B_{\rm cl}\log k)\), the temperatures \(O(k)\).
Indeed the original ranks are bounded, every private
mode count is at most \(2\sqrt{\log k}/\lambda\), and
the added modes have \(\lambda D_*=O(1)\). The registers
of the source construction and its auxiliary placements
satisfy the same bound at fixed accuracy. All normalized
pole terms \(\lambda S\cdot m/R_*\) are bounded by the
estimates above. On the good places the scaled log
norms of each gate and inverse are \(O(R_*)\), also
pointwise at the arc specialization. These bounds are
uniform over the retained scales and amplitudes.

For any of the unscored products of gates \(V\), the
chain from an ordinary product \(G_{\rm b}\) through
the origin, its image under \(V\), and \(VG_{\rm b}\)
has the uniform tails used in the cited proof. The first
and last links have ordinary template tails, and the
middle relative coordinates are bounded in signal units.
Postcomposition by \(\Pi_h\) changes neither bound. The
same argument after clipping gives a common threshold
range for the final distances. Thus one can fix the slot
counts, the clipping interval, the interpolation mesh
and the threshold mesh independently of \(h\).

For completeness, put \(\widetilde Y=Y[-\sigma]\) for
an increment between operands \(X,Y\). The three terms
of the switch calculation in \cite[\S8.4]{AbPS} are
\[
 F_{XY}(\sigma)=\lim_{B_{\rm cl}}
 \frac{f(E,S_\vee)-f(E_{\widetilde Y})-f(E_X,S_X)}
      {d_{\rm b}},
\]
in the notation there. Use also the reverse increment.
Apply the pivot construction of
\cite[\S8.4, \emph{Pivoting the row systems}]{AbPS}
and \cite[\S13.3]{AbMP}. Here is why it is uniform in
a controlled permutation. Send each shift and the final
gate down to the leaves below it. Remove the resulting
column operators and scores for the moment. The equations
and the last output together then have the form
\(L\otimes 1\) for a fixed rational matrix \(L\) depending
only on the expression tree. To see surjectivity, first
solve each child's internal equations with its output
still arbitrary. For a join, split the prescribed total
as \((z,0)\). For a meet, prescribe outputs \((z+d,z)\)
for difference \(d\) and common value \(z\) on the
kernel of that difference. This induction works also
at the switch, and implies independence for every
required sublist of these rows. Fix the first full
row minor with nonzero determinant in \(L\). On restoring the
columns and normalizing the pivots, the nonpivot blocks
are rational multiples of \(V_i^{-1}V_j\), or of
\[
                 V_i^{-1}\Pi_h^{\pm1}V_j .
\]
The permutation and inverse have norm one at every
place and determinant of modulus one. They add no
coefficient slopes or poles. The determinant cost of
the row operations is the one already bounded, including
for the identity amplifications. Neither the pivots
nor the coefficients require the value of an evaluated
minor. For the arc comparison the positive term uses the
pointwise upper estimate at \(p\). In each negative term
the entire final gate can be removed, at the stated
determinant cost, leaving only the source expression
and fixed permutations for a Common~1 comparison.
These reductions preserve candidate and request
independence in Common~2. All rows for both operands
use the same numerical prescriptions. The Lipschitz
bound in the threshold and the uniform quadratic tails
give a row-to-distance bound uniform in the index.
This last assertion applies at each fixed operand
accuracy, with arbitrarily fine row approximations to
those very operands.

\paragraph{One law.}
At a given \(k\) put the finite data for all candidates,
roots, covers, source operations and markings through
the required levels in a single number field. Its degree
need not be small. Taylor coefficients of arbitrary
orders here only use field operations and rational
constants. At infinity require just the fixed embedding
of the ground data. Choose a uniform starting marking
and one candidate index, with all requests using this
index, and use the conditional laws of Section~10 at
the receivers. Take the local functionals with the same
conditional law given the embedding, and the common
root covers for the angular variables. At \(p\) use the
same rounding choices on each shared occurrence. In
Common~2 the test of success itself uses no other tests
and is independent of the candidate and request.
Take \(N_0\) there with \((N_0p_0)^{-1/2}\le k^{-2}\).

Write \(\delta_1,\delta_2,\delta_{\rm arc}\) for upper
bounds in \cite[(8.3)]{AbPS}, including convolutions
and the archimedean margin. For any deterministic \(h\)
the failure probability for a fixed finite list with
tolerance \(0<\tau<1\), including good-place tests, is
at most, in the cloud limit,
\[
 b_k\ \ll_{\rm list}\
 \frac{k^{-1}+\delta_1+\delta_2+\delta_{\rm arc}}{\tau}
 +\sum_{i=1}^2
      \frac{D_i k^{a_{\rm sc}}(k^{-1}+\delta_i)}{\tau}
 +k^{-2}+o(1).
\]
Indeed apply \cite[Proposition~8.2]{AbPS} at infinity
for each fixed candidate and request, and at \(p\)
with the first density bound for Common~1. For Common~2
first turn the error into a probability and average
over the candidates and starting marking as in
Section~10. Only then take the union over requests.
The specialized arc assertion at \(p\) applies pointwise.
The constants include these requests and the finite
row meshes. They exclude the numbers of candidates,
control elements and geometric net points. The bounds
for the sources and both kinds of motion give \(b_k=o(1)\)
uniformly in the replica level after its own cloud limit.

\paragraph{Whole lists of good indices.}
For the common random data, including the private angle,
let \(H\) consist of the indices with no failure anywhere
in the retained tests of this product. Average the failure
indicators before choosing the replica level. As in
Lemma~\ref{lem:controls} the event \(\#H\le3\#G_k/4\)
has probability at most \(4b_k\) in the cloud limit.
Take the union over the fixed list of control types,
products and uncontrolled tests. Markov's inequality
once more allows an exceptional set of private angles of
measure \(\tau\), still with failure probability tending
to zero. This is an admissible additional condition on
the success bits of \cite[Proposition~8.5]{AbPS}.
There is no factor \(\#G_k\).

\paragraph{Turning the conclusion into a cap.}
At infinity the entire group fixes the exact recentered
product at fixed \(k\). Indeed the cap additions are
exact group isomorphism tests there. For the lower
control enlarge the cold target by the controlling label
and a binary spectator, increasing its cardinality to
at least eight if necessary. The diagonal alternating
group and its conjugate by controlled addition separate
each pair of fibers, since distinct translations have
nonidentity ratio and the alternating group has trivial
centralizer. The subdirect product argument of
\cite[Appendix~A.2]{AbPS} gives independent even
permutations on all fibers. Doubling a desired permutation
on the binary spectator makes it even. Remove the
extra factors by product isometry. Upper translations
follow by the hot commutator in the same argument.
Consequently on an approximation \(y\) to the product
\(x\), \(d(y,hy)\le2d(y,x)\) uniformly. No length of
a generating word occurs in this bound.

At the selected level and fixed \(k\), \(H\) is constant
on a member of the cloud ultrafilter. For any desired
\(g\), even a maximizing one, choose \(h,hg\in H\).
Apply the preceding distance estimates to each of the
two entire sets of rows, then the triangle inequality of
Lemma~\ref{lem:controls} at the receiver. Both compare
the same arithmetic operand. Their limiting displacements
are bounded by twice the geometric approximation error
each, which tends to zero on improving that accuracy.
The same argument works after the two charts have been
identified by the full markings. This proves the lemma.
\end{proof}

\subsection{One choice for the whole family}\label{sec:m-joint}

\begin{theorem}[Joint measurement]\label{thm:m-real}
Use the external comparison and preparation results of
\cite{AbAC,AbMP,AbOZ,AbPS} specified in this section.
For the approximation data of Section~3 the abelian
systems of Sections~7--10 satisfy
Definition~\ref{def:comparison} for every fixed choice
of orders and prescribed finite tests. The construction
works with either allowed radix. It uses the density
bounds of Section~10 and the flag calculation of
\cite[Proposition~9.1]{AbPS}. It requires no assumption
on the size of the projected arc kernel.
\end{theorem}
\begin{proof}
We give the order of construction, since approximating
each factor on its own subsequence would leave the
assertion unproved. In using Section~10 here we take only
its division markings, their marginal laws and the
definitions of the short readings. We do not use
\eqref{ab:sum}. Likewise Section~6 supplies a fixed
displacement list. The realization works for any such
list, regardless of the ranks it detects. The common
minor estimates of this section can therefore be used
to check the last step of Lemma~\ref{ab:scalar} without
appealing to that lemma for the realization.

\paragraph{1. Data fixed before sampling.}
Fix the ranks and orders, the exponent ranges, the
displacements and the desired tests. Take a uniform
marker range and a sufficiently large band, widened
for the source subquotients before the final restriction.
The common level can be increased by a fixed multiple
in its logarithm to include the markings, all bands
and their shifts. Choose the digit parameters and
\(E_+\) in the order above, then the constants of
the deep radii. Keep the same integral bases and
denominator multipliers in every invocation of a row.
At each precision name a source by its lattice, twist,
marker, physical band, marking and preparation. Extend
the list of names to the two endpoint transports, the
scalar operands and the readings, recording the actual
parameters of each operation. Evaluate each name only
once at a given sample and use copies of its value,
including the same placement of the auxiliary registers
up to the prescribed permutations. In a product these
copies are disjoint. Equality of variables is imposed
on the product by a subgroup condition. For example,
a row may refer twice to a particular output while
equating coordinates of two differently displaced inputs.
The first operation uses the same output representative.
The second does not identify the two input flags.

In particular Proposition~\ref{prop:m-seed} gives a
formula \(X_L\) with its auxiliary slots for each
source. Schematically the next expressions are
\[
 \begin{split}
  Y_{ij}&=P^{\rm init}_{ij}P^{\rm term}_{ij}X_{L_i},\\
  S&=\Big(\prod T_{\rm log}\Big)
                       \Big(\bigotimes_{i,j}Y_{ij}\Big),\\
  \mathcal E_{\rm fin}&=T_{\rm end}S .
 \end{split}
\]
Include pure scalar factors as necessary. The first
line uses the two path movements to the actual shifted
endpoints. The second uses separate logarithm transports
of the split blocks to the deep starting point. The
third is a single extension motion, with every addition
for one input and its joint outputs included. Each
stage acts by the identity on earlier auxiliary
registers. Unused modes are at the origin.

All the subquotient operations on the seeds precede
these final movements. Permutations of their registers
can be distributed to the leaves of a geodesic
interpolation by isometry. A product with an unchanged
factor uses that factor on both sides of the same
interpolation. This puts the seed part in the form
of \cite[\S8.4]{AbPS}. For a known centered ancillary
template \(F\) use the construction in the proof of
\cite[Proposition~8.6]{AbPS}, as in \cite[Theorem~18.3]{ChenMT}.
Make \(q_0\) copies of the expression, putting \(F\)
in slot \(j\) of copy \(j\) and the origin \(o\)
in all its other slots. Average by introducing copy
\(j\) at geodesic fraction \(1/j\). Each ideal slot
then lies at fraction \(1/q_0\) from \(o\) to \(F\).
Adding the squared distances gives auxiliary distance
\(d(F,o)/\sqrt{q_0}\) to the origin, and convexity
bounds the additional error by the average error.
Choose \(q_0\) at fixed accuracy. The ordered product
of the path and scalar movements is now one final
gate. In particular we never have to interpolate
different final gates in a negative switch term.

For all operands including \(S\) and \(T_{\rm end}S\)
prescribe comparisons of disjoint auxiliary placements.
Prescribe both full rays, the self-shears in both signs,
the required arrow shears and the product controls.
For every required subgroup use the partition of the
dual labels by restriction, at all fixed positive
integer times, retaining the witnesses. Include
zero outputs, common kernels and interval conditions.
For each extension add \(R,T_{\rm end}R\) for the
output reading \(R\) on the full register, with
origins on all modes and auxiliary slots. Prescribe
\[
                   (S,R),\quad (T_{\rm end}S,R),
                           \quad(T_{\rm end}R,R).
\]
Use these tests also for sums, components and pairs
of columns. All these operations involve a bounded
number of factors in each fixed prescription.

For a nonsplit quotient use the least nonnegative
sections on cyclic factors as in the calculation before
\cite[Proposition~8.6]{AbPS}. In the subtraction rule
there is at most one borrow per cyclic factor. For
\(m_0\) factors the two conditional entropies are
bounded by \(m_0\log 2\), giving signal error at
most \(2V\sqrt{m_0\log 2/\log k}+o(1)\) at fixed
temperature width \(V\). The number \(m_0\) is
bounded on each test. The replacement is made on
the reading only. The state being read retains its
original label law.

\paragraph{2. Simultaneous success before fixing geometry.}
The arithmetic expressions and the rules for their
coefficients have now been prescribed. Their fields
and their dependence on the sample are those of
Lemma~\ref{lem:m-control}. In particular all mixed
tests using the guard and the moving paths are on
the arc. Common~1 includes the unguarded comparisons,
and Common~2 uses only the independent small system.
Each receiver uses one set of functionals, phases
and rounding choices for its two charts.

Use a countable list of outer stages of geometric
accuracy, depths, widths and reading times. In the
first \(m\) stages include also approximations through
precision \(m\) of the rows measuring the distances
on each \emph{fixed} pair of operands in those stages.
Refining these rows is separate from replacing the
operands by more accurate ones. Include the retained
rational scale exponents, dyadic private amplitudes
down to \(2^{-m}\), and all the needed combinations.
Include the template conditions of \cite[\S B10]{AbAC}.
Take \(\tau=1/m\), \(m\ge 3\).
By Lemma~\ref{lem:m-control} and the estimates for
the gates, choose \(K_m\) increasing so that for
\(k\ge K_m\) each replica level \(2^j\) has limiting
success probability at least \(1/2\), including the
requirement on fractions of good indices, with at
most a fraction \(\tau\) of exceptional private angles.
Require also all the normalized arithmetic errors
after conditioning in this finite list to be at
most \(1/m\) in the cloud limit. Let \(m=m(k)\)
increase accordingly. For fixed finite instructions
the vanishing error bounds have the order
\[
      \lim_{k\to\infty}\sup_j
          \limsup_{B_{\rm cl}\to\infty}
               \epsilon_{k,j,B_{\rm cl}}=0 .
\]
Here failure probabilities are for the specified
averaged law. Where the inner limit is given along
an ultrafilter take an ordinary realizing subsequence
for the countably many level conditions first.
We do not interchange the supremum and inner limit.

Here are the details of the phase selection in
\cite[Lemma~8.4 and Proposition~8.5]{AbPS}. At fixed
\(k\) condition the sequence of success bits on the
common complex angles \(\vartheta\) other than the
private ones. Take weak-star limits of the conditional
probabilities of all finite cylinders along one
subsequence. This is possible by separability of
\(L^1\), and gives consistent probabilities off a
null set. The integrated limiting law assigns mass
at least \(1/2\) to infinitely many successes, by
the bounds on every individual bit. For each cylinder
\(D\) and each starting index, test weak-star
convergence against the indicator of the angular
set on which the conditional probabilities of \(D\)
are zero at every later index of this subsequence.
Its limit probability is zero almost everywhere on
this set. Remove the countable union of these null
exceptions. At a remaining angle with positive mass
on infinitely many successes take such a string
in the support of the conditional law. Every one of
its prefixes can be attained at arbitrarily late
indices at this \emph{same} angle. This gives the
common subsequence by increasing the prefix length.
No pointwise convergence of the conditional laws
has been used.

Indeed a prefix of positive limiting conditional
mass must have positive conditional probability at
some index beyond every starting index. Choose the
other data at that index realizing the prefix and
increase the starting index. Every selected successful
level then works eventually on this sequence of cloud
indices. The same argument keeps the increasing
template conditions included in its success bit.

At this \(k\) the candidates, markings and embeddings
of the finite data field have only finitely many
possibilities. Retain a single recurring tuple of them.
All operations at this \(k\) now use one free ultrafilter
on the corresponding indices. The set of successful dyadic levels is
unbounded. The actual errors at \(p\) now give the
candidate centers. In fact with
\(T_*=-\log|t_*|_p>0\), each coordinate error satisfies
up to a fixed constant
\[
       |z|_p\le\max\{\exp(-k^{1+\delta}),
                      \exp(-T_*\lfloor k^2\rfloor)\}
\]
by \eqref{ab:height} and the arc construction, reducing
\(\delta>0\) if necessary. This is within the prescribed
matched error disks. At infinity the corresponding
arc error coordinate has depth a large fixed multiple
of \(k\); the complex series truncation error is
\(O(\exp(-c k^{2+a_{\rm sc}}))\). These are choices of
centers, with no specialization of the independent
variables inside a jet test.

\paragraph{3. One geometric realization.}
On the resulting sequence choose the scales at continuity
points of the common grids as in
\cite[Proposition~9.1]{AbPS}, approximating within the
retained rational choices. The room in the exponent
ranges is fixed. The \(k^{o(1)}\) variations of the
individual scales allowed there apply also to the
intermediate inverse bounds involving \(H_k\).
For the largest normalized source energy error
\(\epsilon_k=o(1)\) for a fixed stage take the smallest
retained dyadic \(\theta\ge\sqrt{\epsilon_k}\).
Then
\[
 \theta\le 2\max\{2^{-m(k)},\sqrt{\epsilon_k}\}\to0,
 \qquad \epsilon_k/\theta\to0 .
\]
Any further fixed-stage upper bounds on the reciprocal
amplitude tending to infinity in the source approximation
can be imposed by rounding that reciprocal down further.

Use one geometric point \(x_a\) for each name.
Here we distinguish the cap conditions from the
vanishing of a normalized defect. Choose the band
representatives of the flag construction by canonical
restriction. They have exact caps at each \(k\):
by \cite[\S\S D6, E1, E8]{AbAC}, restrict a capped
approximation on a larger band and take its metric
limit on the specified band. The two cap tests are
closed there. The operations of grading and comparison
used in \cite[Proposition~9.1]{AbPS} preserve these
caps. Translate the interval and enlarge it to include
the temperatures of the finite tests, as in
\cite[\S8.5]{AbPS}. Thus the additions needed to
generate the product controls are tested on the exact
recentered points. The defects defining general arrows
and the errors of a finite realization only have to
vanish in their indicated limits.

Choose the endpoint splittings consistently and the tensor
frames with these splittings on the path factors.
For every motion \(e:a\to b\) include the original
boundary points \(\xi_e,\eta_e\), their whole lifted
tuple in Lemma~\ref{lem:m-motion} and the two distances
to \(x_a,x_b\). The latter errors tend to zero by the
endpoint frame estimates, the normalization of the
two orientations as in \cite[Lemma~9.5]{AbPS} and
the stability of the deep splitting. In the last
case each addition and its required derivatives at
the initial ramp have size
\(k^{O(1)}\exp(-C_{\rm deep}k/2)\) before basis
changes. Take \(C_{\rm deep}\) sufficiently large
in \cite[Proposition~9.1]{AbPS}. Keep each original
energy test even when two neighboring boundary
values approximate the same point.

Add all tests of Proposition~\ref{prop:m-seed}, the
finite phase nets, all product control permutations
at this \(k\), the swap averages and the cap tests
in Lemma~\ref{lem:m-motion}. These are finite
geometric prescriptions. By \cite[\S H4c]{AbAC} and
\cite[\S11.4]{AbMP} take a common recentering time
and a common starting replica level for the diagram.
Double only centered points in the completion. Product
isometry preserves the normalized distances and sums
of squared speeds in this step. Choose one successful
dyadic level above the resulting thresholds and take
finite representatives at it, with one sufficiently
low old bottom. Pad the disjoint spectator sets on
the same common register. The additional passive
factors cancel in distances. Finite errors may be
taken below \(k^{-20}\) for energies in squared
signal units and \(1/k\) for signal distances, and
smaller for each net when needed. The number of
geometric tests affects only the threshold and this
last precision. Form the replica-dependent gates
at the chosen level.

In symbols, if \(\mathcal J_k\) is the unbounded set
of successful replica numbers and \(j_0\) the outer
stage, choose
\[
 n_*(k,j_0)\in \mathcal J_k\cap
          [n_{\min}(k,j_0),\infty),\qquad j_0\le m(k).
\]
The lower threshold includes all the phase nets at
that stage. A stage contains the tests of all earlier
stages with the current accuracy. The same \(n_*(k,j_0)\)
serves every occurrence within the stage. Limits of
the estimates below are taken with \(j_0\) fixed, first
in \(B_{\rm cl}\) and then in \(k\), keeping the same
grids and geometrical points across the stages. Setting
\(j_0=m(k)\) in these estimates would require extra
uniformity in geometric complexity which we do not use.

\paragraph{4. Approximation of those same operands.}
In the common realization let \(\widehat T_e\) denote
a gate with its local scalar mean removed. Extend by
the identity on all earlier modes, and include the
new mode at the origin in the two boundary points.
For any approximate input \(y\) one has
\[
 \begin{split}
 d(\widehat T_e y,x_b)
 &\le d(y,x_a)+d(x_a,\xi_e)\\
 &\quad + d(\widehat T_e\xi_e,\eta_e)+d(\eta_e,x_b).
 \end{split}
\]
The third term uses Lemma~\ref{lem:m-motion} on the
unmodified boundary tuple. In particular we have no
need of a stability estimate for the energy of a
tuple with \(y\) substituted in it. Starting with
Proposition~\ref{prop:m-seed}, iterate this inequality
and use the product isometry and convexity. For any
prescribed \(\zeta>0\) distribute the tolerances
\(\zeta_a\) so that \(\sum_a\zeta_a^2<\zeta^2/8\)
over the operands at this stage. Then in the cloud
limit
\[
 \|d(X_a^{\rm ar},x_a)\|_{L^2(w_{\rm c})}
                         \le \zeta_a+o_k(1).
\]
Here only the errors within each expression have
been summed. A product and all its controlled transforms
use the same approximation error by isometry. In
particular there is no sum over the group or over
phase-net points. The determinant bounds allow use
of either centered or uncentered versions in the
limiting comparisons.

By the squared-error bound the union of the geometric
failures has angular measure at most \(1/8+o(1)\)
at this fixed stage. The private angular law is
uniform on the common covering circle. Thus, at each
successful cloud index, at least
\(7/8-1/m(k)-o(1)\) of that circle satisfies both
tolerances. Choose any point of this intersection. Take the limit
of these angles on the compact cover along the same
ultrafilter. Proposition~\ref{prop:m-seed} identifies
the operands along the varying angles with the
operands at the limiting angle. All subsequent gates
preserve distances and use parameters independent
of the private angle. We may take the geometric tolerances to be closed
inequalities and thus retain them at the limit point.
The arithmetic inequalities are taken
along the successful evaluations themselves.

\paragraph{5. Measurements and support.}
We have now checked both approximation hypotheses
of \cite[Proposition~8.6]{AbPS} for the prescribed
expressions. Apply it with the row comparisons of
\cite[Theorem~8.1]{AbPS}, using
Lemma~\ref{lem:m-control} for the enlarged success
condition. More explicitly, fix the outer stage, pass
to the limit in \(k\) using the arbitrarily fine
row comparisons on these operands, and only afterwards
improve the stage accuracy and enlarge the recentering
interval. The geometric error on each fixed product
then tends to zero. This order avoids requiring
a uniform geometric tail estimate for a growing
number of factors. The base-point distances are bounded
by comparison with the full anchors.

In this step compare the same operand in two disjoint
placements of all its modes and auxiliary slots, with
the other slots at the origin. At infinity this costs
at most twice its approximation error. The bound
passes to the receiver. Thus the resulting point in
the pointed limit is fixed under exchanging its
auxiliaries with arbitrarily many empty slots. The
support argument in \cite[Proposition~8.6]{AbPS}
places it on the named wires alone. In particular
independent preparations give the indicated products
there. We have made no finite-level factorization
assumption at \(p\).

The good sets of Lemma~\ref{lem:m-control} yield the
two joint controls, and the prescribed self-shears
and arrow comparisons pass directly. Now apply
\cite[Proposition~7.8]{AbPS}. For the two opposite
full Busemann functions the sum is nonnegative at
a receiver and zero at infinity. Since each value
is bounded above by the corresponding value at
infinity, both agree. For each subgroup use the
positive reading at every fixed integer time first.
The finite-time error is bounded by the squared
distance to the base divided by twice the time,
so the time can tend to infinity last. The sign in
the restriction formula gives a lower bound on
the arc and equality on the common calculations.
This includes exactly the systems with witnesses,
the interval differences and the scalar tests listed
above. It makes no assertion of equality on the
enlarged arc kernel.

The changes of markings proved above identify the
unguarded preparations at a receiver on their entire
registers before passage to metric limits. Indeed they
start with the same arithmetic expressions and placements,
the error substitutions give the same values, and both
ramp endpoints have \(|m|_p<1\) for every monomial.
The interior marking changes cancel, and the terminal
permutation transports the reading partition.
The candidate and the complex embedding were single
choices for all requests. With the three-flag calculation
and the simultaneous frames above, this proves M1 and
M2. In applying \eqref{size:flags}, an input diagonal
between different displacements is only a subgroup
reading. No equality of their displaced flags or
small-height claim on a full marking change is used.

\paragraph{6. Exact vertical kernels on the arc.}
We spell out the application of
\cite[Corollary~7.9 and Proposition~10.4]{AbPS}, as
the distinction between equality of sizes and use of
one representative is important here. Let \(\mathcal I_0\)
and \(\mathcal O_0\) be the deep split objects and
let \(\mathcal I,\mathcal O,\mathcal E\) denote the
final input, output and extension. The common marker
lists and the indices of the lift basis give
\[
 |\mathcal I_0|=|\mathcal I|,\qquad
 |\mathcal O_0|=|\mathcal O|,\qquad
 |\mathcal E|=|\mathcal I|+|\mathcal O|.
\]
The two output objects need not have identical
flags. The output insertion and input projection
are arrows, since the lift basis induces exactly the
output and quotient flags and markers. These facts
remain true after tensoring with the path basis.

For the three pairs in step 1 use a single copy of the
formula for \(S\) with the same auxiliary positions and
a single reading \(R\) at the chosen time. More precisely,
\(S\) is a product of the input and output preparations
at the initial ramp, with their separate logarithmic
transports on disjoint modes as in
\cite[proof of Proposition~10.4]{AbPS}. Only the unused
mode of the final gate is added, at the origin. A new
preparation of the same limiting length would not control
the error in the following inequality. At the receiver, with
\(T=T_{\rm end}\), isometry gives
\[
             |d(\widehat T S,R)-d(S,R)|
                         \le d(\widehat T R,R).
\]
The right side tends to zero by the constant-field
test in Lemma~\ref{lem:m-motion} and step 5.
This estimate holds before knowing that \(S\)
splits at the receiver. After the support step the
split product has zero-input restriction of size
\(|\mathcal O_0|\). Thus the extension has that
same restriction size. The restriction contains
\(\mathcal O\) by the arrow, so they are equal by
strict increase of size. Subtraction now gives the
whole \(\mathcal I\) as input image. Pure log
transports with invariant wire restrictions use
the identical argument. This conclusion concerns
the ambient extension. It gives no exact size for
a general vector row with output set to zero.

For several outputs on one input, the joint extension
maps into the fiber product of the separate ones.
The two sizes are the input size plus the sum of the
vertical sizes, giving equality. Conversely for several
inputs on one output the separate extensions map by
insertion and addition to the joint extension. Their
sum projects onto every input jointly, with the common
vertical object, and so equals the joint extension.
These maps on the uncorrected codes are flag arrows
in the lift bases. Pulling back to equal or opposite
inputs therefore gives the ordinary sum and difference
rules of \cite[\S12.1]{AbPS}. Equality of the maps
of two different codes with equal jets is deduced
only after the rank calculation, by testing their
difference.

\paragraph{7. Guard and shared output.}
Let \(D=M+Q_{\rm cl}\) in this paragraph and
\(\tau_0=2\pi i\). Use \cite[Lemma~12.4]{AbPS}
on the independent guard variable \(g\). For
\(c=\tau_0^{-1}\log(1+g)\), the vector \(T^{Q_{\rm cl}}\)
has centered constant coefficient \(c^{Q_{\rm cl}}\).
Replacing the centered constant by it costs at most
\(k^{O(1)}\exp(O(Q_{\rm cl} k^{a_{\rm sc}}H_k))\)
in both directions. The three indices are \(M,M,D\),
putting \(c=0\) on the last factor. The allowance of
subpower factors in \cite[Proposition~9.1]{AbPS} is
needed for the middle bound. Common~2 preserves the
size of this guard \(U_g\). Each degree \(j\) clock
monomial with offset \(D-j\) has its marker, and
satisfies the indicated steps, using zero clock
logarithms on the last factor. The simultaneous
equations for these coordinates are a graph over
the guard. Their size can only increase on the arc
while the projection is injective into \(U_g\).
It is therefore onto. This establishes the maps on
the entire guard without assuming exactness for an
arc restriction.

For the unit use the same code and multiplier \(A_k\)
in every occurrence. With just the ramp and the digit
base in the output, zero output restricts the product
to a line. Its active constant coefficient detects
\(\tau_0^{-D}A_k u\) up to sign, with inverse cost
\(\exp(O(k^{s_{\rm sc}}))\). Replace the degree-zero
output vector by this line generator. On the other
two factors use the split diagonal and guard bases
just described. The only index loss from \(U_g\)
is \(M\) on the first factor. This Common~2
calculation gives rank \(2\eta M\).

Now omit the guard and compare the two unpulled
extensions on the full scalar input. With the same
degree cutoff, centered monomials in the two chosen
logs give a simultaneous basis for the small output
inside the large one. The inclusion of extensions
with the identical unit code respects the markings,
since the other translations fix these monomials.
By Common~1 the inclusions and the output restriction
size are preserved, whence \(O|_{\Gamma'}=O'\) on
the smaller output lattice \(\Gamma'\). Only now,
at the receiver, pull both columns back to \(U_g\).
The small column is contained in the restriction of
the large one to the smaller wires. This restriction
has vertical kernel \(O'\) and projects into \(U_g\),
so its size is at most \(|O'|+|U_g|\), attained by
the small column. Equality and then restriction
to zero output give the same unit kernel. Thus the
use of \cite[Proposition~12.5]{AbPS} requires no
two-sided test involving both \(g\) and the candidate.

\paragraph{8. Correction precedes every restriction.}
These arrows and representatives were built on actual
codes. To compute flags at infinity, make the following
replacements on the ambient objects. In every ordinary
input replace the centered polynomial of the lift by
the desired jets through its order minus one. On path
blocks make this change before imposing any of the
diagonals. The common multiplier includes the ramp,
with its whole jet as in the simultaneous-frame
calculation. For a degree \(j\) clock term the order
is \(D-j\), and the extra \(j\) normalized log factors
give total constant \(\tau_0^{-D}\) on every term.
The required correction for the guard is on the
\emph{sum} on the designated diagonal. Include a
degree-zero clock block even when its coefficient is
zero. In its scalar lift of offset \(D\) correct
exactly that sum through orders \(<M\), component
by component, retaining all higher terms. This is
an ambient change, before restricting to the
diagonal. The guard has no active input above
step \(M\).

In a basis \(P\) adapted to a step, the size of the
change in its span is controlled by
\(\|\Delta P^{-1}\|\) when \(P\) is changed to
\(P+\Delta\) with this quantity small. The endpoint
and centered coordinate losses are \(\exp(o(k))\)
at fixed orders. The bounds of the coding calculation,
the deep choice and the arc error bound of step 2
therefore give the required \(\exp(-Ck)\) accuracy
for the first factor. On the other two factors
the extension entries are
\(\exp(-k^{s_{\rm sc}}+o(k^{s_{\rm sc}}))\)
and can be omitted. Apply
\cite[Proposition~9.1 and Lemma~12.1]{AbPS} before
taking zero outputs or any other restriction.
This computes the same objects with the same
arithmetic representatives, coordinate equations
and output lattices. In particular the independent
jets, the upper bound for ranks (using induced
flags), and the exact scalar calculations used in
Section~8 are available. This proves M3.

The argument proves all three requirements without
using the projected estimates, the addition of the
interval images, or the contradiction below. Applications
to other finite families repeat the selection with
the additions specified in their sections.
\end{proof}

\section{The contradiction for abelian varieties}

Apply Theorem~\ref{thm:m-real} to the fixed orders below.
In particular the common and arc measurements used in
Sections~8--10 are on the same family.

Substituting \eqref{ab:upper} and \eqref{ab:lower} in
\eqref{ab:sum} and canceling the common band terms gives
\[
                   \eta R_0\le
                      2d+\eta C_1 R_0^{2h}/q .
\]
The constants and the positive lower bound on \(\eta\)
precede the choice of \(R_0,d\). Take
\(d=\lfloor R_0^{1-1/(4b_0)}\rfloor\).
For \(1\le h\le b_0\),
\[
       \frac{R_0^{2h}}{\binom{d+2h}{2h}}
            \ll_{b_0} (R_0/d)^{2h}=O_{b_0}(R_0^{1/2}).
\]
The right side of the preceding comparison is \(o(R_0)\),
a contradiction for any sufficiently large initial choice of
\(R_0\). This proves Theorem~\ref{ab:thm} under its stated assumptions.
\hfill\(\square\)

\section{Split semi-abelian groups}\label{ab:split}

The preceding argument also allows arbitrary simultaneous
multiplicative logarithms on the unit group. We give the
details since the fields for the two Kummer calculations
cannot be treated as independent.

\begin{theorem}[Split version]\label{ab:splitthm}
Assume the external approximation and comparison results
of Theorem~\ref{ab:thm}, and the toric results of
\cite{AbPS} specified below.
Let \(T_0=\AbG_m^t\) and \(S=A\times T_0\), with vector extension
\(S^\natural=A^\natural\times T_0\). Suppose
\((P,y)\in S(\AbC_p)\) generates a dense cyclic subgroup and
\(|y_i|_p=1\) for \(1\le i\le t\). For \(R\in A^\natural(\AbC_p)\)
over \(P\), put \(Z=\log_{A^\natural}R\), \(z=\log_p y\).
The \(2g+t\) entries of
\[
            (R^*\omega-dZ,\ dy/y-dz)
\]
are independent in \(\Omega^1_{\AbC_p/\overline{\AbQ}}\). In particular,
\[
 \begin{split}
  \Abtr_{\overline{\AbQ}}\overline{\AbQ}(R,y,Z,z)&\ge2g+t,\\
  \Abtr_{\overline{\AbQ}}\overline{\AbQ}(P,y,\log_A P,z)&\ge g+t .
 \end{split}
\]
The unit-group logarithm is defined by division from the power
series at one. For algebraic \(R,y\) all \(2g+t\) logarithm
coordinates are algebraically independent.
\end{theorem}

\begin{proof}
The case of a torus alone follows from
\cite[Theorems~A and 2.3]{AbPS} by fixed powering into its
exponential disk. Equivalently the proof below works when
the abelian component is absent, with the toric Kummer
estimate alone. Suppose \(g>0\). We describe the changes
in order.

\emph{Differentials.}
Connected algebraic subgroups of \(A\times T_0\) are products
of an abelian subvariety and a subtorus. For example the
affine and proper factors admit no common positive-dimensional
algebraic group quotient, and the same conclusion for connected
subgroups follows by passage to the two projections modulo
the respective kernels. In Lemma~\ref{ab:alb} suppose a
constant linear combination of the abelian and logarithmic
forms is exact at the generic point of a smooth projective
model. At each prime divisor the abelian summands have zero
residue. Indeed the map to \(A\) extends over the generic
point, a regular local lift to the vector extension exists,
and the other lift differs by a vector of rational functions
whose derivatives have zero residues. Thus the toric row
annihilates every vector of orders of the \(y_i\) at prime
divisors. Their rational span is the cocharacter space of
the torus generated by quotients of points of the image.
An integral row killing all these order vectors gives a
rational function with zero divisor, hence a constant.
Consequently the toric part of the relation is itself the
zero differential, by linear combination of those integral
rows. Lemma~\ref{ab:alb} applies to the abelian part.
This supplies the required common subspace for the constant
relations. Minimize \(2g+t\) under passage to proper connected
quotients. The coefficient-field argument, the simple-zero
reduction and the exclusion of formal lines now apply with
\(d(P,y)\ne0\) in the contact test. Each unit has torsion
residue and fixed powering puts all of them in the small
convergence disk. This is the only local restriction on the
multiplicative coordinates.

\emph{Sheets and geometry.}
Adjoin \(t\) affine curves with coordinate \(T_i\) mapping
to the respective multiplicative factor by \(T_i\mapsto
1+c_iT_i\), with \(c_i\) a fixed nonzero rational integer
of sufficiently small \(p\)-adic norm. Delete the zero of
this function and infinity, and take the two additional
punctures separately and outside the split disk, exactly as
above. Use the first letter \(d\log(1+c_iT_i)\) and complete
to a regular de Rham basis. The maps are \'etale near zero,
and the one-dimensional invariant pullback is injective on
cohomology. For the auxiliary word expansions the primitive
is the ordinary logarithm series. The scalar coding and
the endpoint construction are therefore unchanged. Include
\(y_i^{\pm1}\) in the affine sheet coordinates to make them
units on the cover. Fixed powering, the independent terminal
variables, and interpolation use the same order of choices.

Write the connected cyclic closure on the cover as
\(H\times T'\) with \(\dim H=h\), \(\dim T'=t'\). The abelian
lattice and Kummer results allow \(H=0\), with the abelian
terms then absent. For the torus apply
\cite[Lemma~6.3]{AbPS}. Its hypotheses hold by the subpower
graph degree and the same small specialization used in
Lemma~\ref{ab:lattice}. The characters whose values are torsion
have a basis of subpower size. Their values are one, by the
distinguished torsion-free small neighborhood. For each such
row \(r\) the linear equation \(rz=0\) holds on the sheet
by \cite[Proposition~6.1(ii)]{AbPS}, since the logarithm of
\(y^r\) is zero and the approximation has the prescribed
precision. These are the toric analogues of
\eqref{ab:fidentity}. Ordinary complex branches of the
logarithms in \(T'\) are obtained using the completed integral
bases. Their imaginary parts have subpower size, by shifting
the principal branches by integral multiples of \(2\pi i\).
Equivalently one chooses the imaginary part in a fundamental
parallelepiped of the subtorus. Their real parts are bounded
by the log moduli of the given coordinates. This latter bound
is \(O(k^{\alpha+10a_++o(1)})\) on the retained embeddings
and the marker drop for such a coordinate is one, so its
scaled norm is bounded. Differences between reference paths
and the chosen bounded-winding paths have integral torus
coordinates of subpower size.

\emph{Simultaneous translations.}
The toric estimate just cited gives
\(\ell^{o(\log k)}T_\ell T'\) over \(F(\mu_{\ell^\infty})\).
We need this estimate after passing to all abelian torsion.
By the Weil pairing for a fixed polarization,
\(F(\mu_{\ell^\infty})\subset F(B[\ell^\infty])\).
Put \(t_0=\lceil\log_\ell [E_0:E_{\rm f}]\rceil\) and let
\(\lambda_0=\lambda^{\ell^{t_0}}\)
denote the scalar from the proof of
Proposition~\ref{ab:kummer}. Choose an automorphism \(\sigma\)
over \(F\) inducing that scalar on \(T_\ell B\). Its action
on \(\AbZ_\ell(1)\) is \(\lambda_0^2\). If \(\tau\) acts
trivially on \(\mu_{\ell^\infty}\) with toric translation
\(u\), the commutator \(\sigma\tau\sigma^{-1}\tau^{-1}\)
fixes \(B[\ell^\infty]\) and has toric translation
\((\lambda_0^2-1)u\). The factor has valuation \(o(\log k)\).
This proves the required toric projection estimate over the
larger field.

The common Kummer image over \(F(B[\ell^\infty])\) is an
additive closed \(\AbZ_\ell\)-submodule stable under
\((x,y)\mapsto(\lambda_0x,\lambda_0^2y)\). Subtracting the
two scalar multiples of \((x,y)\) separately shows that it
contains the product of its two projections multiplied by
\(\lambda_0^2-\lambda_0\). This last factor also has
subpower inverse \(\ell\)-adic norm. Thus the joint index
bound holds, with no independence hypothesis on the two
division fields. Use bases and division points of both
groups on the same finite marking torsor. The product of the
two full subpower translation groups is stable under the two
linear changes of marking, as required for the sheet permutations.

\emph{Counting.}
Use total degree at most \(d\) in the symmetric path algebra
of \(B\times T_0\). The torus letters have weight \(-2\)
and Hodge index \(-1\), and the abelian letters are unchanged.
In particular the marker range on the target is still contained
in \([m_{\rm in}-d,m_{\rm in}]\), the last \(d\) Hodge steps
still suffice for the dormant loss, and \eqref{ab:Ksurj}
holds for the total hidden count. The supported loop tests
work in each new factor. The restriction on the common
retained coordinate has dimension
\(q=\binom{d+u}{u}\) with \(u=2h+t'\), and the contact
estimate is \(C(m+1)^{u-1}\), where \(u\ge1\).
To apply Theorem~\ref{thm:m-real}, use these additional
affine lines with the same fixed two ordinary source points
per line. The new letters are visible and their residues
lower weight by two. The regular primitives have just the
ordinary integral denominator per integration. In the
simultaneous frames for the restricted target, the toric
lattice basis, bounded branch changes and scaled real
parts have the bounds proved above. The resulting
translations lie in the logarithm space of \(T'\), so
they preserve the indicated subspace there. The product
marking torsor supplies the required marginals. The
sampling and realization are done once for this enlarged
list. The interval comparison gives
\[
              \eta R_0\le2d+\eta C_1 R_0^u/q.
\]
Taking \(d=\lfloor R_0^{1-1/(2(2b_0+t))}\rfloor\) gives
the contradiction uniformly in \(u\). The ordinary logarithm
inequality follows by projection of the differential, as in
Corollary~\ref{ab:ordinary}.
\end{proof}

\section{A coefficient field of short-path values}\label{ab:relative}

\subsection{Numerical short paths and the exact extra input}

For a finite nonempty set \(\Sigma\subset\overline{\Q}^{\,\times}\)
and \(x\in\overline{\Q}^{\,\times}\) satisfying
\(|x|_p<\min_{b\in\Sigma}|b|_p\), use the alphabet
\(\{0\}\cup\Sigma\). Let \(I_{\varnothing}=1\). For each word
whose rightmost letter is nonzero put
\[
       I_{bw}(T)=\int_0^T I_w(z)\frac{dz}{z-b}.
\]
The rightmost form is integrated first, always with zero initial
constant for nonempty words. An integration at \(b=0\) has a
regular integrand, since \(I_w(0)=0\) in that case. Expanding
geometric series and using \(|1/j|_p\le j\) gives, in degree \(j>0\)
and length \(l\), a bound \(j^l(\min |b|_p)^{-j}\) with the
minimum over \(\Sigma\). Thus the values at \(x\) converge.
Let \(k_{\rm sh}\) be the algebraic closure inside \(\C_p\)
of the field generated over \(\overline{\Q}\) by these values for
all such data. No identification with a full motivic period field
is needed. For instance \(I_b(x)=\log_p(1-x/b)\).
Every algebraic scalar logarithm with \(\log_p p=0\)
belongs to \(k_{\rm sh}\), since one can remove its rational
valuation by a power of \(p\) and raise the unit to an integral
power close to one.

For clarity we state separately the amount of orbit growth used
in the relative argument. Normalize a finite list as below and take
its coordinates \(C_*\) through length \(n_0\), with the empty
coordinate fixed to one. Let \(n\) be their actual transcendence
degree over the algebraic numbers. For \(d\ge1\) let \(V_2(d)\)
be the dual of the space of products of retained word functions,
each of length at most \(n_0\), of total length at most \(d\).
This is a quotient of the path module of length \(d\) by shuffle.
Its integral realizations use saturated lattices. Let \(v_2(d)\)
denote the local \'etale path from the tangent at zero at auxiliary
prime \(\ell\), after quotienting by initial inertia. In a punctured
disk this is continuation using compatible prime-to-\(p\) roots of
the endpoint. The choices differ by initial inertia, which is
killed in the quotient. Use the same definition for a product
with the additional ordinary Kummer factors in Section~17, assigning
their retained coordinates degree one.

\begin{hypothesis}[Short-path orbit bound]\label{hyp:short}
For each such fixed list and each fixed finite extension \(E\)
of its field of definition, the span of all translates of \(v_2(d)\)
under the absolute Galois group of \(E\) has dimension
\(q_2(d)\gg d^n\) over \(\Q_\ell\). The implied constant may
depend on the list and \(E\), but is independent of \(d\).
We denote this assertion by \(\shp\).
\end{hypothesis}

\paragraph{A sufficient comparison for \(\shp\).}
The short path objects and composition operations are those of
\cite[\S4]{DG}. In the graded de Rham realization let \(\mathcal O\)
be the closure of the orbit of the empty vector under the unipotent
motivic group, in the coordinates through \(n_0\). Suppose
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \(C_*\in\mathcal O(\C_p)\), and
\item the \'etale translates of \(v_2(d)\) span at least the
dimension of the span of the degree-\(\le d\) evaluation vectors
on \(\mathcal O\).
\end{enumerate}
Choose \(n\) of the actual numerical coordinates algebraically
independent. Their monomials of ordinary degree at most
\(\lfloor d/n_0\rfloor\) are independent as functions on
\(\mathcal O\), by evaluation at \(C_*\). Hence
\(q_2(d)\ge\binom{\lfloor d/n_0\rfloor+n}{n}\).
This reasoning requires no assertion that every numerical
relation is a motivic one.

Here is a useful simplification of (b). Under Zariski
density of the global image in the group of the indicated mixed
Tate representation, the orbit span of \emph{any} vector of
augmentation one contains the span of the motivic orbit of
the empty vector, after identifying the fibre functors. Indeed,
extend scalars to an algebraically closed field and identify
the \'etale fibre with the graded fibre, preserving augmentation.
The span of the translates is a subrepresentation by density.
It is stable under the grading torus. Its degree-zero projection
therefore belongs to the span and equals the empty vector, as
the degree-zero space has dimension one. Acting on this vector
gives the required inclusion. Dimensions of these algebraic
spans are unchanged on extending scalars. Finite-index
restriction is addressed below. This deduction needs no
identification of a particular local Frobenius-fixed vector.

Appendix~\ref{app:annulus} gives the deduction of (a) and (b)
from specified external realization results, including an
annulus computation for colliding punctures. The theorem below
needs only \(\shp\), and is independent of that route to it.
This separation is useful because the proof of \(\shp\)
concerns a fixed finite mixed Tate system. It does not
provide the simultaneous measurement of moving path systems.

\begin{theorem}[Conditional relative version]\label{ab:relthm}
Assume \(\shp\), the external inputs of Theorem~\ref{ab:thm}
and the approximation input of Section~3 with the selection
described below.
For \(A,P,R,Z\) as in Theorem~\ref{ab:thm}, the \(2g\) entries
of \(R^*\omega-dZ\) are independent in
\(\Omega^1_{\AbC_p/k_{\rm sh}}\). Consequently
\[
       \Abtr_{k_{\rm sh}}k_{\rm sh}(R,Z)\ge2g,\qquad
       \Abtr_{k_{\rm sh}}k_{\rm sh}(P,\log_A P)\ge g.
\]
In particular the simultaneous logarithms of an algebraic lift
of a point generating a dense cyclic subgroup are algebraically
independent over \(k_{\rm sh}\).
\end{theorem}

We will use an additional selection observation. Its role is
to ensure that a moving tangent remains available with the
period coordinates held fixed, unless those coordinates already
lose a dimension on the approximating sheet.

\begin{lemma}\label{ab:selection}
Let \(c=(c_1,\ldots,c_n)\) be algebraically independent over
\(\overline{\AbQ}\) in a finite extension of \(\AbQ_p\).
For \(u\) in such an extension, transcendental over
\(\overline{\AbQ}(c)\), at least one of the following alternatives holds.
\begin{enumerate}
\item On an infinite sequence of dyadic \(K\) there exist
nonzero integral polynomials \(D_K\) of subpower degree and
logarithmic height in \(K\) with
\[
                        |D_K(c)|_p\le \exp(-K^{1-o(1)}).
\]
\item On an infinite sequence of dyadic \(K\) the full
tuple \((u,c)\) satisfies \cite[(6.3)]{AbPS}. Thus on every
infinite subsequence, for any sequence of nonzero integral
polynomials \(D_K\) of subpower degree and logarithmic height,
one has \(|D_K(u,c)|_p>\exp(-K^{1-\delta_0})\) eventually
for some \(\delta_0>0\).
\end{enumerate}
In the first case the coordinate selection in
\cite[Proposition~6.1]{AbPS} can be carried out on a subsequence
of those same scales after adding one free coordinate. In the
second case the listed tuple can be taken among the initial
independent coordinates in that method.
\end{lemma}
\begin{proof}
Suppose the first alternative fails. Then \(c\) alone
satisfies the stated lower bound on every infinite subsequence
of the full dyadic sequence. Suppose also that the second
alternative fails. For every fixed \(\epsilon_0>0\) and all
large dyadic \(K\) there exists a nonzero polynomial
\(Q_K(C,T)\) of degree and logarithmic height at most
\(K^{\epsilon_0}\) with
\[
              |Q_K(c,u)|_p\le\exp(-K^{1-\epsilon_0}) .
\]
Otherwise take the infinite good scales for that fixed
\(\epsilon_0\). Choosing \(\epsilon_0\) decreasing sufficiently
slowly gives these approximants on \emph{all} large dyadic
scales with subpower complexity. We may take a primitive
irreducible factor with accuracy \(\exp(-K^{1-o(1)})\), by
the height inequality \cite[(6.4)]{AbPS} and the bound on
the number of factors. Its \(T\)-degree is positive for
all large \(K\).

If two consecutive factors for \(K,2K\) are relatively
prime over \(\AbQ(C)\), their nonzero resultant in \(C\)
has subpower degree and logarithmic height by the Sylvester
determinant. Its value at \(c\) is at most
\(\exp(-K^{1-o(1)})\). Indeed the polynomial cofactors in
the resultant identity also have subpower complexity, and
their evaluations at \(c,u\) cost at most
\(\exp(K^{o(1)})\) in the local norm. Infinitely many such
pairs would give the first alternative. Thus the primitive
irreducible polynomials are eventually the same up to sign.
Their values tend to zero, contradicting transcendence of
\(u\) over the field generated by \(c\).

For the first alternative we may append a dummy coordinate
\(u_0\in\AbZ_p\) satisfying the one-variable initial estimate
of \cite[\S6.1]{AbPS} for every sufficiently large dyadic
\(K\). Indeed each violation for a nonzero integral polynomial
of degree and log coefficient size at most \(K^{1/8}\)
forces distance at most \(\exp(-K^{3/4}/2)\) from one of its
roots. The leading coefficient has valuation cost at most
\(K^{1/8}\). There are at most \(\exp(O(K^{1/4}))\) such
polynomials, so the measure of the union of the exceptional
sets is summable. The assertion follows by Borel--Cantelli.
Take a product of the original variety with a free affine
line for this coordinate. The argument in \cite[\S6.1]{AbPS}
now starts on the specified subsequence. In the second
alternative start its coordinate selection with all of
\((u,c)\), which already satisfy (6.3). Adding or omitting
further coordinates, the resultant estimates, and the
construction of the analytic section require only (6.3)
for the retained coordinates. The estimates in
\cite[\S\S6.2--6.4]{AbPS} concern that final independent
tuple and its subtuples, so they are unchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ab:relthm}]
Assume a dependence and choose a counterexample of minimum
dimension. Apply the differential reduction of
Lemmas~\ref{ab:alb}--\ref{ab:contact} over \(k_{\rm sh}\).
The coefficient-field argument works over this algebraically
closed field, and every finite subset of it is contained
in a finite extension of \(\AbQ_p\), by convergence of the
series over the corresponding number-field completions.
Thus the simple-zero argument again gives all numerical data
over a finite local field. The rank and relative dimension
are \(r<2g\).

\emph{One numerical locus.}
The ideal of the relative locus and all the data used to
express its equations descend to the algebraic closure of
the field generated by a finite list of short values.
Enlarge the list so that if \(P\) is algebraic over \(k_{\rm sh}\), its coordinates are algebraic over that field.

Use one line for all these coordinates, as in
\cite[\S2]{ChenMT}. Choose a finite Galois field \(K\) over
\(\Q\) containing all algebraic data and whose chosen completion
contains the given finite local field. This is possible by
Krasner approximation followed by a Galois closure. At its
chosen prime \(\mathfrak q\mid p\), each ratio \(b/x\) of
puncture to endpoint has order at most \(-1\) in the integral
normalization. Choose a primitive \(\pi\in K\) by weak
approximation with order one at \(\mathfrak q\), and order
negative enough at every other \(\mathfrak r\mid p\) that
\(\ord_{\mathfrak r}(\pi b/x)\le0\) for the whole list.
A perturbation by a sufficiently small rational multiple of
a primitive element avoids the finitely many proper intermediate
fields. Take \(T_*=\pi/d_0\), where the positive integer \(d_0\)
prime to \(p\) clears all inverse denominators away from \(p\)
for \(\pi\) and \(\pi b/x\). Scale each original coordinate
\(z\) to \(T=T_*z/x\). Delete the union of the conjugates of
the nonzero \(T_*b/x\), calling this set \(\Sigma\). It has
integral inverses. The scaled words have unchanged values
by substitution. The resulting common line is
\(X_2=\G_m\setminus\Sigma\). The primitive integral minimal
polynomial \(G_0\) of \(T_*\) has signed constant term a power
of \(p\), since \(T_*^{-1}\) is integral away from \(p\).
The interior roots are exactly the local conjugates and all
other roots are exterior, by the orders at primes above \(p\).

Let \(C_*\) contain all retained coordinates through a fixed
length \(n_0\) on that line. In algebraic coordinates take
\(\mathcal Y=\operatorname{loc}_{\overline{\Q}}C_*\).
Use \(n=\dim\mathcal Y\) coordinates forming a transcendence
basis \(c\). The projection is \'etale on an open containing
the generic point \(C_*\). We can ensure \(n>0\) by adding
a nonzero short logarithm of an algebraic unit sufficiently
near one, using \cite[Theorem~A]{AbPS}. The absolute locus
of \((P,Z,C_*)\) has dimension \(r+n\) because the equations of
the relative locus descend to the algebraic closure of the
field of this finite list, and extending that field to
\(k_{\rm sh}\) does not change their dimension.

The polynomial \(G_0\) replaces \(g_0\) in the interpolation.
Use its monic interior factor in \(\AbZ_p[T]\) in the local
jet algebra. Its reduction is a power of \(T\) and its root
generates the chosen local field, so the same digit argument
applies. We need only the local factor for choosing the
integral digits. In the scalar quotient use the full rational
integer polynomial \(G(t)=G_0(t^{b_1})\). At \(p\) the reciprocal
of each exterior factor normalized to constant one is integral.
The fixed scalar in the factorization costs only a fixed
valuation. Thus division at interior roots followed by this
integral reciprocal preserves the finite estimates above,
including the small errors in the sheet equations. We do
not evaluate any series at exterior roots.

\emph{The relative contact bound.}
Adjoin \(C_*\), in separate affine coordinates \(C\), to the
algebraic tuple on the sheet. Work with its absolute locus over
\(\overline{\AbQ}\) and the same \'etale pullback to the curves
as before. Before that pullback the absolute locus of
\((P,Z,C_*)\) has dimension \(r+n\).
The formal map
\[
             (\Phi_b,\ c-c(b))
\]
is an immersion on a dense open containing the numerical
point. Indeed in the relative tangent kernel \(dc=0\) one
has the relative immersion from Lemma~\ref{ab:simple}, since
the finite algebraic extension for the remaining coefficients
is separable. On a line whose \(c\)-components are constant
the local lift has constant \(C\), by the chosen \'etale
projection. The exclusion of formal lines from the proof
of Lemma~\ref{ab:contact} therefore applies to directions
with \(dc=0\) moving \(P\). Repeat the Noetherian argument
on the relative tangent vectors \(dc=0\), now for the full
absolute formal map. For any space \(L_H\) containing the
first component of such a tangent, restriction of the image
to \(L_H\oplus\AbA^n\) has jet bound
\(O((m+1)^{2h+n-1})\) in the same way. This is a bound on
the full intersection including the \(c\)-directions, since
one defining formal equation has bounded nonzero initial
order already on the specified line.

For \(P\) transcendental over \(k_{\rm sh}\), use
Lemma~\ref{ab:selection} with a coordinate \(u\) of \(P\)
transcendental over that field. In the first alternative
\cite[Proposition~6.1(ii)]{AbPS} forces \(D_K(c)=0\) identically
on the sheet, by the proximity to the numerical point.
Thus the projection of the sheet to \(\mathcal Y\) has
dimension \(n'<n\). Choose the candidate over the smooth
locus of the closure of that image, as allowed by
\cite[Proposition~6.1(iii)]{AbPS}. The jets of the coordinate
functions now factor through the product of \(L_H\) and
this smooth image, so the bound
\(O((m+1)^{2h+n-1})\) follows without a tangent assertion.
The order of the possibly large polynomial \(D_K\) has no
effect on the bound. In the second alternative take the
retained independent coordinates \((u,c)\). The tangent
moving \(u\) with the other independent coordinates fixed
has \(dc=0\), giving the relative contact bound above.
If instead \(P\) is algebraic over \(k_{\rm sh}\), append
the free auxiliary coordinate and carry out the original
approximation. A deficient projection to \(\mathcal Y\)
is treated just as before. If it is dominant, the projection
to the absolute locus of \((P,C_*)\) is also dominant,
because this latter irreducible locus has dimension \(n\).
Thus \(H\) contains the original \(P\), so \(H=A\). The
absolute dimension \(r+n<2g+n\) suffices in this case, and
the free coordinate is absent from every moment.
In all cases the estimates precede \(d,R_0\). The abelian
Kummer assertions and \eqref{ab:fidentity} continue to hold
on these sheets, including for \(h=0\) with a trivial abelian
translation factor.

\emph{The additional path system.}

The rational alphabet on the normalized line is \(dT/T\) and
\(T^i\,dT/P(T)\), \(0\le i<\deg P\), where
\(P(T)=\prod_{\alpha\in\Sigma}(1-T/\alpha)\in\Z[T]\).
Indeed the conjugate set is stable, all inverse punctures are
integral, and partial fractions give an invertible change of
basis over the fixed field. At each Taylor order \(j\), the
coefficient denominator of a word of length \(l\) divides
\({\rm lcm}(1,\ldots,j)^l\), by induction on integration.
We use the initial-inertia quotient by right multiples of the
initial loop difference. Its saturated basis can be read in
monomials in the free loop differences. In de Rham coordinates
the removed words are precisely those ending on the right in
\(X_0\), by the residue at zero. The diagonal of a path followed
by tensor truncations realizes the products defining \(V_2(d)\).
It is compatible with the three realizations by path composition
and shuffle \cite[\S4]{DG}. Thus we use the entire quotient
\(V\otimes V_2(d)\), at weight and Hodge cost at most \(2d\).
A smaller \'etale orbit span will enter only through a minor,
as in \S\ref{sec:project}.

For the additional raw factor use the full path space on \(X_2\)
through length \(D\). The initial endpoint is \(v\), displaced
to \(v(1+\beta v)\), and the terminal parameter is
\(T=t^{b_1}\), displaced to \(T(1+\gamma v)\).
Use independent integer multipliers as in Sections~5--6. This factor has no hidden letters.
Move the initial segment from the tangent at zero and take
the quotient by initial inertia. The rightmost
\(\exp(\log v\,X_0)\) acts trivially in the quotient, so the
corresponding \(B_v\) matrix on chosen homogeneous lifts is
regular at zero and triangular with invertible diagonal.
The finite scalar test needs the identity on the full
truncations through degree \(d\) in each factor. In the
argument of Lemma~\ref{ab:scalar} replace the total bound
\(d\) there by \(2d\), increase \(D_{\rm tot}\) to
\((b_0+1)D\), and use the two noncommuting visible letters
of the new factor for the same centralizer test. No sheet
separation is needed on this last factor. For its finite
rank test the \(v\)-coefficients are regular at \(T=0\) in
the displaced word matrices, since a displacement by a unit
changes \(dT/T\) by a regular form in the displacement.
The finite rank test for the actual arc is obtained as follows.
Choose a sufficiently small nonzero \(t_1\) on the analytic
arc, hence \(T=t_1^{b_1}\ne0\). At these exact terminal
coordinates and nonzero small \(v\) the independent
displacements exhaust the holomorphic tests. Some finite
minor is nonzero there as a function of the displacement
multipliers. Its \(v\)-coefficients are polynomials in those
multipliers. Choose an integer tuple nonvanishing for one
coefficient at \(t_1\), and simultaneously for the common
rank tests as in Lemma~\ref{ab:scalar}. That coefficient is
not identically zero on the germ of the actual arc, so its
first nonidentically zero \(v\)-coefficient has finite order
at \(t=0\). This gives the required lower bound at the arc
centers. This argument requires only a fixed analytic arc,
chosen before the displacement list. All other operators
and lifting assertions now apply verbatim with the extended
tensor product, using \eqref{ab:Ksurj} and that the added
factor is entirely visible.

Write \(e(C)\) for the monomial evaluation vector in
\(V_2(d)\), represented on the ambient space by fixed
polynomials, with empty entry one. Let \(D_2(T)\) be the
rational polynomial matrix interpolating the Taylor jets
through \(J_0\) of the horizontal transports from each
conjugate of \(T_*\) to \(T\). The jets are algebraic and
conjugate, so ordinary Hermite interpolation gives this
matrix over \(\AbQ\), preserving augmentation. Replace
\(b(Y)\) by
\[
        b(Y)\otimes D_2(t^{b_1})e(C).
\]
In \eqref{ab:cancel} the second factor after comparison is
now \(\Phi_2(T_*)^{-1} e(C)\) through the required jets.
Its coefficients are fixed linear combinations of
functions of \(C\), so the common jet estimate is the one on
\(\mathcal Y\). No restriction to a smaller motivic subobject
at the common point is needed. In the corresponding
\(b_*\) use the product with the actual regular horizontal
series from the tangent at zero on \(X_2\). Take the
coordinates \(C(t)\) flat at the interior roots, as for the
other coordinates in \(X(t)\). All corrections have the
same high vanishing at these roots, and the fixed-power
denominator estimate for the new terms follows from the rational alphabet above and the division argument in Section~11. Every occurrence in the extra factor
of a fixed power of \(T^{-1}\) from differentiations can be
cleared by a fixed power of \(t\) on the entire corresponding
row. The true primed vector along the graph is again the
flat empty class. Equations \eqref{ab:pformula}--\eqref{ab:auxrow}
and the upper bound \eqref{ab:kernelbound} apply to the single
retained tensor coordinate. In the common positive-step rank
replace \eqref{ab:jetbound} by the bound
\(C(m+1)^{2h+n-1}\) just proved.

\emph{Independence of the two sets of markings.}
Write \(v_2=v_2(d)\) and \(\rho_2\) for the representation on
the saturated lattice \(U_2(d)\) of its orbit span in \(V_2(d)_{\et}\).
By \(\shp\) this span has dimension \(q_2\gg d^n\).
We may pass to a finite auxiliary extension after fixing \(d\)
without changing this dimension. Indeed, after splitting the
punctures the graded action consists of powers of the cyclotomic
character. Its Zariski closure on the grades is a connected torus
or trivial. The kernel on the grades is unipotent and hence
connected in characteristic zero. The full Zariski closure
is connected since its identity component maps onto the
connected graded image, and contains the kernel. Restriction
to a finite-index subgroup preserves the closure and its orbit
span. In particular the constant in the lower bound is taken
before increasing \(d\). Enlarge \(E_{\rm f}\) so that the
image on this lattice is congruent to one modulo \(\ell^2\).
We verify the variable-field index needed for the first
factor after adjoining this fixed representation. Use the
Galois subgroup over \(F(B[\ell^\infty])\).
Its simultaneous image consists of the abelian Kummer
translation \(u\) and a unipotent matrix on \(U_2(d)\),
since the subgroup fixes the cyclotomic character.
The filtration by increase of Tate degree in the second
factor has successive matrix quotients on which conjugation
by an element of cyclotomic character \(\chi\) acts by
\(\chi^j\) at increase \(j>0\). The degrees are taken in
homology convention, so the degree \(j\) constituent is
\(\AbQ_\ell(j)\). This follows from the Tate length grades
after splitting the finite puncture set. The number of these
quotients is fixed. The scalar \(\lambda_0\) on \(T_\ell B\)
from Proposition~\ref{ab:kummer} lifts to an automorphism
\(\sigma\) over \(F\) with cyclotomic character
\(\lambda_0^2\). In the simultaneous image, if \(\tau\)
has second matrix congruent to the identity through degree
\(j-1\), form
\[
        (\sigma\tau\sigma^{-1})\tau^{-\lambda_0^{2j}} .
\]
The notation uses \(\AbZ_\ell\)-powers in the closed
pro-\(\ell\) image of translations and upper unipotent
matrices. Conjugation by \(\sigma\) is well defined there,
and multiplies the first translation by \(\lambda_0\).
Thus the displayed element has second matrix equal to the
identity through degree \(j\), and first translation
\((\lambda_0-\lambda_0^{2j})u\).
The factors have valuations \(o(\log k)\) for fixed \(j\),
by the power formula for an infinite-order scalar congruent
to one modulo \(\ell^2\). Iterating through all degrees shows
that the first Kummer subgroup still contains
\(\ell^{s'_k}T_H\), \(s'_k=o(\log k)\), when the entire second
action is fixed. This proves the required independence even
though the initial fields \(E_0\) vary.

Include the second arithmetic marking modulo \(N\) in the
finite marking torsor. The increase of degree is bounded
by another factor \(k^{C_3\epsilon}\) with fixed \(C_3\).
The pure first translations just obtained, reducing modulo
\(N\), permute its sheets and fix the second marking.
To arrange the different second directions, choose
\(q_2\) automorphisms over \(E_{\rm f}\) with matrices \(A_j\)
such that \(A_j^{-1}v_2\) are independent. Such a choice
exists by the preceding span. The analytic function
\[
           f(z)=\det(A_j^{-z}v_2)_{j=1}^{q_2}
                    \qquad (z\in\AbZ_\ell)
\]
is nonzero at one. Its first nonzero Taylor term at zero
implies valuation \(O(1+u)\) at \(z=\ell^u\) for sufficiently
large \(u\). The subgroup \(\rho_2(\AbGal(\overline{\AbQ}/E_0))\)
has index at most \([E_0:E_{\rm f}]\) in the fixed image.
Thus we can take \(u=o(\log k)\) tending to infinity with
\(A_j^{\ell^u}\) in that subgroup for each \(j\), by the
procyclic argument used earlier. Choose lifts \(\tau_j\)
over \(E_0\).

Sample a Haar automorphism \(\sigma_0\) over \(E_0\), and
for the \(j\)-th second direction prescribe the restriction
of \(\tau_j\sigma_0\) on the finite field of the second
marking, using the chosen embedding into \(\AbC_p\).
For each such restriction choose a uniform starting sheet
above it on the joint marking cover, then take the \(q\)
first translations fixing that second marking. Every sheet
marginal is uniform. Indeed the second marking is a constant
finite Galois datum. All embeddings of this constant field
over \(E_0\) have equal numbers of sheets over the split
base, by the conjugate geometric components. Right
translation in the first factor permutes the sheets above
each such embedding. The inverse-action convention gives
second columns
\[
                 \rho_2(\sigma_0)^{-1} A_j^{-\ell^u}v_2
                                        \pmod N
\]
in the common coordinates. Their determinant has valuation
\(o(\log k)\), uniformly in \(\sigma_0\).
Each group of \(q\) first columns above a fixed second
column satisfies the earlier determinant bound, regardless
of its chosen starting displacement. The determinant of the
tensor columns is the \(q\)-th power of the second determinant
times the product of the \(q_2\) first determinants, up to
sign. Thus the short interval argument applies to the
\(q q_2\) lines. The case \(h=0\) just takes the sole
augmentation column in the first factor.

The sampling proof applies with the enlarged constant in
\(D_1\) and the same \(D_2\), since only the individual
The same selection works with the additional movements.
We detail the changes to the proof of
Theorem~\ref{thm:m-real}, with the orbit bound and the
requests supplied separately as above.

\emph{A punctured endpoint.}
Start the path on \(X_2\) at two distinct ordinary
parameters as in Lemma~\ref{lem:m-end}. The two movements
are made on the full path system. Their final centers are
\[
 x=v(1+\beta v),\qquad
 y=T_*(1+\gamma v)\ \text{ or }\ t^{b_1}(1+\gamma v)
\]
on the common chart and arc respectively for the second
center. First do the terminal edge and then the initial one.
The opposite endpoint stays fixed on each edge, and the
two endpoints of the same edge remain separated from one
another at its start and finish by the choice of the fixed
sources. In the bounded-winding sectors the two endpoint
logarithms have size \(O(k^{s_{\rm sc}})\). A power of a
puncture logarithm costs two units of weight drop. This
gives the same scaled endpoint bounds and hole estimates
as in Lemma~\ref{lem:m-motion}. The disks at moving
punctured endpoints of radius \(\exp(-C_3 k)\) avoid
the puncture.

The length grades are constant, so the level group
has \(\ell\)-power order \(\ell^{O(\nu)}\). Use a
Puiseux parameter at zero and take the compatible
inertia roots before continuation. Since the inverses
of the nonzero punctures are integral, the punctured
disk estimate of \cite[Lemma~H.13]{AbAC} at two and
\cite[Lemma~A.1]{AbPS} at five gives summed slope
\(O(1+\log k)\) and allows the entire punctured open
unit disk at \(p\). The regular group-algebra frame
on the punctured base is meromorphic at the missing
points. Clear its pole at fixed \(k\) first, using
the same estimate for its inverse. For an exponent
\(r\) in the resulting mesh, the divided Taylor term
of order \(i\) in an absolute coordinate at \(x\)
has factor \(\binom ri x^{r-i}\). The denominator
of \(r\) divides a fixed power of \(\ell^\nu\).
The weighted finite log cost of the binomial is
\(O(i(1+\log k))\). At infinity use Cauchy's bound
on a smaller relative disk. Powers of \(1+\beta v\)
and \(1+\gamma v\) are expanded at one. The ordinary
common terminal center before displacement is a fixed
nonzero algebraic number. Thus in the notation of
the coefficient comparison, for either direction,
\[
 \begin{split}
 m_v,m_t&\le O(D_*)+O_k(1),\quad m_{\rm err}=0,\\
 \sum_w n_w b_w&\le C_k+
       O(D_*(1+\log k)+\log(2D_*)),\qquad h_{t,p}=0 .
 \end{split}
\]
There is no inverse power of the difference of centers in
the polynomial translation. With \(\lambda D_*\asymp1\)
the normalized pole charge in the cloud limit is
\(O((k^{s_{\rm sc}}+k^{a_{\rm sc}})/R_*)\), with
\(O(k^{a_{\rm sc}}/R_*)\) at the specialized \(t_*\).
This is a pole bound in \cite[(8.2), (8.4)]{AbPS},
separate from the coefficient slope error to which
one applies the density bound. In the scalar coding,
multiplicative displacement of the endpoint contributes
\(\log(1+\gamma v)\) for the form \(dT/T\).

\emph{Two inertia actions.}
Let \(\gamma_0\) be the local positive loop at zero
and \(\Lambda_D\) the truncated integral group algebra.
In the tangential marking the initial root change acts
on the right. The quotient
\[
                  \Lambda_D/\Lambda_D(\gamma_0-1)
\]
kills every such change, by continuity of the truncated
binomial polynomials on \(\Z_\ell\). It is the quotient
by words ending in the corresponding generator difference
in a free basis. For the retained products first apply
the path diagonal, then the indicated length cuts and
initial quotients and take the joint image. Its dual
has the shuffle products in the statement. This
uses the full specified alphabets and a saturated
quotient. In the regular singular expression at the
initial endpoint, the common inertia exponential
is therefore trivial on this target. The regular
part differs from the identity by \(O(v)\).
In the raw system keep the exponential. It is the
same on all the displaced copies up to the contribution
of \(\log(1+\beta v)\). In the dormant calculation
the latter and the regular displacement cost
\(O(|v|)\) times a fixed power of the log depths.
The common exponential and its inverse are bounded
in scaled coordinates and preserve lengths, augmentation,
the zero target equation and repeated-input diagonals.
At the original tangent the projection is a strict
Hodge epimorphism. In a common zero equation the
fixed terminal change is an invertible change of
the whole target and cancels. Thus the same inverse
tests apply. They use the full target, never a
varying orbit minor as a Hodge subspace.

At \(p\) first embed the common data, choosing roots
of \(T_*\) by raising those of \(t_*\) to the power
\(b_1\). Continue with the binomial roots of all the
displacement units. The angle change at the terminal
endpoint acts on the left. It fixes the local empty
class in the above quotient since
\((\gamma_0-1)1\) is killed. In general it does
\emph{not} fix a nonempty class \(X\), since
\((\gamma_0-1)X\) need not end in \(\gamma_0-1\).
The arc restrictions here require the local empty
line, zero and augmentation. For the interval lines
use the actual marked \(\rho_2(\sigma)^{-1}v_2(d)\)
in the common coordinates. The same terminal change
is used on all copies. Hence these are the needed
readings, with no assertion of trivial terminal
monodromy on the full quotient.

These verifications give the inputs for steps 1--8
of Theorem~\ref{thm:m-real} on the enlarged list.
The tests with the extra paths are in Common~1 or
on the arc. Common~2 is unchanged. Use the full
common image in \eqref{eq:minor} with \(q'=q q_2\)
and \(D'=2d\).
Consequently the projected form of \eqref{ab:upper}--\eqref{ab:sum} gives
\[
       \eta R_0\le 4d+
             \eta C_4\,\frac{R_0^{2h+n}}{q q_2}.
\]
Here one may charge the first \(2d\) active levels at full
rank and the last \(2d\) dormant levels at one per line.
We have \(q q_2\gg d^{2h+n}\), with a constant fixed by
the initial period list. Take
\(d=\lfloor R_0^{1-1/(2(2b_0+n))}\rfloor\).
The ratio term is \(O(R_0^{1/2})\) uniformly for
\(0\le h\le b_0\). The contradiction proves
Theorem~\ref{ab:relthm}.
\end{proof}

\section{Semi-abelian varieties and division orbits}\label{ns:start}

The logarithms of an extension by a torus include integrals of
the third kind. The full \(2g+t\) bound needs a qualification in
this setting. Certain lifts given by the Poincar\'e biextension
satisfy quadratic identities. We give a formulation which takes
this into account even for nonalgebraic points.

The background here includes the work on deficient points of
Jacquinot and Ribet \cite{JR}, Jossen's open-image theorem for
the unipotent part of a 1-motive and his account of deficient
points \cite[Theorem~6.2 and \S8]{AbJos}, and the Ribet section
of \cite[Proposition~3.1]{AbBE}. The description of the unipotent radical by a bracket
and an extra toric component is due to Deligne and Bertolin
\cite[Theorem~0.1 and Corollary~3.10]{BMot}. For the
complex semi-abelian analogues see
\cite[Construction~3.4, Lemma~3.5, Conjectures~4.5 and~4.7]{BPSS}.
Their relative bound uses the field generated by complex
periods of \(G\). The field in Section~17 consists of short
\(p\)-adic path values and their algebraic consequences.
For the complex semi-elliptic conjecture
compare Bertolin \cite{BeSch} and Goel \cite[Theorems~1.1--1.2]{GoEll}.
Long and Le Blanc \cite[Theorem~A and Proposition~5.2]{LL1}
study complex comparison periods of 1-motives under explicit
external hypotheses. Zhang and Yang
\cite[Theorem~1.1 and Corollary~6.1]{ZY} deduce the complex
semi-abelian inequality of \cite[Conjecture~4.5]{BPSS} under
their assumptions (A1)--(A3), including nonsplit extensions.
They count the defining field and the full period matrix of the
1-motive. This gives no lower bound by itself for the smaller
list of numerical \(p\)-adic values here.

The alternating commutator and
its vanishing in skew directions are part of that theory. We
give a direct count for the field with the \emph{graded} torsion
adjoined, and keep track of indices for the varying models.
The field to be used below need not contain all the torsion of
the extension. In particular the action may have a shear.

Let
\[
        1\longrightarrow \AbG_m^t\longrightarrow G
           \longrightarrow A\longrightarrow 0
\]
be defined over \(\overline{\AbQ}\), with \(\dim A=g\). Write
\(G^\natural=G\times_A A^\natural\). This is the universal
vector extension, since the torus has no additive quotient
and its extensions by vector groups split uniquely. Put
\(L_G=\AbLie G^\natural\) and use the invariant \(L_G\)-valued
differential \(\omega_G\) of the identity. We consider points
\(Q\in G(\AbC_p)\) for which a positive multiple lies in a
small logarithm ball. Equivalently they generate a relatively
compact subgroup. Indeed one may shrink the ball arbitrarily
by taking further multiples, and in a sufficiently small ball
the closure of the group generated by one point is a continuous
image of \(\AbZ_p\). Every lift \(R\in G^\natural(\AbC_p)\)
of such a point has a logarithm by division, as in the abelian
case. We take \(Q\) to generate a Zariski dense cyclic subgroup.

Let \(F_0\subset\AbC_p\) be a field finitely generated over
\(\AbQ\) containing the data for \(G,Q\), including the split
torus and a polarization of \(A\). In this section we may use
any auxiliary prime \(\ell\) in the division count. Write
\[
        F_\infty=F_0(A[\ell^\infty],\mu_{\ell^\infty}) .
\]
Choose a compatible sequence \(Q_j\) with \(\ell^j Q_j=Q\)
in an algebraic closure of \(F_0\). Define
\[
   b_\ell(Q)=\lim_{j\to\infty}
       \frac{\log [F_\infty(Q_j):F_\infty]}{j\log\ell}.
\]

\begin{theorem}[Division count]\label{ns:orbit}
The limit exists and is independent of the compatible divisions,
the finitely generated field of definition and the prime \(\ell\).
Writing \(b(Q)\) for this limit, one has
\[
  [F_\infty(Q_j):F_\infty]\asymp
     \ell^{j b(Q)},\qquad b(Q)=2g+t-e ,
\]
where \(e\) is the rank of \eqref{eq:torsionrows} below.
The comparison constants are for fixed data and \(\ell\).
\end{theorem}

\begin{theorem}[Discrepancy and local dimension]\label{ns:thm}
For \(Z=\log_{G^\natural}R\), the rank of \(R^*\omega_G-dZ\)
is at most \(b(Q)\). For algebraic \(R\) the transcendence
degree of \(Z\) is also at most \(b(Q)\).

Assume in addition the external approximation and comparison
inputs of Theorem~\ref{ab:thm} for the fixed data below,
including the connected quotients and fixed isogenous
models used in the reduction. Then
\begin{align*}
 \operatorname{rank}_{\AbC_p}(R^*\omega_G-dZ)
             &= b(Q),\\
 \Abtr_{\overline{\AbQ}}\overline{\AbQ}(R,Z)&\ge b(Q).
\end{align*}
The rank denotes the dimension of the span of the entries in
\(\Omega^1_{\AbC_p/\overline{\AbQ}}\).
For algebraic \(R\) the inequality is an equality. More generally
if \(W\) is the algebraic locus of \((R,Z)\) over the algebraic
numbers, the local analytic dimension at \((R,Z)\) of its
intersection with the graph of the logarithm equals
\(\dim W-b(Q)\).
\end{theorem}

The division count and the two upper bounds use neither
\(\cmp\) nor the approximation of Section~3. For the count
it suffices to read through Lemma~\ref{ns:unipotent} with
all data fixed. For the upper bounds continue directly to
\S\ref{sec:nsupper}.

In the split case
\(e=0\) by density. In the nonsplit case one always has
\(0\le e\le\min(t,g_{\rm rel})\), where \(g_{\rm rel}\)
here denotes the dimension over \(\AbQ\) of
\[
 \{\phi\in\operatorname{Hom}(A,\widehat A)\otimes\AbQ:
                                             \widehat\phi=-\phi\}.
\]
For example \(e=0\) on an elliptic curve without complex
multiplication. Under the additional hypotheses the lower
bound also gives the first- and third-kind estimate
\[
  \Abtr_{\overline{\AbQ}}\overline{\AbQ}(Q,\log_G Q)
           \ge b(Q)-g .
\]
Choose a section defined over the algebraic numbers on a
neighborhood of \(Q\) and omit the \(g\) vector coordinates.

\subsection{Biextensions and the logarithm of a Ribet lift}

Use the rigidified Poincar\'e torsor \(\mathcal P\) on
\(A\times\widehat A\). The extension is specified by a tuple
\(a=(a_1,\ldots,a_t)\) in \(\widehat A(\overline{\AbQ})^t\).
A point over \(x\in A\) is given by nonzero vectors
\(q_i\in\mathcal P(x,a_i)\). Products of vectors over different
parameters always use the indicated biextension isomorphisms.
We identify biduals canonically. A lift \(a_i^\natural\)
determines an invariant differential \(\theta_{a_i^\natural}\)
on the extension with parameter \(a_i\), restricting to
\(d\log\) on its torus. Under addition of a vertical vector
\(\eta\in(\AbLie A)^\vee\), this differential changes by
the pullback of \(\eta\). These facts follow from the description
of \(\widehat A^\natural\) by extensions with connection, with
the convention on signs fixed by this last formula. See
\cite[\S\S2--4]{AbCol}, and compare \cite[\S12.1]{AbFW}.
For fixed algebraic lifts they give algebraic coordinates
\[
      L_G=L_A\oplus\AbA^t,\qquad
                Z=(Z_A,Z_T),\qquad R=(Q,S),\quad S\in A^\natural .
\]
The last coordinates evaluate the \(\theta_{a_i^\natural}\).

For \(u\in L_A,\ w\in L_{\widehat A}\) use small exponential
charts in the nonarchimedean case and the full Lie spaces in
the complex case. Let \(h_1(u,w)\) be the horizontal lift of
the exponential of \(u\) in the first variable for the parameter
\(\exp_{\widehat A^\natural}(w)\). Thus one exponentiates
in the extension with tangent coordinates
\((d\pi_A u,0)\) for the projection and the indicated differential.
Use \(h_2(u,w)\) for the analogous lift in the other variable.
Both vectors belong to the same Poincar\'e fiber. Each is
additive in both variables in the sense of the biextension.
For the horizontal variable this is the group exponential,
and in the other variable multiplication of the two lifts
gives the horizontal lift for the sum, by functoriality of
the connection and equality on the axis. Consequently
\[
             B_A(u,w)=\log\frac{h_2(u,w)}{h_1(u,w)}
\]
is bilinear with algebraic coefficients, given by the mixed
second Taylor coefficient at zero. Over \(\AbC\) take the
logarithm on the simply connected product, zero on the axes.
The identities follow over either field from the formal
identities at zero. In particular
\[
 \begin{split}
 B_A(u,\eta)&=\eta(d\pi_A u)
           \qquad (\eta\text{ vertical}),\\
 B_{\widehat A}(w,u)&=-B_A(u,w),\\
 B_{A'}(df^\natural u,w')&=B_A(u,d\widehat f^\natural w')
           \qquad (f:A\to A').
 \end{split}
\]
The first identity follows by taking the second parameter over
zero with the stated vertical change of differential. We suppress
the Lie or universal extension decorations on homomorphisms
when their domain is clear.

For an integral \(\phi:A\to\widehat A\) with
\(\widehat\phi=-\phi\), the form \(B_A(u,\phi v)\) is symmetric
in \(u,v\). Transposition gives an isomorphism
\(\mathcal P(x,\phi x)\to\mathcal P(x,\widehat\phi x)
=\mathcal P(x,\phi x)^\vee\). If \(v\) is any nonzero vector
and \(v'\) its image, put
\[
        \mathfrak r_\phi(x)=v\otimes(v')^{-1}
                         \in\mathcal P(x,\phi x)^{\otimes2}.
\]
This is the doubled version of the usual Ribet section,
as in \cite[Proposition~3.1]{AbBE}. Its independence of \(v\), algebraicity
and identity
\[
             \mathfrak r_\phi(nx)=\mathfrak r_\phi(x)^{\otimes n^2}
\]
follow from transposition and the two biextension laws.
In exponential charts the section is exactly
\(h_1(u,\phi u)h_2(u,\phi u)\). Indeed the transpose of
\(h_1(u,\phi u)\) is \(h_2(u,\widehat\phi u)\), the inverse of
the indicated second factor. This also proves the formula
over a small \(p\)-adic chart without any reduction assumption.

Here is the identity we shall use. Let \(H\subset A\) contain
\(x\), take \(d_0\in\AbEnd A\) with \(d_0|_H=N\,\mathrm{id}\)
for a positive integer \(N\), and suppose that for a row
\(r\in\AbZ^t\) and integer \(m>0\)
\begin{equation}\label{ns:pair}
           m\widehat d_0\,a_r=\phi x,\qquad
                 a_r=\sum_i r_i a_i .
\end{equation}
Biextension functoriality identifies
\(\mathcal P(x,\phi x)\) with
\(\mathcal P(d_0x,m a_r)=\mathcal P(x,a_r)^{\otimes Nm}\).
Put
\[
 Y_r=\frac{(\prod_i q_i^{r_i})^{\otimes 2Nm}}
                           {\mathfrak r_\phi(x)},\qquad
 \Delta_r=m\widehat d_0\Big(\sum_i r_i a_i^\natural\Big)-\phi S .
\]
The second expression is vertical. In small \(p\)-adic charts,
for \(Z\) the actual logarithm, one has
\begin{equation}\label{ns:quadratic}
     2Nm\, r Z_T =
        B_A(Z_A,\phi Z_A)+2B_A(Z_A,\Delta_r)+\log_p Y_r .
\end{equation}
The notation \(r Z_T\) means the row applied to the column.
Indeed \(h_1\) only sees the first projection of its first
argument. Pulling back the \(m\)-fold parameter by \(d_0\)
therefore identifies the \(Nm\)-th power of the horizontal
lift with the lift for the parameter \(\phi S+\Delta_r\).
Shifting the parameter by \(\Delta_r\) multiplies the lift
by the exponential of \(-B_A(Z_A,\Delta_r)\).
The formula follows from the preceding expression for
\(\mathfrak r_\phi\). At the complex place the corresponding
identity holds for local primitives \(\mathscr L\) up to an
additive constant on any germ on which \(x\in H\) and
\eqref{ns:pair} hold. To check this take the branch of
\(\mathscr L_A\) with projected paths in \(H\).
Other branches change \(d_0 d\pi_A\mathscr L_A-Nd\pi_A\mathscr L_A\)
by a fixed period. Its horizontal lift for a fixed parameter
changes the scalar by a constant, which disappears on centering.
The lift of \(m\widehat d_0 a_r^\natural\) in the second Lie
space can always be taken to be \(\phi\mathscr L_A+\Delta_r\),
a constant on the germ.

\subsection{A division estimate with varying fields and subgroups}
\label{ns:kummer}

We give a uniform calculation both for \(F=F_0\) at the given
point and for the function field \(F=E_0(\mathcal S)\) of a
sheet as in \S3. In the latter case \(Q\) denotes its generic
point in \(G(F)\), \(x\) the projection to \(A\) and \(H\)
the identity component of the cyclic closure of \(x\).
At the original point \(H=A\). Apply the abelian estimates of
\S4 to the point
\[
              (x,a)\in A\times\widehat A^t
\]
in a fixed ambient product. We may work after restricting
scalars from the number field of definition, as in that section.
All homomorphisms between the fixed factors are defined over
a fixed finite enlargement. A finite ground field enlargement
does not change an orbit growth exponent, as both orbit sizes
differ by a bounded factor. When applying the estimates over
the actual finitely generated field take a projective model
of that field over its relative field of constants. The two
heights, a smooth specialization and the projection argument
of Lemma~\ref{ab:lattice} and Proposition~\ref{ab:kummer}
work with fixed bounds. In dimension zero omit the geometric
height. Equivalently the fixed abelian Kummer assertion follows
from \cite[\S\S3,6]{AbJos}. We use the variable estimates
only for sheets with the subpower degree and height bounds
of \S\S3--4.

We can suppose that \(x,a\) and the chosen lifts are
sufficiently small at the distinguished \(p\)-adic point.
For \(a\) use pushout of the extension by a fixed multiplication
on the torus, an isogeny, and take small algebraic lifts.
For \(Q\) use a further fixed multiplication. These operations
commute with logarithm, and the induced Lie maps are invertible.

For an isogeny \(f\), work over a common field containing its
data. The infinite abelian torsion fields agree since a
quasi-inverse is an inverse up to multiplication. For every
chosen division \(q\) at any one level,
\[
 |\operatorname{Orb}(f(q))|\le |\operatorname{Orb}(q)|
       \le \deg(f)\,|\operatorname{Orb}(f(q))|.
\]
Indeed the orbit map is onto and its fibers lie in translates
of the fixed kernel. Apply the count to the forward image of
each original division system. Lifting a prescribed system
back with a prescribed bottom point is unnecessary and in
general impossible. For instance under \([\ell]\) on \(\G_m\),
every first division of \(y\) maps to \(y\), whereas \(y^\ell\)
also has first divisions \(\zeta_\ell y\) with \(\zeta_\ell\ne1\).
Smallness is not required for complex branches.

Write \(J\subset A\times\widehat A^t\) for the connected
cyclic closure of \((x,a)\). Both \(x\in H\) and \((x,a)\in J\)
hold by the smallness argument in Lemma~\ref{ab:lattice}.
The first projection \(J\to H\) is surjective. Work on rational
first homology with the pairing
\(\langle v,u\rangle\) of \(A,\widehat A\) from the Poincar\'e
torsor, suppressing its Tate twist. Write a vector in \(H_1(J)\)
as \((v,u)\) with \(u=(u_i)_i\) and put \(u_r=\sum_i r_i u_i\).
Define a primitive lattice \(\mathcal R\subset\AbZ^t\) by
\begin{equation}\label{ns:bracket}
 r\in\mathcal R
 \quad\Longleftrightarrow\quad
       \langle v',u_r\rangle-\langle v,u'_r\rangle=0
       \quad\text{for all }(v,u),(v',u')\in H_1(J).
\end{equation}
The same equations describe its scalar extension on every
Tate module, by the comparison of the Poincar\'e pairing
with the Weil pairing. One can read the integral equations
by monodromy on the multiplication covers of the complex
torus. The two trivializations of a torsion Poincar\'e fiber
give the exponential modulo the level of this pairing.
Thus no choice of basis for the Tate twist changes the lattice.

For later use we produce \eqref{ns:pair} in fixed ambient
coordinates. Choose an isogeny projector
\(\epsilon_H\in\AbEnd A\otimes\AbQ\) onto \(H\) acting as the
identity on \(H\), and \(d_0=N\epsilon_H\in\AbEnd A\).
For \(r\in\mathcal R\) the map
\[
      (v,u)\longmapsto\widehat d_0 u_r
\]
on \(H_1(J)\) kills the kernel of its first projection.
Indeed for \(v=0\) the functional \(u_r\) vanishes on
\(H_1(H)\) by \eqref{ns:bracket}. The corresponding homomorphism
of abelian varieties therefore factors through \(H\) up to
isogeny. Compose this rational map with \(\epsilon_H\) on
the source to obtain a rational homomorphism \(A\to\widehat A\).
Its form on \(H_1(A)\) is symmetric by \eqref{ns:bracket},
since the form is zero in either argument on the complement.
Hence its dual homomorphism is its negative. Here the sign is
from the alternating identification of the two transposed Weil
pairings. Clearing a denominator \(m\) gives \(\phi\) with
\eqref{ns:pair}, by evaluating the identity on \(J\) at
\((x,a)\).

Take a basis \(r_1,\ldots,r_f\) of \(\mathcal R\). One common
\(m\) suffices, with \(\phi_i\) and \(Y_i=Y_{r_i}\) as above.
Let
\begin{equation}\label{eq:torsionrows}
       \mathcal T_Y=\{b\in\AbZ^f:\prod_iY_i^{b_i}
                                      \text{ is torsion}\},
         \qquad e=\operatorname{rank}_{\AbZ}\mathcal T_Y.
\end{equation}
In particular the \(e\) independent rows \(\sum_i b_i r_i\)
obtained from a basis of \(\mathcal T_Y\) have their own
quadratic identities, obtained by summing \eqref{ns:quadratic}.
On the original dense tuple the map \(b\mapsto\sum_i b_i\phi_i\)
is injective on \(\mathcal T_Y\otimes\AbQ\). Indeed here \(H=A\)
and we take \(d_0=\mathrm{id}\). A nonzero integral row in its
kernel would define the nonzero torus character \(m\sum_i b_i r_i\)
with trivial extension parameter. Its value at \(Q\) would be
torsion, by the definition of \(Y_i\) and the multiplicativity
of the doubled section in \(\phi\). To check the latter property,
take tensor products in its definition and use additivity of
transposition. The character extends to \(G\) since the pushed
out extension is split. This contradicts density and proves the
asserted bound for \(e\).

All the integer data just used have subpower size on the sheets.
To see this, Lemma~\ref{ab:lattice} in the fixed product gives
subpower bases for the homology lattices of \(H,J\).
The equations for the projector (image in \(H\), identity on
\(H\)) are linear in a fixed endomorphism basis. They have a
solution by reducibility, so fixed-dimensional minors give a
solution with subpower numerator and denominator. The equations
\eqref{ns:bracket} and those for \(\phi_i\) likewise involve only
subpower integers. They include the equations that the rational
homomorphism vanish on the complement of the projector.
Taking a common denominator and using integer elimination proves
the assertion for these data.

We explain why the same estimates apply to the \(Y_i\),
including the heights and degrees needed for
\cite[Lemma~3.1]{AbMP}. The torsor, its two additions, the
rigidifications, inverse, transposition and the pullback
isomorphisms for a fixed basis of each homomorphism lattice
are fixed algebraic maps in finitely many affine charts.
For a sum of two homomorphisms the pullback isomorphism is
the tensor product of their two pullbacks under the respective
biextension laws. This follows from uniqueness with the
rigidifications. Thus the isomorphism for any required
integer combination is computed by binary additions and
doublings in both variables, with the same rule for negative
coefficients using inverses. In taking tensor powers there is
no need to introduce a growing ambient space. Store a nonzero
vector by its coordinate in the local trivialization of the
resulting Poincar\'e fiber. Each addition is a fixed map on
such coordinates. The numerator and denominator of \(Y_i\)
are computed in this way, using any local nonzero vector
to define the doubled section. One can choose the charts
to contain the specialized arguments at the distinguished
point. In fact all intermediate base arguments are integral
combinations of fixed images of the small coordinates, and
one can work near the rigidifications at the origins.
There are \(O(1+\log M_0)\) successive stages of fixed
rational operations in fixed dimensions, where \(M_0\) bounds
all the integers just found. Thus degrees and logarithmic
heights after substitution are bounded by a fixed power
of \(1+M_0\). This also applies to the vertical differences
\(\Delta_i\), using the fixed maps on universal extensions.
Clearing denominators costs at most \(\exp(k^{o(1)})\)
in the small value test, and their nonvanishing at the
distinguished point suffices for identities of rational maps.

This use of multiplicative Kummer theory follows
\cite[Lemma~3.1]{AbMP}. See also \cite{BBP} for the
function-field input of that lemma.
The auxiliary functions \(Y_i\) are units on a suitable open
of the sheet. Their graphs have subpower degree, and a small
specialization of subpower height and degree avoiding their
zeros and poles exists by the grid argument of
Lemma~\ref{ab:lattice}. In the graph model one may exclude
the norms of their denominators, which have subpower degree
by elimination. Consequently \cite[Lemma~3.1]{AbMP} gives a
basis for \(\mathcal T_Y\) of subpower size and its quantitative
multiplicative Kummer bound. The same facts with fixed constants
hold at the original point over its finitely generated field.
For the fixed case we spell out the divisor and \(S\)-unit
argument from \cite[proof of Lemma~3.1]{Sch}, using an
arbitrary prime and keeping the saturation index. Write \(F\) for the fixed finitely generated
field, \(E\) for its number field of constants, and \(U\)
for the subgroup generated by the \(Y_i\) modulo roots of unity.
Set \(U_0=U\cap(E^\times/\mu(E))\), and on a projective
normal \(E\)-model let \(D\) be the set of prime divisors
where at least one \(Y_i\) has nonzero order. Taking orders gives
\[
  0\longrightarrow U_0^{\rm sat}\longrightarrow
      U^{\rm sat}\xrightarrow{\operatorname{div}}\Z^D ,
\]
where saturation is taken in the corresponding multiplicative
group modulo torsion. Indeed \(n\,\operatorname{ord}_v(f)=0\)
forces \(\operatorname{ord}_v(f)=0\) for \(v\notin D\) and \(n>0\).
An element of divisor zero is constant by normality and
properness. The same valuation argument on \(E\) puts
\(U_0^{\rm sat}\) in the group of \(S\)-units modulo torsion,
using the finite support of generators of \(U_0\) and the
archimedean places. The \(S\)-unit theorem and the display
make \(U^{\rm sat}\) finitely generated. Its quotient by \(U\)
is torsion and therefore finite.

Choose a basis \(u_1,\ldots,u_b\) of \(U\) with representatives
in \(F^\times\). If a primitive \(\ell\)-adic row pairs into
\(\ell^j\Z_\ell\) on the Kummer image of these representatives
over \(F(\mu_{\ell^\infty})\), take integral representatives
of its exponents modulo \(\ell^j\). The Kummer class of the
resulting product inflates from the cyclotomic group. This
group is abelian with open image in \(\Z_\ell^\times\), by
regularity over \(E\). A fixed nonidentity element \(c\) kills
the class after subtraction of the identity, by the cocycle
calculation in \S4. Thus the product raised to the scalar
\(c-1\) modulo \(\ell^j\) is an \(\ell^j\)-th power in \(F\).
Primitivity gives
\[
 j\le v_\ell(c-1)+v_\ell([U^{\rm sat}:U]).
\]
Smith normal form gives finite index in the full translation
lattice on the basis. Roots of the original torsion factors
already lie in the cyclotomic tower, since extraction of
\(\ell\)-power roots is bijective on the prime-to-\(\ell\)
part. Pulling the basis calculation back gives exactly the
finite-index assertion on the annihilator of \(\mathcal T_Y\).
The argument includes \(b=0\) with a zero translation lattice.

\begin{lemma}\label{ns:unipotent}
Over \(F(A[\ell^\infty],\mu_{\ell^\infty})\), the action on the
compatible divisions of the point in \(G_H=G\times_A H\)
has the following properties, in bases lifting the abelian
lattice and fixed on the torus.
\begin{enumerate}
\item Its projected translations in \(T_\ell H\) contain
\(\ell^{s_k}T_\ell H\).
\item Its pure torus translations, fixing the whole torsion
of \(G_H\) at \(\ell\), contain \(\ell^{s_k}\) times the
integral \(\ell\)-adic annihilator of the \(e\) rows
\(\sum_i b_i r_i\) for \(b\in\mathcal T_Y\).
\end{enumerate}
Here \(s_k=o(\log k)\) on sheets and is bounded for fixed
data. At the original point the orbit at \(n=\ell^j\) has
cardinality comparable to \(n^{2g+t-e}\) with fixed positive
constants.
\end{lemma}
\begin{proof}
The pure torus and pure abelian cases follow from the respective
Kummer estimates, so suppose \(g>0\). Over the stated field
the only linear action on \(T_\ell G_H\) is the shear
\[
         (v',z')\longmapsto
              (v',z'+(\langle v',u_i\rangle)_i),
\]
where \(u_i\) are the Kummer translations of \(a_i\) in
\(T_\ell\widehat A\). The abelian translation on the division
torsor is the Kummer translation \(v\) of \(x\).
To check the shear at level \(n\) take an \(n\)-division
\(a_{i,n}\) of \(a_i\). The rigidification of
\(\mathcal P(nh,a_{i,n})\) for \(h\in H[n]\) trivializes
\(\mathcal P(h,a_i)\) by the two biextension laws, splitting
the extension on \(n\)-torsion. Changing \(a_{i,n}\) by
torsion changes the trivialization by the Weil pairing.
This is its biextension definition. An overall inverse convention
changes the sign in every toric shear and has no effect on
\eqref{ns:bracket}.

The abelian Kummer estimate for \((x,a)\) gives all of
\(T_\ell J\) up to a factor \(\ell^{o(\log k)}\).
In applying it we may first pass to the larger torsion field
of a fixed ambient product, by the proof of
Proposition~\ref{ab:kummer}. Its abelian first projection
gives (1) since the image lattice in \(T_\ell H\) has subpower
index by the homology bases and minors. Taking commutators
of two affine actions gives pure toric translations with
coordinates
\[
       \big(\langle v',u_i\rangle-
                       \langle v,u'_i\rangle\big)_i .
\]
Indeed the two linear shears commute and their products
above the diagonal are zero. These vectors span the annihilator
of \(\mathcal R\) up to the same kind of factor. This follows
by taking the pairwise brackets on the subpower integral basis
of \(H_1(J)\) and bounding a nonzero maximal minor.

Related uses of the same shear and quadratic terms occur in
\cite[proof of Theorem~1, pp.~6--7]{AltRed} for orders after
reduction. For translated Ribet points compare the Weil-pairing
calculation in \cite[Propositions~3.18 and~3.20]{NgD}.
Those orders in closed fibres are distinct from the cardinalities
of Galois orbits counted here. Our commutator calculation takes
place on the full inverse limit. Its image in the pure central translations is a compact
subgroup, hence a closed \(\Z_\ell\)-submodule. In particular
the integer span estimates on brackets give the asserted
\(\ell\)-adic inclusions, also at \(\ell=2\).

For the other directions let \(\kappa_Y\) denote the Kummer
translations of the \(Y_i\). Their image over the simultaneous
abelian torsion field, with the entire Kummer action on \((x,a)\)
fixed, contains the annihilator of \(\mathcal T_Y\) up to
\(\ell^{o(\log k)}\). Indeed first use the multiplicative
estimate over the cyclotomic tower. Then take the commutator
with the homothety of Proposition~\ref{ab:kummer} as in
\S\ref{ab:split}, to pass to the abelian torsion field.
For the joint image of \(\kappa_Y\) and the translations of
\((x,a)\) over that field, subtract the scalar \(\lambda_0\)
from the conjugation by this homothety. The \((x,a)\)
translation vanishes and \(\kappa_Y\) is multiplied by
\(\lambda_0^2-\lambda_0\). The loss is again of the required
size. These operations involve only the simultaneous additive
images of the abelian and multiplicative Kummer maps.

For an automorphism fixing those abelian divisions let \(z\)
be its pure torus translation on the divisions of \(Q\). Then
\begin{equation}\label{ns:pure}
                    2Nm\,r_i z=\kappa_{Y_i}
                        \qquad(1\le i\le f).
\end{equation}
Here is a direct verification at level \(n\). Take the
abelian division \(x_n\) of \(x\) in \(H\) underlying a
division of \(Q\). The vector
\(\mathfrak r_{\phi_i}(x_n)^{\otimes n}\) belongs to
\(\mathcal P(x_n,\phi_i x)^{\otimes2}\) under addition in
the second variable. Addition by \(n\) in the first variable
takes it to \(\mathfrak r_{\phi_i}(x)\). It is defined over
the field of \(x_n\) and the fixed data. Using
\(d_0x_n=Nx_n\) and \eqref{ns:pair}, the quotient of the
corresponding numerator built from the torus lifts above
\(x_n\) by this vector is an \(n\)-th root of \(Y_i\).
Its transformation gives \eqref{ns:pure}.

Together with the commutators already obtained, this proves
(2). For clarity, the map from the torus lattice to the
\(f\) coordinates with rows \(2Nm\,r_i\) has kernel the
annihilator of \(\mathcal R\). For a vector annihilated by
all \(\sum b_i r_i\), multiply by the factor in the bound for
\(\kappa_Y\) to lift its image to a pure translation. The
difference is in that kernel and is obtained after one more
factor by the commutators.

At the original point take \(H=A\). The lower orbit bound
follows from (1) and (2), by first choosing projected images
and then applying the pure translations. For the upper bound
fix a projected division \(x_n\). The preceding root quotient
works for every division over that \(x_n\). If \(b\in\mathcal T_Y\)
its product with exponents \(b_i\) is a root of a fixed
root of unity, hence fixed over \(F_\infty\) after adjoining
the finitely many prime-to-\(\ell\) parts if needed.
Thus two conjugates above that projected division differ on
the torus by a vector annihilated modulo \(n\) by all the
rows \(2Nm\sum b_i r_i\). The Smith form of these fixed
rank-\(e\) equations gives at most \(O(n^{t-e})\) possibilities.
There are at most \(n^{2g}\) projected divisions. The argument
works for arbitrary compatible choices and every auxiliary
prime. Enlarging the finitely generated field of definition
also preserves the exponent. Indeed finite algebraic extensions
change degrees by a bounded factor, and a regular extension
is linearly disjoint from the algebraic closure of the base
field. Use a common compositum of finitely generated fields
and their finite relative constant extensions.
\end{proof}

\paragraph{Relation to the open-image theorem for 1-motives.}
For fixed data even the existence of a power-growth exponent has
a short explanation using Jossen \cite[\S6.1, Theorem~6.2]{AbJos}.
Apply it to \([\Z\xrightarrow{1\mapsto Q}G]\). Over \(F_\infty\)
the action on the graded pieces is trivial. In a splitting of the
three-step filtration its logarithmic image is compact and open
in a rational \(\ell\)-adic Lie space \(\mathfrak u\). Choose
an integral lift \(v\) of \(1\) given by the divisions. For
\(N=\log\gamma\) one has \(N^3=0\) and
\[
             (\gamma-1)v=(1+N/2)Nv.
\]
On a sufficiently small open subgroup the factor \(1+N/2\)
is integral and invertible, also for \(\ell=2\). Thus the
stabilizer modulo \(\ell^j\) tests the linear map
\(N\mapsto Nv\). To see the counting step, take a lattice
\(\Lambda\) in \(\mathfrak u\) small enough that
\([\Lambda,\Lambda]\subset 2\Lambda\), its exponential
is in the image, and all its entries are in \(2\Z_\ell\).
In these coordinates left multiplication is translation
followed by \(1+\tfrac12\operatorname{ad}N\), of determinant
one. Additive Haar measure therefore gives the subgroup index.
Smith normal form gives exponent
\(\dim_{\Q_\ell}\mathfrak u v\). Passing back to the whole
image changes the bounds by a fixed factor. In particular the
dimension of the entire unipotent group need not be the orbit
dimension. The preceding direct calculation identifies the latter
with \(2g+t-e\) for every choice of \(v\) and keeps the index
bounds when the point and field vary. We make no priority claim
for the fixed-data openness or the bracket construction.

\subsection{The full orbit case and quadratic contact}

We now prove the differential assertion of Theorem~\ref{ns:thm}
when \(b(Q)=2g+t\). The full orbit property passes to
quotients by connected subgroups. After enlarging the fixed
field the torsion field of the abelian quotient is contained
in the original torsion field, by functoriality of division
and surjectivity on torsion up to isogeny. Each fiber on
\(n\)-division points has size at most \(n^{2g_D+t_D}\)
for a kernel \(D\) of abelian and torus dimensions \(g_D,t_D\).
The lower bound for the projected orbit follows. The property
also passes to fixed multiples and isogenous images.

We need two modifications of \S2. First the closed form
assertion of Lemma~\ref{ab:alb} holds with \(G\) in place
of \(A\), and \(D\) the connected subgroup generated by
differences of a locus in \(G\). Indeed some sum of differences
of copies of this locus dominates \(D\), by stabilization of
dimensions of the irreducible closures. Take a rational section
of \(D^\natural\to D\). Along the sum-of-differences map the
induced lift and the given sum of lifts differ by a rational
vector, so the section pullback of the given invariant form
is exact after this dominant map. A rational exact form
descends in this situation. In characteristic zero one may
cut out a generically finite multisection on an open where
the primitive is regular, for instance by a closed point of
the generic fiber, and use the normalized field trace on the
primitive. Thus we have exactness on the section over the
generic point of \(D\), hence exactness on \(D^\natural\)
by adding the vector coordinates. A rational primitive of a
regular differential has no divisorial poles and so is regular
on this smooth group. Normalizing at zero gives a homomorphism
to \(\AbG_a\). It vanishes first on the torus and then on
the universal extension of the abelian quotient, proving the
assertion.

Connected subgroups of a fixed semi-abelian variety do not
increase on algebraically closed base change. Their images
in \(A\) and their tori descend. After quotient by the latter
a subgroup is an abelian variety projecting isogenously to the
image. It is determined by that image, since composing a
quasi-inverse and taking an integer multiple gives a lift of
a multiplication map that is unique by the absence of maps
from the abelian variety to the remaining torus. The lift
exists over the original field by descent, or by the vanishing
of the pulled-back extension parameters. The Lie spaces of
universal extensions form an exact sequence for a connected
subgroup and the quotient. On the toric subspaces this is
exactness up to isogeny on tori, and on the abelian spaces it
is complete reducibility.

Choose a counterexample of minimal \(2g+t\) in the full
orbit case, use an algebraic section for its lift and write
\(W_0\) for the locus of \((Q,Z)\). Then the tangent image
of \(\Omega=\sigma^*\omega_G-dZ\) contains no \(L_D\)
for any nonzero connected subgroup \(D\), by the quotient
argument of \S2. The preceding constant-relation lemma gives
the full proof of Lemma~\ref{ab:simple} over again. In
particular the formal centered map
\[
        \Phi_b=\log_{G^\natural}(\sigma(Q)-\sigma(Q(b)))
                                      -(Z-Z(b))
\]
is a formal immersion on a dense open, the dimension of
\(W_0\) is \(<2g+t\) and all numerical data lie in a finite
extension of \(\AbQ_p\).

Here and below a counterexample means a failure of full
discrepancy rank. The proof uses the comparison and
approximation assumptions of Theorem~\ref{ns:thm}. The
reduction is valid since full rank implies the displayed
transcendence bound by the dimension of the space of
differentials of the field generated by the coordinates.

Second, the line exclusion of Lemma~\ref{ab:contact} works
for any curve
\[
                  \beta s+\beta' s^2,\qquad
        \beta=\Omega_b(\xi),\qquad dQ(\xi)\ne0 ,
\]
at the numerical generic point. In its proof replace
\(\beta\,ds\) by \((\beta+2s\beta')\,ds\), still exact.
Contraction of a normal row with \(d/ds\) gives its vanishing
on \(\beta+2s\beta'\) over the whole formal field. Thus the
same positive-dimensional subgroup violates minimality.
Apply Noetherianity now with the extra affine parameters
\(\beta'\), and shrink the original open as in that proof.
It follows that for any graph through zero over \(u\) linear
coordinates given by polynomials of degree at most two,
the jet dimension of its intersection with the formal image
is at most \(C(m_0+1)^{u-1}\) at order \(m_0\), provided
the graph tangent contains some \(\Omega_b(\xi)\) with
\(dQ(\xi)\ne0\). Indeed substitute the line in the graph
parameters projecting to that tangent. The resulting quadratic
arc detects an equation on the graph of bounded initial order.
The estimate is independent of the graph coefficients and
the projection defining the graph.

Use the approximation procedure of \S3 with a transcendental
coordinate of \(Q\) first if one exists, and otherwise with
the auxiliary free coordinate. In the latter case keep
\(Q\) constant. Use \(F\) for a sheet field and the rows
of Lemma~\ref{ns:unipotent} for that sheet. The abelian
identity \eqref{ab:fidentity} on the projected sheet implies
that the variation of the abelian part of the centered map
lies in \(L_H\). For each row \(b'\) of a subpower basis
of \(\mathcal T_Y\), the sum with coefficients \(b'_i\) of
the polynomial equations
\[
     2Nm\,r_i Z_T-B_A(Z_A,\phi_i Z_A)-2B_A(Z_A,\Delta_i)=0
\]
holds identically on the sheet. Here we assert the summed
equations only. To verify them, evaluate the true logarithm
at the distinguished approximation. By
\eqref{ns:quadratic} the sum equals the logarithm of a torsion
value and vanishes. The prescribed log coordinates differ
from these true logarithms by at most
\(\exp(-K^{1-o(1)})\), and the Lie actions of integral
combinations of the fixed homomorphisms are uniformly bounded
at \(p\). The small charts for all the formal identities can
be taken uniformly. Choose an origin neighborhood stable under
integral combinations of the fixed homomorphism images inside
the prescribed small balls. On these balls the two horizontal
lifts exist by the inverse function theorem with parameters.
Under each addition of small parameters, horizontality and the
identity at the origin give the same analytic lift. Thus
arbitrarily large integral combinations cause no shrinkage.
The rational expression bounds above and
\cite[Proposition~6.1(ii)]{AbPS} now prove the assertions
after clearing denominators. In this argument the lift \(S\)
on the sheet is the algebraic lift from the curves of \S3,
with the corresponding adjustment of \(Z_A\) by a vector.
The \(Z_T\) coordinates use the fixed differentials on \(G\).

For the complex calculation put
\[
         U_A=\mathscr L_A-Z_A,\qquad U_T=\mathscr L_T-Z_T .
\]
On the germ of the sheet \(W_i=\phi_i\mathscr L_A+\Delta_i\)
is constant since it is a logarithm of a fixed parameter.
Subtract the preceding polynomial identity from the complex
version of \eqref{ns:quadratic} and use the constancy of the
weighted products of the \(Y_i\). Symmetry of
\(B_A(v,\phi_i w)\) gives
\begin{equation}\label{ns:centered}
 2Nm\sum_i b'_i r_i U_T
     =\sum_i b'_i
      \bigl(2B_A(U_A,W_i)-B_A(U_A,\phi_i U_A)\bigr)
                                      +\text{constant}.
\end{equation}
Centering at the candidate thus puts the variation in a
quadratic graph over \(L_H\) and \(t-e\) toric coordinates,
of dimension
\[
                         u=2h+t-e .
\]
Here \(h=\dim H\), and \(e\) refers to the sheet and may
differ from its value at the original point. If \(Q\) is
transcendental, the chosen independent coordinate supplies
the moving tangent and forces \(u\ge1\). Quadratic contact
gives the jet bound \(C(m_0+1)^{u-1}\) for all polynomials
in the retained log differences. If \(Q\) is algebraic then
\(H=A,\ e=0\) by Lemma~\ref{ns:unipotent} and the assumed
full orbit. The dimension of \(W_0\) gives the same bound,
as the free coordinate is absent. All constants in this
bound precede the choice of the moment degree \(d\).

\subsection{Paths, moment bounds and markings}

We specify the changes to the geometry and to
\eqref{ab:upper}--\eqref{ab:sum}. It is important here
to avoid requiring all the finite-place directions to lie
in a predetermined Hodge substructure of the smaller rank.

\emph{Fixed curves and comparison.}
Take the restriction of scalars of \(G\) from a number field
to \(\AbQ\), denoting this fixed semi-abelian variety by
\(G_0\), and embed \(G\) as a single factor geometrically.
Let \(b=\dim G_0\) and \(b^\natural=\dim L_{G_0}\).
Choose \(b\) affine curves through zero whose maps by addition
are \'etale at zero and which separately surject on rational
first homology. Here are details. Compactify each geometric
semi-abelian factor by the product over its abelian base of
the projective line bundles of the extension parameters,
using the zero and infinity boundary sections. This construction
is available over the initial field of definition with split
torus, and one may restrict scalars. It is smooth projective
with normal-crossing geometric boundary. Take sufficiently ample
smooth complete-intersection curves through the origin with
the required independent first jets. Demand transversality to
the boundary components, nonempty intersection with each of
them, and avoidance of the deeper strata. These conditions
hold simultaneously by Bertini and ampleness. The compact
curves surject on first homology of the abelian base by weak
Lefschetz and the projective bundle formula. The small loops
at the transverse boundary points give all the toric generators.
The exact homotopy sequence of the torus bundle gives the
surjection. In dimension one use the group itself. Delete
further points for the sections and the two supported
punctures as in \S3.

Invariant differentials on \(G_0^\natural\) identify with
\(H^1_{\AbdR}(G_0)\). The proof of
Lemma~\ref{ab:alb} applies using the absence of additive
characters, and the homology dimension is \(b^\natural\)
by the homotopy sequence. In particular the projections from
the raw paths now use the \(b^\natural\) invariant integrals
in place of the \(2b_0\) integrals of \S5. They can be
represented by regular forms on the chosen affine curves.
The symmetric truncation of the path torsor of \(G_0\) has
length grades \(\AbSym^j H_1(G_0)\) since its fundamental
group is a free abelian group. Its coordinates in de Rham
realization are given by the truncated symmetric exponential
of the invariant integrals, with the endpoint sections as
in \S3. This follows by multiplying the path coefficients
by the shuffle identity, or directly by integrating the
commutative connection. The vector-kernel correction from
a different lift is additive as before. If the section in
the other restriction-of-scalars factors is nonzero it is
vertical on the given locus. Its logarithm contributes
exactly that algebraic vector to both terms. In particular
the centered discrepancy is the one in \(L_G\).

We always use the entire moment space \(V\) at the common
place, with no subspace \(U\) condition. The maps onto
the symmetric truncation, at the original initial points,
are mixed Hodge morphisms by the path construction and the
group law. They are strict surjections by the first homology
surjections. The first homology has weights \(-1,-2\)
and Hodge indices \(0,-1\). A bifiltered splitting at the
fixed base, followed by symmetric powers, proves
\eqref{ab:Ksurj} for this target just as in \S5.
Translations by arbitrary auxiliary initial paths preserve
the weight and hidden filtrations and act identically on
the associated weight graded. In particular all target
markers are in \([m_{\rm in}-d,m_{\rm in}]\), and the
Hodge loss is at most \(d\). The same statements hold for
the arc line in the respective one-sided bounds.

The scalar test, vector and numerical rows, and the two
auxiliary systems in \S\S6--8 are unchanged with these
dimensions. In particular the correction of \(c_0\) at
small active steps uses only \eqref{ab:Ksurj}. Formula
\eqref{ab:cancel} uses the invariant integrals as before.
Its coefficients are polynomials in the log differences
after a constant change of frame. Thus for \(d<a\le R_0\)
their jet rank is at most \(C(m_0+1)^{u-1}\) for
\(m_0=R_0-a\), by \eqref{ns:centered} and quadratic contact.
Above \(R_0\) the retained coordinate vanishes at positive
active steps. All other vector variables and all extra
witness freedoms are as before. The offset ranges in the
count are independent of \(b^\natural\) since the number
of hidden letters in a target word is at most its length.

Only the fixed affine curves are used in the raw preparation
of \S11. Neither a varying extension of \(H\) nor a varying
angular coordinate is prepared there. In particular
\(B_A,\Delta_i,Y_i\) in \eqref{ns:quadratic} are used only
in estimating the common jet rank. They are absent from
the wire polynomials. The ordinary coefficients and the
arc primitives of the extra invariant integrals have the
same algebraic power series bounds and fixed powers of the
least common multiple as before. The full common equations
for which inverse estimates are needed include no restriction
on \(c_0\) beyond its defining formula. In de Rham coordinates
the latter has the algebraic and initial-segment matrices
of \S7. For the exact zero restriction in \(Z^{\rm base}\)
the map onto the target at the original initial points
is a strict Hodge epimorphism. A splitting in the fixed
based path algebras and the smooth \(F^0\) sections on the
curves give bounded splittings at the moving endpoints.
More explicitly, identify the target with its based
symmetric algebra by multiplication by the image of the
tensor of those sections. The target map then coincides
with the fixed based map. Its right inverse can be chosen
bifiltered there by simultaneous strictness. In the scaled
frames the multiplications and inverses are bounded, since
they are images of the bounded canonical sections on the
curves under a fixed filtered map. For the Betti reference
in the target take the sum of the images of the bounded
winding paths on the curves. Thus no choice of a lattice
basis for a varying subgroup is needed at this stage.
The extra kernel used below needs only the lower comparison.

These checks allow the same proof of
Theorem~\ref{thm:m-real} with the arithmetic requests
below. Use one preparation for each of the fixed
curve modules, irrespective of the intermediate
subvariety \(H\). Their two endpoint movements,
ordinary scalar rows and guards belong to a single list.
The semi-abelian maps were used to define target readings
and their splittings. They add no new arithmetic gate.
The projections in \S\ref{sec:project} are made only
at infinity after comparing the short readings of the
unprojected system.

\emph{Arithmetic directions.}
For the comparisons use again \(\ell=2\) for \(p\ne2\)
and \(\ell=5\) for \(p=2\). At level \(n=\ell^{m_\ell}\)
as in \S10, mark the torsion lattice of \(G_H\), respecting
the torus with its fixed characters and a common primitive
root, and a solution of \(nq=Q\) in \(G_H\).
Take one connected component of this marking torsor.
The degree is at most \(k^{C_2\epsilon+o(1)}\) with \(C_2\)
fixed by the ranks. The markings split over the distinguished
sheet since the small root
\(\exp_G(n^{-1}\log_G Q)\) lies in \(G_H\), by projection to
\(A\), and all other choices differ by constant torsion data.
Conjugation of a toric translation by the change of torus
marking only multiplies it by a unit. In the abelian quotient
it is permissible to change basis by an arbitrary invertible
matrix. One may further extend these bases to the ambient
group, by the primitive homology sequences for connected
subgroups. The multiplication covers are cofinal on the
pro-\(\ell\) fundamental group, by comparison with the
topological lattice. Thus the small path and its continuation
give the same division coordinates as in \S10.

Put \(t'=t-e\), and choose a primitive basis of the integral
\(\ell\)-adic annihilator of the \(e\) rows from
Lemma~\ref{ns:unipotent}, completed to a basis of the torus
module. Use the geometric generic marking to identify the
connected component with an orbit of a left arithmetic
image in the right marking torsor. The right stabilizer
of this component is the corresponding conjugate of that
image. In particular we may choose fixed right actions
from that stabilizer with prescribed projected translation
and identity linear part on the abelian quotient and torus.
The actions may contain a shear from the abelian quotient
to the torus. Lemma~\ref{ns:unipotent} gives such elements
for every abelian translation \(-\ell^{s_k}\alpha\), and
pure torus actions with translation \(-\ell^{s_k}\beta\)
in the chosen \(t'\) directions. We increase \(s_k=o(\log k)\)
to a common exponent as needed. All right actions permute
the sheets of this one component, which is all that the
sampling argument requires.

Take a single uniform starting sheet. Use the stated
abelian right action for each \(\alpha\) and follow it by
the pure torus action for \(\beta\), where
\[
             \alpha\in\AbZ_{\ge0}^{2h},\quad
             \beta\in\AbZ_{\ge0}^{t'},\qquad
                         |\alpha|+|\beta|\le d .
\]
In the coordinates of the marking write the small root
as \(q+jx_0\), with \(j\) the torsion basis isomorphism.
Changing \((j,q)\) to \((jL,q+jv)\) replaces \(x_0\)
by \(L^{-1}(x_0-v)\). Thus the column displacements in
the projected abelian and chosen toric coordinates have
the form
\[
             (v_0+\ell^{s_k}\alpha,\ z_\alpha+\ell^{s_k}\beta)
                                         \pmod n
\]
for arbitrary integral \(z_\alpha\). Each sheet marginal
is uniform. The ordinary conditional sampling and
the two density losses of \S10 apply since the degree bound
and splitting are unchanged.

The resulting
\[
                         q_*=\binom{d+u}{u}
\]
columns have a minor of valuation \(o(\log k)\) in the
full moment lattice, uniformly in all the starting values
and the shears. Indeed project the lattice to the displayed
\(u\) coordinates in a compatible primitive basis and pass
to the truncated group ring. The entries there are the
multi-binomial polynomials through total degree \(d\).
For each fixed \(\alpha\), replace evaluation at \(\beta\)
by the multi-difference of order \(\beta\) at zero in the
toric grid indices. This is unitriangular since the set
of allowed \(\beta\)'s is downward closed. On toric binomials
of degree below \(|\beta|\) it gives zero. In degree
\(|\beta|\) it gives only the matching binomial, with value
\(\ell^{s_k|\beta|}\). Consequently the remaining diagonal
blocks are the abelian grids \(|\alpha|\le d-|\beta|\),
whose determinants have the bound from \S10. Reduction
modulo \(n\) loses only the fixed factorial digits there.
The ideal of the maximal minors is unchanged by an integral
invertible change of basis. Therefore there is a coordinate
minor with the asserted bound also in the full geometric
Betti lattice at the common comparison.

\paragraph{Projecting the image at infinity.}
Apply \S\ref{sec:project} to the full moment space, with
\(q'=q_*,\ D'=d\). The torus basis and the shears enter
only the arithmetic proof about the ideal of minors. Take a
coordinate minor in the common geometric basis after transport.
The two copies use the same projection. Its kernel at
infinity has the lower estimate by the induced-flag rule
in \cite[Proposition~9.1]{AbPS}. Indeed the coordinate
projection uses only zeros and ones and the preimage of zero
has subpower height by the lattice bounds above. No comparison
at a receiver is required for this kernel. Equation
\eqref{ns:centered} supplies the rank bound after step \(d\).
The analogue of \eqref{ab:sum} is
\[
                   \eta R_0\le 2d+\eta C_1 R_0^u/q_* .
\]
We may pass to a subsequence of fixed \(u\). Taking
\(d=\lfloor R_0^{1-1/(2b^\natural)}\rfloor\) gives a contradiction
uniformly for \(1\le u\le b^\natural\). This proves the
full orbit case.

\subsection{Removing the full orbit hypothesis}

Apply Lemma~\ref{ns:unipotent} at the original point, so
\(H=A\) and \(d_0=\mathrm{id}\). Project the torus onto
a \((t-e)\)-dimensional torus by coordinate characters
giving full rank on the annihilator of the \(e\) rows.
Such a choice exists by a nonzero minor. In the resulting
quotient \(G'\) the pure central directions and the abelian
projection have full rank. The orbit of the projected
divisions therefore has growth exponent \(2g+t-e\).
The projected point generates densely. By the full orbit
case its discrepancy rows are independent. Hence the rank
of the original discrepancy is at least \(2g+t-e\).

\subsection{Upper bounds from identities}\label{sec:nsupper}

Here we drop the additional comparison assumptions. Take
\(H=A,\ d_0=\mathrm{id}\) and work after the fixed small
multiplications of \S\ref{ns:kummer}. Their Lie maps are
algebraic isomorphisms and their point maps are finite.
We prove the opposite inequality on the algebraic locus.
We can write our lifts as \(R=(Q,S)\) without assuming that
\(S\) is the value of an algebraic section. For any
\(b'\in\mathcal T_Y\) put \(r=\sum_i b'_i r_i\),
\(\phi=\sum_i b'_i\phi_i\), \(\Delta=\sum_i b'_i\Delta_i\).
Write the components of \(R^*\omega_G\) as
\((\omega_A^*,\omega_T^*)\).
The algebraic locus of \((R,Z)\) satisfies \eqref{ns:pair}
with \(N=1\), the constancy of the corresponding product
of the \(Y_i\), and the summed equation
\[
               2m\,r Z_T =
                  B_A(Z_A,\phi Z_A)+2B_A(Z_A,\Delta).
\]
These are algebraic equations because the torsion product
is algebraic, \(\Delta\) is vertical and the coefficients
of \(B_A\) are algebraic. We have \(d\Delta=-\phi\omega_A^*\)
on this locus. The same identity with complex primitives
in place of \(Z\) holds up to an additive constant. On
differentiating the latter identity, the symmetry of
\(B_A(u,\phi v)\) cancels the terms involving the primitive,
leaving
\[
                         m\,r\omega_T^*=B_A(\omega_A^*,\Delta).
\]
This equality of algebraic forms descends from the complex
germ at any smooth point of the locus. Subtract the
differentiated algebraic identity for \(Z\). In detail the
latter, after division by two, is
\[
 m r\, dZ_T =
   B_A(dZ_A,\phi Z_A)+ B_A(dZ_A,\Delta)
                  - B_A(Z_A,\phi\omega_A^*).
\]
The last term is \(-B_A(\omega_A^*,\phi Z_A)\).
Consequently
\[
        m\,r(\omega_T^*-dZ_T)
              =B_A(\omega_A^*-dZ_A,\Delta+\phi Z_A).
\]
The \(e\) rows from a basis of \(\mathcal T_Y\) have independent
toric coefficients. This proves the rank upper bound.
For algebraic \(R\), the same \(e\) polynomial equations
express \(e\) independent toric linear combinations of \(Z_T\)
in terms of \(Z_A\) and algebraic numbers. They prove the
transcendence degree upper bound.

\paragraph{Local dimension under the additional hypotheses.}
Restore the assumptions giving the reverse rank inequality.
Finally the algebraic locus \(W\) of \((R,Z)\) is smooth
at this generic point in characteristic zero. The rank of
the algebraic differential of the analytic map
\((R',Z')\mapsto\log_{G^\natural}R'-Z'\) on \(W\) is
\(b(Q)\) at the point and on a Zariski neighborhood of it.
Indeed the bigger minors vanish identically on \(W\) and one
of that size is nonzero. The analytic constant rank theorem
gives a smooth local zero locus of dimension \(\dim W-b(Q)\).
Equivalently, use \(b(Q)\) independent components as analytic
coordinates and observe that the differentials of the remaining
components vanish along their fibers. In characteristic zero
this makes them constant on a sufficiently small polydisk in
each fiber. This completes the proof of Theorem~\ref{ns:thm}.
\hfill\(\square\)

\begin{corollary}[Conditional algebraic-point assertion]\label{ns:alg}
Assume the additional hypotheses of Theorem~\ref{ns:thm}.
For any semi-abelian variety over the algebraic numbers
and any algebraic \(R\) with \(Q\) as above, all algebraic
relations over \(\overline{\AbQ}\) among the logarithms of
the first, second and third kinds are generated by the
\(e\) quadratic equations above in algebraic differential
coordinates. In particular all \(2g+t\) logarithms are
algebraically independent when the skew homomorphism space
of \(A\) is zero.
\end{corollary}
\begin{proof}
The triangular system of \(e\) equations has prime ideal
and dimension \(2g+t-e\), by solving for \(e\) toric coordinates.
Equality in the theorem forces this to be the full ideal.
Passing through the preliminary isogenies and multiplications
amounts to invertible algebraic linear changes of the
logarithm coordinates.
\end{proof}

\section{Algebraic height splittings and the kernel of the logarithm}
\label{ns:heights}

\paragraph{Exact dependence on the nonsplit argument.}
Let \(\mathsf T\) denote the following assertion.
Whenever
\(e=0\), the \(2g+t\) coordinates of the logarithm of any algebraic
lift of a dense, relatively compact algebraic point are
algebraically independent over \(\overline{\Q}\). We require this for all the enlarged products
used below. The hypothesis is the \(e=0\) case of the
corollary, including when skew maps exist. It implies
\(\alg\) by taking \(t=0\). The direct comparison with ordinary
heights at the end of this section has a different input.

Put \(k_{\log}\) equal to the algebraic closure in
\(\AbC_p\) of the field generated over \(\overline{\AbQ}\)
by all first- and second-kind logarithms of algebraic lifts
on abelian varieties and all \(\log_p\alpha\) for nonzero
algebraic \(\alpha\), with \(\log_p p=0\). In saying that
a class modulo \(k_{\log}\) is algebraically independent we
mean that any choice of a representative is so over that field.
We use the additive quotient only for linear identities.

\begin{lemma}[Third-kind classes]\label{ns:third}
Let \(H\) be an abelian variety over the algebraic numbers and
\(x\in H(\overline{\AbQ})\) generate a dense cyclic subgroup.
For a homomorphism \(\phi:H\to\widehat H\), choose an algebraic
vector \(q\in\mathcal P_H(x,\phi x)\) generating a relatively
compact subgroup in the extension with parameter \(\phi x\).
Choose an algebraic lift \(a^\natural\) of that parameter.
The class
\[
       T_x(\phi)=\theta_{a^\natural}(\log q)
                              \pmod {k_{\log}}
\]
is well defined and additive and kills every skew map.
Under \(\mathsf T\), on rational homomorphisms
it has kernel the skew homomorphisms.
Images of any rationally independent classes modulo the skew
homomorphisms are algebraically independent over \(k_{\log}\).
\end{lemma}
\begin{proof}
To obtain a compact lift, first take any algebraic vector and
multiply it in the extension by an integer bringing \(x\)
into a small neighborhood of zero. Its ratio to the value
of a regular algebraic section normalized at zero is algebraic.
Correct the original vector by an algebraic root of that
ratio to put the multiple on the section. Changes of lift
then contribute only algebraic scalar logarithms, or an
algebraic form evaluated on \(\log_H x\). Here \(\log q\)
is the Lie logarithm of the rank-one extension with the
specified parameter. A ratio of two compact lifts is a
compact point of the torus and therefore a unit.
Additivity is the biextension rule. The skew classes vanish
by \eqref{ns:quadratic} applied to the doubled Ribet lift,
after fixed multiplications into the small charts. In this
argument a multiple \(M\) on both variables raises the vector
to its tensor power \(M^2\) and multiplies its logarithm
coordinate by \(M^2\) with the compatible lift. Any ratio
of algebraic vectors contributes only to \(k_{\log}\).

Now assume \(\mathsf T\). For independence take an arbitrary finite list of the generators
of \(k_{\log}\). Adjoin its abelian points to \(x\), multiply
the resulting tuple into the connected cyclic closure \(H'\),
and call the new point \(x'\). The projection \(f:H'\to H\)
is surjective and \(fx'=Mx\) for some \(M>0\).
The first- and second-kind values from the finite list are
algebraic linear combinations of the logarithms of an algebraic
lift of \(x'\), up to algebraic constants. Indeed project
that lift by each homomorphism, compare it with the corresponding
multiple of the original algebraic lift, and subtract the
algebraic vector difference. The maps
\(\widehat f\phi f\) remain independent modulo skew maps by
surjectivity of \(f\). The old third-kind fiber vectors give
the new ones by pullback and powering by \(M^2\), and the
lifts can be taken compatibly. Write the multiplicative
logarithms in terms of units independent modulo torsion,
by dividing out rational powers of \(p\) and taking a
basis of the finite rational span.

Use the extension of \(H'\) given by the tuple
\((\widehat f\phi_i f(x'))_i\), with an extra trivial
parameter for each independent unit. The point formed from
these lifts and those units generates densely. In fact its
projection generates \(H'\), and a deficient connected torus
in its closure would give an integral character whose pushed
out parameter is torsion. This follows by taking a
quasi-inverse to the isogeny from the image of the closure
in that rank-one extension to \(H'\). Density of \(x'\)
forces the corresponding homomorphism to vanish, leaving a
pure unit character, which cannot take a torsion value.
Likewise a row in \eqref{ns:bracket} would give, by
\eqref{ns:pair} with \(d_0=\mathrm{id}\), a skew rational
combination of these homomorphisms. Hence only pure unit
rows can occur there, with no further torsion relations.
Thus \(e=0\). Hypothesis \(\mathsf T\) gives joint independence
in the extension. Passing through all finite lists and then
to an algebraic extension proves the lemma.
\end{proof}

We recall the precise convention for the heights.
Let \(A/K\) be an abelian variety over a number field,
\(\lambda:A\to\widehat A\) a polarization over \(K\).
Use the cyclotomic character on ideles with local additive
components
\[
 \rho_v(z)=
 \begin{cases}
    \operatorname{Tr}_{K_v/\AbQ_p}\log_p(z)&v\mid p,\\
    -\operatorname{ord}_v(z)\log_p\#\kappa(v)
                                 &v\nmid p,\ v\text{ finite},\\
    0&v\text{ infinite}.
 \end{cases}
\]
This convention gives zero on \(K^\times\) by the norm formula.
We use the height obtained by summing local \(\rho_v\)-splittings
of the Poincar\'e biextension, with the second point mapped
by \(\lambda\), as in \cite[\S\S1,3]{AbMazTate},
\cite[\S2]{AbWerner}. Each splitting is additive in each
variable in the biextension sense and changes by \(\rho_v\)
under scalar multiplication. At finite places away from \(p\)
take the canonical unramified splittings, at infinity zero.
At \(v\mid p\), one choice is given by a linear splitting
\(s_v:\AbLie\widehat A\to L_{\widehat A}\) of the projection,
over \(K_v\). For small \(x,y\) and a nonzero vector
\(q\in\mathcal P_A(x,y)(K_v)\), its value is
\[
      \rho_v\bigl(q/h_1(u,s_v\log_{\widehat A}y)\bigr),
            \qquad d\pi_A u=\log_A x .
\]
The denominator is independent of the lift \(u\).
The horizontal identities above make this biadditive.
Extend to all fibers by multiplication in both variables
and division of the value by the corresponding product of
integers. This is well defined by biadditivity on small
subgroups and compactness of \(A(K_v),\widehat A(K_v)\).
Call such a choice algebraic if the coefficients of \(s_v\)
in algebraic bases are algebraic over \(\AbQ\).
There are always such choices, for instance over \(K\).
No reduction assumption is needed for this definition.
The resulting global pairing \(h\) is computed using any
nonzero vector over \(K\) in the appropriate Poincar\'e fiber.
The sum is finite by spreading out over the good integral
models, and independence of the vector follows from the
vanishing on \(K^\times\). We allow nonsymmetric splittings.

\begin{theorem}[Conditional height assertion]\label{ns:reg}
Assume \(\mathsf T\).
Let \(P_1,\ldots,P_r\in A(K)\) be independent modulo torsion.
For algebraic splittings at all \(v\mid p\) the matrix
\[
                     (h(P_i,P_j))_{1\le i,j\le r}
\]
is invertible. For arbitrary continuous local
\(\rho_v\)-splittings its restriction to
\[
  D_p=\ker\left(\AbQ_p^r\longrightarrow
          \bigoplus_{v\mid p}\AbLie A(K_v),\quad
           c\longmapsto\bigl(\sum_i c_i\log_{A,v}P_i\bigr)_v
          \right)
\]
is independent of the choices and nondegenerate.
Each determinant of positive size asserted to be nonzero
here is transcendental over \(k_{\log}\), using a basis
over \(k_{\log}\) for the second determinant after extension
of scalars.
\end{theorem}
\begin{proof}
For any two continuous splittings their difference descends
to a continuous biadditive pairing on
\(A(K_v)\times\widehat A(K_v)\). Away from \(p\) this pairing is zero. At a finite place of residue
characteristic \(\ell\ne p\) an open pro-\(\ell\) subgroup has zero
image in the additive group of \(\AbQ_p\), and at infinity the
identity component has zero image by connectedness. In both cases
the remaining quotient is finite. At a place above \(p\), on small logarithm charts
such a pairing is \(\AbZ_p\)-bilinear by continuity, hence
extends to a \(\AbQ_p\)-bilinear form on the Lie spaces.
Multiplication into the charts shows that the original
pairing factors through the logarithms. This proves
independence on \(D_p\) and reduces both conclusions to
algebraic splittings.

Put \(B=\operatorname{Res}_{K/\AbQ}A\), with polarization
\(\lambda_B\) given geometrically by the product of the
conjugate polarizations. Use the tuple of the \(P_i\) in
\(B^r(\AbQ)\), and multiply all of them by the same positive
integer so that their tuple \(x\) is dense cyclic in the
identity component \(H\) of its closure. This multiplies
the original matrix by a nonzero rational scalar and
leaves \(D_p\) unchanged. Write \(f_i:H\to B\) for the
projections and
\(\phi_{ij}=\widehat f_i\lambda_B f_j\).
We claim, with this multiplication understood, that
\begin{equation}\label{ns:hen}
                  h(P_i,P_j)=T_x(\phi_{ij})\pmod {k_{\log}}.
\end{equation}

Indeed for a finite \(v\nmid p\) the value of the canonical
unramified splitting is a rational multiple of
\(\log_p\#\kappa(v)\), by multiplying both variables into the
identity components of the N\'eron models and using the
integral biextension there. At \(v\mid p\) first multiply
both arguments into small charts, which can be done at all
such places simultaneously. Use algebraic lifts of the
parameters, small after the same multiplication.
In each embedding inducing \(v\), replacing \(s_v\log y\)
in the local expression by the logarithm of an algebraic
lift of \(y\) changes the logarithm of the ratio by
\(B_A(u,\eta)\) for a vertical difference \(\eta\).
It belongs to \(k_{\log}\), since the splitting is algebraic
and the entries of \(\eta\) use only first- and second-kind
logarithms. A noncompact vector can be corrected by an
algebraic scalar separately in each embedding, with cost
in \(k_{\log}\). The remaining term in that embedding is
the third-kind coordinate in Lemma~\ref{ns:third}, for the
given conjugate pair of points. This follows directly by
dividing by the horizontal lift defining the logarithm.
The trace at \(v\) sums exactly these terms over the
embeddings inducing \(v\). Tensoring all conjugate Poincar\'e
fibers and pulling back by the \(f_i\) gives the fiber
\(\mathcal P_H(x,\widehat f_i\lambda_B f_j(x))\).
Functoriality and the biextension law sum the logarithm
coordinates to give \eqref{ns:hen}.

Let \(E\) be the rational span of the classes of the
\(\phi_{ij}\) modulo skew homomorphisms. In that quotient
\(\phi_{ij}=\phi_{ji}\). By Lemma~\ref{ns:third} the matrix
is the sum of a matrix over \(k_{\log}\) and the symmetric
matrix
\[
               M(T)=(T([\phi_{ij}]))_{i,j},
\]
where \(T\) is a linear functional on \(E\) whose coordinates
in a rational basis are algebraically independent over
\(k_{\log}\). We use the positive-definite specialization
of Fan and Wan \cite[Proposition~13.2]{AbFW}. It applies to
the leading part even if our matrix over \(k_{\log}\) is
nonsymmetric. Indeed evaluation on \(x\) by the real
canonical Poincar\'e height defines a real linear functional
\(\phi\mapsto\langle x,\phi x\rangle_{\rm NT}\), vanishing
on skew homomorphisms by functoriality and symmetry under
transposition. With the positive sign convention its values
on the \(\phi_{ij}\) form the ordinary N\'eron--Tate Gram
matrix on the independent points of \(B(\AbQ)\).
Consequently the top homogeneous part of the determinant
is nonzero.

For the restriction, choose a rational basis of \(\AbLie B\).
The matrix \(L\) with columns \(\log_B P_i\) in that basis
is generic over \(\overline{\AbQ}\) on the rational subspace
\(\AbLie H\) by \(\alg\) applied to \(x\). Its kernel
is exactly \(D_p\), since the local Lie algebra of the
restriction of scalars is the indicated direct sum. On a
nonempty rational open of that subspace there is a rational
matrix \(U(L)\) whose columns form a basis of its kernel,
by solving with a maximal minor. The entries at the given
\(L\) lie in \(k_{\log}\). If the kernel dimension is positive,
\(\det(U(L)^{\mathsf t}M(T)U(L))\) is a nonzero polynomial
in the variables of \(T\) over \(k_{\log}\).
In fact specialize \(L\) first to a rational point of that
open and \(T\) to the real positive definite example. This
makes the determinant positive. Genericity of the actual
\(L\) then gives the asserted nonvanishing polynomial.
It is the leading homogeneous part of the restricted
determinant. In both arguments positive degree and algebraic
independence imply transcendence of the value. A basis
change over \(k_{\log}\) changes the latter determinant by a
nonzero square in that field.
\end{proof}

\paragraph{Why the restriction is necessary.}
Take a nontorsion point \(P\) and a place \(v\mid p\).
Both \(\log_{A,v}P\) and \(\log_{\widehat A,v}\lambda P\)
are nonzero, by multiplying into injectivity neighborhoods.
Choose \(\Q_p\)-linear functionals \(a,b\) with value one on
the respective vectors. Modify just that local splitting by
adding the pairing
\[
  (X,Y)\longmapsto
       -h(P,P)\,a(\log_{A,v}X)\,b(\log_{\widehat A,v}Y).
\]
It is continuous, biadditive and independent of the fiber
vector, so the scalar rule is preserved. The new global
value on \((P,P)\) is zero. This rules out full
nondegeneracy for \emph{all} continuous choices already
for a list of length one. Independence of the restriction
to \(D_p\) needed no transcendence assumption.

\subsection{Comparison with the ordinary and elliptic cases}

The full cyclotomic assertion at good ordinary places is
Fan and Wan's \cite[Theorems~A and B]{AbFW}, with their
connected monodromy assumption in the general case. Their
unit-root complement need not satisfy our algebraicity
condition. The identification of the ordinary Mazur--Tate
pairing with the one from the unit root is due to Iovita and
Werner \cite[Proposition~3.2 and Theorem~3.6]{IW}. In fact
Fan and Wan's stronger independence assertion already implies
the following two nondegeneracy conclusions in their setting.
We include the change of splitting so that the extent of
this overlap is explicit.

\begin{proposition}[Consequence of Fan and Wan]\label{prop:fw}
Assume the setting and the claims of
\cite[\S13, Propositions~13.2 and 18.1]{AbFW} under their
Theorem~B. Then the full matrix is invertible for algebraic
splittings. Its restriction to \(D_p\) is nondegenerate for
every continuous splitting. Neither conclusion here requires
\(\mathsf T\) or \(\cmp\).
\end{proposition}
\begin{proof}
Use their \(C'\) isogenous to \(H_{\overline{\Q}}\) and
their lift \(P\) of the tuple multiplied by \(m_1\).
Their \(l=\log P^\natural\) and \(T_a\) are jointly independent
over \(\overline{\Q}(\Pi)\), with \(\Pi\) their unit-root
projection. The images of \(l\) giving the columns of \(m_1 L\)
are an algebraic linear projection onto \(\Lie H\). Hence
\(L\) is generic there, and the \(T_a\) are independent over
\(\overline{\Q}(L)\). Their matrix for the unit-root height is
\[
            m_1^{-2}\Big(\sum_a c_{ij,a}T_a\Big)_{i,j}.
\]
The coefficients are rational and the same real positive
definite specialization is available by their Proposition~13.2.

For the full matrix put \(F=\overline{\Q}(\Pi,l)\).
Replacing the unit-root splittings by algebraic ones adds
a matrix over \(F\). To verify this without adjoining the
unit-root projection for the whole ambient product, let
\(\varphi_j:C'\to B_{\overline{\Q}}\) be their projection on
the \(j\)-th column. In every embedding above \(p\), the
unit-root lift of the second argument, multiplied by \(m_1\),
is the corresponding component of
\[
        d(\lambda_B\varphi_j)^\natural(1-\Pi)l .
\]
Indeed it has the correct projection and is in the unit-root
complement by functoriality of the slope decomposition
\cite[\S\S12.1, 13.1--13.2]{AbFW}. Here \(d(\cdot)^\natural\)
means the Lie map on universal extensions. An algebraic splitting
applied to the same projected logarithm has entries in
\(\overline{\Q}(l)\). Pair the difference of these lifts with
the first logarithm and sum over the embeddings, which computes
the traces. This gives the asserted correction over \(F\),
including the factor from dividing out \(m_1^2\).
The adjusted determinant as a polynomial in the \(T_a\) over
\(F\) still has the same nonzero top homogeneous part. By
\cite[Proposition~18.1]{AbFW} it is nonzero at the actual values.

For the restriction start with the unit-root choice.
In the rational chart for \(U(L)\), specialize \(L\) to a
rational point to test the determinant, exactly as above.
Independence now gives nonvanishing at the actual \(L,T_a\).
The difference-of-splittings argument transfers it to all
choices. This argument alone gives no independence over
the whole field \(k_{\log}\).
\end{proof}

For \(E/\Q\) see also Stefansson \cite[Proposed theorem~1]{AbStef}.
His statement includes the upper triangle of the polarized
Bernardi matrix and the first- and second-kind values at good
\(p\ge5\) and at good \(p=3\) with \(3\mid a_3(E)\).
The vectors \(e_i-(z_i/z_1)e_1\), \(i>1\), used there are
precisely a basis of \(D_p\) in that case.

\section{The relative semi-abelian statement}\label{ns:relative}

The relative version uses the same coefficient field
\(k_{\rm sh}\) as Theorem~\ref{ab:relthm}. The rank count
changes in one place. At the original point in \S\ref{ns:kummer}
use \(H=A\), \(d_0=\mathrm{id}\) and replace \(\mathcal T_Y\)
by
\[
         \mathcal T_{\rm alg}
             =\{b'\in\AbZ^f:\ \prod_iY_i^{b'_i}
                                  \in\overline{\AbQ}^{\,\times}\}.
\]
Write \(e_{\rm alg}=\operatorname{rank}_{\AbZ}\mathcal T_{\rm alg}\).
In the split case this counts precisely the independent
multiplicative relations with algebraic right hand sides.

\begin{theorem}[Conditional relative version]\label{ns:rel}
Assume \(\shp\) for the enlarged short paths below,
the approximation input of Section~14, the scalar logarithm
assertion of \cite[Theorem~A]{AbPS}, and the external
comparison and approximation inputs of
Theorem~\ref{ns:thm} for the fixed data used here.
In Theorem~\ref{ns:thm} the rank of the discrepancy in
\(\Omega^1_{\AbC_p/k_{\rm sh}}\) is \(2g+t-e_{\rm alg}\).
The corresponding statements on transcendence degree and
on local dimension hold with base \(k_{\rm sh}\) and this
number in place of \(b(Q)\).
In Lemma~\ref{ns:third} and Theorem~\ref{ns:reg} one may
therefore enlarge \(k_{\log}\) to the algebraic closure
of \(k_{\log}k_{\rm sh}\) in \(\AbC_p\).
\end{theorem}

\begin{proof}
We first describe the obstruction intrinsically. For
\(H=A\), rational rows in \(\mathcal R\) correspond exactly
to relations \(a_r=\phi x\) up to isogeny with \(\phi\)
skew, by \eqref{ns:bracket} and \eqref{ns:pair}. In one
direction take a common multiple to clear torsion.
Conversely such an equality at the dense cyclic tuple in
\(J\) holds on \(J\), yielding \eqref{ns:bracket}. The map
\(\phi\) is unique up to the specified common denominator
by density of \(x\) in \(A\). The doubled sections are
multiplicative in the row and homomorphism, so the additional
condition of an algebraic quotient \(Y\) is independent of
clearing denominators. This description also shows that a
rational row gives an obstruction if and only if any nonzero
multiple does. Under isogenies and multiplication of the
point the same criterion holds with the transported data,
by the biextension laws and the quadratic multiplication
identity. More explicitly, multiplying the base point \(x\)
and the lifted point in \(G\) by \(M\) permits replacing
\(m\) in \eqref{ns:pair} by \(Mm\), and raises the quotient
to its \(M^2\)-th power. Multiplying just the extension
parameters and fiber vectors by \(M\) replaces \(\phi\)
by \(M\phi\) and raises the quotient to the \(M\)-th power.

The absence of these rows passes to connected quotients.
Indeed a character of the quotient torus pulls back to
a character of the original torus, injectively, and a skew
homomorphism on the abelian quotient pulls back along
\(f:A\to A'\) to \(\widehat f\phi f\). The corresponding
Poincar\'e vectors are identified by functoriality. This
applies also to the doubled section by its definition
using transposition. The pushout fiber identification uses
the given homomorphism of extensions. It is unique since
there is no nontrivial character of the abelian base.
Thus a nonzero obstructing row downstairs gives one upstairs.

Prove first the assertion of full differential rank when
\(e_{\rm alg}=0\). Use the minimal counterexample, closed
forms and quadratic contact of \S\ref{ns:start} over
\(k_{\rm sh}\). As in \S\ref{ab:relative} choose the fixed
line, number field \(K\), endpoint \(T_*\), and truncation
\(n_0\) accounting for the coefficients, including \(Q\)
if it is algebraic over this field of periods. We must allow
a common Tate degree one in the two systems.

\emph{Fixing the Tate degree one classes.}
Let \(\Gamma\subset K^\times\otimes\AbQ\) be the finite
span of the classes of the two-step subquotients between
successive Tate degrees in the retained object through
\(n_0\), read entrywise in bases of the graded terms.
We use the Kummer identification
\[
 \operatorname{Ext}^1_{\mathrm{MT}(K)}
              (\AbQ(0),\AbQ(1))=K^\times\otimes\AbQ
\]
and the realization of each class in the proof of
\cite[Proposition~1.7]{DG}, applied to the path groupoids of
\cite[Theorem~4.4]{DG} with the rational punctures and tangent
over \(K\). On the
cyclotomic kernel, if all the Kummer characters of
\(\Gamma\) vanish, the Galois matrix is the identity through
degree increase one. The statement is independent of a
splitting of the grades there. It passes to tensor products,
subobjects and quotients, using the induced filtrations.
Choose representatives \(\gamma_1,\ldots,\gamma_{f_0}\) of
a basis of \(\Gamma\), with \(f_0=\dim\Gamma\), the first \(s\)
spanning the kernel of the chosen \(p\)-adic valuation.
Append to the fixed period list
\[
                      l_j=\log_p(\gamma_j^a),
                        \qquad 1\le j\le s,
\]
for a sufficiently divisible fixed positive integer \(a\).

For precision use separate ordinary curves with maps
\(E_j\mapsto1+c_j E_j\) as in \S\ref{ab:split}, with
terminal value \(E_j^*=(\gamma_j^a-1)/c_j\), taking \(a\)
large enough for the interpolation at the already chosen
\(T_*\). The added endpoints are in \(K\), hence their
chosen values lie in \(\AbQ_p(T_*)\).
Retain just the two-dimensional Kummer quotient in each
of those systems. This prevents the additional raw punctures
from enlarging \(\Gamma\). All the products in the definition
of \(V_2(d)\) in \S\ref{ab:relative} thus use this same
\(\Gamma\), independently of \(d\).

Include the new numerical coordinates in \(C_*\), and set
\(\mathcal Y=\operatorname{loc}_{\overline{\Q}}(C_*)\)
and \(n=\dim\mathcal Y\) for the enlarged list.
The first \(s\) logarithms are rationally independent. Indeed a
relation, after clearing denominators and exponentiating
on the small disk, gives a multiplicative relation on the
\(\gamma_j\). They are algebraically independent by
\cite[Theorem~A]{AbPS} applied to these small logarithms,
whose exponentials are algebraic. Hence we may extend them
to a coordinate transcendence basis \(c\) of \(\mathcal Y\).
This step needs an assertion on numerical values. Independence
of formal Kummer characters alone would not suffice.
If necessary start with one nonzero short logarithm before
fixing \(\Gamma\), to make \(n>0\).
Use degree one for each new retained coordinate.
The new raw factors are entirely visible. To keep the degree
bounds precise, truncate the \emph{combined} second system at
total degree \(d\) with the Kummer variables counted once per
letter. Its degree-zero term is retained. For the scalar test
take full raw path truncations before passing to the Kummer
quotients, adding the two available puncture letters on each
auxiliary curve as in \S\ref{ab:split}. Give each new factor
its own length bound \(D\). Relative to \S14 this adds \(sD\)
to \(D_{\rm tot}\), without changing the bound \(2d\) on
the total retained degree of the two systems. In the scalar
and rank tests they use independent ordinary displacements,
the Taylor transports in \(E_j-E_j^*\) and the ordinary
logarithm series on the arc. The algebraic endpoints are
included among the flat \(X\) coordinates of the sheet.
The \(p\)-adic continuation on the split disk is the
Kummer vector obtained by the compatible small roots,
fixed by local Frobenius. Thus the joint system has
the scalar and comparison requirements of \S\ref{ab:relative}
with a fixed number of additional ordinary factors. The
lower bound \(q_2\gg d^n\) is the separate hypothesis
\(\shp\) for this list.

\emph{The sheet calculation.}
Use the construction of \S\ref{ns:kummer} on each sheet,
but apply \cite[Lemma~3.1]{AbMP} to
\((Y_1,\ldots,Y_f,\gamma_1,\ldots,\gamma_{f_0})\).
The extra coordinates are fixed algebraic numbers. Let
\(\mathcal T_\Gamma\) be the saturation of the projection
of its torsion relation lattice onto the first \(f\)
coordinates. By taking minors and saturation in fixed
dimensions this lattice has a subpower basis and for each
basis row \(b'\) we have an equality
\begin{equation}\label{ns:shared}
           \prod_i Y_i^{q_0 b'_i}
                  =\zeta\prod_{j=1}^s(\gamma_j^a)^{a_j},
       \qquad q_0>0,\qquad q_0,\ |a_j|\le k^{o(1)}
\end{equation}
with \(\zeta\) a root of unity. To see the restriction to
the first \(s\) constants, evaluate on the small sheet.
All \(Y_i\) are \(p\)-adic units by the small charts in
\eqref{ns:quadratic}. Hence the constant exponent combination
is in the valuation kernel. Clear a nonzero minor in the
projected relation space and the fixed factor \(a\).

Put \(e'=\operatorname{rank}\mathcal T_\Gamma\) and
\(u=2h+t-e'\). Taking the logarithm of \eqref{ns:shared}
in \eqref{ns:quadratic} gives the summed polynomial equations
on the sheet as before, now with right hand side
\(q_0^{-1}\sum_j a_j l_j\). To apply the small value
criterion multiply through by \(q_0\). The logarithm of
the torsion factor vanishes. On the complex germ
\eqref{ns:centered} accordingly acquires the extra term
\(-q_0^{-1}\sum_j a_j l_j\) on the right. Thus the joint
centered map lies in a graph of degree at most two over
\(u+n\) coordinates. Its fiber with \(dc=0\) has the
same quadratic form as before.

Use Lemma~\ref{ab:selection} with a transcendental
coordinate of \(Q\) over \(k_{\rm sh}\), when available.
Either the projection to \(\mathcal Y\) loses dimension
and the smooth locus of its image gives the bound
\(C(m_0+1)^{u+n-1}\), or the independent variables supply
a tangent moving \(Q\) with \(dc=0\). In the latter case
apply the relative contact argument of \S\ref{ab:relative},
using quadratic arcs instead of lines as in
\S\ref{ns:start}. The \(c\)-coordinates are constant along
the chosen arc in the graph parameters. If \(Q\) is algebraic
over \(k_{\rm sh}\) and the projection to \(\mathcal Y\) is dominant,
the sheet dominates the absolute locus of \((Q,C_*)\).
It then has \(H=A\) and \(e'=0\), since any row in
\eqref{ns:shared} would give an algebraic obstruction at
the original point. The strict absolute dimension bound
applies. This proves the stated jet estimate in every case.

\emph{Separating the actions.}
The abelian translations \(T_\ell J\) still have a subpower
index bound after requiring the entire second action
\(\rho_2\) on \(U_2(d)\) to be fixed. This is the successive
conjugation argument of \S\ref{ab:relative}, applied to the
fixed ambient abelian product. Thus the commutators giving
the annihilator of the rows \(r_i\) in Lemma~\ref{ns:unipotent}
can also be taken to fix \(\rho_2\).

For the remaining directions the joint multiplicative
estimate gives \(\kappa_Y\) in the annihilator of
\(\mathcal T_\Gamma\) up to subpower index while fixing
all divisions of the \(\gamma_j\) and the cyclotomic
character. Indeed a pair \((w,0)\) for such a vector \(w\)
annihilates the entire torsion relation lattice. The
corresponding second actions are already the identity
through degree increase one. First pass to the abelian
torsion field by taking the commutator with the homothety
as before, with torus factor \(\chi-1\) for
\(\chi=\lambda_0^2\). Conjugation preserves vanishing
through degree one. Next in the joint image on
\((\kappa_{(x,a)},\kappa_Y,\rho_2)\) take conjugation minus
the scalar \(\lambda_0\), meaning the group operation
\((\sigma\tau\sigma^{-1})\tau^{-\lambda_0}\) of
\S\ref{ab:relative}. This kills \(\kappa_{(x,a)}\)
and multiplies \(\kappa_Y\) by \(\chi-\lambda_0\).
For every remaining degree \(j\ge2\) in order apply
\((\sigma\tau\sigma^{-1})\tau^{-\chi^j}\). This kills the
degree \(j\) term of \(\rho_2\) and multiplies \(\kappa_Y\)
by \(\chi-\chi^j\). All factors have valuations
\(o(\log k)\), and the number of degrees is fixed.
In the pure torus case omit the abelian operations and
take a cyclotomic scalar of infinite order, raised to an
\(\ell\)-power of subpower size to lie over \(E_0\).
Now \eqref{ns:pure} and the commutator directions give all
the pure central directions needed for \(t-e'\) in the
first system, fixing the full second action.

Sample the \(q_2\) second columns by the powered automorphisms
of \S\ref{ab:relative}. Over each prescribed second sheet
use a conditionally uniform starting first sheet followed by the
\(q_*=\binom{d+u}{u}\) right actions above. All marginals
are uniform. For the enlarged measurement run the proof
of Theorem~\ref{thm:m-real} once with the punctured
endpoints of \S\ref{ab:relative}, the additional ordinary
Kummer factors and the fixed curves of \S15. Give the
extra ordinary factors their own independent endpoint
coordinates, using the flat copies only at specialization.
Their integrals have differentials \(d\log(1+c_jE_j)\).
The additional punctures used in the raw tests have zero
image in the Kummer quotient. Both parts use the same
candidate and the conditional marking law just given.
The mixed tests use the arc, leaving the small unit
comparison independent of these markings. For the
\(q_*q_2\) tensor columns there is
a minor of valuation \(o(\log k)\). In fact one can first
project in the common integral arithmetic basis to the
chosen abelian and torus coordinates of the first system
and to the saturated orbit span of the second. In these coordinates let \(B_j\)
be the matrix of the first columns above second column \(j\),
and \(C\) the matrix of the second columns. In block order the
projected matrix is
\((C\otimes I_{q_*})\operatorname{diag}(B_1,\ldots,B_{q_2})\).
Thus its determinant is
\((\det C)^{q_*}\prod_j\det B_j\), without any requirement
that the first matrices coincide. The arithmetic projections
here are used only to bound the ideal of minors. Apply the
coordinate projection at infinity to the unrestricted
common image, using both systems as in \S\ref{sec:project}
with \(D'=2d\).
The bounds are
\[
            \eta R_0\le 4d+\eta C_1
                    \frac{R_0^{u+n}}{q_*q_2},
          \qquad q_*q_2\gg d^{u+n}.
\]
Taking \(d=\lfloor R_0^{1-1/(2(b^\natural+n))}\rfloor\)
gives a contradiction uniformly, proving full rank in the
absence of algebraic obstructions.

For the general case select quotient torus characters whose
row space is complementary to the obstruction space. By
the pullback description at the start of the proof there
is no obstruction in this quotient. This gives the lower
bound. For the reverse inequality use the differentiated
identities of \S\ref{ns:start}, now with additive constants
\(\log_p(\prod Y_i^{b'_i})\) in \(k_{\rm sh}\). Every
algebraic scalar logarithm for this branch belongs to
\(k_{\rm sh}\), by clearing valuation with a rational
power of \(p\) and taking a power into the small unit disk.
The same argument gives the dimension statement and equality
at algebraic lifts.

In Lemma~\ref{ns:third} over the enlarged field only
the additional abelian generators are needed, since the
multiplicative generators already lie in \(k_{\rm sh}\).
The skew-independent list gives \(\mathcal R=0\) in the
enlarged abelian product. The independence assertion follows
from the relative result on this product, by the finite-list
argument. For the determinant use the same \(U(L)\) and
specialization as in Theorem~\ref{ns:reg}. Here genericity
of \(L\) follows already from the relative theorem with
trivial torus.
\end{proof}

\section{Algebraic points in a logarithmic span}\label{ab:wald}

This section can be read on its own. Set \(k_0=\overline{\Q}\). Use the following
preprint assertion of He and Jian \cite[Theorem~1.2]{HJ}
as an explicit input, denoted by \(\mathsf{A}\). For an abelian variety
\(H/k_0\) and \(Q\in H(k_0)\) with dense cyclic subgroup, its logarithm
at every prime and embedding is a generic point of \(\Lie H\) over \(k_0\).
Generic means that evaluation on the coordinate ring is injective.
For a zero-dimensional variety the convention is vacuous.
We will say explicitly where we need the stronger statement
\(\mathsf{N}\) of \S\ref{intro}, which involves nonalgebraic points.

\subsection{Two uses of generic rank}

For the closure problem of Poonen and Waldschmidt
\cite{Po,AbWald}, the simple case over \(\Q\) is already
\cite[Theorem~1.1]{HJ}. For \(A/\Q\) simple over \(\Q\) and a subgroup
of \(A(\Q)\) of rank \(r\), the predicted dimension is
\(\min(r,\dim A)\). Their Lemma~2.1 gives the maximal-rank argument.
We use the matrix space attached to one cyclic closure as in
Ganz \cite[Theorem~1.1 and \S7]{AbGanz}. Generic rank in this space need
not be replaced by a noncommutative rank.

\begin{proposition}\label{ab:rankplaces}
Assume \(\mathsf A\) for abelian varieties. For the mixed case
assume in addition genericity of ordinary logarithms of dense
\emph{algebraic} points with unit torus coordinates on split products,
and for tori alone use the corresponding assertion of \cite{AbPS}.
Let \(G/K\) over a number field be a product of an abelian variety and a torus, or become such a product up to isogeny over the algebraic numbers. Let \(\Gamma\subset G(K)\) be finitely generated, with relatively compact image in each \(G(K_v)\) for a set of places \(v\) over \(p\). For a tuple \(\mathbf P\) of \(r\) generators, choose an embedding \(\overline{\mathbb Q}\to\mathbb C_p\) and let \(I\) be the embeddings of \(K\) inducing the selected places, viewed as embeddings into the algebraic numbers. Form
\[
   \mathcal G=\prod_{\tau\in I}{}^\tau G,\qquad
   H=\overline{\mathbb Z\,(\tau\mathbf P)_{\tau\in I}}^{\,\mathrm{Zar},\circ}
       \subset\mathcal G^r .
\]
The \(\mathbb Q_p\)-analytic dimension of the closure in the selected product equals the generic column rank of
\(\operatorname{Lie} H\subset(\operatorname{Lie}\mathcal G)^r\).
For an abelian variety, if all places above \(p\) are selected this dimension is independent of \(p\).
\end{proposition}

\begin{proof}
Pass to a common multiple of the generators in compact logarithm charts, which does not affect dimension. The closure in those charts is a finite union of translates of the span over \(\mathbb Z_p\) of the logarithms. Extending the coefficient field from \(\mathbb Q_p\) to \(\mathbb C_p\) separates the components indexed by \(I\). After passing to an isogeny, \(H\) is a product of an abelian variety and a torus, as in Section~\ref{ab:split}. All projected torus coordinates are units by relative compactness. The indicated input on \(H\), applied to a multiple in its identity component, gives genericity for the tuple in its Lie algebra. Isogenies are invertible on Lie algebras, so this argument applies before the change of group as well. For all places the set \(I\) consists of all embeddings into the algebraic numbers, independent of \(p\).
\end{proof}

\subsection{The subgroup detected by the logarithm}

Fix an abelian variety \(A/k_0\) and a finite list
\(\mathbf P=(P_i)_{i=1}^r\) in \(A(k_0)\). Put
\[
 H=(\overline{\Z\mathbf P}^{\,\mathrm{Zar}})^\circ,\qquad
 Q=a\mathbf P\in H(k_0),\qquad a\in\Z_{>0}.
\]
Multiplication by \(a\) maps the connected component onto itself
and kills the component of \(\mathbf P\), so \(Q\) generates densely in \(H\).
Let \(x\) be the generic point of \(\Lie H\) with field
\(F=k_0(\Lie H)\). Write \(x_i\) for the columns in \(\Lie A_F\).
Define
\[
 W_x=\Span_F\{x_i\},\qquad
 D_*=\sum_{\Lie D_F\subset W_x} D,\qquad
 \pi:A\to B=A/D_* .
\]
Here and below \(D\) runs through abelian subvarieties over \(k_0\).
A finite sum of maximal dimension realizes the displayed sum,
since Lie algebras add. Define the subgroup
\[
\begin{aligned}
 U&=\{u\in\Hom(H,B):du(x)\in d\pi(W_x)\},\\
 \Delta&=\{b\in B(k_0):mb=u(Q)\text{ for some }m>0,\ u\in U\}.
\end{aligned}
\]
The integer \(m\) may depend on \(b\). The condition on \(du\) amounts
to linear equations on \(u\) by adjoining a column and expanding minors
of size \(1+\dim_F d\pi(W_x)\). If that rank is full there are no
conditions. The group \(U\) is finitely generated, since \(\Hom(H,B)\)
is, and \(\Delta\) has finite rank. It includes all torsion.
Replacing \(a\) by a multiple does not change \(\Delta\).

The use of constant directions and augmented minors parallels the spaces
\(E,S\) in Ganz \cite[\S11, Theorem~11.1]{AbGanz} for split tori.
Here the constant directions retained are Lie algebras of abelian
subvarieties. Ganz's Theorem~14.4 concerns the components of the
Zariski closure of \(X(K)\) for a fixed number field \(K\).
Here the point being tested ranges over \(k_0\). We test
membership in a vector span, which forgets
the integral lattice and the finite components of a topological closure.

\paragraph{The classical linear case.}
If at one fixed prime the space \(W_p=\Span_{\C_p}\{\log_A P_i\}\)
descends to \(k_0\), the analytic subgroup theorem already
settles the membership test at that prime. Apply
\cite[Theorem~1]{MaT}, or \cite[Theorem~1.1]{FP}, to every
nontorsion \(P_i\) for a proper nonzero \(W_p\). The resulting
algebraic subgroups contain the points and have Lie algebras
inside \(W_p\). Their connected components sum to an abelian
subvariety \(D\) with \(\Lie D_{\C_p}=W_p\), since every
logarithm is in the sum after multiplication. For the zero
and full spaces take \(D=0,A\), respectively. The points
passing the test then project precisely to torsion in \(A/D\),
even for points of \(\C_p\), by injectivity on a small
logarithm chart after multiplication. Compare also the
nonvanishing result of \cite[Theorem~1.1]{BSW}.
For a span that moves with the logarithms the augmented
minors can have higher degree, and we instead use \(\alg\).

\begin{theorem}[Exact algebraic locus under \(\mathsf A\)]\label{th:loc}
For every prime and embedding, put \(W_p=\Span_{\C_p}\{\log_A P_i\}\).
Then
\[
 \{y\in A(k_0):\log_A y\in W_p\}=\pi^{-1}(\Delta)\cap A(k_0).
\]
In particular the set on the left is independent of both choices.
\end{theorem}

\begin{proof}
Write \(Z=\log_H Q\). Under \(\mathsf A\), evaluation \(x\mapsto Z\)
embeds \(F\) in \(\C_p\) and identifies \(W_x\) after scalar extension
with \(W_p\). Thus \(\Lie(D_*)_{\C_p}\subset W_p\). For \(\pi y\in\Delta\),
the equality \(m\,d\pi(\log_A y)=du(Z)\) proves the asserted membership,
because the kernel of \(d\pi\) is already in \(W_p\).

For the converse, set
\[
 J_y=(\overline{\Z(Q,y)}^{\,\mathrm{Zar}})^\circ\subset H\times A,\qquad
 D_y=\ker(J_y\to H)^\circ\subset A .
\]
The image in \(H\) is all of \(H\), as it contains a positive multiple
of \(Q\) with dense orbit. A suitable multiple of \((Q,y)\) generates
densely in \(J_y\). Apply \(\mathsf A\) to that multiple and divide by
the same integer. Then \((Z,\log_A y)\) is generic on \(\Lie J_y\).
All minors of size \(1+\dim W_x\) of the columns augmented by the
last logarithm vanish identically on this Lie algebra. Above \(x\)
the original columns have full generic rank. Hence each last column
in the affine fibre belongs to \(W_x\). Subtracting two such columns
gives \(\Lie(D_y)_F\subset W_x\), so \(D_y\subset D_*\).

The map \(J_y/D_y\to H\) is an isogeny, say \(\alpha\). Projection
to \(B\) induces a morphism \(v:J_y/D_y\to B\). Choose an isogeny
\(\eta:H\to J_y/D_y\) with \(\eta\alpha=[t]\), \(t>0\).
If \(s(Q,y)\in J_y\), \(s>0\), then
\[
 st\,\pi y=(s\,v\eta)(Q).
\]
This calculation retains the factor \(s\) even if the cyclic closure
is disconnected. With \(u=s\,v\eta\), taking logarithms gives
\(du(Z)\in d\pi(W_p)\). Genericity of \(Z\) and the augmented-minor
test give \(u\in U\), as required.
\end{proof}

\begin{remark}\label{rm:geofactor}
Even for \(y\in A(\C_p)\) the varieties \(J_y,D_y\) descend to \(k_0\).
Indeed homomorphisms of abelian varieties are unchanged by extension
of algebraically closed fields, by rigidity, and a rational idempotent
cuts out each abelian subvariety up to isogeny. The isogeny calculation
with \(D_y\) in place of \(D_*\) shows that \(y\bmod D_y\) is algebraic.
It uses only the algebraicity of \(Q\) and finiteness of multiplication.
It gives no genericity assertion for the joint logarithms of a
nonalgebraic pair.
\end{remark}

\section{Curves, local points and finite descent}\label{ab:descent}

Stoll's strong Chabauty conjecture and a saturation variant are recorded
in \cite[\S4.2, Conjectures~2--3]{Dog}. They concern density one and
rational local points. We distinguish two quantifiers in a related
logarithmic test. The first concerns algebraic points at every prime.
The second concerns \emph{all} local points. The distinction is essential
to finite descent.

\begin{theorem}[Curves]\label{ab:finite}
Let \(C/k_0\) be a smooth projective connected curve and \(f:C\to A\)
a map whose image generates \(A\) by differences. Keep the notation
of Theorem~\ref{th:loc}, including \(b=\dim B\), and assume \(\mathsf A\).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The algebraic solutions of \(\log_A f(x)\in W_p\) form exactly
\((\pi f)^{-1}(\Delta)\) on \(C(k_0)\). This set is finite if and only
if \(b\ge2\).
\item Suppose \(\dim A-\dim_F W_x\ge2\). It suffices to verify
this inequality on a quotient, projecting \(W_x\) as well. Assuming
\(\mathsf N\) on the abelian varieties used below, every solution in
\(C(\C_p)\) belongs to the finite algebraic set in \textup{(i)}.
This applies when \(\rk\langle P_i\rangle\le\dim A-2\).
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), apply Theorem~\ref{th:loc}. If \(b=0\), every point qualifies.
If \(b=1\), the map to the elliptic curve \(B\) is surjective and all
torsion fibres qualify. For \(b\ge2\), the image of \(\pi f\) is an
irreducible curve generating \(B\) by differences, so it cannot be
a translate of an elliptic curve. Finite-rank Mordell--Lang
\cite{AbMcQ} gives finiteness of its intersection with \(\Delta\).
Pull back along the finite map to the image.

For (ii), codimension cannot increase on taking a linear quotient, and
\(\dim_F W_x\ge\dim D_*\). Thus \(b\ge2\). Suppose \(x'\in C(\C_p)\)
is transcendental and \(y=f(x')\). By Remark~\ref{rm:geofactor},
\(y\bmod D_y\) is algebraic. If \(D_y\ne A\), the map to \(A/D_y\)
is nonconstant with finite fibres, contradicting transcendence.
Thus \(J_y=H\times A\). Put \(h=\dim H\), \(g=\dim A\), \(w=\dim W_x\).
The ordinary inequality \(\mathsf N\) on \(J_y\) gives
\[
 h+g\le\operatorname{trdeg}_{k_0} k_0(Z,y,\log_A y)
 \le h+1+w .
\]
Indeed the first point \(Q\) is algebraic, \(Z\) has at most \(h\)
parameters, \(y\) has at most one and \(\log_A y\) needs at most \(w\)
coefficients in a column basis over \(k_0(Z)\). This contradicts
\(g-w\ge2\). The rank criterion follows because torsion has zero
logarithm and rational relations persist after taking logarithms.
\end{proof}

\paragraph{Boundary checks.}
If \(A\) is simple of dimension at least two and \(W_p\) is proper,
then \(D_*=0\). Even codimension one gives finitely many
\emph{algebraic} solutions. The displayed inequality in (ii) allows
equality in this case. At the other extreme, on \(E_1\times E_2\)
take a single generator \((P,0)\) with \(P\) nontorsion on \(E_1\).
Then \(D_*=E_1\times0\). On any curve generating this surface the
fibres above torsion on \(E_2\) already give infinitely many solutions.

\subsection{The global implication}

Use the modified adelic set with complex places omitted and real places
replaced by connected components \cite[\S1]{AbErr}. The superscript
\(\mathrm{f\text{-}ab}\) selects tuples that lift to some twist of each
finite abelian torsor. The twist may depend on the torsor.

For the adelic Mordell--Lang viewpoint compare
\cite[\S7]{Cr}, including its conditional treatment of totally
imaginary number fields. The finite-support argument below has
a rank hypothesis and uses only abelian logarithms. For other
approaches see Goel \cite{GoKim} on nonabelian Chabauty and
the author's proposed finite solvable descent \cite{ChenSec}.
Neither result is needed for the implication here.

\begin{corollary}[Conditional descent]\label{ab:stoll}
Let \(C/K\) be smooth, proper and geometrically connected of genus
\(g\ge2\) over a number field, with Jacobian \(J\).
Assume \(\rk J(K)\le g-2\), or the projected codimension hypothesis
of Theorem~\ref{ab:finite}(ii) for \(J(K)\).
Assume \(\mathsf A,\mathsf N\) as there and
\(\mathrm{Sha}(J/K)_{\rm div}=0\), for which the stronger finiteness
assertion of \cite[Theorem~1.1]{AbSha} would suffice. Then
\[
 C(\mathbb A_K)_{\bullet}^{\mathrm{f\text{-}ab}}
 = C(\mathbb A_K)_{\bullet}^{\mathrm{Br}}=C(K).
\]
If one also assumes the finite-cover criterion of
\cite[Theorem~8.2]{AbLocal}, the section map of \(C/K\) is bijective.
\end{corollary}

\begin{proof}
For a \(K\)-divisor \(D_0\) of degree \(a>0\), for instance a canonical
divisor, put \(f(x)=[a x-D_0]\). Its differences generate \(J\).
By pullback of torsors and \cite[Corollary~6.2]{AbStoll}, the image
of a surviving tuple belongs to the adelic closure of \(J(K)\).
At every finite place the logarithm therefore belongs to the local
linear span of \(\log J(K)\), since this subspace is closed.
Part (ii) of Theorem~\ref{ab:finite} puts every finite component in
one fixed finite set. Taking its \(K\)-conjugates and giving the union
the reduced structure yields a finite subscheme over \(K\).

The density-one version of \cite[Theorem~8.2]{AbStoll} makes the tuple
diagonal. No containment in that subscheme at real places is required,
as explained in \cite[\S3]{AbErr}. The reverse inclusion follows by
twisting at a rational point. For the Brauer--Manin equality use
\cite[Corollary~7.3]{AbStoll}. The locus surviving all finite torsors
lies between the rational points and the finite abelian locus.
The last assertion is the external criterion in
\cite[Theorem~8.2]{AbLocal}. Its passage from diagonal local
support to a point section uses Stix's theorem on Selmer
sections of finite support \cite[\S3, Corollary~5]{Stix}.
The identification of localizations of arbitrary sections
needed before that step is part of the cited external input.
\end{proof}

\section{Simultaneous descent over a number field}\label{ab:sim}

Considering all completions over a rational prime simultaneously increases the range of ranks in the previous application. The estimate below uses the subgroup generated by the algebraic locus of the whole tuple. Correlations among conjugate components therefore do not require an independence assumption on those components.

\begin{lemma}\label{ab:slope}
Assume \(\mathsf A\). Let \(B/\mathbb Q\) be a positive-dimensional abelian variety, \(\mathbf P\in B^r(\mathbb Q)\), and \(H\) the connected component of its cyclic closure. Fix a prime and an embedding. Write \(W\subset \operatorname{Lie} B_{\mathbb C_p}\) for the column span of \(Z=\log_{B^r}\mathbf P\). For an abelian subvariety \(D\subset B_{\overline{\mathbb Q}}\) put
\[
 c(D)=\dim D-\dim(W\cap\operatorname{Lie}D_{\mathbb C_p}).
\]
The minimum of \(c(D)/\dim D\) over all nonzero \(D\) is attained at a subvariety defined over \(\mathbb Q\). The function \(c\) is independent of the prime and the embedding. In particular, if
\[
             \operatorname{rank} D(\mathbb Q)<(1-\beta)\dim D
\]
for every \(\mathbb Q\)-simple isogeny factor \(D\) of \(B\), then \(c(D)>\beta\dim D\) for every nonzero geometric abelian subvariety \(D\).
\end{lemma}

\begin{proof}
The rank of \(Z\) and its rank after projection modulo any such \(D\) are the generic ranks on \(\operatorname{Lie}H\) by \(\mathsf A\) on a multiple of the tuple. Their difference computes the subtracted dimension in \(c\). In particular \(c\) is invariant under the action of the absolute Galois group of \(\mathbb Q\), and independent of the prime. For abelian subvarieties \(D,E\), the Lie spaces of \(D+E\) and \((D\cap E)^\circ\) are the sum and intersection of the respective Lie spaces. Projecting these vector spaces modulo \(W\) gives
\[
        c(D+E)+c((D\cap E)^\circ)\le c(D)+c(E).
\]
The possible ratios form a finite set. If their minimum is \(\beta_0\), the nonnegative function \(c(D)-\beta_0\dim D\) satisfies the same inequality and vanishes at zero. Thus the sum of any two minimizers is a minimizer. The largest one is unique, hence defined over \(\mathbb Q\). If \(D\) is defined over \(\mathbb Q\), an isogeny projector over \(\mathbb Q\) onto \(D\) sends \(W\) to a space of dimension at most \(\operatorname{rank}D(\mathbb Q)\) and is injective on \(W\cap\operatorname{Lie}D\). Ranks and dimensions add under isogeny products. Applying the rank hypothesis at the largest minimizer finishes the proof.
\end{proof}

\begin{theorem}[Dimension test]\label{ab:generalfinite}
Use the notation of \S\ref{ab:wald} with ambient variety \(A\)
over \(k_0\), and put
\(c(D)=\dim D-\dim_F(W_x\cap\Lie D_F)\).
Assume \(\mathsf A\). Let \(X\subset A\) be closed. Suppose that for
every positive-dimensional irreducible subvariety \(Y\subset X\)
over \(k_0\),
\begin{equation}\label{eq:strict}
 \dim Y<c(\langle Y-Y\rangle),
\end{equation}
where the brackets denote the abelian subvariety generated by differences.
The algebraic points \(y\in X(k_0)\) with \(\log_A y\in W_p\)
form one finite set, independent of the prime and embedding.
Assume also \(\mathsf N\) for the connected cyclic closures \(J_y\)
of Remark~\ref{rm:geofactor}. Then the same set exhausts the solutions
in \(X(\C_p)\).
\end{theorem}

\begin{proof}
The number \(c(D)\) is the dimension of the image modulo \(W_x\),
hence increases weakly with \(D\). Moreover
\(c(D)\le\dim\pi D\), since \(\Lie(D_*)_F\subset W_x\).
The map \(\pi|_X\) has finite fibres. Otherwise a positive-dimensional
irreducible subvariety of a fibre over a closed point would have its
differences in \(D_*\), contradicting \eqref{eq:strict}. The image
contains no translate of a positive-dimensional abelian subvariety \(E\)
of \(B\). Indeed a component \(Y\) above that translate dominating it
would satisfy
\[
 \dim Y=\dim E=\dim\pi\langle Y-Y\rangle
             \ge c(\langle Y-Y\rangle).
\]
As \(X\) is proper, its image is closed. Apply \cite{AbMcQ} to
\(\pi(X)\cap\Delta\), then use Theorem~\ref{th:loc}.

For an arbitrary solution, write \(z=\log_A y\), \(Z=\log_H Q\).
Let \(Y\) be its algebraic locus (the locus of \(y\) over \(k_0\)).
By Remark~\ref{rm:geofactor}, \(\langle Y-Y\rangle\subset D_y\).
The last coordinate in \(\Lie J_y\) above \(Z\) runs over an affine
space parallel to \(\Lie D_y\). Its intersection with \(W_p\)
contains \(z\), is defined over \(k_0(Z)\), and has dimension
\(\dim D_y-c(D_y)\), by genericity of \(Z\).
Now \(\mathsf N\) on a multiple of \((Q,y)\) gives, for \(h=\dim H\),
\[
 h+\dim D_y\le\operatorname{trdeg}_{k_0} k_0(Z,y,z)
       \le h+\dim Y+\dim D_y-c(D_y).
\]
A positive-dimensional \(Y\) would contradict \eqref{eq:strict}.
Thus \(y\) is algebraic, which reduces the claim to the first part.
\end{proof}

For the variety \(B\) of Lemma~\ref{ab:slope},
\eqref{eq:strict} follows if \(c(D)>\beta\dim D\) for all nonzero
geometric \(D\) and \(\dim Y\le\beta\dim\langle Y-Y\rangle\)
for all such \(Y\). This sufficient test leads to the following
restriction-of-scalars calculation.

\begin{corollary}\label{ab:weil}
Assume the same external inputs as in Corollary~\ref{ab:stoll}, with \(\mathsf N\) on the cyclic closures for the restriction of scalars. Let \(C/K\) be a smooth proper geometrically connected curve of genus \(g\ge2\) over a number field with Jacobian \(J\), let \(d_K=[K:\mathbb Q]\) and put \(B=\operatorname{Res}_{K/\mathbb Q}J\). If
\begin{equation}\label{ab:resrank}
       \operatorname{rank} D(\mathbb Q)<(1-1/g)\dim D
\end{equation}
for each \(\mathbb Q\)-simple isogeny factor \(D\) of \(B\), the conclusions of Corollary~\ref{ab:stoll} hold under these assumptions. In particular, when \(B\) is \(\mathbb Q\)-simple the rank condition is just
\[
                        \operatorname{rank}J(K)<d_K(g-1).
\]
\end{corollary}

\begin{proof}
Use the same morphism \(f:C\to J\) and take \(X\) to be the product over all embeddings of the conjugate image curves. If an irreducible subvariety \(Y\subset X\) has dimension \(s>0\), its projection on some \(s\) factors is dominant. Indeed the function field is generated up to algebraic extension by one nonconstant parameter from each nonconstant curve projection. A transcendence basis can be selected from these parameters. Thus \(\langle Y-Y\rangle\) projects onto the product of the corresponding \(s\) Jacobians, since each image curve generates by differences. It has dimension at least \(gs\). Lemma~\ref{ab:slope} and Theorem~\ref{ab:generalfinite} apply with \(\beta=1/g\) and generators of \(B(\mathbb Q)=J(K)\).

For a tuple surviving finite abelian descent on \(C\), the image under \(f\) belongs to the adelic closure of \(J(K)\) by the same argument as in Corollary~\ref{ab:stoll}. At all places over \(p\) together it belongs to the closure of \(B(\mathbb Q)\) in \(B(\mathbb Q_p)\). In particular the logarithm belongs to the simultaneous span of the columns after splitting into geometric factors. Projecting the finite set above and taking inverse images under \(f\), its conjugates and field conjugation gives one finite closed subscheme of \(C/K\) containing all the finite components. Apply the same finite-subscheme and section theorems as before.
\end{proof}

For example, absolute simplicity and pairwise geometric non-isogeny of the distinct conjugate Jacobians imply simplicity of the restriction of scalars over the rationals, by transitivity on the factors. The strict inequality in \eqref{ab:resrank} matters. When equality holds the dimension estimate can allow a positive-dimensional algebraic locus. The use of all completions is related to the method of \cite{AbSiksek}. Here the conclusion is a uniform finite algebraic support for the simultaneous logarithmic condition.

\subsection{What the local dimension test alone gives}

There is a useful distinction between finiteness over one finite
local field and a common finite set of global algebraic points.
Dogra \cite[Theorem~2.1 and Corollaries~2.1--2.2]{DogUI}
uses Ax--Schanuel and the image of the Albanese to study the
first issue for restriction of scalars. Compare also the
subgroup obstructions of Triantafillou \cite{Tri}.
The following version of the dimension argument uses
Corollary~\ref{cor:local} and the actual local span. It requires
neither \(\alg\) nor \(\num\).

\begin{proposition}[A fixed local field]\label{prop:singlefield}
Let \(X\subset A\) be closed over \(k_0\), and let
\(W\subset\Lie A_{\C_p}\) be a vector space defined over \(K_p\).
Put \(c_W(D)=\dim D-\dim(W\cap\Lie D_{\C_p})\).
Suppose that for each positive-dimensional irreducible
\(Y\subset X\) over \(k_0\),
\[
                  \dim Y\le c_W(\langle Y-Y\rangle).
\]
Then every \(y\in X(\C_p)\) with \(\log_A y\in W\) lies in
\(X(K_p)\). For each finite extension of \(\Q_p\) containing
fields of definition of the data, only finitely many such points
are rational over that extension.
\end{proposition}

\begin{proof}
Let \(s=\Abtr_{K_p}K_p(y)>0\) and let \(D=D_{\rm loc}\)
for \(y\), of dimension \(d\). The fibre of \(X\to A/D\)
through \(y\) contains its \(K_p\)-locus, hence has dimension
at least \(s\). Since the morphism is proper and defined over
\(k_0\), upper semicontinuity gives a fibre over a \(k_0\)-point
with a component \(Y\) of dimension at least \(s\).
Its differences lie in \(D\). Thus \(s\le c_W(D)\), by
monotonicity. On the other hand, the projected logarithm
belongs to \(\Lie(A/D)(K_p)\). Its fibre inside \(W\) is an
affine space over \(K_p\) of dimension \(d-c_W(D)\). Hence
Corollary~\ref{cor:local} gives
\[
 d+1\le\Abtr_{K_p}K_p(y,\log_A y)
                  \le s+d-c_W(D)\le d ,
\]
a contradiction.

For the finiteness statement let \(L\) be the fixed local field.
Cover the compact set \(A(L)\) by finitely many small closed
coordinate balls on which the logarithm is analytic. Use charts
over \(L\), so that a point in a ball with all coordinates in
\(K_p\) is defined over \(K_p\), and conversely. The equations
of \(X\) and the linear tests on the logarithm cut out an
affinoid space on each ball after extension to \(\C_p\).
If it has positive dimension, Noether normalization gives a
finite surjection to a positive-dimensional closed polydisc.
The normalization parameters can be taken polynomial in
the chart coordinates over \(K_p\). Indeed the Weierstrass
argument in \cite[\S2.2, Lemma~7 and Corollary~11]{Bosch}
uses triangular substitutions adding integral powers of the
last variable, followed by projections. By lying over, a
\(\C_p\)-point of the polydisc with one coordinate outside
\(K_p\) would lift to a point outside \(X(K_p)\).

Such coordinates exist by Baire's theorem. In the closed unit
ball, elements of degree at most \(n\) over \(\Q_p\) form a
closed set by compactness of the coefficients of monic integral
polynomials of degree \(n\). This set has empty interior, since
the difference of two such elements has degree at most \(n^2\),
whereas any ball about zero contains elements of arbitrarily
large degree. Thus every affinoid in the cover is zero-dimensional
or empty and has only finitely many points.
\end{proof}

For a curve generating \(A\) by differences any proper \(W\) suffices for this last
argument. In Theorem~\ref{ab:generalfinite}, under \(\alg\) the
space \(W_p\) is defined over \(K_p\) by its algebraic-point
logarithms and \(c_{W_p}=c\). Consequently one need only assume
\(\num\) there for dense cyclic points over finite local extensions.
The additional conclusion under the strict inequality is the
description by a \emph{single} finite set over \(k_0\).
In the elliptic quotient example of \S\ref{ab:descent}, varying
the finite extension already produces infinitely many solutions.

\clearpage
\appendix
\section{A comparison giving the short-path bound}\label{app:annulus}

We give details of the auxiliary comparison used to motivate
Hypothesis~\ref{hyp:short}. Its two parts have different primes.
At \(\ell\) we need a lower bound on the span of a global Galois
orbit. At \(p\) we need one point on a motivic orbit at which
the retained coordinates take the prescribed values. The
two-endpoint method in this appendix is from the author's public
preprint \cite[Proposition~4.1 and \S4]{ChenMT}. We include
the argument and specify the external inputs so that no theorem
of that preprint is required. For the good-reduction comparison
with Coleman functions see \cite[Proposition~5.3]{DC}.

\subsection{Realizations and the span calculation}

Use the following external statements in their indicated scope.

\begin{enumerate}[label=\textup{R\arabic*.},leftmargin=*]
\item For a number field \(K\) splitting the punctures,
use the mixed Tate realizations of unipotent paths between
ordinary or tangential base points, including composition and the
inertia map \(\Q(1)\to\operatorname{Lie}\pi_1\) at a tangent,
from \cite[\S\S3--4, Theorem~4.4 and (4.4.2)]{DG}.
For the global \(\ell\)-adic comparison use the realization
equivalence of \cite[discussion after (94) and Theorem~3.12]{Gon},
on mixed Tate systems unramified outside a finite set containing
the primes over \(\ell\). One may enlarge the set for each finite
system and pass first to a totally imaginary field. Compare
\cite[\S4]{AbOZ} for the unramified case over the integers
and \cite[\S4]{GoMT} for a dyadic account over number fields.

\item Use tensor-compatible potentially semistable, Hyodo--Kato
and de Rham realization for geometric motives over the local
field, including the cohomology of the doubles below. The
comparisons needed are \cite[\S4.2, (4.2) and the comparison
preceding Remark~4.16]{DN} and \cite[\S3.1.3]{ShaHK}. Use a
single choice of the Hyodo--Kato comparison throughout.
For geometric analytification use
\cite[Theorems~5.1 and 5.3]{ShaHK}, with their compatibility
with Frobenius and the de Rham comparison.

\item Use restriction to dagger spaces and descent for the
\'eh topology, the dagger Hyodo--Kato comparison and finiteness
on smooth quasi-compact dagger spaces as in
\cite[\S2.3, Propositions~3.11 and A.7]{ShaHK}. The restriction
on a smooth dagger affinoid uses overconvergent cohomology, i.e.
the limit over strict neighborhoods
\cite[Lemma~3.23, Remark~3.24 and Proposition~3.25]{Bosco}.
For completed coefficients compare also
\cite[Theorems~3.28 and 3.29]{Bosco}.
\end{enumerate}

\begin{proposition}\label{prop:ann}
With R1--R3 the bound in Hypothesis~\ref{hyp:short} holds
for the short paths of Sections~14 and 17. In fact if \(n_0\ge1\)
and \(n\) are as there, then
\[
          q_2(d)\ \ge\ \binom{\lfloor d/n_0\rfloor+n}{n}.
\]
\end{proposition}

\begin{proof}
In R1 the realization equivalence gives density on the finite
Tannakian group in use. To see the point, the category of mixed
Tate \(\ell\)-adic representations in that statement is full
and closed under subquotients. A Galois-stable subspace of any
tensor construction is again mixed Tate, by taking its induced
filtration with Tate grades. By the equivalence it is a subobject
over \(\Q_\ell\). Thus Galois and the realized group have the
same invariant subspaces in all tensor constructions. This
determines the algebraic group, by the stabilizer-of-a-line
description of a closed subgroup. For the subcategory generated
by the indicated objects use its image group. The grading torus
and unipotent radical are connected, so passage to any further
finite extension does not change the image closure. The
augmentation argument of Section~14 proves (b).

For (a) use the fibre functor given by the Tate gradeds, identified
in de Rham coordinates by the splitting from the Hodge filtration.
Indeed the only Hodge index of the \(j\)-th homological Tate
grade is \(-j\), so its lift in \(W_{-2j}\cap F^{-j}\) is unique.
On a path of a split punctured line these are the word coordinates
in the logarithmic forms, with later forms on the left.
On the other hand the potentially semistable realization splits
by Frobenius, with the \(j\)-th Tate grade of slope \(-j\).
These splittings commute with morphisms, direct sums and tensor
products. Explicitly, after a finite local extension of residue
degree \(f\) on which the data are semistable, use the distinct
eigenvalues \(p^{-fj}\) of the linearized \(f\)-th power.
The action on each grade is scalar, so the product of the distinct
linear factors kills the filtered operator. The resulting
splitting is independent of enlarging the extension, by uniqueness.
For rational graded vectors the lifts have semilinear Frobenius
eigenvalue \(p^{-j}\). This uniqueness persists in geometric
coefficients. A difference in a deeper grade \(i>j\) would give
\(p^{-i}\sigma a=p^{-j}a\) there for an isometric Frobenius
\(\sigma\), which forces \(a=0\).

Transport the latter splitting to de Rham coordinates by R2.
It agrees with the Hodge splitting on Tate gradeds by the Tate
comparison. Thus the map sending the Hodge lifts to these new
lifts is one unipotent tensor automorphism \(u\) for the whole
finite diagram. We may include higher truncations when needed.
We now compute its action on the empty vector at a short endpoint.

\paragraph{Two ordinary endpoints.}
Write \(X=\G_m\setminus\Sigma,\ Y=\G_m\), take \(y=-x\),
and use \(x,y\) as ordinary endpoints. At \(p=2\) the points
are still distinct in the generic fibre. For \(Z=X,Y\) and
\(m\ge1\) put
\[
  f_m=(T_1-x)(T_m-y)\prod_{i=1}^{m-1}(T_i-T_{i+1}),\qquad
  B_m(Z)=\{b(b-f_m)=0\}\longrightarrow Z^m .
\]
The involution \(b\mapsto f_m-b\) exchanges the copies of \(Z^m\)
glued along \(D_m=\{f_m=0\}\). Its negative part in degree
\(m\) is \(H^m(Z^m,D_m)\). Indeed the complex for the union
has the two copies mapping by difference to their intersection.
The switch changes the sign on that intersection, and in the
negative summand the difference coordinate gives the relative
complex. We work over fields of characteristic zero.
This gives a variety to which R2 applies before taking the
summand, avoiding any inference of compatibility of cones
from separate isomorphisms of cohomology groups.

The dual relative group is the linearized path through
length \(m\), by Beilinson's construction
\cite[Propositions~3.4 and 3.10, \S\S3.11--3.13]{DG} and
\cite[Proposition~3.2]{AbOZ}. For clarity, imposing a subset
of the successive equalities leaves one free variable for
each block of the chain not meeting an endpoint. The full
intersection is empty. In the alternating face resolution,
summing over the copies with \(s\) free variables and dividing
out degeneracies gives the normalized bar complex.
Number the \(m+1\) gaps from zero. After shifting by \(m\),
use sign \((-1)^{\sum_{j\in J}j+\binom{|J|}{2}}\) on the
summand imposing \(J\). Deleting the \(i\)-th remaining gap,
counting from zero, has sign \((-1)^{s+i}\), since a gap
numbered \(b\) has \(b-i\) imposed predecessors. These are
the bar cofaces. The reduced cochain motive of \(Z\) is a sum
of \(\Q(-1)[-1]\) by localization and a rational base point.
After normalization and the shift the terms are tensor powers
of Tate objects in degree zero. The description therefore
applies to a mixed Tate object, with the natural comparison
to its ordinary-endpoint realizations.

\paragraph{The restriction map.}
On the dagger annulus \(\mathcal A\) with \(V=T/x\) and
\(|V|=1\), all the maps to \(X,Y\) extend to strict
neighborhoods because \(|x|_p<|b|_p\) for \(b\in\Sigma\).
Form the same double on \(\mathcal A^m\).
Restriction gives a diagram on negative cohomology
\[
   H^m(B_m(X))^-\ \longrightarrow\
   H^m(B_m(\mathcal A))^-\ \longleftarrow\
   H^m(B_m(Y))^-
\]
in both geometric Hyodo--Kato and de Rham cohomology.
Here R2 and R3 identify algebraic groups with their analytic
counterparts and allow restriction. To see the descent used for
the middle term, blow up the double in the ideal \((b,f_m)\).
Its square is \(f_m(b,f_m)\), so the \(f_m\)-chart covers.
Adjoining the idempotent \(b/f_m\) separates the two copies,
whose inverse image of the center is two copies of \(D_m\).
The blowup square yields the same difference complex.
For a union \(gh=0\) of two groups of faces, separate them
by blowing up \((g,h)\). On the union its square equals
\((g+h)(g,h)\), and \(g+h\) is a nonzerodivisor because
the two factors have no common component. The idempotent
\(g/(g+h)\) separates the branches. Repeating on intersections
recovers the alternating face resolution. All its nonempty
intersections are smooth powers of the annulus. Thus the
finiteness in R3 suffices term by term.

The right arrow is an isomorphism. In de Rham cohomology,
on each power the inclusion of the exterior algebra on the
\(dV_i/V_i\) is a quasi-isomorphism. On a Laurent monomial
of nonzero multidegree contract with a coordinate Euler
derivation and divide by its nonzero exponent. This costs
only polynomial growth in the exponents and so preserves
overconvergence. The same computation for Laurent polynomials
gives the assertion for the algebraic torus. The resolutions
therefore give an isomorphism on the negative part. By finite
dimensionality and R3 the same is true before extension of
scalars in Hyodo--Kato cohomology, with Frobenius. Invert this
arrow and dualize. We obtain a Frobenius-equivariant map
from torus path homology to that for \(X\), with the following
de Rham description.

\paragraph{The two coefficients that suffice.}
Use the noncommuting alphabet \(X_0,X_b\) for \(b\in\Sigma\) and set
\[
 \Omega=X_0\,dT/T+\sum_{b\in\Sigma}X_b\,dT/(T-b),\qquad
 d\Psi=\Omega\Psi-\Psi X_0\,dT/T,\qquad \Psi(0)=1.
\]
There is a unique series regular at zero in each truncation.
At power \(j>0\) invert \(j-\operatorname{ad}(X_0)\) by a
finite geometric sum. Equivalently work in increasing word
length. Each integration costs at most a power of \(j\),
and the \(dT/(T-b)\) have geometric bounds. At a fixed
length the power coefficients are bounded by a fixed
polynomial in \(j\) times \((\min_b|b|_p)^{-j}\).
Thus \(\Psi\) converges past the annulus. For words ending
on the right in a nonzero letter the final term of the
differential equation is absent and the coefficients at
\(x\) are exactly the \(I_w(x)\) of Section~14.

For an indeterminate \(L\) the map on path homology just
constructed takes the torus exponential \(\exp(LX_0)\) to
\[
                         \Psi(y)\exp(LX_0)\Psi(x)^{-1} .
\]
Here \(L\) is a formal endpoint value of a primitive of \(dT/T\).
To verify the formula, let \(E=\mathcal O^\dagger(\mathcal A)\).
In \(E[L]\) give \(L\) differential \(dT/T\). Every one-form
has a primitive, unique after normalization to zero at \((x,0)\).
On \(V^j\) with \(j\ne0\), invert \(j+\partial_L\) on polynomials
by a finite sum. At \(j=0\) integrate the polynomial in \(L\).
The same polynomial loss preserves overconvergence. Successive
normalized primitives of the forms in chronological order,
evaluated at \((y,L)\), compute the map. In fact the tensor
powers of the two-term complex \(E\to E\,dT/T\) compute the
face complexes by the Laurent calculation. The degree-zero
bar relations are integration by parts. For example a slot
\(dh\) between two forms gives the difference of inserting
\(h\) in the next and the preceding form, with the endpoint
value if the adjacent form is absent. This follows from the
two adjacent cofaces with the signs above. Normalized primitives
respect these relations and assign \(L^i/i!\) to \(i\) torus
letters. They give the solution of \(dC=\Omega C\) with value
one at \((x,0)\), which is the displayed expression.

The torus path from \(x\) to \(y\) is split in rational mixed
Tate objects, since \(y/x=-1\) has trivial rational Kummer
class and the torus truncations are symmetric powers of the
length-one extension. The coefficients of \(1,L\) in the
last display are therefore the Frobenius lifts of the empty
vector and of \(X_0\) in path homology on \(X\). Their lowest
grades are respectively \(1,X_0\), and uniqueness was checked
above. Let \(J(z)\) be the image under \(u\) of the empty path
from the tangent \(0^+\) to \(z\). By composition through
that tangent and the motivic inertia map of R1, the same two
lifts are \(J(y)J(x)^{-1}\) and \(J(y)X_0J(x)^{-1}\).
Taking the inverse of the first times the second gives
\[
         J(x)X_0J(x)^{-1}=\Psi(x)X_0\Psi(x)^{-1}.
\]
Hence through degree \(m-1\), \(\Psi(x)^{-1}J(x)\) is a
series in \(X_0\) alone. Indeed a homogeneous polynomial
commuting with \(X_0\) has every word beginning with \(X_0\)
in positive degree. Cancel this initial letter and induct.
Right multiplication by such a series of constant term one
preserves every coefficient ending in a nonzero letter.
Taking \(m\) at least one higher than the desired truncation
proves (a). The extra Kummer logarithms in Section~17 are
length-one short values, by taking \(x=1-\gamma_j^a,\ b=1\)
when nonzero. Tensor compatibility supplies the same \(u\)
for the entire list. The monomial count of Section~14
now proves the proposition.
\end{proof}

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{BPSS}
\small\raggedright
\bibitem[AC]{AbAC}
OpenAI, \href{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Adelic-comparison-for-tensors-and-Hodge-filtrations-December-11-2026}{\emph{Adelic comparison for tensors and Hodge filtrations}}, 11 December 2026 release.
\bibitem[AR]{AltRed}
F.~Alderliefste (coordinator), Gemini 4 Neon and GPT-6.3 Astra,
\emph{Reduction detects containment up to a multiple in an abelian subvariety of a semiabelian variety}, \href{https://hexagonmath.org/2612.04460v2}{Hexagon 2612.04460v2}.
\bibitem[AT]{AbAT}
OpenAI, \href{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Arithmetic-tensor-geometry-December-11-2026}{\emph{Arithmetic tensor geometry}}, 11 December 2026 release.
\bibitem[Ax]{Ax}
J.~Ax, \emph{On Schanuel's conjectures}, Ann. of Math. (2) \textbf{93} (1971), 252--268.
\bibitem[AxF]{AxF}
J.~Ax, \emph{Some topics in differential algebraic geometry. I. Analytic subgroups of algebraic groups}, Amer. J. Math. \textbf{94} (1972), 1195--1204.
\bibitem[BBP]{BBP}
F.~Baril Boudreau and A.~Perucca, \href{https://doi.org/10.1016/j.jnt.2025.01.004}{\emph{Kummer theory for function fields}},
J. Number Theory \textbf{271} (2025), 504--525.
\bibitem[BE]{AbBE}
D.~Bertrand and B.~Edixhoven,
\emph{Pink's conjecture on unlikely intersections and families of
semi-abelian varieties}, J. \'Ec. polytech. Math.
\textbf{7} (2020), 711--742.
\bibitem[Be]{BeK}
D.~Bertrand, \emph{Galois representations and transcendental numbers},
in New Advances in Transcendence Theory, Cambridge Univ. Press (1988), 37--55.
\bibitem[Bm]{BMot}
C.~Bertolin, \emph{Le radical unipotent du groupe de Galois motivique d'un 1-motif}, \href{https://arxiv.org/abs/math/0305046v1}{arXiv:math/0305046v1}.
\bibitem[Bo]{AbBog}
F.~A.~Bogomolov, \emph{Points of finite order on an Abelian variety},
Math. USSR-Izv. \textbf{17} (1981), 55--72.
\bibitem[BoR]{Bosch}
S.~Bosch, \emph{Lectures on Formal and Rigid Geometry}, Lecture Notes in Mathematics \textbf{2105}, Springer, 2014.
\bibitem[BPSS]{BPSS}
C.~Bertolin, P.~Philippon, B.~Saha and E.~Saha, \href{https://doi.org/10.1016/j.jalgebra.2021.12.040}{\emph{Semi-abelian analogues of Schanuel conjecture and applications}}, J. Algebra \textbf{596} (2022), 250--288. Numbering here follows \href{https://arxiv.org/abs/2010.15170v2}{arXiv:2010.15170v2}.
\bibitem[Bs]{Bosco}
G.~Bosco, \emph{Rational \(p\)-adic Hodge theory for rigid-analytic varieties}, \href{https://arxiv.org/abs/2306.06100}{arXiv:2306.06100}.
\bibitem[BSW]{BSW}
A.~Burungale, C.~Skinner and X.~Wan, \emph{A refined non-vanishing of the \(p\)-adic logarithm of a rational point on an abelian variety}, \href{https://arxiv.org/abs/2603.20886v2}{arXiv:2603.20886v2}.
\bibitem[Bt]{BeSch}
C.~Bertolin, \emph{A conjecture in Schanuel style for 1-motives}, \href{https://arxiv.org/abs/2509.08700}{arXiv:2509.08700}.
\bibitem[Ch1]{ChenMT}
S.~Chen, \emph{Numerical \(p\)-adic periods of mixed Tate motives and Schneider's conjecture}, \href{https://hexagonmath.org/2612.09205v1}{Hexagon 2612.09205v1}.
\bibitem[Ch2]{ChenSec}
S.~Chen, \emph{Finite solvable descent on curves and the section conjecture over number fields}, \href{https://hexagonmath.org/2612.08588v2}{Hexagon 2612.08588v2}.
\bibitem[Co]{AbCol}
R.~F.~Coleman, \emph{Duality for the de Rham cohomology of an abelian scheme},
Ann. Inst. Fourier \textbf{48} (1998), 1379--1393. \href{https://doi.org/10.5802/aif.1659}{DOI 10.5802/aif.1659}.
\bibitem[Cr]{Cr}
B.~Creutz, \emph{Adelic Mordell--Lang and the Brauer--Manin obstruction}, \href{https://arxiv.org/abs/2510.25931}{arXiv:2510.25931}.
\bibitem[Da]{Dav}
M.~Davidson, \emph{Algebraic independence of \(p\)-adic zeta and \(L\)-values}, \href{https://hexagonmath.org/2612.02000v1}{Hexagon 2612.02000v1}.
\bibitem[DC]{DC}
I.~Dan-Cohen, \emph{On Andr\'e periods of mixed Tate motives}, \href{https://arxiv.org/abs/2502.17404}{arXiv:2502.17404}.
\bibitem[DG]{DG}
P.~Deligne and A.~B.~Goncharov, \emph{Groupes fondamentaux motiviques de Tate mixte}, \href{https://arxiv.org/abs/math/0302267v2}{arXiv:math/0302267v2}.
\bibitem[DN]{DN}
F.~D\'eglise and W.~Nizio\l, \emph{On \(p\)-adic absolute Hodge cohomology and syntomic coefficients, I}, \href{https://arxiv.org/abs/1508.02567v2}{arXiv:1508.02567v2}.
\bibitem[Do]{Dog}
N.~Dogra, \emph{The Chabauty--Coleman method and \(p\)-adic linear forms in logarithms}, \href{https://arxiv.org/abs/2008.09560v1}{arXiv:2008.09560v1}.
\bibitem[Do2]{DogUI}
N.~Dogra, \href{https://doi.org/10.1007/s00208-023-02638-2}{\emph{Unlikely intersections and the Chabauty--Kim method over number fields}}, Math. Ann. \textbf{389} (2024), 1--62.
\bibitem[Er]{AbErr}
M.~Stoll, \href{https://msp.org/ant/2007/1-4/ant-v1-n4-x01-Errata-FiniteDescent.pdf}{\emph{Errata to Finite descent obstructions and rational points on curves}}.
\bibitem[Fa]{AbFaltings}
G.~Faltings, \emph{Endlichkeitss\"atze f\"ur abelsche Variet\"aten
\"uber Zahlk\"orpern}, Invent. Math. \textbf{73} (1983), 349--366,
with correction in \textbf{75} (1984), 381.
\bibitem[FP]{FP}
C.~Fuchs and D.~H.~Pham, \emph{Some applications of the \(p\)-adic analytic subgroup theorem}, \href{https://arxiv.org/abs/1412.1248v2}{arXiv:1412.1248v2}.
\bibitem[FW]{AbFW}
Y.~Fan and X.~Wan, \emph{Nondegeneracy of Schneider's cyclotomic
height at primes of good ordinary reduction},
\href{https://hexagonmath.org/2612.01654v1}{Hexagon 2612.01654v1}.
\bibitem[Ga]{AbGanz}
D.~Ganz (contributor), \emph{Computing bounds for \(p\)-adic closures of rational points}, \href{https://hexagonmath.org/2612.01545v1}{Hexagon 2612.01545v1}, 2026.
\bibitem[Go1]{AbGoel}
D.~Goel, \emph{Abelian Lindemann--Weierstrass, Elliptic Four
Exponentials, and Split Semi-Abelian Schanuel Are True},
\href{https://hexagonmath.org/2612.01642v2}{Hexagon 2612.01642v2}.
\bibitem[Go2]{GoMT}
D.~Goel, \emph{Grothendieck's (1966) period conjecture holds for mixed Tate motives over every number field}, \href{https://hexagonmath.org/2612.01575v1}{Hexagon 2612.01575v1}.
\bibitem[Go3]{GoKim}
D.~Goel, \emph{Kim's (2005) nonabelian Chabauty method proves Mordell's conjecture over every number field}, \href{https://hexagonmath.org/2612.03058v2}{Hexagon 2612.03058v2}.
\bibitem[Go4]{GoEll}
D.~Goel, \emph{The elliptic Schanuel conjecture holds, completing all seven Bertolin--Waldschmidt conjectures}, \href{https://hexagonmath.org/2612.01656v1}{Hexagon 2612.01656v1}.
\bibitem[Go5]{GoTrans}
D.~Goel, \emph{Uniform subgroup transfer for periods of abelian varieties and elliptic curves}, \href{https://hexagonmath.org/2612.01622v1}{Hexagon 2612.01622v1}.
\bibitem[Gon]{Gon}
A.~B.~Goncharov, \emph{Multiple polylogarithms and mixed Tate motives}, \href{https://arxiv.org/abs/math/0103059v4}{arXiv:math/0103059v4}.
\bibitem[Ha]{AbHain}
R.~Hain, \href{https://doi.org/10.2140/gt.2020.24.1841}{\emph{Hodge theory of the Goldman bracket}},
Geom. Topol. \textbf{24} (2020), 1841--1906.
\href{https://arxiv.org/abs/1710.06053v4}{arXiv:1710.06053v4}.
\bibitem[HJ]{HJ}
K.~He and W.~Jian, \emph{Waldschmidt's rank conjecture and algebraic independence of \(p\)-adic abelian logarithms}, \href{https://hexagonmath.org/2612.08419v1}{Hexagon 2612.08419v1}.
\bibitem[HZ]{HZ}
R.~Hain and S.~Zucker, \href{https://doi.org/10.1007/BF01405093}{\emph{Unipotent variations of mixed Hodge structure}},
Invent. Math. \textbf{88} (1987), 83--124.
\bibitem[IW]{IW}
A.~Iovita and A.~Werner, \emph{\(p\)-adic height pairings on abelian varieties with semistable ordinary reduction}, \href{https://arxiv.org/abs/math/0209362v1}{arXiv:math/0209362v1}.
\bibitem[JK]{JK}
R.~Jaoui and J.~Kirby, \emph{Integration in finite terms and exponentially algebraic functions}, \href{https://arxiv.org/abs/2510.26248v1}{arXiv:2510.26248v1}.
\bibitem[Jo]{AbJos}
P.~Jossen, \emph{On the Mumford--Tate conjecture for 1-motives},
Invent. Math. \textbf{195} (2014), 393--439.
Numbering follows \href{https://arxiv.org/abs/1107.5259v2}{arXiv:1107.5259v2}.
\bibitem[JR]{JR}
O.~Jacquinot and K.~A.~Ribet, \href{https://doi.org/10.1016/0022-314X(87)90020-5}{\emph{Deficient points on extensions of abelian varieties by \(\G_m\)}},
J. Number Theory \textbf{25} (1987), 133--151.
\bibitem[Ki]{Kir}
J.~Kirby, \emph{The theory of the exponential differential equations of semiabelian varieties}, \href{https://arxiv.org/abs/0708.1352v3}{arXiv:0708.1352v3}.
\bibitem[Ki2]{Ki2}
J.~Kirby, \emph{Exponential algebraicity in exponential fields}, \href{https://arxiv.org/abs/0810.4285v2}{arXiv:0810.4285v2}.
\bibitem[Ko]{Kow}
P.~Kowalski, \emph{Ax--Schanuel condition in arbitrary characteristic}, \href{https://arxiv.org/abs/1402.1951v3}{arXiv:1402.1951v3}.
\bibitem[LL]{LL}
C.~D.~Long and A.-A.~Le Blanc, \emph{A relative Schanuel theorem over fields of periods}, \href{https://hexagonmath.org/2612.01535v1}{Hexagon 2612.01535v1}.
\bibitem[LL2]{LL1}
C.~D.~Long and A.-A.~Le Blanc, \emph{The Grothendieck--Andr\'e period conjecture for arbitrary 1-motives}, \href{https://hexagonmath.org/2612.01652v1}{Hexagon 2612.01652v1}.
\bibitem[Lo]{Lo}
E.~Looijenga, \emph{On the motivic description of truncated fundamental group rings}, \href{https://arxiv.org/abs/2403.03748v2}{arXiv:2403.03748v2}.
\bibitem[Ma]{AbMasser}
D.~W.~Masser, \emph{Small values of the quadratic part of the
N\'eron--Tate height on an abelian variety},
Compos. Math. \textbf{53} (1984), 153--170.
\bibitem[McQ]{AbMcQ}
M.~McQuillan, \href{https://doi.org/10.1007/BF01241125}{\emph{Division points on semi-abelian varieties}}, Invent. Math. \textbf{120} (1995), 143--159.
\bibitem[MP]{AbMP}
OpenAI, \href{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Monodromy-and-algebraic-relations-among-periods-December-11-2026}{\emph{Monodromy and algebraic relations among periods}}, 11 December 2026 release.
\bibitem[MT]{AbMazTate}
B.~Mazur and J.~Tate, \emph{Canonical height pairings via biextensions},
in Arithmetic and Geometry, Vol.~I, Progress in Mathematics
\textbf{35}, Birkh\"auser (1983), 195--237.
\bibitem[Mt]{MaT}
T.~Matev, \emph{The \(p\)-adic analytic subgroup theorem and applications}, \href{https://arxiv.org/abs/1010.3156v1}{arXiv:1010.3156v1}.
\bibitem[ND]{NgD}
K.-H.~Nguyen-Dang, \emph{Ribet points, geometric divisibility sequence and order of reductions on semiabelian varieties}, \href{https://arxiv.org/abs/2608.19742v2}{arXiv:2608.19742v2}.
\bibitem[OMT]{OMT}
OpenAI, \href{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-Mumford-Tate-conjecture-for-abelian-varieties-December-11-2026}{\emph{The Mumford--Tate conjecture for abelian varieties}}, 11 December 2026 release.
\bibitem[OZ]{AbOZ}
OpenAI, \href{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Algebraic-independence-of-odd-zeta-values-December-11-2026}{\emph{Algebraic independence of odd zeta values}}, 11 December 2026 release.
\bibitem[Pe]{Per}
F.~Perissinotto, \emph{Kummer theory for abelian varieties},
\href{https://hdl.handle.net/10993/61819}{University of Luxembourg repository, 2024}.
\bibitem[Po]{Po}
B.~Poonen, \emph{The \(p\)-adic closure of a subgroup of rational points on a commutative algebraic group}, \href{https://arxiv.org/abs/0711.5028v1}{arXiv:0711.5028v1}.
\bibitem[PS]{AbPS}
OpenAI, \href{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-p-adic-Schanuel-conjecture-December-11-2026}{\emph{The \(p\)-adic Schanuel conjecture}}, 11 December 2026 release.
\bibitem[Ri]{Ri}
K.~A.~Ribet, \emph{Kummer theory on extensions of abelian varieties by tori},
Duke Math. J. \textbf{46} (1979), 745--761.
\bibitem[SA]{Sim}
OpenAI, \href{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Simultaneous-adelic-comparison-and-arithmetic-tensor-geometry-December-14-2026}{\emph{Simultaneous adelic comparison and arithmetic tensor geometry}}, 14 December 2026 release.
\bibitem[Sch]{Sch}
OpenAI, \href{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Schanuels-conjecture-December-11-2026}{\emph{Schanuel's conjecture}}, 11 December 2026 release.
\bibitem[Sec]{AbLocal}
OpenAI, \href{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/The-p-adic-section-conjecture-October-6-2026}{\emph{The \(p\)-adic section conjecture}}, 6 October 2026 release.
\bibitem[Sh]{ShaHK}
X.~Shao, \emph{Hyodo--Kato cohomology in rigid geometry: some foundational results}, \href{https://arxiv.org/abs/2502.13315v1}{arXiv:2502.13315v1}.
\bibitem[Sha]{AbSha}
OpenAI, \href{https://github.com/openai/math/tree/25d68c071b4859f800ddbe07a3d51f37830104d2/preprints/Finiteness-of-Tate-Shafarevich-groups-of-abelian-varieties-over-number-fields-December-19-2026}{\emph{Finiteness of Tate--Shafarevich groups of abelian varieties over number fields}}, 19 December 2026 release.
\bibitem[Si]{AbSiksek}
S.~Siksek, \emph{Explicit Chabauty over number fields}, \href{https://arxiv.org/abs/1010.2603}{arXiv:1010.2603}.
\bibitem[St]{AbStoll}
M.~Stoll, \emph{Finite descent obstructions and rational points on curves}, Algebra Number Theory \textbf{1} (2007), 349--391. We use the \href{https://www.mathe2.uni-bayreuth.de/stoll/papers/covers-revised.pdf}{revised text}.
\bibitem[Stf]{AbStef}
S.~L.~Stefansson, \emph{Algebraic independence of \(p\)-adic elliptic
logarithms and Bernardi heights},
\href{https://hexagonmath.org/2612.03870v1}{Hexagon 2612.03870v1}.
\bibitem[Stx]{Stix}
J.~Stix, \emph{On the birational section conjecture with local conditions}, Invent. Math. \textbf{199} (2015), 239--265. Numbering follows \href{https://arxiv.org/abs/1203.3236v3}{arXiv:1203.3236v3}.
\bibitem[Tri]{Tri}
N.~Triantafillou, \emph{Restriction of scalars Chabauty and the \(S\)-unit equation}, \href{https://arxiv.org/abs/2006.10590}{arXiv:2006.10590}.
\bibitem[Tr]{Tr}
S.~Tronto, \emph{Division in modules and Kummer theory}, \href{https://arxiv.org/abs/2111.14363}{arXiv:2111.14363}.
\bibitem[Wa]{AbWald}
M.~Waldschmidt, \emph{On the \(p\)-adic closure of a subgroup of rational points on an Abelian variety}, \href{https://arxiv.org/abs/1012.4823}{arXiv:1012.4823}, 2010.
\bibitem[We]{AbWerner}
A.~Werner, \href{https://doi.org/10.4171/dm/47}{\emph{Local heights on Abelian varieties and rigid analytic uniformization}},
Doc. Math. \textbf{3} (1998), 301--319.
\bibitem[ZY]{ZY}
Y.~Zhang and Y.~Yang, \emph{The generalized period conjecture for the category generated by 1-motives}, \href{https://hexagonmath.org/2612.01738v1}{Hexagon 2612.01738v1}.
\end{thebibliography}
\end{document}